\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,enumitem}
\usepackage{tikz,fancyhdr,xcolor,titlesec,needspace,xurl}
\definecolor{ink}{HTML}{16314A}
\definecolor{sea}{HTML}{00665F}
\definecolor{shade}{HTML}{E4EDED}
\usepackage[unicode,hypertexnames=false,colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfauthor={Kazuki Matoya}]{hyperref}
\hypersetup{pdftitle={A Deterministic Algorithm for Graphic Matroid Parity}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\setlist{topsep=4pt,itemsep=2.5pt,parsep=0pt,leftmargin=*}
\newcommand{\code}[1]{\textnormal{\small\texttt{#1}}}
\newcounter{algorithm}
\newenvironment{procedure}[2]{\par\smallskip\noindent\begin{minipage}{\linewidth}\color{ink}\hrule height .8pt\vspace{4pt}%
\refstepcounter{algorithm}\label{#1}%
\textsf{\bfseries Algorithm~\thealgorithm.\enspace #2}\par\vspace{4pt}\hrule height .3pt\vspace{3pt}\normalcolor\small\begin{enumerate}[label=\textsf{\bfseries\arabic*.},leftmargin=2em,itemsep=3pt,topsep=3pt]}{\end{enumerate}\vspace{2pt}\hrule height .5pt\end{minipage}\par\smallskip}

\usepackage{bookmark}
\makeatletter
\newcommand{\proofbookmark}[2]{\leavevmode\bookmark[level=#1,dest=\@currentHref]{#2}}
\makeatother
\hypersetup{pdfsubject={Maximum forest of edge pairs in the unit-cost arithmetic and comparison model},
 pdfkeywords={graphic matroid parity, matroid matching, shortest augmenting paths, deterministic algorithms, Lean 4}}

\newcommand{\MSTitle}{A Deterministic Algorithm for Graphic Matroid Parity}
\newcommand{\MSPaperTitle}{A Deterministic Algorithm for Graphic Matroid Parity}
\newcommand{\MSDisplayTitle}{A Deterministic Algorithm for\\Graphic Matroid Parity}
\newcommand{\MSShortTitle}{Graphic Matroid Parity}
\newcommand{\MSRecord}{Hexagon 2612.10384}
\newcommand{\MSRecordLink}{https://hexagonmath.org/2612.10384}
\newcommand{\MSBeforeDate}{Revision of \href{https://hexagonmath.org/2612.10384v2}{v2}\enspace\textperiodcentered\enspace }
\newcommand{\MSDate}{1 January 2027}
\newcommand{\MSMain}{thm:main}
\newcommand{\MSProofSection}{sec:lean}
\newcommand{\MSProofURL}{https://github.com/tomabou/math/tree/c3d168765d78454c491ab5cd581886c3f1e038ca/graphic-matroid-parity}
\newcommand{\MSProofID}{c3d168765d78}
\newcommand{\MSDeclaration}{GMP.main}
\newcommand{\MSProofFile}{https://github.com/tomabou/math/blob/c3d168765d78454c491ab5cd581886c3f1e038ca/graphic-matroid-parity/GMP.lean\#L70}
\newcommand{\MSTextWidth}{154mm}

\RequirePackage{geometry,xcolor,fancyhdr,titlesec,hyperref,etoolbox}
\providecommand{\MSTextWidth}{158mm}
\providecommand{\MSAuthor}{Kazuki Matoya}
\providecommand{\MSOrcid}{0009-0003-6714-827X}
\providecommand{\MSAuthorPage}{https://github.com/tomabou}
\providecommand{\MSDisplayTitle}{\MSTitle}
\providecommand{\MSPaperTitle}{\MSTitle}
\providecommand{\MSDate}{\today}
\providecommand{\MSRecord}{Preprint}
\providecommand{\MSRecordLink}{}
\providecommand{\MSBeforeDate}{}
\providecommand{\MSMain}{thm:main}
\providecommand{\MSProofSection}{sec:verification}
\providecommand{\MSProofURL}{}
\providecommand{\MSProofID}{}
\providecommand{\MSProofFile}{}
\providecommand{\MSDeclaration}{}
\providecommand{\MSProofHeading}{Formal verification}
\providecommand{\MSShortTitle}{\MSTitle}
\providecommand{\MSIfLink}[2]{\ifdefempty{#1}{#2}{\href{#1}{#2}}}
\definecolor{MSInk}{HTML}{15364A}
\definecolor{MSAccent}{HTML}{00635E}
\definecolor{MSSlate}{HTML}{41576A}
\definecolor{MSRule}{HTML}{A0BABB}
\title{\MSTitle}
\author{\MSAuthor}
\date{\MSDate}
\hypersetup{pdfauthor={\MSAuthor},pdftitle={\MSPaperTitle},pdflang={en},
  pdfdisplaydoctitle=true,colorlinks=true,linkcolor=MSAccent,
  citecolor=MSAccent,urlcolor=MSAccent,bookmarksnumbered=true}
\newcommand{\MSRoman}{\fontfamily{lmr}\selectfont}
\newcommand{\MSSans}{\fontfamily{lmss}\selectfont}
\newcommand{\MSPageNumber}{{\small\MSSans\color{MSInk}\thepage}}
\fancypagestyle{msopening}{\fancyhf{}\fancyfoot[C]{\MSPageNumber}%
 }
\titleformat{\section}{\normalfont\MSRoman\bfseries\fontsize{14}{17}\selectfont\color{MSInk}}%
  {\textcolor{MSAccent}{\thesection}}{.68em}{}
\titleformat{\subsection}{\normalfont\MSRoman\bfseries\fontsize{12}{15}\selectfont\color{MSInk}}%
  {\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .9ex minus .3ex}{1.25ex plus .25ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.85ex plus .25ex}
\newcommand{\MSRuleLine}[2]{\par\nobreak\nointerlineskip
  \hbox{\color{#1}\rule{\linewidth}{#2}}\par\nobreak}
\renewcommand{\maketitle}{%
  \thispagestyle{msopening}\pdfbookmark[1]{Title and abstract}{msopening}%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  {\MSSans\small\color{MSSlate}\MSIfLink{\MSRecordLink}{\textbf{\MSRecord}}%
     \hfill\MSBeforeDate\MSDate\par}
  \vspace{6pt}\MSRuleLine{MSAccent}{.85pt}\vspace{10pt}%
  {\MSRoman\bfseries\fontsize{18}{21.6}\selectfont\color{MSInk}%
    \raggedright\MSDisplayTitle\par}
  \vspace{7pt}%
  {\MSRoman\large\color{MSInk}\MSAuthor
    \hfill{\MSSans\footnotesize\href{https://orcid.org/\MSOrcid}{ORCID \MSOrcid}%
    \hspace{1.2em}\href{\MSAuthorPage}{Contact}}\par}
  \vspace{8pt}\MSRuleLine{MSRule}{.45pt}\vspace{7pt}%
  \endgroup}
\renewenvironment{abstract}{\par\begingroup\small\setlength{\parindent}{0pt}%
  \setlength{\parskip}{2.5pt}\textbf{\color{MSInk}Abstract.}\enspace\ignorespaces}%
  {\par\endgroup\nobreak\vspace{6pt}}
\newcommand{\MSGuide}[1]{%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  \MSRuleLine{MSRule}{.45pt}\vspace{6pt}%
  {\MSSans\small\bfseries\hyperref[\MSMain]{Theorem~\ref*{\MSMain}}%
   \hspace{1.3em}\hyperref[\MSProofSection]{\MSProofHeading}%
   \ifdefempty{\MSProofURL}{}{\hfill\href{\MSProofURL}{Proof sources \texttt{\MSProofID}}}\par}
  \ifdefempty{\MSProofFile}{}{%
   \vspace{2pt}{\small\color{MSSlate}\MSSans Lean 4\enspace
      \href{\MSProofFile}{\texttt{\MSDeclaration}}\par}%
  }%
  \vspace{2pt}{\small\color{MSSlate}\raggedright #1\par}%
  \vspace{6pt}\MSRuleLine{MSRule}{.45pt}\endgroup}

\begin{document}
\maketitle
\begin{abstract}
In graphic matroid parity, the $2m$ edges of an undirected multigraph on $n\ge1$ vertices come in prescribed pairs. We want to select as many whole pairs as possible without creating a cycle. Our deterministic algorithm takes $O(n+m\sqrt n\log(2n))$ time in the unit-cost arithmetic and comparison model. On graphs with $m=\Theta(n)$ after removing unusable pairs, duplicate pair types and isolated vertices, this lowers the deterministic bound from $O(n^2\log^6 n)$ for Gabow and Stallmann's algorithm to $O(n^{3/2}\log(2n))$. Two exchanges that are safe individually can create a cycle together. We use tree queries to test exchanges jointly without building a matrix that can have quadratically many nonzero entries even for a sparse graph. Lean 4 verifies optimality and the operation bound.
\end{abstract}
\MSGuide{Start with Figure~\ref{fig:cycle} and Algorithm~\ref{alg:main}, then see Section~\ref{sec:total} for the time bound and Section~\ref{sec:lean} for the Lean proof.}

\section{Introduction}\label{sec:intro}

Adding edges to a forest one at a time is enough to find a
maximum forest. Suppose instead that the edges come in pairs
and that we must take both edges of a pair or neither.
On five vertices consider the three pairs
\[
        A=(01,23),\qquad B=(01,12),\qquad C=(23,34),
\]
where $uv$ denotes an edge with ends $u,v$ and repeated
occurrences are distinct parallel copies. Taking $A$ prevents
us from adding either $B$ or $C$. Replacing $A$ by both gives
the path $0,1,2,3,4$. We have gained one pair at the cost of
changing three decisions. Our aim is to find several gains
from one search, even when the changes for different gains
interact.

Formally, the input gives the vertex count $n_{\rm in}$ of an
undirected multigraph and the endpoints of $2m_{\rm in}$ labeled
edges, four consecutive entries per pair. A set of pair indices
is feasible if all its edges together form a forest. A loop is
a cycle, as are two parallel edges joining distinct vertices.
The edges within a pair may have a common endpoint. The problem
of maximizing the cardinality of a feasible set is \emph{graphic
matroid parity}, also called the spanning tree parity problem.

\begin{theorem}\label{thm:main}
For $n_{\rm in}\ge1$ a maximum feasible set can be found
deterministically in the unit-cost arithmetic and comparison model in time
\begin{equation}\tag{U3}\label{eq:U3}
    O\!\left(n_{\rm in}
       +m_{\rm in}\sqrt{n_{\rm in}}\log(2n_{\rm in})\right).
\end{equation}
The output is a Boolean array indexed by the original pairs.
The algorithm requires neither the optimum value nor a
density assumption.
\end{theorem}

For $m_{\rm in}=\Theta(n_{\rm in})$ this gives
$O(n_{\rm in}^{3/2}\log(2n_{\rm in}))$ time. On sparse graphs
the bounds of Gabow and Stallmann~\cite{GS85} and
Terao~\cite{T} are both quadratic up to logarithmic factors.
Even writing out one fundamental matrix can take quadratic
time. Consider a path in the current forest with linearly many
additional edges joining its first quarter to its last. Each
additional edge has a fundamental cycle using a linear number
of path edges. Our algorithm keeps the tree and asks which
edges cross particular cuts. The challenge is to keep answering
these questions as the search contracts sets of positions and
a sequence of exchanges changes the tree.

\subsection{Related work}\label{subsec:related}

\paragraph{Two special cases.}%
\proofbookmark{3}{Two special cases}%
Take an ordinary loopless matching instance.
As in \cite[Section~1, footnote~1]{T}, replace each vertex by
two vertices. For each edge $uv$ create a pair consisting of
one edge between the two copies of $u$ and one between the two
copies of $v$. Give every occurrence a fresh label, including
parallel copies. Each component with edges consists of the two
copies of one vertex and the edges between them. Thus a cycle
occurs precisely when two chosen edges of the matching instance
share a vertex. With $v_0$ vertices and $e_0$ edges the
construction takes linear time and gives $n_{\rm in}=2v_0$,
$m_{\rm in}=e_0$ before simplification. The answer mask
already indexes the matching instance. See
\code{Tests/RawMatching.lean} for the reduction including
the cost of producing all four endpoint slots per label.

A second special case is the intersection of two graphic
matroids \cite[Section~1]{T}. Given two graphs with edges
indexed by a common set, take their disjoint union and pair
the two occurrences of each index. An index set gives a forest
in the union exactly when it gives a forest in each graph.
Both reductions take linear time. In a general instance of
graphic matroid parity the two edges of a pair can interact in
the same component, as they do for $B$ in the opening example.

These reductions suggest a target running time. Discard isolated
vertices in linear time. On $v$ remaining vertices and $e$
edges, the bipartite matching algorithm of Hopcroft
and Karp~\cite[p.~231]{HK} takes $O((v+e)\sqrt v)$ time. For general
matching the Micali--Vazirani algorithm~\cite{MV} takes
$O(e\sqrt v)$ time on a RAM
\cite[Theorem~8]{Vaz}. For graphic matroid intersection the
Gabow--Xu bound~\cite{GX} is $\widetilde O(e\sqrt v)$, with
$e$ common edge indices and $v$ vertices in the disjoint union
\cite[Section~1]{T}. In each case $v=O(e)$.
Thus $\widetilde O(e\sqrt v)$ is the common benchmark, where
$\widetilde O$ suppresses polylogarithmic factors.
Theorem~\ref{thm:main} attains it for arbitrary edge pairs.

\paragraph{From matroids to graphs.}%
\proofbookmark{3}{From matroids to graphs}%
Lawler's formulation of matroid parity~\cite[Chapter~9]{Law}
replaces the forest condition by independence in a matroid.
For a linear representation the elements are columns and a
feasible selection consists of pairs whose columns are jointly
independent. Lov\'asz established a min--max formula for this
problem~\cite[Theorem~2]{Lov80} and gave a polynomial
algorithm~\cite{Lov81} (see also \cite[Section~1]{HI}). Szigeti~\cite{Szi} gave a proof
for the graphic case of the min--max theorem (see also
\cite[Section~1.1]{T}).
Geelen and Iwata~\cite[Section~4, (4.1)]{GI} express twice the
optimum as the rank of a mixed skew-symmetric matrix minus the
number of input columns. Iwata and Kobayashi~\cite{IK} use
a Pfaffian formulation and a primal--dual algorithm to solve
weighted linear matroid parity in deterministic polynomial time.
Here we maximize cardinality.

A graph on $n$ vertices with $m$ pairs gives a representation over $\mathbb F_2$.
The incidence columns of a cycle sum to zero. Conversely,
a nonempty set of columns summing to zero gives an even-degree
subgraph, which contains a cycle. For a graph with $c$ connected
components the incidence matrix has rank $r=n-c$, since the
row relations are precisely the vectors constant on each
component. Delete one row per component to obtain a full-row-rank
matrix with $M=2m$ columns. An algorithm for linear matroid parity applies, but
even writing this matrix in dense form takes $\Theta(nm)$
operations on a loopless graph without isolated vertices.

\paragraph{Running times.}%
\proofbookmark{3}{Running times}%
Table~\ref{tab:comparison} compares exact algorithms on a
common nonempty input after removing unusable pairs, duplicate
pair types and isolated vertices. In the table $n,m$ count the
remaining vertices and pairs. Then $n\le4m$, $m\le n^4$ and
$n/2\le r<n$. Preparing this input and restoring the answer
cost $O(n_{\rm in}+m_{\rm in})$ in total.
Algorithm~\ref{alg:main} also tries a stopping test before
simplification. For the version that simplifies first see
\eqref{eq:simplified} in Section~\ref{sec:total}.

Gabow and Stallmann search for one augmentation at a time.
Their direct graphic implementation~\cite[Theorem~5.2]{GS86}
takes $O(mn^2)$ time. Their range-search implementation
\cite[Section~6, Theorem~6.1]{GS85} reduces this to
$O(mn\log^6 n)$. In the latter, a query or update in five
dimensions costs $O(\log^5 n)$. Each change of blossom number
at least doubles the size of the containing blossom, giving
$O(\log(2m))=O(\log n)$ changes per element in a search.

\begin{table}[t]
\centering
\caption{Maximum graphic matroid parity on $n$ vertices and
$m$ pairs \emph{after simplification}. Preparing the reduced input
and restoring the answer cost $O(n_{\rm in}+m_{\rm in})$ extra.
See \eqref{eq:simplified} for the variant that simplifies first.
The first five rows take a graph. The last two use its binary
incidence matrix with dependent rows removed. Each bound uses the
cost model of the cited paper.}
\label{tab:comparison}
\par\smallskip
\small
\setlength{\tabcolsep}{2pt}
\renewcommand{\arraystretch}{1.28}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllll@{}}
\toprule
Algorithm & Type & Computation & General bound & $m=\Theta(n)$\\
\midrule
Gabow--Stallmann~\cite{GS86} & Det. & Direct search & $O(mn^2)$ & $O(n^3)$\\
Gabow--Stallmann~\cite{GS85} & Det. & Range search & $O(mn\log^6 n)$ & $O(n^2\log^6 n)$\\
Cheung--Lau--Leung~\cite{CLL} & Rand. & Field arithmetic & $O(n^4)$ & $O(n^4)$\\
Terao~\cite{T} & Rand. & Sampling &
$\widetilde O(n^{3/2}\sqrt m+m\sqrt n)$ & $\widetilde O(n^2)$\\
\textbf{Theorem~\ref{thm:main}} & \textbf{Det.} & \textbf{Unit-cost scalars} &
$\boldsymbol{O(m\sqrt n\log(2n))}$ & $\boldsymbol{O(n^{3/2}\log(2n))}$\\
\midrule
Hamada--Iwata~\cite{HI} & Det. & Fast products & $O(mn^2)$ & $O(n^3)$\\
Matoya~\cite{M} & Det. & Fixed finite field & $O_\varepsilon(mn^{3/2+\varepsilon})$ & $O_\varepsilon(n^{5/2+\varepsilon})$\\
\bottomrule
\end{tabular*}
\par\smallskip
\begin{minipage}{\linewidth}\footnotesize
Det.\ means deterministic and Rand.\ means randomized.
The algebraic bounds count field operations at unit cost.
Both matrix bounds include forming the representation over
$\mathbb F_2$. In the last row $\varepsilon>0$ is fixed.
Our scalar model is specified in Section~\ref{subsec:storage}.
\end{minipage}
\end{table}

Cheung, Lau and Leung~\cite[Theorem~1.4 and Section~5.2]{CLL}
recursively partition the four endpoint indices. Their faster
$O(n^3)$ bound uses fast matrix multiplication and requires
the edges of \emph{each} pair to meet.

Terao~\cite[Theorems~1 and~2]{T} first obtains a
$(1-\delta)$-approximation by random sampling and then uses
single augmentations to reach an optimum with high probability.
For $m\ge n$ the two parts together cost
$\widetilde O((m+n^2)/\delta+\delta nm)$.
Taking $\delta=\max\{\sqrt{n/m},1/\sqrt n\}$ gives the
fourth row. For $m<n$ the second row suffices for that bound.

The dependence on density matters. Write $m=\Theta(n^\alpha)$.
For $1\le\alpha<2$ the leading exponent of $n$ in Terao's
bound is $3/2+\alpha/2$, compared with $\alpha+1/2$ here.
At $\alpha=2$ both give exponent $5/2$ and the exponents
continue to agree for $\alpha>2$. For $7/2<\alpha\le4$ the
randomized $O(n^4)$ bound of Cheung, Lau and Leung has
a smaller exponent than ours.

\paragraph{Which part of a search can be reused?}%
\proofbookmark{3}{Which part of a search can be reused?}%
Hamada and Iwata~\cite[Theorem~1.1]{HI} find shortest
augmenting paths in linear matroids. Their total bound is
$O(Mr^2\log(2r))$ under unit-cost field operations and
$O(Mr^2)$ with fast matrix multiplication. Matoya
\cite[Theorem~1.2]{M} obtains
$O_{\mathbb F,\varepsilon}(Mr^{3/2+\varepsilon})$
over each fixed finite field with decidable equality.
Substitution of $M=2m$, $r=n-c$ and $\mathbb F=\mathbb F_2$
gives the last two rows of Table~\ref{tab:comparison}.

Hopcroft and Karp~\cite[Algorithm~A, p.~228]{HK} exhaust one
length by augmenting along a maximal family of vertex-disjoint
shortest augmenting paths. For general matching and Karzanov's
independent work see \cite[Sections~1 and~3]{Vaz}. For pairs of columns even
disjoint changes can cancel in a determinant
\cite[Section~1]{M}. Figure~\ref{fig:cycle} shows what the
cancellation means in a graph. We use the forest form of the
Hamada--Iwata search~\cite[Section~5]{M} and Matoya's
cumulative minor test~\cite[Sections~6--8]{M}.
Matoya~\cite[Section~12]{M} asks how to maintain a positive cut
on sparse graphic input without forming the dense fundamental matrix.

\Needspace{14\baselineskip}
\paragraph{Our contribution.}%
\proofbookmark{3}{Our contribution}%
We freeze the search one round before a possible gain and
allow a single length to use several tables. Two bounds make
this useful. The first controls what we have to store at
each positive cut. The second controls how often we pay to
build another table at the same length.

Matoya \cite[Section~5.3 and Lemma~6.2]{M} eliminates auxiliary
pairs split by no positive cut and bounds the projected cofactor
by two positions of the remaining table. We keep all auxiliary
pairs. Even at the required level, three positions can have
nonzero cofactors, as in the example following Lemma~\ref{lem:two}.
Moreover, one position can represent two original edge labels.
Lemma~\ref{lem:two} bounds the support after this change of
coordinates by two original labels in total. This lets us test
cumulative exchanges by tree queries and local corrections.

For the second bound, suppose a table runs out of compatible
choices after $i$ gains. Lemma~\ref{lem:restart} bounds all
later gains at that length by the number of maximal positive
cuts closed in the table. Under one of our two rules there
are at most $i$ such cuts. Thus this batch accounts for at
least half the gains obtained at this length from the start
of the batch onward. Section~\ref{subsec:rebuild} explains
why we also stop some tables early, before this argument applies.

\paragraph{How to read the proof.}%
\proofbookmark{3}{How to read the proof}%
Figure~\ref{fig:cycle} illustrates the obstruction.
Algorithm~\ref{alg:main} and Table~\ref{tab:policy} in
Section~\ref{subsec:driver} give the procedure and its parameters.
The following questions separate the correctness argument from
the data structures and the cost analysis.
\begin{itemize}
\item \emph{Which changes can share a search?}
Sections~\ref{sec:distance}--\ref{sec:exits} characterize tight
exchanges. Sections~\ref{sec:short-support}--\ref{sec:compare}
explain how to extend and decode a cumulative selection.
\item \emph{When may we discard a table?}
Lemma~\ref{lem:restart} in Section~\ref{sec:restart} bounds the
remaining gains after exhaustion. Section~\ref{sec:total} combines
this estimate with the cost of batches that reach their cap.
\item \emph{How do we avoid a dense matrix?}
Sections~\ref{sec:tree}--\ref{sec:local} evaluate entries by tree
queries and local corrections. The implementations for short,
intermediate and near-square-root lengths are in
Sections~\ref{sec:short}, \ref{sec:walk} and \ref{sec:near},
respectively. Section~\ref{sec:search} implements the search itself.
\end{itemize}
Section~\ref{sec:lean} states the formal result, identifies the
execution whose operations it counts and gives replay instructions.

\subsection{Why test a cumulative minor?}

Terao \cite[p.~4]{T} suggests seeking a maximal family of
disjoint shortest augmenting paths in one fast search.
For the exchanges considered here, disjoint changes of
labels alone do not ensure simultaneous feasibility.

Suppose initially no pair is selected. Complete the empty forest
by a star from a new vertex to $a,b,c,d$. Either pair in
Figure~\ref{fig:cycle} can replace the two indicated spokes.
Even the spokes used by the two replacements are disjoint.
Together the pairs give a cycle.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \k/\labeltext in {0/{Remove $ob,oc$},1/{Remove $od,oa$},2/{Remove all four}}{
 \begin{scope}[xshift=\k*4.7cm]
 \coordinate (a) at (-1.18,.84);
 \coordinate (b) at (1.18,.84);
 \coordinate (c) at (1.18,-.84);
 \coordinate (d) at (-1.18,-.84);
 \coordinate (o) at (0,0);
 \draw[line width=.55pt,gray!58,dashed] (a)--(o)--(c) (d)--(o)--(b);
 \ifnum\k=0
   \draw[ink!65,line width=.8pt] (a)--(o)--(d);
 \fi
 \ifnum\k=1
   \draw[ink!65,line width=.8pt] (b)--(o)--(c);
 \fi
 \ifnum\k=1\else
   \draw[sea,line width=1.4pt] (a)--(b)--(c);
 \fi
 \ifnum\k=0\else
   \draw[ink,line width=1.4pt,double=white,double distance=.55pt] (c)--(d)--(a);
 \fi
 \foreach \v/\pos in {a/left,b/right,c/right,d/left}{
   \fill[ink] (\v) circle (2pt) node[\pos] {$\v$};
 }
 \fill[ink] (o) circle (1.65pt) node[above=1pt] {$o$};
 \node[ink] at (0,-1.28) {\labeltext};
 \end{scope}
}
\end{tikzpicture}
\caption{Two valid exchanges. The solid pair is $ab,bc$ and
the double pair is $cd,da$. Dashed edges are removed spokes.
The combined exchange disconnects $o$.}\label{fig:cycle}
\end{figure}

In row order $ob,oc,od,oa$ and column order $ab,bc,cd,da$,
the corresponding binary matrix is
\[
 \left(\begin{array}{cc|cc}
   1&1&0&0\\0&1&1&0\\ \hline
   0&0&1&1\\1&0&0&1
 \end{array}\right).
\]
The two diagonal blocks have determinant one. The full matrix
annihilates the all-ones vector. After the first exchange the
Schur complement for the second is the all-ones matrix of
order two, so it correctly rejects the second exchange.
Our algorithm applies this test to every level of a larger
table in which some positions can themselves represent many
different local exchanges.

\subsection{From one search to several gains}\label{subsec:overview}

We give the argument behind Algorithm~\ref{alg:main} before
specifying its parameters. First try the pairs greedily in reverse
order. Sometimes the number accepted already proves optimality,
as in the opening example. Otherwise start again, drop unusable
and duplicate pairs, and remove vertices no longer incident to
any pair. Write $n,m$ for the remaining counts and suppose $m>0$.
In particular $n\le4m$. Greedy insertion in increasing order
gives a feasible set $J$ to which no single pair can be added.

\paragraph{Why the square root appears.}%
\proofbookmark{3}{Why the square root appears}%
An augmentation takes $J$ to a feasible set of size $|J|+1$.
Its length counts the pairs removed and the pairs inserted.
Removing $k$ pairs requires inserting $k+1$, giving length
$\ell=2k+1$. Initially we have the lower bound $\ell=3$.
Let $\nu$ be the optimum and $d=\nu-|J|$. Neither quantity
is given to the algorithm.

If no shorter augmentation exists, Lemma~\ref{lem:distance}
gives a stronger statement about \emph{every} feasible set $U$,
\[
       |J\triangle U|\ \ge\ \ell(|U|-|J|).
\]
Indeed the proof extracts disjoint single gains from the
difference with a larger solution. Each gain is feasible from
$J$ individually. Taking $U$ optimal gives
$d\ell\le |J\triangle U|\le 2\nu-d$, whence
\[
               d\le\frac{2\nu}{\ell+1}\le\frac{n}{\ell+1}.
\]
Consequently once the lower bound exceeds $X=\sqrt n$, at most
$X$ gains remain and we can afford a new search for each one.
Below $X$ there are only $O(X)$ possible lengths but there
can be order $n$ gains even at length three. This is where
sharing a search matters.

A batch aims for equality in the bound on $|J\triangle U|$.
If it returns $J'$ after $i$ successes, we want
\[
      |J'|=|J|+i,\qquad |J\triangle J'|=i\ell .
\]
Call such a gain \emph{tight}. The triangle inequality then gives
$|J'\triangle U|\ge\ell(|U|-|J'|)$ for every feasible $U$.
This is why the next batch can start at the same lower bound.
The guarantee compares each decoded answer with the \emph{start}
of the batch. It allows a later success to change the realization
of an earlier one.

\paragraph{What we keep from the search.}%
\proofbookmark{3}{What we keep from the search}%
Join a new vertex $o$ to one vertex of each component of the
current forest. These extra edges, called sources, complete it
to a tree. A tight gain of one pair can be completed by dropping two of
these sources.
The search grows a separate search tree from each source.
It follows nonzero entries, called contacts, of a binary table
and crosses from a position to its mate. A contact between
different search trees can give an augmentation. Within one
search tree the search can merge parts of two paths into a
blossom. The order matters, since a merge can change the contacts
seen later in the same round.

At length $\ell=2k+1$ the first $k$ rounds finish without a
hit. We freeze their history just before the round in which a
length-$\ell$ gain could first be found. A blossom cut with
positive price is called a \emph{shell}. In the Pfaffian
expansion for a tight exchange, each contributing perfect matching
crosses each shell exactly once. Thus the part inside the
shell must expose one position to the outside. The number of
changed pairs inside determines the level of this exit.
Sections~\ref{sec:frozen}--\ref{sec:exits} derive these facts
and show how to realize exits by paths in the search history.

The frozen table separates into $k+1$ rectangular matrices.
They connect consecutive depths, from unused sources at depth
zero to the two slots of a central record at depth $k+1$.
An internal index labels a column of one rectangle and a row of
the next. To extend the batch, choose two indices $I_r$ at each
depth $r$, using both slots of one record at the center.
With $R_r$ the residual of rectangle $r$ after all previous
extensions, the test is
\[
          \det R_r[I_r,I_{r+1}]=1\quad (0\le r\le k).
\]
For example, at length three the same two intermediate indices
must work with two sources on one side and the central pair on
the other. Two unrelated nonsingular minors would not suffice.
The determinant identity in Lemma~\ref{lem:panel} multiplies
the old determinant by the squares of these small determinants.
The realization part of the lemma turns the selected indices
into changes of actual pairs. This is the step that gives a
tight gain even when several possible exits represented a
single contracted region.

\paragraph{How to find the two indices.}%
\proofbookmark{3}{How to find the two indices}%
The nonzero row patterns on two binary columns $c,d$ are
$10,01,11$. A two-row minor is invertible
exactly when its patterns are nonzero and distinct. After finding
a first row of type $11$, for example, we can seek the second by
asking for a one in $c+d$. The analogous queries for first rows
of type $10$ and $01$ use $d$ and $c$, respectively.

The two rows must themselves extend down to the sources.
The recursive comparison keeps colors that certify when two
indices cannot do so together. A query can exclude one color.
Each failed recursive call on distinct pending colors deletes
a candidate or merges colors, so a retry
does not repeat the same search on the same candidates.
Section~\ref{sec:compare} proves why these certificates remain
valid under the permitted pivots. This reduces the work to
finding a qualifying row in one binary column or a sum of two,
and reading individual entries.

\subsection{When to rebuild the table}\label{subsec:rebuild}

The frozen information can become too expensive to maintain.
We limit the number of successes in a table by a cap $b$, and
also close some shells to further use. This gives two different
reasons to stop a batch. At the cap we have obtained $b$ gains
and can pay for rebuilding. If instead we exhaust the permitted
comparisons, there may be very few gains to pay for the work.
Moreover, an augmentation using a closed shell might still exist.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 box/.style={draw=ink!75,line width=.55pt,fill=white,align=center,
     minimum height=.86cm,inner sep=4pt,text width=7.05cm},
 action/.style={box,fill=shade,draw=sea},
 route/.style={->,>=stealth,draw=ink,line width=.75pt},
 retry/.style={->,>=stealth,draw=sea,line width=.9pt},
 tag/.style={fill=white,inner sep=2pt,font=\small\sffamily}]
\node[action] (start) at (0,0) {Complete the forest of $J$ to a tree.\\
 Run $k$ rounds and freeze a new table.};
\node[box] (batch) at (0,-1.72) {Extend the cumulative minors until the cap\\
 or exhaustion. Decode $J'$ and set $J\gets J'$.};
\node[box] (again) at (0,-3.87) {Run a fresh search for $k+1$ rounds\\
 on the decoded forest of $J$.};
\node[action] (next) at (0,-5.76) {Raise the lower bound to $\ell+2$.};
\draw[route] (start) -- (batch);
\draw[route] (batch) -- node[tag,right] {exhausted below the cap} (again);
\draw[route] (again) -- node[tag,right] {miss} (next);
\draw[retry] (batch.east) -- node[tag,above,text=sea] {cap reached} (6.45,-1.72)
 -- (6.45,0) -- (start.east);
\draw[retry] (again.west) -- node[tag,above,text=sea] {hit} (-5.93,-3.87)
 -- (-5.93,0) -- (start.west);
\node[align=center,text=sea,font=\small\sffamily] at (-4.81,-1.93) {keep\\$\ell$};
\node[align=center,text=sea,font=\small\sffamily] at (5.06,-.61) {keep $\ell$};
\end{tikzpicture}
\caption{Processing one odd length $\ell=2k+1\le\sqrt n$.
Both return arrows keep the decoded solution and start a new
table. A hit in the fresh search certifies that the length is
still attainable. Its exchange is not performed.}\label{fig:restart}
\end{figure}

Figure~\ref{fig:restart} shows how a fresh check resolves the
ambiguity. The check can decide whether to advance, but by
itself gives no bound on how often we must repeat a length.
The key estimate is Lemma~\ref{lem:restart}. Suppose exhaustion
occurs after $i$ successes. Any further tight gain $v$ from the
decoded solution is bounded by the number of maximal shells
closed in this table. The reason is that the further gain would
use $2v$ more sources in the original table. Unless enough
closed shells intervene, the corresponding nonsingular
restriction would still admit an extension, contradicting
exhaustion.

Under rule S we close a maximal shell on first use, so
$v\le i\ell$. Rule T lets a shell be used again until it
reaches the center, with a restriction on which exits may
be used next. At most one shell closes per success and $v\le i$.
In particular, under T an exhausted batch obtains at least half
of the gains still to be made at its length, counting its own.
Both rules imply that an empty batch is the last at its length.

\paragraph{A batch that must fill.}%
\proofbookmark{3}{A batch that must fill}%
Take four disjoint copies of the opening example, in the order
$A,B,C$ within each copy. The initial reverse scan finds the
unique optimum of eight pairs. It cannot certify it by the
size test below, since $8<12$ and $2\cdot8+2<20$.
Simplification leaves all pairs and vertices. The increasing
scan now chooses the four copies of $A$.

At $\ell=3$ Table~\ref{tab:policy} uses rule T with cap two.
Indeed $20^{3/13}<3<20^{2/5}<20^{1/2-1/2000}$,
$(20^{63/64}/3)^{2/5}>2$ and $\lfloor20/9\rfloor=2$.
Each copy admits just the empty set, the three singletons and
$\{B,C\}$. A tight gain of $i$ must therefore replace $A$ by
$B,C$ in exactly $i$ copies and leave all other copies alone.
At least $i$ copies must improve, and each improvement costs
three changes, already using the entire allowance $3i$.
From the decoded solution the optimum is a tight gain of $4-i$.
If the first batch exhausted below its cap, we would have
$4-i\le i$ with $i<2$. Thus one frozen table must supply
two gains. This argument does not prescribe which copies the
algorithm improves first.

\subsection{Finding contacts without writing the matrices}

The algebra explains which changes can be combined. It leaves
two algorithmic questions. How can we read an entry after many
exchanges? How can we find a nonzero entry without first
reading a whole column?

\paragraph{Reading one entry.}%
\proofbookmark{3}{Reading one entry}%
Root the completion tree at $o$. For a tree edge $e$ let $T_e$
be the vertices below it. The fundamental entry for $e$ and
a nontree edge $uv$ is
\[
    [e\text{ lies on the path from }u\text{ to }v]
       =[u\in T_e]+[v\in T_e]\quad\text{in }\mathbb F_2 .
\]
A subtree is an interval in preorder. Thus a column with
linearly many ones has a description by two endpoints. This
simple observation would suffice if we only exchanged ordinary
edges of the tree. The search also has to account for all the
ways of leaving a contracted blossom.

For a given internal choice, deleting one position and summing
the matching terms on what remains gives a binary cofactor at
that position. Together these values describe how the inside
can be joined to the outside. Keep the positions at the required
exit level, then expand their labels back into original edge
coordinates and cancel repeated occurrences in pairs.
Lemma~\ref{lem:two} says that at most two original labels remain.
The order of these operations matters. The full vector can be
long, and a single auxiliary position may stand for two labels.
Sections~\ref{sec:tree} and~\ref{sec:local} show how to use
this bound again when a previously used shell is still open.
They express a residual entry by tree queries and a correction
for the part internal to a shell. The residual matrices
themselves may be dense.

\paragraph{Locating a witness.}%
\proofbookmark{3}{Locating a witness}%
The initial search must reproduce a prescribed order of
discoveries. In Section~\ref{sec:search} we schedule contacts
between groups of positions, retaining enough information to
return the first eligible one even after a merge. The cost for
$r=O(n)$ rounds actually entered is
$O(mw+(1+r)n^{1/4})$, where $w=\lceil\log_2(2n)\rceil$.
In particular, a new table and its possible fresh check spend
$O(mw)$ on synchronized searches when $\ell\le X$.

Inside a frozen table any qualifying row suffices. The main
difficulty is that each successful pivot changes what qualifies.
Three features of the binary representation lead to different
implementations.
\begin{itemize}
\item At short lengths a row can have four endpoint occurrences.
If two edges both cross a cut, each is easy to find, yet their
sum has value zero. Pairing the occurrences on the same side
removes this false witness for the current cut. The point of
Section~\ref{sec:short} is to make one repair per row suffice
through all later searches in that table.
\item At intermediate lengths many values change by a common
rule. Regard the rows as edges $uv$ of an auxiliary graph.
For a fixed query, a value of the form $g_{uv}+a(u)+a(v)$
has sum $\sum g_{uv}$ on a closed walk. Each vertex term
occurs an even number of times. An odd sum therefore identifies
a short list containing a witness if the walk is short.
Section~\ref{sec:walk} constructs the walks deterministically
and gives a reduced set of rows sufficient when all walk sums
are zero.
\item Near $X$, even an extra logarithm per search can be too
expensive. Several queries share a boundary coordinate.
Section~\ref{sec:near} uses this common coordinate to share
lists. A list that is empty or has only the excluded color
cannot answer a query. Recording these changes for groups of
lists avoids repeating the same inspection for every query.
\end{itemize}

\subsection{Why a single logarithm suffices}

If a table cost $O(mw)$ and there were $O(X)$ tables, the
bound would follow immediately. In fact the cost depends
on both the length and the cap. We describe how the two
estimates fit together. Section~\ref{sec:total} supplies
the rounding and the full summation.

\paragraph{Below the last range of batches.}%
\proofbookmark{3}{Below the last range of batches}%
For $\ell\le n^{1/8}$ we allow a table to run to exhaustion.
Rule S bounds the number of tables at a length by $O(\ell w)$.
Multiplying by \eqref{eq:H1} and summing over these lengths
gives $\widetilde O(mn^{25/64})$.
For the next two ranges let $a_2=n^{1/2-1/2000}$ be their
upper endpoint. The caps in Table~\ref{tab:policy} have two
jobs. They limit the cost of a table to
$\widetilde O(mn^{1/4096})$ and ensure $d/b\le2a_2$
at its start. For a full table the $b$ positive deficits
$d,d-1,\ldots,d-b+1$ contribute at least $b/d$ to the
harmonic sum. They can never be charged again. Hence there
are $O(a_2 w)$ full tables in these two ranges together.
The change from S to T makes the same bound possible for
exhausted tables. Since $1/4096<1/2000$, the product still
leaves a fixed power of $n$ to absorb logarithmic factors.

\paragraph{Near the square root.}%
\proofbookmark{3}{Near the square root}%
For $a_2<\ell\le X$, set $b=\lfloor n/\ell^2\rfloor$.
Classify the lengths by $X/2^{j+1}<\ell\le X/2^j$.
Moving one band away from $X$ doubles the upper bound on
the remaining gain but quadruples the lower bound on the cap.
Indeed band $j$ has at most $2X2^j$ gains and every full
table in it contributes at least $4^j$. Thus full tables
number $O(X2^{-j})$.

Charging $O(\log n)$ exhausted tables independently to each
length would now lose a logarithm. Instead let $t_\ell$ count
the successes at length $\ell$. The halving under T bounds the
number of exhausted tables by $2j+2+t_\ell/4^j$.
Indeed, reading backwards, $u\ge2$
exhaustions require at least $2^{u-2}$ gains. The last can be
empty, the penultimate must gain at least one, and each earlier
one gains at least the total that follows it. Thus when
$r=u-2j-2>0$, we have $t_\ell/4^j\ge2^r\ge r$.
With at most $X2^{-j}$ lengths
in the band, the total number of tables is
$O((1+j)X2^{-j})$.

The two implementations of Section~\ref{sec:near} together
bound the work per table here by $O(mw(1+j)^c)$ for a fixed
$c$. In particular the version for the smallest caps avoids
an extra factor depending on $\log w$ when $j$ is bounded.
The resulting sum is
\[
              O\left(mwX\sum_{j\ge0}
                         \frac{(1+j)^{c+1}}{2^j}\right)
                   = O(mwX).
\]

\paragraph{Beyond the square root.}%
\proofbookmark{3}{Beyond the square root}%
We have at most $X$ successful searches left. At positive
deficit $d$ the first hit has length $\lambda$ and costs
$(\lambda+1)/2\le\nu/d$ rounds by the distance bound.
The final miss takes $\lfloor n/2\rfloor$ rounds. The sum is
$O(nw)$ rounds, so the terms beyond the $O(mw)$ cost per
search add only $O(n^{5/4}w)$. Since $n\le4m$, this fits
in $O(mwX)$ as well. Restoring the original indices and
including the preliminary scans gives \eqref{eq:U3}.

\subsection{The algorithm and its parameters}\label{subsec:driver}

Algorithm~\ref{alg:main} gives the order of the searches.
Table~\ref{tab:policy} specifies the rule and cap in step~3.
We describe the elementary passes, then give the integer
tests for choosing a row of the table. The model and the
implementation of array operations follow in
Section~\ref{subsec:storage}.

\begin{procedure}{alg:main}{Maximum graphic matroid parity}
\item Apply the initial stopping test. If it fails, simplify the
original input. If no pair survives, return the all-zero mask of
length $m_{\rm in}$. Otherwise perform the increasing-order
greedy pass and set $\ell=3$.
While $\ell\le X=\sqrt n$, carry out steps 2--4 with $k=(\ell-1)/2$.
\item Complete the current forest to a tree. Run $k$ rounds of
the synchronized search (Algorithm~\ref{alg:round}). Freeze the
table, with empty pivot lists
and success count zero.
\item Try the central pairs in order. For each, seek compatible
two-by-two pivots down to the sources by Algorithm~\ref{alg:compare}
or its certified variants. On success realize the
exits one at a time, commit all pivots and update the restrictions,
colors and pending rows. Stop at the cap or on exhaustion.
\item Decode the final cumulative selection. At the cap repeat
the same length. Otherwise search afresh on the decoded forest
for $k+1$ rounds. Repeat this length on a hit and increase it
by two on a miss.
\item Beyond $X$, run the search for at most $\lfloor n/2\rfloor$
rounds. Perform its first augmentation and repeat on a hit.
On a miss return the mask marking the saved original indices of the current pairs.
\end{procedure}

All choices left open in the procedure can be made by fixed
iteration orders and successive creation numbers. The comparison
data structures can return the first qualifying row they encounter.
A fresh hit in step 4 serves only to decide whether to repeat.
Neither the caps nor the choice of length use the unknown optimum.
In step 3 the comparison method is determined by the length,
the slot types, the shell identifiers and the numbers of steps
already committed. The private-link rule of Section~\ref{sec:walk}
and the tests of Section~\ref{subsec:short-tests} require no
advance listing of the supports.

\paragraph{Simplification.}%
\proofbookmark{3}{Simplification}%
For the sorting key, order the two endpoints of each edge,
then order the two edges lexicographically. Keep the original
slot order in the graph. Discard a pair containing a loop or
consisting of two parallel edges. For each distinct resulting
four-tuple keep the first original label. Two equal tuples cannot both be
selected, and substituting one for the other preserves feasibility.
Sort the labels stably by the four entries, last entry first.
In each pass zero $n_{\rm in}$ counts, increment the appropriate
count for each label, replace counts by starting offsets by a
prefix sum, and scatter the labels in order, incrementing offsets.
Mark the first valid label of each run, then list marked labels
in their original order. Mark their incident vertices and number
these consecutively by a second prefix sum. All passes together
take $O(n_{\rm in}+m_{\rm in})$ time. To undo the reduction
initialize $m_{\rm in}$ zero bits and set the saved labels of
the output. Write $n,m$ for the reduced counts.
Return the empty selection if $m=0$. Otherwise
\[
  n\le4m,\qquad m\le \binom{\binom n2}2\le n^4,\qquad
  w=\lceil\log_2(2n)\rceil,\qquad s=1+\lceil\log_2 w\rceil .
\]
Indeed a retained label specifies an unordered pair of
distinct edges, each a two-element subset of the active
vertices. The edges may meet. The binomial bound is attained by
listing all $n^4$ ordered four-tuples on $n\ge3$ vertices.
This leaves one representative for each such pair and uses every
vertex. Thus even after simplification $m=\Theta(n^4)$ is
possible. The search keys of the reduced solver use $O(w)$ bits.
Addresses in shared storage and the original labels kept for
the final lift use $O(\log(2+n_{\rm in}+m_{\rm in}))$ bits.
Below $\widetilde O$ suppresses fixed powers of $w$.
We write $[P]$ for the indicator of $P$ and use base two
logarithms except where another base is displayed.

\paragraph{Initialization.}%
\proofbookmark{3}{Initialization}%
On the reduced instance start with the empty set.
Try each pair in label order, keeping
it if its two edges can be added while preserving the forest.
Find the four component representatives. For the first edge
plan a link $u\to v$ between its roots with the smaller
component at $u$. In a tie, take $u$ from the first endpoint.
Replace each occurrence of $u$ by $v$ among the representatives
of the second edge. Reject if $u=v$ or if the two resulting
representatives agree.
On acceptance commit the first link, update sizes and join the
remaining two roots by size. Use the same tie rule, taking the
projected endpoints in their given order. All four root walks
use the old parent array and leave it unchanged.
At each parent step the component
size recorded at the time of the link at least doubles. Hence
the trial uses $O(w)$ operations. A rejected pair remains
impossible to add as the forest grows.

An augmentation increases the number of pairs by one. Its
length is the number of pairs changed, which is odd. There is
no augmentation of length one after this pass. For instance, in the opening
example this pass takes $A$ and rejects $B,C$. The only
improvement is to exchange $A$ for $B,C$, at length three.

\paragraph{An initial stopping test.}%
\proofbookmark{3}{An initial stopping test}%
We include one pass before simplification so that the program
can sometimes be run to completion without building any of the
search tables. Start with the empty forest on the original
vertices. Use the same trial in \emph{decreasing} label order.
Count the $q$ accepted pairs by a scan of the mask. Return that
mask if
\[
             m_{\rm in}\le q\quad\text{or}\quad
             n_{\rm in}\le 2q+2 .
\]
Indeed a better answer would need at least $q+1$ pairs and a
forest with at least $2q+2$ edges, requiring at least $2q+3$
vertices. On the five-vertex example this pass takes both later
pairs and stops. Failure of the test says nothing about
optimality. For example, adding two isolated vertices leaves
the same optimum but makes the test fail. In that case discard
the trial forest and proceed from the unchanged input.
The two scans and the test take
$O(1+n_{\rm in}+m_{\rm in}\log(2n_{\rm in}))$
time for $n_{\rm in}>0$ by the doubling argument.
If $n_{\rm in}=0$ they take constant time.

\paragraph{Ranges.}%
\proofbookmark{3}{Length ranges}%
Set
\[
       a_0=n^{1/8},\qquad a_1=n^{3/13},\qquad
       a_2=n^{1/2-1/2000},\qquad X=\sqrt n .
\]
Table~\ref{tab:policy} gives the policy. A batch retains one
search table. A success increases the cumulative gain by one,
and its cap $b$ limits the number of successes in that table.
The two rules S and T control when a used blossom becomes
unavailable in the remainder of a batch. S closes it on first
use. T keeps it available for extensions up to the center,
subject to an ancestry restriction. Section~\ref{sec:restart}
gives the exact rules.

\begin{table}[htbp]
\centering
\small
\caption{Length ranges, closure rules and caps for one table.
In the fourth range use \eqref{eq:Q6} if $(b+2)^{10000}\le w$
and \eqref{eq:Q1} otherwise.}\label{tab:policy}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcll@{}}
\toprule
Length $\ell$ & Rule & Cap $b$ & Cost bound\\
\midrule
$3\le\ell\le a_0$   & S & no cap & \eqref{eq:H1}\\[2pt]
$a_0<\ell\le a_1$   & S & $\lfloor(n^{63/64}/\ell)^{1/2}\rfloor$ & \eqref{eq:J2}\\[2pt]
$a_1<\ell\le a_2$   & T & $\lfloor\min\{(n^{63/64}/\ell)^{2/5},n/\ell^2\}\rfloor$ & \eqref{eq:J3}\\[2pt]
$a_2<\ell\le X$     & T & $\lfloor n/\ell^2\rfloor$ & \eqref{eq:Q1}, \eqref{eq:Q6}\\[2pt]
$X<\ell$ & single & $1$ & \eqref{eq:U1}\\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Computing the parameters.}\label{par:parameters}%
\proofbookmark{3}{Computing the parameters}%
The real thresholds are only notation for integer tests.
Doubling from one up to the first power of two at least $2n$
gives $w$ as the number of doublings. Applying the same rule
to $2w$ gives $s$. For $R_0=\lfloor\sqrt n\rfloor$ there are
$\lfloor(R_0-1)/2\rfloor$ lengths $3,5,\ldots$ up to $X$.
For each of them test, in order,
\[
 \ell^8\le n,\qquad \ell^{13}\le n^3,\qquad
 \ell^{2000}\le n^{999}.
\]
In the first range the cap $n+1$ is unreachable, since each
success adds one pair and a forest has fewer than $n$ edges.
In the next two ranges find the largest integer $x\ge0$ satisfying
\[
                   x^u\ell^{64}\le n^{63},
            \qquad u=128,\ 160,\ \text{respectively}.
\]
Use $b=x$ in the second range. When starting a table in the
third range take the smaller of $x$ and $\lfloor n/\ell^2\rfloor$.
This is the floor of the minimum in Table~\ref{tab:policy}.
The extra constraint pays for the $O(b\ell^2 w)$ preparation
in Section~\ref{subsec:fixed}. Both integers are positive since
$\ell\le\sqrt n\le n^{63/64}$. In the fourth range use just the
quotient $\lfloor n/\ell^2\rfloor$ and test $(b+2)^{10000}\le w$.

Use bisection for $R_0$ with the test $x^2\le n$ and for the two
integer power tests defining the middle caps. Each test passes
at zero and fails at $n+1$. Keep passing and failing endpoints
and replace one by their rounded-down midpoint until they are
adjacent. A gap of $g$ becomes at most $\lceil g/2\rceil$, giving
at most $\lceil\log_2(n+1)\rceil\le w$ replacements.
All powers in these tests have fixed exponents, so repeated
squaring costs a bounded number of operations on polynomially
bounded integers. Thus the initial calculation and the policy
choice at each length take $O(w)$ time, with $O(1)$ additional
time for the minimum at each new table.

\subsection{Scalar operations and storage}\label{subsec:storage}

We count scalar field operations and zero tests, elementary arithmetic
and comparisons on prices and indices, and reads and writes of a
single array cell. Index arithmetic consists of addition,
truncated subtraction, multiplication, integer quotient and
remainder. At divisor zero we use quotient zero and
remainder equal to the dividend, a convention implementable by a
guard with constant overhead. A cell holds a scalar or an index.
A fixed record occupies one cell per scalar field.
Branches, loop increments and tests also take unit time. Arrays are
built explicitly. A dense array reference is an index with exclusive
ownership on updates. To append a record, read the length,
write its fields at that index, increment the length and store it.
An out-of-range read returns a supplied default and an out-of-range
write leaves the array unchanged. These conventions can also be
implemented with guards at constant overhead.
Distinct arrays have distinct index spaces. For example, use
even addresses $(a+i)(a+i+1)+2i$ for dense array number $a$,
where $i=0$ holds the length and $i=1+ur+j$ holds field
$j<u$ of row $r$ of width $u$. Use odd addresses $2q+1$
for indices $q$ of the sparse storage below. For fixed
$t=a+i$ the even addresses are distinct and lie in
$[t(t+1),(t+1)(t+2))$. Thus the ranges for different
diagonals are disjoint. A new dense
array takes a fresh number and a zero length. A change of owner transfers a reference, never a copy of
the contents. We count fixed records as units in intermediate
estimates. Expanding each access into its scalar operations
changes the bound by a fixed factor. In particular a matrix product,
a comparison of two variable-length lists and the retrieval of a
set of neighbors must be charged for the individual operations
of their implementations. The algorithm needs only indices and
intermediate integers polynomially bounded in the input dimensions.
Only the two scalar values of $\mathbb F_2$ are needed for the
linear algebra. Vertices and pairs are numbered by consecutive
integers. A graph with no pairs, in particular a graph with
no vertices, gives the empty selection.

We also use sparse arrays of indices. For a related
sparse-set representation see Briggs and Torczon~\cite{BT}.
Reserve a fresh range of
$3N$ addresses with a header comprising the base index, $N$
and a count $k=0$. Keep this header in the working tuple
while the array is in use. If it is stored in a record, charge
all three fields on each transfer.
No contents of the range need to be initialized. The addresses
$3i,3i+1,3i+2$ hold a position $p_i$, a value $v_i$ and the
$i$th key $a_i$ of a dense list, numbered from zero.
A read at $i$ returns $v_i$ if $p_i<k$ and $a_{p_i}=i$ and
returns zero otherwise. Both the reverse entry and the value
may be probed unconditionally, using zero for an out-of-range
physical read. Ignore writes with $i\ge N$. On a write of $v$
at $i<N$ make the same round-trip test. If it succeeds use
$j=p_i$. Otherwise use $j=k$ and increment $k$. Write
$p_i=j$, $v_i=v$ and $a_j=i$.

The first $k$ keys are distinct, belong to $[0,N)$ and satisfy
$p_{a_j}=j$ for $j<k$. This holds initially and makes the test
exactly membership in the prefix. A missing key can occur on an
in-range write only if $k<N$. Appending that key or rewriting
an existing entry preserves the invariant. This proves the
zero default even for arbitrary old contents. Each reservation,
read and write takes a constant number of scalar operations.
For the bound on indices we can take unused cells to contain
any value within the same polynomial bound. Correctness and
cost hold for all such initializations and even for larger
values. Section~\ref{sec:lean} also gives a version that checks
each key and replaces a position outside the active prefix by
zero before forming the reverse address. Filling a dense array still takes linear time.

To relate this account to word size, put $R=2+n_{\rm in}+m_{\rm in}$.
On valid inputs let $F=F(R)\ge4R$ be a polynomial covering
the operation bound and the estimates below for the logical
indices, intermediate products, initial lengths and capacities,
before translating array addresses. The arithmetic estimates
matter here, since repeated squaring can produce an integer
of exponential bit length in a linear number of operations.
Even without reuse there are at most $F+1$ dense names and $F$
sparse ranges. Each dense length is at most $2F$ by counting
appends. The record widths are fixed, so the displayed dense
addresses are $O(F^2)$, and the reserved ranges together use at
most $3F^2$ cells. In the checked version old words can be loaded and
compared. A failed lookup returns zero. Only a position below
the active count or the fallback row zero enters the reverse
address calculation. Thus a sufficiently large fixed multiple
of $\lceil\log_2 R\rceil$ bits per word suffices. We count
operations on these words. The constants may be very large.

For instance, one can split each polynomially bounded index
into a fixed number of digits in the even radix $D=2R$.
Compare from the leading end and multiply by adding shifted
rows with carries. A single update uses numbers at most
$(D-1)^2+2(D-1)=D^2-1$. To divide by $v>0$, write $P$ for
the place of its leading digit $a$. Take $e=\lfloor D/(a+1)\rfloor$.
Then $ev$ has the same leading place $P$, with leading digit
$b\ge D/2$, since $D<(e+1)(a+1)\le2ea+2$ and $D$ is even.
In a division step let $u<Dv$ be the previous remainder
shifted by one digit and extended by the next dividend digit.
For $q=\lfloor u/v\rfloor$ we have $q+1\le D\le2b$ and
\[
 qbP\le eu<(q+1)(b+1)P\le(q+3)bP .
\]
Take the smaller of $D-1$ and
$\lfloor\lfloor eu/P\rfloor/b\rfloor$. The numerator of
this division uses at most two digits since $eu<D^2P$.
As $q<D$, the estimate fits in one digit and lies between
$q$ and $q+2$. Test it by digitwise multiplication by $v$,
decreasing it at most twice. The place $P$ is used by its
position. Each operation still takes boundedly many scalar steps.

\paragraph{Small tables.}\label{par:tables}%
\proofbookmark{3}{Small tables}%
Some searches maintain an index into an explicitly constructed
array of local configurations. For $q=o(w)$ binary choices the
index range is $2^q=n^{o(1)}$. Given the digits individually it
takes $O(q+1)$ time to build an index by successive doubling and
addition. To concatenate two indices $i,j$ with $j<2^a$, use
$i\,2^a+j$. Read digit $a$ of $x$ as
$\lfloor x/2^a\rfloor\bmod 2$. A change from zero to one adds
$2^a$ and the reverse change subtracts it. The list of powers
is prepared by doubling in $O(w)$ time. Operations on a bounded
number of current indices take a single lookup only when every
answer has already been computed and stored. We count decoding
the arguments, computing the answers by scalar operations and
encoding them. A polynomial in $w$ per entry gives $n^{o(1)}$
work for one such table. Global labels stay in separate arrays.
We also use a table on two digits of radix at most
$2^{1+\lfloor w/8\rfloor}$, with its cost given in Section~\ref{subsec:tiny}.

\paragraph{Organization.}
Sections~\ref{sec:distance}--\ref{sec:restart} prove correctness
and the bounds on rebuilding. The key graphic statement is
Lemma~\ref{lem:two}. Sections~\ref{sec:tree} and~\ref{sec:local}
explain how to read a residual entry from two trees.
Sections~\ref{sec:walk} and~\ref{sec:short} give the intermediate
and short implementations. Section~\ref{sec:search} proves the
cost of the synchronized search itself. The final two batch
implementations are in Section~\ref{sec:near}.
Section~\ref{sec:total} derives the bound over all lengths.
Section~\ref{sec:lean} describes the scope of the companion
Lean development.
\section{Exchange distance and the forest completion}\label{sec:distance}

Let $J$ be a feasible set of pairs after the initial simplifications,
let $V(J)$ be the set of their edge labels, and let $\nu$ be the optimum.
A cycle consists of a vertex-simple path and an additional edge
joining its ends. A path with zero edges gives a loop and a path
with one edge gives a cycle of two parallel edges. A set contains
no cycle exactly when every nonempty subset of its edges has a
vertex of degree one. Indeed, a cycle has no leaf. Conversely,
in a nonempty leafless subset take a longest vertex-simple path
starting at a touched vertex. Its last vertex has an incident edge
outside the path. The other end must already lie on the path,
giving a cycle.

We use the binary vertex--edge incidence matrix, counting both
endpoints of a loop. Its independent column sets are exactly the
forests. A cycle sums to zero. Any nonempty selection of columns
from a forest has a leaf row, so its sum is nonzero.

An \emph{augmentation} takes $J$ to a feasible $U$ with $|U|=|J|+1$.
Its length $|J\triangle U|$ is odd. For a fixed $\ell=2k+1$ write
\[
  L_J(U)=\frac{|J\triangle U|-\ell(|U|-|J|)}{2}.
\]
A feasible $U$ with $L_J(U)=0$ is \emph{tight from $J$}. We recall
the distance argument of \cite[Lemmas 2.1--2.3]{M}, including the
parts used when a batch stops early.

\begin{lemma}[Distance and completion]\label{lem:distance}
Suppose no augmentation from $J$ has length less than $\ell$. Then
every feasible $U$ satisfies $L_J(U)\ge0$, and
\begin{equation}\label{eq:distance}
                (\nu-|J|)(\ell+1)\le 2\nu\le n .
\end{equation}
If $T$ is tight from $J$, then $\operatorname{span}V(J)\subseteq
\operatorname{span}V(T)$ and
\begin{equation}\label{eq:tight}
       L_T(U)=L_J(U)+|(J\triangle T)\cap(T\triangle U)|.
\end{equation}
In particular there is no shorter augmentation from $T$. If $U$ is
tight from $T$, then $U$ is tight from $J$ and
$J\triangle U=(J\triangle T)\sqcup(T\triangle U)$.
\end{lemma}

\begin{proof}
We first show that, for $a=|U|-|J|>0$, the difference $J\triangle U$
contains $a$ disjoint sets of changes, each giving an augmentation
from $J$. Contract the common pairs by quotienting out their span.
Write $P,Q$ for the spans of the remaining columns of $J,U$,
respectively, so $\dim Q=\dim P+2a$. In the quotient take a maximal
subspace $W$ meeting each of $P,Q$ only in zero. Then $Q+W$ is the
whole space. Otherwise $P+W$ is proper too, and the union of two
proper subspaces misses some vector, allowing us to enlarge $W$.
This last fact works over the binary field as well. If neither
subspace contains the other, add a vector in each difference.
Projection along $W$ onto $Q$ thus preserves independence of the
remaining columns of $J$.

Complete the projected columns of $J$ by $2a$ single columns to a
basis of $Q$. These completion slots are distinct from all pair
positions, even when the same vector is used on both sides.
The coordinates of the remaining columns of $U$ give
a square nonsingular matrix in this basis. Overlay a nonzero
determinant term, viewed as a matching between rows and columns,
with the edges joining mates on each side. The components are
cycles and $a$ paths with endpoints among the single rows. Group
terms by the partition of the positions into components. Choose a
partition with nonzero coefficient sum that has no strict refinement
with nonzero sum. Zeroing all entries between its parts leaves the
sum for this partition and its refinements, hence a nonzero
determinant. Each part has equally many rows and columns by the
matching, so its square submatrix is nonsingular. On a path the
rows consist of $j$ pairs and two singles, and the columns of
$j+1$ pairs. Exchange these rows for these columns in the completed
basis and drop all remaining singles. Lifting through the projection
and the contraction gives the asserted augmentation. Distinct paths
use disjoint pairs.

It follows that $a\ell\le |J\triangle U|$. For $a\le0$ the conclusion
$L_J(U)\ge0$ is immediate. Taking $U$ optimal and using
$|J\triangle U|\le 2\nu-a$ gives \eqref{eq:distance}. Counting
membership in three sets gives \eqref{eq:tight}.

Give pairs in $J$ weight $k+1$ and all others weight $k$. The loss
in weight from $J$ to $T$ is $L_J(T)$, so a tight $T$ has maximum
weight. If one column $e$ of a missing pair of $J$ were independent
of $V(T)$, add it. If its mate can also be added, the weight
increases. Otherwise the mate's unique expansion in $V(T)\cup\{e\}$
uses a column of a pair in $T\setminus J$, since $J$ is independent.
Exchange that column for the mate and drop the other column of
the displaced pair. This increases the weight by one, again a
contradiction.
\end{proof}

Adjoin a vertex $o$ and one edge from $o$ to a chosen vertex of each
component of the forest $V(J)$, including single vertices. Call these
edges the \emph{sources} $S$. Now $T=V(J)\sqcup S$ is a spanning tree.
Here and below tree letters used for the completion denote edge sets.
The sources are auxiliary singletons and do not enter the objective.
Delete row $o$, leaving all $n$ original vertex rows.
The span of $V(J)$ consists of the vectors summing to zero on
each component. Indeed, every selected column has this property,
and summing along the path from the chosen vertex $r$ to $v$ in
its component gives $\mathbf e_r+\mathbf e_v$. Under the component
sums the source columns $\mathbf e_r$ give the distinct unit vectors.
Thus $|S|=n-2|J|$ and $T$ is a basis.

If $U$ is tight from $J$, the span inclusion in
Lemma~\ref{lem:distance} implies that each component of $V(J)$
lies in a component of $V(U)$. Indeed, for $u\ne v$ the vector
$\mathbf e_u+\mathbf e_v$ belongs to the new span precisely
when the two vertices are connected. Keep one old source per
new component. This completes $V(U)$ and removes exactly $2a$
sources for a gain of $a$ pairs. We may repeat this argument for
a set tight from $U$. Within a batch we use tightness from its
fixed starting set. Lemma~\ref{lem:panel} certifies the actual
remaining sources at each extension.

For a tree edge $e$ let $T_e$ be the component below $e$ in the tree
rooted at $o$. The fundamental matrix $C$ has a row for each tree
edge and a column for each nontree edge. Write
\begin{equation}\label{eq:tree}
 C_{e,uv}=[e\in T[u,v]]=[u\in T_e]+[v\in T_e],\qquad
 K_0=\begin{pmatrix}0&C\\ C^\top&0\end{pmatrix}.
\end{equation}
All matrix and Pfaffian computations from now on are over
$\mathbb F_2$, so signs disappear. The column combination along the
unique path has the required boundary, proving the formula.
For row and column sets $I,J_1$ of equal size, exchanging $I$ for
$J_1$ gives a basis precisely when $\det C[I,J_1]\ne0$, by eliminating
the unchanged identity columns. Equivalently the Pfaffian of $K_0$
on $I\sqcup J_1$ is nonzero. We use the convention that the empty
Pfaffian is one. The Pfaffian of a binary alternating matrix is the
sum of the products over perfect matchings of its positions. Its
square is the determinant. Indeed fixed points give zero in the
determinant expansion. In each permutation with a cycle of length
at least three, reverse the cycle containing the least position in
such cycles. These terms cancel in pairs by symmetry, leaving
the squares of the matching products. In characteristic two their
sum is the square of the Pfaffian.

\begin{example}[Disjoint shortest changes]\label{ex:simultaneous}
In Figure~\ref{fig:cycle} the full exchange failed.
If it succeeds, can we choose the disjoint changes in the
proof of Lemma~\ref{lem:distance} so that every subfamily works?

Take the path $0123$ with edges $e_0,e_1,e_2$ in order.
Write $(x_0y_0,x_1y_1,x_2y_2)=(03,02,13)$ for the other
edges of $K_4$. For $i=0,1,2$ take fresh vertices $u_i,v_i,z_i$
and pairs
\[
 A_i=\{e_i,u_iv_i\},\qquad B_i=\{0u_i,0v_i\},\qquad
 C_i=\{x_iz_i,z_iy_i\}.
\]
Start with the three $A_i$. No pair can be added. On removing
$A_i$ only $B_i$ among the $B$ pairs becomes available.
Two $C$ pairs would connect the two remaining path components
twice or create an internal cycle. Thus the shortest changes
are precisely $\{A_i,B_i,C_j\}$ with $x_j\le i<y_j$.
For disjoint changes test the minor on their rows $i$
and columns $j$ of
\[
 H_{ij}=[x_j\le i<y_j],\qquad
 H=\begin{pmatrix}1&1&0\\1&1&1\\1&0&1\end{pmatrix}.
\]
Indeed, discard the edges at $u_i,v_i$, which lie on no cycle,
suppress the $z_j$ in use and apply \eqref{eq:tree}
to $0123$. The full matrix is invertible. The only disjoint
triples assign columns $012,102,120$ to rows $012$.
For the first two assignments rows $0,1$ give a singular minor.
For the last use rows $1,2$. Each triple gives the same spanning
tree, tight from the start with gain three and distance nine,
yet two changes in it fail together.

These dimensions are minimal for a gain of three when no
augmentation of length one exists. Indeed for any such improvement
from $J$ to $U$, Lemma~\ref{lem:distance} gives
\[
 9\le |J\triangle U|\le |J|+|U|=2|U|-3 .
\]
Thus at least nine pairs and thirteen vertices are needed.
In label order $A,B,C$ the descending pass already solves this
example. Adding two isolated vertices makes the size test in
Algorithm~\ref{alg:main} fail. Simplification drops them and the increasing
pass gives exactly the stated start. The cap there is one,
so the example concerns the distance argument.
See \code{Tests/Simultaneous.lean}.
\end{example}

\section{Freezing the synchronized search}\label{sec:frozen}

We specify the search order because the data structure must reproduce
it, including contacts created during a scan. These are the forest
rules of \cite[Section 5]{M} based on \cite[Sections 4.2--4.5]{HI}.
A position is an edge label or a new auxiliary label. The working
alternating table $K^*$ starts at $K_0$. A contact is a nonzero
entry. Each source $s$ starts its own tree with path $P(s)=(s)$
and level $a(s)=0$. Each subsequent path lists complete pairs after
its source, with a contact into each pair. Its level counts just the
input pairs. Upon discovery the entrance of a pair is called upper,
its mate lower, and $\rho$ on both denotes the predecessor of the
upper position. The two positions of an auxiliary pair are its
upper \emph{bud} and lower \emph{tip}. The search forest has
the sources and all pairs found or inserted so far. Its edges
join mates and join upper positions to their predecessors.
A block is a source, an
unmerged discovered pair or a maximal current blossom. Fix an order
of the sources and an order of the input labels. Order discovered
labels by level and then insertion order, subject to the tip
insertion rule. Write $\prec$ for this order. A \emph{scanned position} is
a labeled position other than a tip or a retired position, whether
or not the scan has reached it yet.

Run Algorithm~\ref{alg:round} for $i=0,1,\ldots$ until a hit
or the prescribed number of rounds. Include new entries appended
during a scan. The order specifies which contacts take precedence.
Section~\ref{sec:search} implements $r_0$ rounds in
$O(mw+(1+r_0)n^{1/4})$ time, without inspecting all pairs of
positions.

\begin{procedure}{alg:round}{Round $i$ of the synchronized search}
\item In \textsc{Grow}, take scanned positions $c$ at level $i$ in
order. At each such position discover adjacent unseen pairs in order
of their first adjacent input label $g$. Assign $\rho(g)=c$ and
$P(\bar g)=P(c)g\bar g$ at level $i+1$. If $\bar g$ also touches $c$,
perform an immediate insertion on this pair as described below.
\item In \textsc{Join}, in increasing order of $h=i+1,\ldots,2i+1$,
take scanned positions $x$ at level $h$ in order, and for each take
scanned positions $y$ at level $2i+1-h$ in order. Use only contacts
between different blocks. Return the current contact if the two
roots differ. Otherwise perform the merge specified below and
resume the scan.
\end{procedure}

\paragraph{Merging the arms.}
Find the last block common to $P(x)$ and $P(y)$, and their respective
last positions $c,c'$ in it. Merge all blocks touched by the two
suffixes after these positions. If $c\ne c'$, include the common
block and inherit its bud and tip. Only a blossom can supply two
distinct labeled exits. If $c=c'$, exclude the common
block and perform a fresh insertion, with $g$ the first position
after $c$ on the $x$ arm.

\paragraph{Fresh insertion.}
Let $U$ be the region about to merge before adding the auxiliary
pair. The immediate case takes $U=\{g,\bar g\}$. On outside positions
let $l$ be the old column at $g$, and on $U$ let $d$ be the old
column at $c$, extending both by zero elsewhere. Add a bud $b$
on the side of $g$ and a tip $t$ on the side of $c$. In the order
old, $b,t$, the new alternating table is
\begin{equation}\label{eq:insertion-matrix}
 \begin{pmatrix}
 K^*+ld^\top+dl^\top & l& d\\
 l^\top&0&1\\
 d^\top&1&0
 \end{pmatrix}.
\end{equation}
This is \cite[Eq.~(5.1)]{M} over the binary field. Eliminating $b,t$
by a Schur complement restores the preceding table, also on any
restriction to old positions. Retire $g$, splice $bt$ after $c$ on
every path meeting $U$, set $P(t)=P(c)bt$, place $t$ immediately
after $c$ at its level, set $\rho(b)=c$ and redirect predecessors
equal to $c$ in $U$ to $t$. Include $b,t$ in the merged block.
In the immediate case the two paths end in $btg\bar g$ and
$bt\bar g g$ after $c$, both at level $i+1$, with $\bar g$ first.
Only $\bar g$ joins the scan list.

In \textsc{Join}, for each previously unlabeled $z$ on the old
$x$ arm, using the spliced paths if needed, set
\[
 P(z)=P(y)\operatorname{rev}(P(x\mid z))z,\qquad
 a(z)=2i+1-a(\rho(z)),
\]
where $P(x\mid z)$ starts strictly after $z$. Interchange $x,y$
for the other arm. Insert these labels in decreasing predecessor
order, breaking the tie in favor of the retiring position. Record
the merged block with its bud removed as a cut, dated $2i+1$.
The immediate case records a cut at the same date.

\paragraph{Search facts used below.}
We use the search properties of \cite[Section~5]{M}, treating
an immediate insertion as part of \textsc{Grow}. Putting basic
labels first while keeping the order within each side changes
nothing, since \textsc{Grow} sees only the opposite side.
If the loop of \cite[Algorithm~2]{HI} would already stop, there
is no label of level at least $i$, so all remaining scans are empty.

The paired incidence matrix alone need not have full row rank.
To meet the input conventions of \cite[Section~2.1]{HI}
and \cite[Section~1.1]{M}, fix the completion first. For each
$s\in S$ adjoin to the paired matrix an unselected pair consisting
of a new copy of $s$ and a zero column. The copies together with
$V(J)$ form a basis. In the dictionary with the original sources
as singletons, each copy touches only its singleton. Thus
\textsc{Grow} labels its zero mate, which has no contacts. These
extra branches never enter a merge. Their entries stay unchanged
by \eqref{eq:insertion-matrix}, since the retiring entrance is
never a singleton. Erasing them leaves the original order, paths
and contacts. This padding is only for the proof.

For the reduction to one root \cite[Eq.~(10)]{HI},
\cite[Section~5.2]{M}, use a new root $s_0$, a new column pair
$q,\bar q$ and a new row $\bar s$ paired with each $s\in S$.
The only new contacts are $s_0q$ and $\bar s\bar q$.
Thus $P(s)=s_0q\bar q\bar s s$ and original levels and rounds
shift by two. Until the first contact between branches, a merge
within a branch cannot absorb the added prefix, since $s$ is its
only labeled exit into the branch. The retiring entrance has
no contact with the added positions, so the insertion creates
none. This gives the same within-branch comparisons.
\begin{itemize}
\item Contracting current blocks gives a forest
\cite[Lemmas~4.5--4.6 and Remark~4.7]{HI}. Each discovered
nonsingleton block has one unlabeled entrance. Search paths are
simple and visit each current block in one interval. For a
\emph{current maximal} blossom with bud $b$, every path meeting
it starts with $P(\rho(b))bt$. The two suffixes at a merge meet
disjoint blocks. For an unlabeled entrance $z$ on $P(x)$, the
prefix through its mate is $P(\rho(z))z\bar z$
\cite[Lemma~4.8 and Corollary~4.9]{HI}. A splice inserts an
auxiliary pair and leaves the input count unchanged. When $z$
on the $x$ arm receives its label, the reversed suffix together
with $z$ contributes $a(x)-a(\rho(z))$ input pairs. Adding
$a(y)$ gives the stated level \cite[Lemma~4.16]{HI}.
After absorption we use the weaker coherence
property. A path missing an auxiliary pair avoids the entire
block of its creation \cite[Definition~4.10 and Lemma~4.11]{HI}.
For either end $v$ of a discovered pair and any labeled neighbor
$z$ we have $\rho(v)\preceq z$. Moreover the mate of a nonretired
upper entrance cannot touch its predecessor
\cite[Lemma 4.18]{HI}.
\item In a fresh insertion $c$ has exactly two neighbors $g,h$ in
$U$. In immediate \textsc{Grow} these are $g,\bar g$. In
\textsc{Join} they are the two unlabeled entrances, one per arm.
Indeed, by ancestry the predecessor of an inside neighbor is
at least $c$ in the order, and by the predecessor rule it is
at most $c$. As shown in \cite[Section 5.2]{M}, each such neighbor
must be the upper entrance of a block immediately below $c$,
hence the first position on an arm. Neither arm can be empty,
since then the other arm's labeled endpoint would be an inside
neighbor of $c$. See also \cite[Lemmas 4.13, 4.18 and 4.61]{HI}.
Tips and retired positions have no neighbors outside their creation
block \cite[Lemma~4.1, (BT2)]{HI}. Subsequent insertions take
whole blocks and cannot change this protection.
\item Before round $i$ a contact between labeled positions in
different blocks has level sum at least $2i+1$, and a labeled
neighbor of an unseen pair has level at least $i$. Both bounds
persist during the round. After \textsc{Grow} the second bound is
$i+1$. Indeed a labeled neighbor of a still unseen pair is
a scanned position, since tips and retirees cannot touch an unseen
pair. Every scanned position of level $i$ has been processed
\cite[Lemma~4.22]{HI}. By \cite[Lemma~4.20 and
Corollary~4.21]{HI}, a new scanned position in
\textsc{Join} has level at least $h$ and at equality is appended
after $x$. A changed entry across blocks involves the newly
labeled head or an unscanned position. Thus an old pair of
scanned positions cannot become eligible behind the scan.
The first bound advances by two after a completed \textsc{Join},
since each input pair changes sides along a path, each auxiliary
pair preserves the side, and contacts between labeled positions
therefore have odd level sum
\cite[Section~5.2]{M}. At the first contact
of different trees in round $i$, the two paths are disjoint
and use $a(x)+a(y)=2i+1$ input pairs. Their positions
have a unique perfect matching of contacts
\cite[Corollary~4.31 and Lemma~4.32]{HI}.
Add all omitted auxiliary pairs. By coherence an omitted tip
has no neighbor on the paths. The oldest remaining omitted tip
must use its own bud, since it cannot touch a later auxiliary
position. Repeat in order of creation. The enlarged Pfaffian
is therefore one. Now eliminate all auxiliary pairs in reverse
order by \eqref{eq:insertion-matrix}, as in \cite[Lemma~4.12]{HI}
and \cite[Lemma~5.1]{M}. The remaining nonsingular minor uses
two sources and whole input pairs. Balancing the two sides
shows that one more pair enters than leaves.
\end{itemize}
There are $O(m)$ names and mergers, excluding the sources. Each
discovery or merging of previously distinct blocks reduces the
count obtained by starting all input labels in separate blocks.
There is at most one new auxiliary pair per such operation.

\paragraph{The external representation.}
For contacts in different current blocks, counting an unseen pair
as its own block, maintain a vector $s_x$ in the original position
coordinates satisfying
\begin{equation}\label{eq:ext}
     K^*_{xy}=s_x^\top K_0s_y,\qquad
     |\operatorname{supp}s_x|\le2 .
\end{equation}
Initially $s_x=e_x$. At a fresh insertion use the simultaneous
assignment
\begin{equation}\label{eq:insert}
 s_b\gets s_g,\qquad s_h\gets s_g+s_h,\qquad s_g,s_t\gets0 .
\end{equation}
Only the two old neighbors of $c$ in $U$ have $d$-entry one, so
\eqref{eq:insertion-matrix} gives exactly \eqref{eq:insert} for
contacts across the new boundary. Both old vectors were units.
Every newly formed sum is scanned from its assignment onward,
and a new unlabeled bud inherits a unit. Thus an unlabeled entrance
never carries a sum. At every stage the nonzero representations
form a basis of the original coordinate space, by the elementary
replacement $(u,v)\mapsto(u,u+v)$. Hence the scanned vectors in any
one block are linearly independent. We retain the full internal
entries of \eqref{eq:insertion-matrix} in all arguments about
contacts within a block.

\subsection{Prices at a miss}

Consider any prefix of $k$ completed rounds without a return,
and set $\ell=2k+1$. The pricing argument requires no prior
lower bound on the length. For a batch at a length $\ell$ for
which shorter augmentations have been excluded, the contact
guarantee ensures this prefix is reached. To test for a gain
of length $\ell$ in that case, allow one more round.
Freeze after the $k$ completed rounds and keep all auxiliary
pairs, with position set $T_*$. Adjoin a root $R$ at date
$D_R=\ell$ to the inclusion forest of all recorded cuts $H$ of dates
$D_H$. The cuts are laminar since mergers use whole blocks and
omit only the fresh or inherited bud. Put
\[
 f_x=\begin{cases}
 a(x)&x\text{ labeled},\\
 \ell-a(\rho(x))&x\text{ an unlabeled entrance},\\
 k+1&x\text{ in an unseen pair}.
 \end{cases}
\]
Call the smallest node $H(x)$ containing $x$ its \emph{owner}.
Write $H(x,y)$ for the smallest node containing both $x,y$.
Each cut $H$ splits exactly one auxiliary pair $(b_H,\tau_H)$,
with tip inside. Write $p_H=f_{\tau_H}$ and
$\lambda_H=(D_{\operatorname{par}(H)}-D_H)/2$. A cut with
$\lambda_H>0$ is called a \emph{shell}. Contract links of zero
weight in this inclusion forest. This preserves all owner and
common ancestor dates. It changes no matrix entries, and we retain
even auxiliary pairs split by no shell. The remaining dates
strictly decrease toward descendants. All maximal cuts are shells
since their dates are at most $\ell-2$.

\begin{lemma}[Pricing]\label{lem:freeze}
For an exchange of $L$ input pairs and $2a$ sources include every
auxiliary pair. Each nonzero perfect matching term $M$ on these
positions satisfies
\begin{equation}\label{eq:price}
 L-a\ell =
 \sum_{xy\in M}(f_x+f_y-D_{H(x,y)})
 +\sum_{H\ne R}\lambda_H\bigl(|\partial_M H|-1\bigr),
\end{equation}
where $\partial_M H$ consists of the matching edges with one end
in $H$. Every summand is nonnegative. For $L=a\ell$ every contact
used is tight in the first sum and each shell is crossed once.
\end{lemma}

\begin{proof}
We give the details of the level inequalities of
\cite[Section~5.3]{M} for the full table. Each cut already has
its final levels at creation, since its only excluded position is
the unlabeled bud. Redirecting a predecessor to a tip preserves
its level. A pair discovered from level $a$ acquires levels
$a+1,D-a$ on first absorption at date $D$, taking $D=\ell$ if
unmerged. Thus input mates have the same owner and level sum
$D_{H(x)}+1$, also for unseen pairs. An auxiliary bud gets the
complement of its tip's level at the first date when included
with that tip, possibly at $R$. Hence $f_b+f_t=D_{H(b,t)}$.

A fresh tip created in round $i$ has level at most $i$. In
\textsc{Join} its predecessor is no later in level than the
lower-level endpoint $y$, by ancestry along the $y$ arm.
Inheritance leaves the tip unchanged. All pairs below it in
$H$ have predecessor levels at least $p_H$, again by ancestry.
Their label assignments in rounds $i'$ use levels $a$, $a+1$
or $2i'+1-a$, with $p_H\le a\le i'\le(D_H-1)/2$. For an upper
on the $x$ arm the bound $a\le i'$ follows from ancestry up to
$x$ and $\rho(x)\preceq y$. Consequently
\[
 0\le p_H\le(D_H-1)/2,\qquad p_H\le f_z\le D_H-p_H\quad(z\in H).
\]

For a contact $uv$ consider the first common node, temporarily
restoring zero-weight links, and write $D$ for its date. If it is
a proper cut, all entries inside it are fixed from then on. Two
previously labeled ends were in different blocks, since a blossom's
old labels already share a cut and an unmerged pair had just one
label. Apply the scan bound. An upper newly labeled $D-a$ has
every old labeled neighbor at level at least $a$ by the predecessor
rule. Two such upper levels each exceed $D/2$. A new tip sees
inside just the two heads at the complementary level. These
checks include immediate discovery with both new ends at $i+1$.
At $R$ the next round's bound covers two labeled ends. A pending
entrance again obeys the predecessor rule, an unseen pair has no
labeled neighbor below $k$, and every unlabeled end has level
at least $k+1$. This proves $f_u+f_v\ge D$ in all cases.

Give $x$ price $\pi_x=f_x-D_{H(x)}/2$. The price sum of $x,y$
minus the weights of the cuts separating them is
$f_x+f_y-D_{H(x,y)}$, by telescoping. Summing prices over the
chosen positions gives $L-a\ell+\sum_{H\ne R}\lambda_H$ since
each cut splits one auxiliary pair. Summing them along $M$ proves
\eqref{eq:price}. Every cut contains an odd number of the chosen
positions and so has at least one crossing.
\end{proof}

We call an exchange of $L=a\ell$ pairs and $2a$ sources
\emph{tight}, whether or not its Pfaffian vanishes. This refers
only to the counts. A set tight from $J$ in the sense of
Section~\ref{sec:distance} must also be feasible. If an
augmentation of length less than $\ell$ existed at a miss,
take a shortest one of length $d$. Apply Lemma~\ref{lem:distance}
at $d$. The resulting completion exchanges $d$ pairs and two sources
with a nonsingular minor. Including every auxiliary pair preserves
nonsingularity by repeated elimination in
\eqref{eq:insertion-matrix}. A nonzero matching term would violate
\eqref{eq:price}. This proves the miss guarantee and, with the
contact guarantee, shortestness of the first hit. In particular
$\lfloor n/2\rfloor$ rounds suffice for an unrestricted test, since
a shortest augmentation removes $d+1$ tree columns including the
two sources, and therefore $d+1\le n$.

\section{Realizing exits by search paths}\label{sec:exits}

For a shell $H$ let $E(H)$ be the set of input pairs inside $H$.
For $Q\subseteq E(H)$ put
\[
 U_H(Q)=V(Q)\cup(T_*\cap H),\qquad
 w_z(Q)=\operatorname{Pf}K^*[U_H(Q)\setminus\{z\}]
       \quad(z\in U_H(Q)).
\]
Set $w_z(Q)=0$ outside $U_H(Q)$. The latter has odd size because
$H$ splits one auxiliary pair. Write $w(Q)$ for the vector of
cofactors and define the height $t_H(Q)=p_H+|Q|$. For a global
selection $Q$ the restriction to $E(H)$ is understood.

\paragraph{Contraction at one crossing.}
In the local calculation use $D=D_H$ for the root date.
The prices of $U_H(Q)$ sum to $t_H(Q)-D/2$ plus the weights of
the proper cuts inside $H$. Indeed each input pair adds one, each
internal auxiliary pair pays for each cut splitting it, and the
tip of the pair split by $H$ contributes $p_H-D/2$ after paying
for its proper separating cuts. Add a test position directly at
this root, at level $D-f_z$, adjacent only to $z$. Applying the
same count as in \eqref{eq:price} gives total slack $t_H(Q)-f_z$.
Hence $w_z(Q)=0$ above height $t_H(Q)$. At equality every term
already satisfies all tight-contact and positive-cut requirements,
counting the test edge as a crossing of every descendant containing
$z$.

Conversely, in a tight exchange any nonzero matching term crosses
$H$ just once. Replace that crossing by the test edge at its inner
endpoint $z$. The crossing counts of all proper descendants are
unchanged, all internal edges are tight and the new edge is tight
by choice. Hence $t_H(Q)-f_z=0$. With that endpoint and its outside
partner fixed, all internal matchings can be combined with any
admissible matching on the remaining positions. Thus $H$ contributes
the vector of cofactors on that level, paired linearly with its
outside neighbor. This argument also applies when the final Pfaffian vanishes
by cancellation. When $Q$ is empty, $U_H(Q)$ has one more
tip than bud. No two tips are adjacent, so deleting a position
with nonzero cofactor must delete a tip. Of these tips only
$\tau_H$ can meet an exterior position, and its only such
neighbor is $b_H$. After removing this edge, the remaining
complete auxiliary pairs have a unique matching. The oldest
remaining tip must use its own bud since it sees no later
auxiliary position. Repeat in order of creation. When $Q\ne\varnothing$
the split tip is below the required height, and other tips and
retired positions have no contacts outside $H$ except possibly to
$b_H$. A tight edge to this bud from a position of height
$p_H+|Q|>p_H$ is impossible. In this case the visible exit is
therefore supported on scanned positions at the required height.

For a maximal shell $H$ these are all the positions we need to
represent at the root. Write $p=p_H$, $b=b_H$ and $t=\tau_H$ for the following lemma.

\begin{lemma}[Triangular exits]\label{lem:triangular}
Let $H$ be a maximal shell and $x\in H$ scanned. Let $Q_x$
consist of the input pairs after
$b$ in $P(x)$. Then
\begin{equation}\label{eq:triangle}
 |Q_x|=f_x-p,\qquad w_x(Q_x)=1,\qquad
 w_z(Q_x)=0\quad
 \bigl(f_z=f_x,\ x\prec z,\ z\text{ scanned}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
The prefix is $P(\rho(b))bt$, and the remaining positions are
in $H$, by the entrance property. Counting input pairs gives
the first equality. Use the path decomposition of
\cite[Corollaries~4.24--4.25 and Lemmas~4.26--4.29]{HI}
in the conventions of
\cite[Section 5.2]{M}. Each odd fragment ends in an active
(nonretired) position, and an unlabeled entrance on the path
must be a separator. In particular $b$ is a separator. The suffix
strictly after $b$ has the form
\[
     L(x_1)y_1L(x_2)\cdots y_{r-1}L(x_r),\qquad
     x_j=\rho(y_j)\prec x_{j+1},\qquad x_r=x.
\]
Distinct fragments have no contacts. The fragment $L(x_j)$ has
no contact to a separator later than $y_j$, and its only contact
to $y_j$ is at $x_j$. Each $L(x_j)\setminus\{x_j\}$ has a unique
perfect matching. Every scanned member of $L(x_j)$ is at most
$x_j$ in the order $\prec$. Indeed the ordinary upper fragment
starts just after the last unlabeled or later position, while
roots, tips and ordinary lower positions have singleton fragments.
In an immediate lower fragment consisting of the new tip and
$g\bar g$, the later position $g$ is retired. This also follows from the observation after
\cite[Corollary 4.25]{HI}, since $x_j$ is not retired.

On deleting $x$, odd cardinality forces $x_1y_1$, then $x_2y_2$,
and so on. The remaining matching inside each fragment is unique.
On deleting a separator $y_j$, the same forcing up to $j-1$
leaves the odd $L(x_j)$ with no available outside neighbor.
Every scanned position later than $x$ in the suffix must be such
a separator.

The suffix already contains $t$ and both ends of each pair in
$Q_x$. No position of $H$ lies in the prefix through $b$.
Since the full path uses both ends of every pair it meets,
the missing positions of $U_H(Q_x)$ are complete auxiliary pairs.
By coherence the path avoids each omitted pair's creation block.
The oldest omitted tip has no neighbor on the path, no neighbor
among later auxiliary positions, and only its bud left as a partner.
Remove this forced pair and repeat, as in the proof of
\cite[Lemma 5.1]{M}. If an omitted bud itself is deleted
as a putative exit, its tip has no partner when reached. Omitted
tips cannot be candidates, since the test is on scanned positions.
A position outside the path and these pairs has zero cofactor by
definition. This proves both remaining assertions.
In particular $f_x>p$, since with $Q_x$ empty only a tip could
have a nonzero cofactor.
\end{proof}

For any fixed level $f>p$, the projected $w(Q_x)$ of that level
span the full coordinate space on scanned positions. Given a nonzero
linear test $\phi$ there, take the \emph{first} $x$ in search order
with $\phi(e_x)\ne0$. Equation~\eqref{eq:triangle} yields
$\phi(w(Q_x))=\phi(e_x)$, where we project before applying the test.
When several exits change, perform this replacement one at a time,
using the current test after each replacement.

\subsection{An explicit formula in the original coordinates}

At a replacement \eqref{eq:insert} write the old unit labels as
$e_i=s_g$ and $e_j=s_h$. Draw an arc $j\to i$ labeled by the
new difference position $h$. A unit ceases to be a root only
once, so these arcs form a forest. Let $D(i)$ list the labels on
the path from $i$ to its root, together with the position holding
the final root unit. Then $e_i=\sum_{z\in D(i)}s_z$.
The levels on this list are nondecreasing. A fresh bud inherits
the predecessor level of the two heads, and its later absorption
at a weakly greater date gives a weakly greater complementary
level. If it remains a bud, the root date gives the final level.
A redirection through a tip preserves the predecessor level.

\paragraph{The tip equations.}
Write $v^0$ for the original coordinates of a vector $v$ on the
frozen positions, including the source coordinates, and set
$B(v)=\sum_z v_zs_z$. A subvector is extended by zero. For an
auxiliary pair $e$ write $\tau_e,b_e$ for its tip and bud,
and $i_e$ for the original unit inherited by its bud at insertion.
For every $v$ we have
\begin{equation}\label{eq:tip-id}
 B(v)=v^0+\sum_e (K^*v)_{\tau_e}\,\mathbf e_{i_e}.
\end{equation}
Indeed, the tip row has ones at its two old heads and its bud.
No later insertion changes that row, by the protection of older
tips and the fact that each old block is taken whole. Thus the new
summand gives exactly the three changes in \eqref{eq:insert}.
In particular the matrix on the tip rows and bud columns is lower
triangular in insertion order with diagonal ones. All tip-to-tip
entries vanish.

If $(K^*v)_{\tau_e}=0$ for every $e$, then $B(v)=v^0$ and the
nonzero $s_z$ form a basis. Thus
\begin{equation}\label{eq:path-read}
 v_z=\sum_{i:z\in D(i)}v_i^0\qquad(s_z\ne0).
\end{equation}
There is a unique extension $Y(q)$ of any original vector $q$
whose image under $K^*$ vanishes on all auxiliary positions.
First solve for the buds with the tip equations, then for the
tips with the bud equations. Eliminating the auxiliary pairs in
reverse order by \eqref{eq:insertion-matrix} gives
$(K^*Y(q))^0=K_0q$. Every vector with original part $q$ satisfying
the tip equations differs from $Y(q)$ only on tips, by triangularity.
It follows that for any two such vectors $v,w$ with possibly
different original parts,
\begin{equation}\label{eq:tip-pair}
             v^\top K^* w=(v^0)^\top K_0 w^0 .
\end{equation}

\paragraph{A shell in the final forest.}
A tip with a neighbor in a shell $H$ belongs to $H$. Indeed a
tip created after $H$ saw only the new bud and the two then
unabsorbed heads, none of which was already labeled in $H$.
For a tip created no later than $H$, any neighbor in $H$ brings
along the whole creation block, except possibly the bud excluded
by $H$. The same reasoning confines the neighbors of a tip in
$H$ to $H$ with the single possible exception of the edge
$\tau_H b_H$. For nonempty $Q\subseteq E(H)$
write $A=V(Q)$ and put
\begin{equation}\label{eq:decode-system}
 d_i=[D(i)\setminus H\ne\varnothing]\quad(i\in A),\qquad
 N=\begin{pmatrix}K_0[A]&d\\d^\top&0\end{pmatrix}.
\end{equation}
In fact $d_i=Y(\mathbf e_i)_{b_H}$. To see this, zero the
coordinates in $H$ in $Y(\mathbf e_i)$. The resulting vector has
original part zero. In \eqref{eq:tip-id} the only possible nonzero
summand comes from $\tau_H$ and has coefficient
$Y(\mathbf e_i)_{b_H}$. Applying \eqref{eq:path-read} to
$Y(\mathbf e_i)$ \emph{before} zeroing $H$ shows that the left
side for the truncated vector is the sum of the distinct
basis elements indexed by
$D(i)\setminus H$. It vanishes exactly when this set is empty,
proving the claim. The extension of a
unit is supported on its own side of the bipartition, by uniqueness
and the off-diagonal form of the equations. Consequently $d$
is supported on the side of $b_H$. For a maximal shell the only
possible position of $D(i)$ outside $H$ is $b_H$.

Let $w=w(Q)$, and let $\beta$ be its original part on $A$.
We claim that $\beta_i$ is the Pfaffian obtained by deleting $i$
from $N$. Write $M=K^*[U_H(Q)]$. There is a linear bijection
between its null space and that of $N$ preserving the coordinates
in $A$. Here are details, including the case of a singular minor.

The tip rows inside $H$ against their own buds, including $b_H$,
give a triangular matrix with diagonal ones. Choose a vector $T$
on those tips whose image on those buds is one at $b_H$ and zero
elsewhere. For $i\in A$, pairing $T$ with $Y(\mathbf e_i)$ under
$K^*$ shows that $(K^*T)_i=d_i$. For an original vector $q$
supported on $A$, zero extension of a local null vector must
satisfy every tip equation. Hence its bud values are those of
$Y(q)$ and $d^\top q=0$. Conversely this condition makes
$Y(q)_{b_H}=0$ and all exterior buds vanish, by the exterior
tip equations in insertion order. Removing the exterior tips
does not change any equation in $H$. Every interior choice of
tip values satisfying the interior bud equations now differs
from this restriction by a unique multiple $aT$. The remaining
equations on $A$ are $K_0[A]q+ad=0$. This proves the bijection.

For an odd alternating matrix the vector of Pfaffians after one
deletion lies in its kernel, by expansion with a duplicated row
and column. It vanishes if the nullity exceeds one. In nullity
one a coordinate where the generator is nonzero can be deleted
to give a nonsingular matrix, since the coordinate hyperplane
is then a complement to the radical. Over the binary field this
identifies the vector uniquely. Applying this observation to
both matrices proves the claim.

For $f=p_H+|Q|$, formula \eqref{eq:path-read} applied to the
zero-extended $w$ now gives
\begin{equation}\label{eq:decode}
 r_H(Q)=\sum_{\substack{z\in H\\ f_z=f}} w_z(Q)s_z
       =\sum_{i\in A}\beta_i
          \sum_{\substack{z\in D(i)\cap H\\ f_z=f}}s_z .
\end{equation}
For any original name $i$, follow the successive holders of the
unit in the construction of $D(i)$. A move from $g$ to $b$ leaves
no label in the list at $g$, while a move from $h$ to $b$ keeps
the difference at $h$. In either case both positions meet the
new tip. If the bud belongs to $H$, so does the tip, hence also
the old head.
If the head belongs to $H$ but the bud does not, the move uses
the split pair of $H$. Thus a path can leave $H$ but cannot enter
from outside. By monotonicity of the levels the inner sum is an
interval of a path, and telescopes to at most two units.
To locate the original names in $s_z$ for $z\in H$,
trace \eqref{eq:insert} backwards. If $z$ is the new bud or
carries the new difference, its tip belongs to $H$ and both
old heads lie in $H$, by the tip-neighbor property. Repeating
at earlier insertions reaches only original labels in $H$.
Consequently
\[
                  \operatorname{supp} r_H(Q)\subseteq V(E(H)).
\]
This bound uses the entire shell, independently of $Q$.
The next lemma bounds the sum over \emph{all} $i$.

\section{Two original coordinates and the admissible exits}
\label{sec:short-support}

\begin{lemma}[Two original coordinates]\label{lem:two}
For every shell $H$ and nonempty $Q\subseteq E(H)$, the vector
$r_H(Q)$ in \eqref{eq:decode} has support of size at most two.
The level projection and the change to original coordinates
are both part of the assertion.
\end{lemma}

\begin{proof}
Work in the final table, with zero-weight links contracted.
A position of a shell is \emph{direct} there if it belongs to
no shell child. A selected input pair is direct if one, hence
both, of its positions are direct. Write $D=D_H$, $p=p_H$,
$t=p+|Q|$ and $t_K=p_K+|Q\cap E(K)|$ for each child $K$.
A child is occupied when $t_K>p_K$. Its split pair is either
that of $H$ or has its bud direct in $H$. In fact the first cut
that absorbs this bud must contain the entire child. If there is
no such cut within $H$, the bud is still excluded by $H$. There
can be at most one child sharing the split tip of $H$.

We may assume a nonzero cofactor at level $t$ and fix a matching
term witnessing it. As in the one-crossing argument, count the
deleted position as matched to a test. Each child has a single
exposure, at level $t_K$. Applying the range bound to this
position gives
\begin{equation}\label{eq:child-price}
 p_K+t_K\le D_K<D .
\end{equation}

\paragraph{A count at any level.}
For a nonnegative integer $j$ put
\[
 \theta_j(v)=[j\le v]+[D<j+v]-1,\qquad
 G_j(a,b)=\theta_j(b)-\theta_j(a).
\]
The equivalent expression $\theta_j(v)=[j\le v]-[j\le D-v]$
shows monotonicity in $v$ and cancellation at complementary levels.
For two levels adding to $D+1$, the sum of their $\theta_j$'s
counts the ends of level $j$.
If $c_j$ is the number of selected direct input positions of
level $j$, then
\begin{equation}\label{eq:level-count}
       G_j(p,t)=c_j+\sum_{K} G_j(p_K,t_K) .
\end{equation}
To prove this, sum $\theta_j$ on the positions of $U_H(Q)$.
Using the matching gives the value $\theta_j(t)$ plus the
sums over edges internal to children. All other edges, apart
from the test edge, have level sum $D$. Using the original
input and auxiliary pairs gives $\theta_j(p)+c_j$ plus the
sums over pairs internal to children. For each child the latter
internal sum exceeds the former by
$\theta_j(t_K)-\theta_j(p_K)$, by counting the same positions
with the single exposure omitted on each side. This calculation
includes a child inheriting the split pair. It gives
\eqref{eq:level-count} without any assumption on cancellation
among matching terms.

The gains in \eqref{eq:level-count} are nonnegative and at most
two, since $-1\le\theta_j\le1$. For an occupied $K$, take
$j=t_K$. By \eqref{eq:child-price},
$\theta_j(p_K)=-1\le\theta_j(p)$. If $t<t_K$ then
$\theta_j(t)<\theta_j(t_K)$, contradicting \eqref{eq:level-count}.
If $t=t_K$, this child uses the entire gain at $j=t$ and its
gain is positive. In particular there is at most one such child.
Also, any occupied child with bud in $H$ of level $t$ uses
at least one unit at $j=t$, since $p_K+t=D$ and $t_K>p_K$.
This child cannot have $t_K=t$ by \eqref{eq:child-price}.

\paragraph{The terms left after projection.}
Put $w=w(Q)$. The bud of any empty child has coefficient zero.
Indeed a nonzero bud forces, by its tip equation, a different
nonzero neighbor, inside that child. In the absence of selected
input positions this is a strictly older bud. Its tip is also
inside the child. Descent in insertion order gives a contradiction.
For any child $K$ and $z\in K$ with $f_z=t$ and $w_z\ne0$, the test
edge at $z$ is the child's unique crossing, whence $t_K=t$.
When $t_K=t$, for all $z\in K$ of this level the parent cofactor is
the child cofactor times
$\operatorname{Pf}K^*[U_H(Q)\setminus K]$. Indeed the unique
crossing is already reserved for the test, so the remaining
matching factors into independent sums inside and outside $K$.
The outside factor is independent of $z$. In an empty child the test
edge can expose only a tip, by the excess of one tip over buds.
Every tip has zero representation.

Consider the vector $v$ equal to $w$ on the direct positions of
level $t$ and zero elsewhere. For a direct tip in $H$ its neighbors
in $H$ are all direct and have the same level, complementary
to the tip. Indeed, a neighboring position inside a child would
put the tip there. Its creation cut has date $D$ because it
belongs to no proper shell inside $H$. The price inequality
and the upper bound in that cut now give equality for every
old neighbor, and the pair equation gives it for an included bud.
Thus on a direct tip the row product with $v$ is either zero
by support or the whole row product with $w$, also zero by
the cofactor kernel equation. Exterior tips cannot meet
$v$. A tip in a child can see $v$ only across the child's split
edge. By \eqref{eq:tip-id}, the possible original units in $B(v)$
are therefore the $c_t$ direct ones and one for each occupied
child with bud in $H$ at level $t$.

If no occupied child reaches height $t$, these are all the
possibilities for $r_H(Q)$ and they number at most two by
\eqref{eq:level-count}. Otherwise the unique child at height
$t$ uses the entire gain. There is no direct unit and every
child bud in $v$ is zero. All tip equations for $v$ hold and
$v^0=0$, so triangularity gives zero on every bud as well.
In particular all non-tip coordinates with nonzero projected
coefficient lie in the unique child. Its representation has
support at most two by induction on the tree, proving the result.
\end{proof}

\paragraph{Three positions and two original labels.}
Set $\ell=5$. On vertices $0,\ldots,6$ take the ordered pairs
\[
 C=(01,02),\quad D=(03,04),\quad A=(15,01),\quad
 B=(05,02),\quad F=(45,01),\quad L=(56,03).
\]
Use subscripts $0,1$ in the displayed order. The increasing
greedy pass takes $J=\{C,D\}$. The only feasible triple is
$B,F,L$. Their six edges form a spanning tree. Conversely,
$C$ blocks $A,B,F$, and $D$ blocks $L$.
Of $A,B,F$ only $B,F$ can coexist, by the triangle $015$ and the repeated edge $01$.
Taking $B,F$ together with $D$ gives the triangle $045$.
Thus the shortest gain has length five.
Four disjoint copies bypass the initial stopping test
($n=28$, $q=12$) and put this length in the third range of
Table~\ref{tab:policy}. We describe one copy with sources
$\sigma_i=oi$ for $i=0,5,6$ in that order.
To obtain these attachments with the largest-vertex rule
of Section~\ref{sec:search}, interchange the names of $0$ and
$4$ in each input copy, carrying the spoke names along.

The first \textsc{Grow} discovers $A,B,F$ from $\sigma_0$ and
$L$ from $\sigma_5$, each at its first slot. The first
\textsc{Join} misses. The next \textsc{Grow} reaches $C_0,D_0$
from $A_1,L_1$, respectively. In \textsc{Join} the contact
$C_1B_1$ inserts $\xi,\tau$ and retires $A_0$. This labels $C_0$
at level two. The contact $C_0F_1$ then inserts $b,t$ and retires
$\xi$. Both insertions are at $\sigma_0$. No further contact
is eligible in this round. The two nested cuts have date three,
leaving one shell $H$ with $p_H=0$.
The path
\[
 P(F_0)=\sigma_0\,b\,t\,\xi\,\tau\,B_0\,B_1\,C_1\,C_0\,F_1\,F_0
\]
gives $Q=\{B,C,F\}$. The contacts on $U_H(Q)$ form two isolated
edges $C_0F_1,C_1B_1$ and the path
$B_0\!-\!\tau\!-\!\xi\!-\!t\!-\!F_0$.
Deleting any of $B_0,\xi,F_0$ gives a unique perfect matching,
and no other deletion works. These three positions all have
level three. The retired $\xi$ contributes zero, giving
\[
 r_H(Q)=(\mathbf e_{B_0}+\mathbf e_{A_0})+
        (\mathbf e_{F_0}+\mathbf e_{A_0})
        =\mathbf e_{B_0}+\mathbf e_{F_0}.
\]
The exchange of $C,D$ for $B,F,L$ spends $\sigma_0,\sigma_5$.
Its shell crossing $D_1F_0$ is forced, as $D_1$ sees only $F_0$.
The other exterior matches are $b\sigma_0,L_0\sigma_5,D_0L_1$.
Eliminating $\xi,\tau$ as in \cite[Section~5.3]{M} would shorten
the displayed contact path to $B_0\!-\!t\!-\!F_0$. Here we
retained both auxiliary pairs.

The same shell shows why the two-coordinate bound needs the
level projection. This time we use a local choice without
requiring an exterior matching. The path to $B_0$ gives
$Q'=\{A,B,C\}$. On $U_H(Q')$ the
contacts are $C_1B_1$, the path
$A_1\!-\!C_0\!-\!A_0\!-\!\tau\!-\!B_0$
and the branch $\tau\!-\!\xi\!-\!t$.
A successful deletion leaves $C_1B_1$ and $\xi t$ forced.
Indeed, deleting $t$ would leave $B_0$ and $\xi$ competing
for $\tau$. Exactly the first, third and fifth positions on
the path can be deleted, each leaving a unique perfect matching.
Thus $w(Q')$ has ones just at $A_1,A_0,B_0$, of levels $1,3,3$.
Since $s_{A_0}=0$, omitting the projection would give
$\mathbf e_{A_1}+\mathbf e_{A_0}+\mathbf e_{B_0}$.
Projection to level three gives
$r_H(Q')=\mathbf e_{A_0}+\mathbf e_{B_0}$.

\subsection{Restricting the next choice}

Fix a tight exchange with nonzero Pfaffian and let $Q$ be its set
of changed pairs. Write $t_J=p_J+|Q\cap E(J)|$ when $J$ is a shell,
and call it nonempty if $t_J>p_J$. In this subsection $J$ as a
subscript of a height denotes a shell. In each nonempty maximal
shell $H$ we assume the choice is realized, that is,
$Q\cap E(H)=Q_a$ for a scanned $a$ as in
Lemma~\ref{lem:triangular}. Call $a$ its terminal position and
put $t=t_H$. For a later unit exit
$z$ in $H$ at a level $f>t$, impose the following condition on
every proper shell descendant $K$ of $H$.
\begin{equation}\label{eq:permit}
     z\in K,\quad p_K<t\qquad\Longrightarrow\qquad a\in K .
\end{equation}
For an empty maximal shell all exits are allowed. At every
available step the zero copy is permitted, including in the
linear expansions below.

\begin{lemma}[Persistence of the permitted exits]\label{lem:permission}
If a tight exchange from the same initial set contains the current
changes and raises $H$ to height $f$, every nonzero scanned
coordinate of its new level-$f$ cofactor is permitted by
\eqref{eq:permit}. All scanned coordinates in the support of the
projected cofactor realized from a permitted $z$ are permitted
as well. As heights increase by permitted terminal choices
the rule only deletes choices.
\end{lemma}

\begin{proof}
Take a nonzero projected cofactor at a shell $J$. The proof of
Lemma~\ref{lem:two} gives $t_K\le t_J$ for every nonempty child
$K$. Equality forces every non-tip coordinate with nonzero
projected coefficient into $K$. Conversely if such a coordinate
lies in $K$, then $K$ is nonempty, its height is $t_J$ and the
coordinate has nonzero projected coefficient there. These facts
iterate down the tree. For a tight exchange of nonzero Pfaffian
each occupied shell has some nonzero non-tip exposure by the
one-crossing argument. More explicitly, group the sum by the
crossing edge. A nonzero group for the shell has a nonzero inner
cofactor, and a tip cannot be its exposed position above the
split tip's level.

In the extension we follow a particular nonzero coefficient.
Factor its cofactor at each child containing that coordinate,
using the test edge of Section~\ref{sec:exits}. This gives a
nonzero cofactor in the child even if the Pfaffian of the full
extension vanishes.
Now let such a coordinate of the extension lie in $K$. Its new height
there is $f$, so the new set of changes within $H$ but outside
$K$ has cardinality exactly $p_K-p_H$. The old set outside $K$
has cardinality at most this much. If $p_K<t$, the old set in
$K$ therefore contains at least $t-p_K>0$ pairs. The old height
in $K$ is at least $t$. Every shell on the chain from $K$ to $H$
is occupied, so the inequalities force equality all the way up
to $H$. By \eqref{eq:triangle} the old cofactor is nonzero at
$a$, forcing $a\in K$.

For a fixed choice of pairs, all scanned nonzero coordinates at the
target level have the same membership in proper shell descendants,
by the equality characterization. In particular the support of a
projected cofactor realized from an allowed coordinate stays within
the allowed set. Once a descendant with $p_K<t$ excludes a candidate
because $a\notin K$, the new terminal position cannot enter $K$.
Its tip level remains smaller than the new height, so the exclusion
persists.
\end{proof}

For using this rule one may order the children of each node by
increasing $p_K$ and take a depth-first order. The tip levels are
nondecreasing toward descendants. Thus at each node of the path
to $a$, the disallowed child subtrees form at most two intervals
after removing the child containing $a$. Keep the permitted exits
separately from the pending positions used in numerical comparisons.

\section{The fixed root table and cumulative minors}\label{sec:panels}

We use a binary specialization of the root construction in
\cite[Sections 7.1, 7.5 and 8.1]{M}. Each \emph{record} has two
positions, called slots, whose levels sum to $\ell+1$.
\begin{itemize}
\item Each input pair directly at the root is one record with its
original slots. Each source is a single position at level zero.
\item A \emph{unit exit} at $x$ uses the unit vector in the scanned
positions. Its representation on original labels is $s_x$, which
can have two entries. A maximal shell $H$ with tip level $p$
supplies steps
$j=1,\ldots,\max_x(f_x-p)$, where $x$ ranges over its scanned
positions. Take the maximum to be zero if none exist. At step $j$
the entrance has level $\ell-p-j+1$ and the exit level $p+j$.
Use one record for each scanned unit exit at that height and one
extra record with zero external exit. The entrance slots of all
copies at that step are distinct indices with identical entries.
At step one they all represent $b_H$.
\item Every later entrance is linked with value one exactly to all
exits of the preceding step of the same shell. We call this a
\emph{private link}. All other contacts within the same shell are
suppressed. Between different blocks ordinary contacts are given
by \eqref{eq:ext} restricted to level sum $\ell$, taking individual
root pairs and sources as separate blocks. A private entrance has
no ordinary contacts.
\end{itemize}
The step bound follows from Lemma~\ref{lem:triangular}, since each
path uses at most $|E(H)|$ input pairs in $H$. The maximal shells
are disjoint, so the total number of records is $O(m)$, including
zero copies. A zero copy at a gap allows a later step to be used.

\paragraph{Root contraction, in both directions.}
For $|Q|=a\ell$ changed pairs and $|\Sigma|=2a$ sources, form
a table $\mathcal C(Q,\Sigma)$ of ordinary contacts as follows.
Keep $\Sigma$ and the selected direct pairs. For each nonempty
maximal shell keep its bud and one exit, of level $t_H(Q)$, given
by $w(Q)$ restricted to the scanned positions there at that level.
Use linearity in each exit, with a zero row and column for a
vanishing projection, even at a height for which no step exists.
Then
\begin{equation}\label{eq:root-evaluation}
 \operatorname{Pf}K^*[V(Q)\sqcup\Sigma\sqcup T_*]
      =\operatorname{Pf}\mathcal C(Q,\Sigma).
\end{equation}
Indeed each maximal shell has just one crossing in every nonzero
term on the left. An empty shell consumes its bud with coefficient
one. In a nonempty shell the crossing uses a scanned position
at the specified height, and the bud remains outside. An edge
from the bud to that exit would have level sum $\ell+|Q\cap E(H)|>\ell$.
A direct pair's internal edge is also excluded by its level sum.
All remaining external edges therefore join distinct blocks at
level sum $\ell$. Fixing the external matching and the positions
at each exposure leaves an independent internal sum in every
shell, equal to its cofactor. Conversely each term of this expansion
on the right, including both factors when two exits meet, glues
to exactly one matching on the left. This proves the identity
before any conclusion about nonsingularity.

In particular, when the left side is nonzero, every required
height has a scanned position and hence a step. Use the indicated
cofactor as terminal exit and fill earlier steps with any copies,
including zero exits. The private entrances force the preceding
exits, leaving exactly $\mathcal C(Q,\Sigma)$. This works also
when earlier copies have already been fixed.

Give the basic side bit $1$ and the other side bit $0$. The
unmatched side at a shell with $j$ selected input pairs is
determined by $j$. Indeed, rows minus columns has absolute value
one in any term with one exit, and is congruent modulo four to the
sign of the tip plus $2j$, since both positions of each input pair
are on the same side. This agrees with the side of each scanned
unit by Lemma~\ref{lem:triangular}. Use it for zero copies as well.
The first step thus has the bud's side and the steps alternate.
Both slots in a record have the same bit. Each contact joins opposite
bits and complementary levels, so it preserves the parity of level
plus bit. Keep only the odd part. An invertible selection of whole
records and sources must be invertible on its even part too, but
this part has no sources. For $q>0$ records its level sum would be
$q(\ell+1)$ from the records and $q\ell$ from a perfect matching,
which is impossible.

\paragraph{Rectangles.}
Let $B_0$ be the sources. For $1\le i\le k$ let $B_i$ have one index
per record whose smaller level is $i$. This index is a column at
level $\ell+1-i$ in the preceding rectangle and a row at level $i$
in the next one. At $B_{k+1}$ put both slots of each central
record, grouped as pairs. Thus $A_i$ has row set $B_i$ and column
set $B_{i+1}$, reading contacts at levels $i$ and $\ell-i$.
Fix the index orders once, using the prescribed input and search
orders to break ties.

In each rectangle let $P_i,Q_i$ denote the cumulative lists of
chosen rows and columns, initially empty. Assuming the cumulative
minor is invertible, write its residual as
\begin{equation}\label{eq:residual}
 R_i=A_i+A_i[:,Q_i]\,A_i[P_i,Q_i]^{-1}A_i[P_i,:].
\end{equation}
The extra term is zero for empty lists. We leave used rows and
columns in place with their resulting zero entries.

Figure~\ref{fig:panel} illustrates the test for adding two indices
at each depth.

\begin{lemma}[One extension]\label{lem:panel}
Fix all previously committed records with their realized values
and all spent sources, starting with both lists empty.
An extension by $\ell$ records and two unused sources keeping the
cumulative minor invertible is equivalent to a choice of two
distinct indices $I_i$ at every depth, with $I_0$ unused and
$I_{k+1}$ one central pair, satisfying
\begin{equation}\label{eq:minor}
            \det R_i[I_i,I_{i+1}]\ne0\qquad (0\le i\le k).
\end{equation}
Each such extension can be realized by genuine terminal choices
and intermediate placeholders. If the choice uses only copies
allowed by \eqref{eq:permit}, the realization can respect this
restriction. After $t$ successful extensions, the decoded set
$Q$ of changed input pairs has size $t\ell$ and
the consumed sources $\Sigma$ have size $2t$. The set
$V(J\triangle Q)\sqcup(S\setminus\Sigma)$ is a basis. Hence the
gain is $t$ and $J\triangle Q$ is tight from $J$.
\end{lemma}

\begin{proof}
The Schur complement preserves complementary levels, as the
alternating matrix is a direct sum of blocks between complementary
levels and the invertible restriction has square invertible
off-diagonal blocks there. In the residual selection, the level
counts $n_j$ obey $n_j=n_{\ell-j}$ by a matching term and
$n_j=n_{\ell+1-j}$ for $1\le j\le\ell$ by the record pairing.
Thus all counts equal $n_0=2$. This gives precisely the index
sets in the statement. Conversely a previously used index
would give a zero row or column, so passing tests automatically
use fresh indices. Let $\mathcal A$ be the alternating root
table including the copies under test, $Z$ the committed
positions and $Z_+$ the proposed additional positions. The
Schur determinant formula and the complementary level blocks give
\[
 \det\mathcal A[Z\sqcup Z_+]
   =\det\mathcal A[Z]\prod_{i=0}^k\det(R_i[I_i,I_{i+1}])^2 .
\]
This includes the first extension with $\det\mathcal A[\varnothing]=1$.
Taking the additional rank-two Schur complements yields
\eqref{eq:residual} for the enlarged lists.

Consider the full cumulative selection. Two copies of the same
step have repeated entrances. A missing predecessor leaves a
private entrance isolated. Thus the selected steps of a shell
form a prefix, with exactly one copy per step. All private links
in this prefix are forced in succession, consuming the intermediate
exits. In a scan try the zero copy first. It succeeds for an
intermediate new exit, since the successor entrance is zero on
the committed positions and still forces that exit in the
residual. The terminal exit must have nonzero ordinary contribution.
For each shell whose prefix has grown, the determinant of the
affected rectangular minor is linear in its new terminal exit.
Indeed the succeeding private entrance is absent from the full
selection, so a zero exit gives zero in this minor. Scan the
units in triangular order, using all permitted copies, including
those no longer pending for comparison. Apply \eqref{eq:permit}
whenever it is in force. At the first passing unit every earlier
permitted trial has value zero. Earlier forbidden units have zero
coefficient by Lemma~\ref{lem:permission}, and later units have
zero coefficient by \eqref{eq:triangle}. Thus replacing this unit
by its projected cofactor preserves the value of the minor.
Recompute the test before treating the next terminal.
After descending to the sources, make a return pass through
depths $1,\ldots,k+1$. At each interior depth try the two
records in the order returned by the descent, using the first
replacement in the second test. The pair below is already
realized and the pair above is still virtual. Keep the committed
pivots, heights and permissions fixed throughout the pass.
At the center take the entrance of the newly chosen copy
together with its exit. This relabels an identical entrance
column. For each nonempty maximal shell retain the exit with
the largest selected step number $j$. A smaller step may be
visited later in the return pass. The old selected records
are unchanged, although the set of input pairs represented by
a growing shell may change completely.

Allow a genuine cofactor to occupy its own conceptual copy of that
step, with the same entrance and the same private link to any
following step. Actual copies need never be enumerated. A vector
$w$ with the common link is represented by
\begin{equation}\label{eq:copies}
 (w,1)=\sum_z w_z(e_z,1)+\left(1+\sum_z w_z\right)(0,1).
\end{equation}
The last coordinate is the private link value. The coefficients
sum to one, preserving the common entrance too. This is why the
zero copy is present even at a step with real exits. The identity
persists after any fixed Schur complement. Indeed, adjoining
trial copies leaves the committed block unchanged, and
\eqref{eq:residual} uses the same inverse for every trial.
Conversely if a choice using such copies succeeds, it has a
successful expansion in unit and zero copies. At a noncentral
depth only one of the two adjacent minors depends on the exit
of a particular copy. At the center the other column of the pair
is fixed. Multilinearity thus permits the replacements one at
a time.

After removing forced private links, each nonempty prefix of
length $j$ represents $j$ changed pairs, the set supplied by its
terminal path. Adding direct records gives $|Q|=t\ell$.
The remaining nonzero matching sum is precisely the right
side of \eqref{eq:root-evaluation}. Thus the full Pfaffian
on $V(Q)\sqcup\Sigma\sqcup T_*$ is nonzero. Undoing the
auxiliary insertions gives
the asserted basis exchange in $K_0$. Counting the unchanged total
number of basis columns gives $|J\triangle Q|=|J|+t$.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \u/\v/\j in {0/2.45/0,3.6/6.05/1,7.2/9.65/2}{
  \fill[shade!68] (\u-.18,-.87) rectangle (\v+.18,.87);
  \node[sea] at ({(\u+\v)/2},1.17) {$R_{\j}$};
}
\foreach \u/\v in {0/2.45,3.6/6.05}{
  \draw[sea,line width=.95pt] (\u,.58)--(\v,.58) (\u,-.58)--(\v,-.58);
}
\draw[sea,line width=.95pt] (0,.58)--(2.45,-.58)
   (3.6,-.58)--(6.05,.58)
   (7.2,-.58)--(9.65,-.58) (7.2,.58)--(9.65,-.58)
   (7.2,-.58)--(9.65,.58);
\foreach \u/\v in {2.45/3.60,6.05/7.20}{
  \draw[ink,line width=1.3pt,double=white,double distance=.7pt]
    (\u,.58)--(\v,.58) (\u,-.58)--(\v,-.58);
}
\draw[ink,line width=1.3pt,double=white,double distance=.7pt]
    (9.65,.58)--(9.65,-.58);
\foreach \u/\lev in {0/0,2.45/5,3.60/1,6.05/4,7.20/2,9.65/3}{
  \foreach \v in {-.58,.58}{
    \fill[ink] (\u,\v) circle (2.45pt);
  }
  \node[ink] at (\u,-1.18) {$\lev$};
}
\node[ink,anchor=east] at (-.35,-1.18) {Level};
\node[ink,anchor=east] at (-.35,0) {Sources};
\node[ink,anchor=west,align=left] at (9.98,0) {Central\\record};
\end{tikzpicture}
\caption{The test on three sample residual blocks for
$\ell=5$. Each shaded rectangle shows the two rows and two
columns tested in \eqref{eq:minor}. Single lines are entries
equal to one. Each double line joins the two slots of a record.
All three minors are invertible. The five records need only
two new sources.}\label{fig:panel}
\end{figure}

\begin{example}[Two shells at length three]\label{ex:shells}
On five vertices in alphabetical order take
\[
 A=\{ab,cd\},\quad B=\{ac,bc\},\quad C=\{ce,de\},
 \qquad J=\{A\}.
\]
Neither remaining pair can be added to $J$. Use sources
$oa,oc,oe$ in that order. In \textsc{Grow}, the source $oa$
meets both edges of $B$, while $oc$ meets both edges of $C$.
Each immediate insertion creates a shell with tip level zero.
Its scanned lower position has level one and represents the sum
of both original units. In the first shell, for instance, the
tip meets both $ac$ and $bc$. Deleting either one leaves a
single matched edge, and $s_{ac}=0$ while
$s_{bc}=\mathbf e_{ac}+\mathbf e_{bc}$. Thus the two-unit bound
can be attained. Both sums vanish against every source, so
\textsc{Join} misses.
The unseen pair $A$ supplies the central columns $ab,cd$.
With rows $oa,oc$ in the first rectangle and shell order $B,C$
the two minors in \eqref{eq:minor} are
\[
 \begin{pmatrix}1&0\\1&1\end{pmatrix},\qquad
 \begin{pmatrix}1&0\\0&1\end{pmatrix}.
\]
Indeed the first entrances represent $ac,ce$, while the two
exit sums meet $ab,cd$, respectively. The exchange leaves the
tree $V(\{B,C\})\sqcup\{oe\}$, increasing the number of pairs
from one to two.
\end{example}

\section{Comparisons with delayed liveness tests}\label{sec:compare}

The input to the comparison routine is a central pair. Its goal is
to produce a chain \eqref{eq:minor} or certify that none exists.
It uses only numerical entries and one type of search in a
rectangle. For two specified columns $c,d$, find a pending row
where one specified member of $c,d,c+d$ is one, optionally
excluding one color. The row order for breaking ties may be fixed
in advance. Individual entries can also be read. We prove the
number of calls independently of how these searches are implemented.

\subsection{Formal directions and their persistence}

An index at depth $i>0$ has an \emph{incoming} column in $R_{i-1}$.
At $i\le k$ it has an \emph{outgoing} row in $R_i$. The two slots
of a central record are separate indices with incoming columns only.
Assign a different unit vector to each unused source and zero to
each used one. Given vectors $v_u$ at depth $i$, extend the current
field by distinct indeterminates $X_{iu}$ and give a column $c$
of $R_i$ the vector $V(c)=\sum_u X_{iu}c_uv_u$.
Use the same indeterminates for every column at this depth. A
position is \emph{live} if its vector is nonzero. Comparing the
coefficients of $X_{iu}$ and $X_{iu}X_{iv}$, $u\ne v$, yields
\begin{equation}\label{eq:directions}
\begin{aligned}
 V(c)\ne0
 &\iff \exists u\quad c_u\ne0,\quad v_u\ne0,\\
 V(c)\wedge V(d)\ne0
 &\iff \exists u,v\quad c_ud_v+c_vd_u\ne0,\quad
                          v_u\wedge v_v\ne0 .
\end{aligned}
\end{equation}
At a central pair the second equivalence unwinds exactly into
\eqref{eq:minor}. The two tests in \eqref{eq:directions}
are the binary instances of \cite[Eqs.~(8.3)--(8.4)]{M}.
No indeterminates are computed.

Use only permitted, unused steps, with restrictions applied at
their current values. For the proof fix a larger table containing
also each possible realized copy, retaining one only while its
expansion \eqref{eq:copies} uses allowed copies. Allow fresh
indeterminates even for these extra indices. For any two query
columns already present, enlarging the table leaves unchanged
whether a chain exists for that pair. Indeed, expand the witnesses from
\eqref{eq:directions}. At every intermediate depth the chosen
record is used on both sides and only the exit side varies in
\eqref{eq:copies}. A second copy of the same step would fail on
the common entrance side. A prescribed terminal column of the
query is kept fixed. A nonsingular witness therefore still
exists after expanding the intermediate records one at a time.
The same expansion works with single entries along a one-column
chain. Thus both liveness and pairwise independence of the
original indices agree in the two tables. The larger table
contains every actual pivot copy when needed, by
Lemma~\ref{lem:permission}. It suffices to consider successive
pivots and deletions.

For all lengths the implementation uses the high virtual columns
of Section~\ref{subsec:common}, which have affine expansions in
both directions within the permitted copies of each step. Use
one such fixed basis throughout a batch. The argument compares
that basis to its enlargement by genuine copies. It requires no
identity between the directions of a column and its replacement
under the change of basis. Realization uses the original scan order.

\begin{lemma}[Persistence under a pivot]\label{lem:progress}
After a successful extension each live position at a depth was
live before the extension and was individually independent of
both pivot positions at that depth. Every pair independent
afterwards was already independent before the extension.
\end{lemma}

\begin{proof}
This is the four-row argument of \cite[Lemma 8.2]{M}. It applies
with arbitrary subsequent deletions. At the sources it follows
by removing the two selected units. Induct on the depth. Write
$e,f$ for the pivot rows and $p,q$ for the pivot columns of a
rectangle. An updated column has entry
$c'_u=c_u+\lambda_uc_e+\mu_uc_f$, with the same coefficients for
all columns, chosen to kill $p$ and $q$. For each row $u$ that
is formally live \emph{after} the update, the three old
directions at $u,e,f$ were pairwise independent by induction
and the successful choice. If $V(c)=0$, the three old entries
of $c$ vanish and so does $c'_u$. If $V(c)$ was
dependent with $V(p)$, all minors of $c,p$ on these three rows
vanish by \eqref{eq:directions}. Since $(p_e,p_f)\ne0$, the
restriction of $c$ is a multiple of that of $p$ there. Thus
$c'_u=0$. The same holds with $q$.

For rows $u,v$ independent after the update, the four old rows
$u,v,e,f$ were pairwise independent. If $V(c),V(d)$ were dependent,
all six minors of $c,d$ on those rows vanished. Recombining the
rows retains rank at most one. Thus the updated minor on $u,v$
vanishes, proving the pair assertion by \eqref{eq:directions}.
\end{proof}

\subsection{Certificates and descent}

Each depth has a pending set. Start with the permitted unused
indices. Delete a dead index when certified, and allow deletion
of an interior index with zero outgoing row on all permitted unused
columns. Keep all unused sources at depth zero. A dead index
stays dead by Lemma~\ref{lem:progress}. A zero outgoing row
remains zero by the Schur formula, including at extra columns
by \eqref{eq:copies}. An index omitted for its zero outgoing row
may still be live. Neither kind of omitted row can contribute to
a chain through the rectangle above it.
Use colors on the pending positions. We shall prove the following
invariant at every positive depth. At least one of two statements
holds for each color, with all columns restricted to the pending
rows one level below.
\begin{itemize}
\item E. All numerically nonzero columns of the color are equal.
\item S. All columns of the color have their supports contained
in one lower color $D$.
\end{itemize}
We call E the equality certificate and S the support certificate.
This disjunction holds with either closure rule of
Section~\ref{sec:restart}. The algorithm need not determine
which certificate holds. Within a color the nonzero formal
vectors share one line by \eqref{eq:directions}. A zero vector
can be in such a color without making other members zero.
Initially use separate colors, except that copies with a common
incoming entrance start together. In particular a high exit $x$
starts alone, even when other copies have the same outgoing row.

Reject a deleted index or an equal-color pair immediately.
At the sources two distinct unused indices succeed. For two
remaining columns $c,d$ of distinct colors at positive depth
apply the following procedure. A failure may change the
certificates available to future comparisons. We also allow
the two variants proved below, for a confined support and for
a private entrance (Section~\ref{sec:forced}).

\begin{procedure}{alg:compare}{Comparing two columns of the current residual}
\item If either column vanishes on pending rows, delete that
index and return failure. If both are nonzero and equal there,
merge their colors using equality and return failure.
\item If both supports lie in a single lower color, merge their
colors using that support and return failure.
\item Otherwise choose pending rows of different colors giving a
nonzero minor on $c,d$. Recurse on their indices as columns one
level below. On success append the current choices to the chain
and return it. On failure retain the lower deletion or merge and
repeat from step~1.
\end{procedure}
Two different nonzero binary columns have a nonzero minor.
Find a nonzero row $a$ on the two columns, then an independent
row $b$. According as the entries of $a$ are $(1,0),(0,1)$ or
$(1,1)$, the second search asks for a one in $d,c$ or $c+d$.
If $a,b$ share a color, a nonzero row elsewhere is independent
of at least one of them. If no such row exists we are in step 2.
This proves the constant search bound per attempt. Equality and
zero tests are also of the stated form.

\paragraph{One support confined to a color.}\label{par:confined}
There is a useful variant if we know that one of the columns
$c,d$ is supported on at most one lower color. We do not need
to know that color or even which column has this property.
Obtain any witness $a$ for $c$ and any witness $b$ for $d$,
deleting a zero column as usual. If the witnesses have different
colors, $c_b d_a=0$, since one of these entries must vanish by
confinement. The minor is therefore nonzero. Otherwise seek a
witness for each column outside their common color. Absence for
both gives step 2. A new witness for either column makes a
nonsingular minor with the earlier witness for the other column
by the same argument. All the searches used here are on single
columns. In a fixed five-call implementation one can repeat the
search for $d$ in the slot reserved for $c+d$. Either witness for
$d$ can be used. When trying an outside witness the algorithm
tests the minor with $a$ and uses $b$ if that minor vanishes.

Two E colors merged at equal, numerically nonzero columns
still satisfy E. If one color satisfies S, the nonempty
support of its compared column lies in a lower color $D$.
An equal nonzero column from the other color forces that entire
color to be supported in $D$, by either E or S. The same argument
applies when two nonempty supports are contained in one lower
color. This explains the nonzero tests at a merge, even when the
formal vectors could be zero.

\paragraph{Persistence of the invariant after success.}
Use the pending sets and colors just before the pivot, applying
new permission restrictions only after the argument. For ordinary
pivot rows $e,f$ their entire colors die. Indeed all nonzero
directions in such a color lie on its pivot line, precluding
survival by Lemma~\ref{lem:progress}. The common Schur row
combinations preserve E, since a numerical zero column
stays zero. For S, if $D$ contains neither pivot row, both old
pivot entries vanish and the surviving support stays in $D$.
If $e\in D$ then $f\notin D$ and the whole lower color $D$
disappears. On surviving rows the updated column has the form
$c'_u=c_e\lambda_u$. All nonzero columns are therefore equal, so
E holds, without inspecting any of them. The case $f\in D$ uses
$\mu$ instead. Deleting rows or combining lower colors also
preserves the invariant.

Two details extend this reasoning to the actual pivot copies.
\begin{itemize}
\item If the lower slot is the exit, all copies of the step have
the same incoming column and start in one color. The actual
outgoing pivot row is an affine combination of the allowed rows
of this step by \eqref{eq:copies}. Its common incoming direction
is live on success, so no still permitted copy could have been
deleted as dead. Missing rows with zero outgoing entries have
zero effect. Hence equalities and zeros on the pending rows
hold at the actual pivot row too. For a support confined to one
lower color, only this step's color can give a nonzero pivot
entry. That whole color dies as above.
\item If the higher slot is the exit, all copies have the same
outgoing row. Call the pending copies twins. Their common row
participates in a nonsingular pivot, so no allowed copy has
been removed for a zero outgoing row. The actual input direction
is the linear combination of the virtual input directions with
coefficients from \eqref{eq:copies}, using the common lower
indeterminates. It is live, so at least one live twin remains.
If all twins have the same color, the actual input lies on its
line and the whole color dies. If the twins span several colors, every S
certificate one level above vanishes on all twin rows. Otherwise
its support would meet every twin color by the common outgoing
row. In this case discard the twins alone, as the pivot zeros
that common row. Equalities are preserved using any twin as
representative of the row.
\end{itemize}
Thus each of the two pivot rows either has a single lower color
whose line contains its direction, or is ineffective on every S
certificate. A common single color for both pivots is impossible
by independence. This justifies the one-multiplier argument above
also for two simultaneous realized pivots. Central slots have no
outgoing row to update. Once a step is used, all other copies are
unusable because their common entrance is zero in the residual.

At each positive depth, including the center, inspect both
selected families before deleting any color at that depth.
For a step, scan its list of permitted copies still pending.
This list is nonempty. Expanding a successful chain in virtual
copies preserves its steps, and a dead index or an interior
row with zero outgoing entries cannot occur in that chain.
Record the first color and a flag indicating whether a different
one occurs. A direct row supplies its own color. A uniform family
requests deletion of its color. A split family requests no color
deletion of its own. Remove the spent copies from the pending
sets, keeping the committed representatives in the pivot lists.
Each step is committed at most once and has at most two slots
to inspect, so these scans cost $O(m)$ per batch.
No search for additional zero rows is needed.

\paragraph{Accounting.}
Every nontrivial failed descent in Algorithm~\ref{alg:compare}
deletes an index or decreases the color count. A recursive call is made only on distinct pending
colors. Each failed child therefore pays for its parent's retry.
A successful chain has $O(\ell)$ calls. Advance the central
cursor after resolving each record. A rejection for dependence
remains valid by Lemma~\ref{lem:progress}. At $t$ successes
the total number of searches and individual tests in this
descent procedure is $O(m+t\ell)$. Section~\ref{subsec:short-tests}
charges separately for the retries that discard the entire
chain in the short-length implementation. Maintain each color as a list. When merging,
rename the smaller list, counting former members in its size.
Each moved member thus sees its historical size at least double.
The total work for these lists and names is $O(m\log(2m))$.
The numerical search structures, realization and processing of
the resulting row recolorings are charged separately below.

\subsection{Avoiding two unused exits of the same shell}\label{sec:forced}

The numerical search can ignore a pair of unused exits in the same
maximal shell. Here is the restriction on its use. In $R_i$ let
one compared column $x$ be an exit of $H$ at level $g=\ell-i$,
possibly a zero copy. Let $t$ be the current height of $H$. A
lower exit of $H$ at level $i$ can still occur only if $t<i$.
For a comparison reached by descending through nonsingular
minors from the center, $t<i$ forces the \emph{other} column
to be the entrance $d$ of the step of $H$ with exit level $i+1$.

Indeed a comparison in this descent is called only after choosing
nonsingular minors from the center down to this pair in the
rectangles above it. If $g>k+1$, the lower entrance of the record with exit
$x$ has entries one exactly at copies of the level-$(g-1)$ exit
among the remaining indices. This private row was zero at the
committed columns since $t<i$, so its entries are unchanged in
the residual. In the already chosen minor this row needs a
nonzero entry, forcing one column to be that preceding exit.
Repeating toward the center forces the central pair to belong to
$H$. Its private entrance now forces the exit at level $k$.
At these lower steps use the same argument for private columns,
which were zero at the committed rows. Intervening private
entrances therefore force the next lower exits down to
level $i+1$. Hence $d$ occurs in the present pair. For $g=k+1$
the claim holds at the central query itself.

The private column $d$ too is unchanged, as no level-$i$ exit
of $H$ has been selected. On pending rows its support is empty
or contained in one color $D$, since those exits have identical
incoming columns and start together. If empty, delete $d$. Otherwise
search for a nonzero entry of $x$ outside $D$. A pending
private entrance of $H$ outside this color is still eligible.
If found, use that
row with any pending row where $d$ is one. Their minor is nonzero
regardless of $x$ on the second row.

Suppose there is no hit. The color of $d$ is supported in $D$
by E or S, since $d$ itself has a witnessed nonzero entry there.
We need not know whether $x$ vanishes on $D$. Indeed $x$ is
still alone in its color if the two colors are distinct. It
started alone. Every earlier comparison with $x$ was also made
while $t<i$, since heights only increase. Thus every such
comparison was with a copy of this same entrance $d$. The
entrances started in one color, and colors never split. A previous
merge involving $x$ would already give it the color of $d$.
The auxiliary descents of Section~\ref{sec:short} use no high exit
columns. Hence the two colors may now be merged using the support
certificate even if $x$ itself vanishes. An aggregate search
for $x$ needs no true entry on an ambiguous row. It may inspect a provisional value
there, since that color is excluded from the result. Individual
entries for realization must still use the true residual
\eqref{eq:residual}.

\section{Closing shells and restarting a length}\label{sec:restart}

A \emph{batch} uses one frozen table. It stops at its cap on
successes, if any, or when the central queries have been exhausted.
After each success apply the chosen closure rule, retaining all
committed pivots and deleting unused steps of closed shells.
\begin{itemize}
\item Rule S closes every maximal shell as soon as it is used.
\item Rule T uses \eqref{eq:permit} and closes a maximal shell
when its height reaches or exceeds $k+1$.
\end{itemize}
A maximal shell has $p_H\le k-1$, so under rule T a closure
consumes the central step with exit level $k+1$. At most one
shell closes per success under T. Under S at most $\ell$ shells
close per success. These counts are independent of whether the
decoded changes are nested inside a batch.

Closing a shell removes choices from the table, so the exhaustion
conclusion of \cite[Lemma~7.5]{M} does not apply directly. Instead
we bound how much can be gained at the same length after a restart.

\begin{lemma}[Bound on future successes]\label{lem:restart}
Suppose a batch stops below its cap, or has no cap and exhausts
the queries, after $i$ successes. Let $v$ be the number of
successes subsequently obtained at this length. More generally,
$v$ may be the gain to any feasible set tight from the
stopped solution. Then
\begin{equation}\label{eq:restart}
        v\le i\ell\quad\text{under S},\qquad
        v\le i\quad\text{under T}.
\end{equation}
\end{lemma}

\begin{proof}
Let $J$ denote the initial solution of the stopped batch, $J'$
its decoded endpoint, and $U$ the later endpoint. Each complete
batch is tight from its own starting point. By
Lemma~\ref{lem:distance}, $U$ is tight from both $J'$ and $J$,
and the changes from $J$ to $U$ contain every change from
$J$ to $J'$. Complete $V(U)$ using only sources that survive in
the current completion. The enlarged exchange uses $2v$ additional
sources and has a nonzero Pfaffian on the original table.

Apply \eqref{eq:root-evaluation} to the enlarged exchange,
temporarily lifting closures. All required terminal steps exist.
Keep the existing direct records and the existing copies in
every shell. At unchanged height the changed pairs of a shell
are exactly the old ones, by inclusion and equality of cardinality.
When the height grows, the old terminal exit, if present, is
absorbed by a new private entrance. Fill the intervening steps
with zero copies and use the new projected cofactor at the last
step. All required terminal
coordinates of an open shell under T satisfy \eqref{eq:permit}
by Lemma~\ref{lem:permission}. For closed shells we temporarily
allow every needed copy. The additional records and sources
give a nonsingular minor in the stopped Schur complement, by
\eqref{eq:residual}. The new positions can be evaluated there
even when they have been deleted from the search lists.

Overlay a nonzero Pfaffian term on the added positions with
the mate edges of the added records. Starting with a matching
edge and then following a mate edge takes level $j$ first to
$\ell-j$, then to $j+1$. The strict advance rules out cycles.
From a source at level zero the walk must pass through exactly
$\ell$ records, then meet a source again, since no record has
level zero. We obtain $v$ paths. Group terms by the partition into
path vertex sets, and choose a partition with coefficient sum
one. On zeroing entries between parts there can be no contributing
strict refinement, since each part contains just two sources and
cycles are impossible. The resulting Pfaffian is one and factors
over the parts. Each part therefore gives a nonsingular extension
with two sources and $\ell$ records. Each such test is against
the same stopped residual, with closures lifted. We need no
assertion about arbitrary unions of parts
(Example~\ref{ex:simultaneous}).

All added steps of any one shell occur in the same part. The
first new entrance might have met a committed exit. Every
subsequent new entrance has zero entries on all committed
positions. Its entire row in the stopped residual is unchanged
by \eqref{eq:residual}, so its only possible partner among the
added positions is the preceding step's exit. These forced edges
keep all the new steps together. If a part avoids every closed
shell, \eqref{eq:copies} expands it to an allowed single
extension. Restoring the unused indices of closed shells in
this argument leaves the old residual entries unchanged, since
the committed inverse in \eqref{eq:residual} is fixed.
A witness to such an
extension cannot require a deleted dead position or a permanently
zero outgoing row, by \eqref{eq:directions} and \eqref{eq:minor}.
Its central pair would have succeeded when visited, by
Lemma~\ref{lem:progress}, even if the intermediate witnesses
at that visit were different. This contradicts exhaustion.
Consequently each of the $v$ parts
uses a distinct closed shell. The two closure counts prove
\eqref{eq:restart}.
\end{proof}

After a capped success count, rebuild for the same length.
After exhaustion, test the length on the decoded forest using
$k+1$ rounds. Rebuild at that length if the test succeeds and
advance to $\ell+2$ otherwise. When $i=0$ the lemma excludes
even one more augmentation of that length. Thus every repeated
batch at that length was preceded by positive progress.
If $t_\ell$ is the total gain at this length, every exhaustion
with more successes left reduces the number still to come,
relative to its value before the batch, by a factor at most
$\ell/(\ell+1)$ under S and $1/2$ under T. Capped batches in
between only decrease the number. Counting a possible final
empty batch, the respective numbers of exhaustions are
\[
 O\bigl(1+\ell\log(1+t_\ell)\bigr)
 \quad\text{and}\quad O\bigl(1+\log(1+t_\ell)\bigr).
\]
Shorter lengths cannot reappear by \eqref{eq:tight}. After the
length cutoff, executing one shortest augmentation at a time
preserves this invariant. An unrestricted miss proves optimality
by Lemma~\ref{lem:distance}, since a larger feasible selection
would supply an augmentation.
\section{Computing a residual entry in a tree}\label{sec:tree}

The root rectangles are submatrices of a contact table, with copies
of some positions. Even when no row has more than two original
coordinates, their Schur complements can be dense. We give two ways
to evaluate an entry. One uses a tree and a correction supported
inside a shell. The other, used when the number of pivots is small,
uses tables of interval indices. This section derives the first
formula. Section~\ref{sec:local} will bound the number of coordinates
needed for the correction.

\subsection{Computing the two-coordinate exit}

We first give the recovery algorithm for \eqref{eq:decode}.
Suppose a local selection has $u>0$ pairs and a nonzero visible
cofactor at the required height. We can recover the full vector
$\beta$ on its original positions and the short representation $r_H$
in $O((1+u)w)$ time, after $O(mw)$ preprocessing for the entire
table. This cost depends on the number selected, even if the shell
is much larger.

Let $I$ be the original tree edges in $V(Q)$ and $J_1$ the other
edges. Contract the tree edges outside $I$. Identify each contracted
vertex by the nearest edge of $I$ above it, with a separate name at
the root. Use the token order of Section~\ref{subsec:tour}, which
places the rooted subtree of a tree edge between its two tokens.
Sort the two tokens of each edge in $I\cup J_1$ in this order.
Open an interval at the first token of an edge of $I$, close it
at the second, and read each endpoint of $J_1$ at its own distinct
stationary token. The intervals are nested or disjoint. The top
of the stack just before opening an interval is its parent, and
the top at a stationary token gives its contracted vertex, using
the root for an empty stack. Thus $F=C[I,J_1]=B_I^{-1}B_{J_1}$,
where $B$ is the binary incidence
matrix of this small graph with its root row deleted.

The indicator $d$ in \eqref{eq:decode-system} is read by ancestry
in the replacement forest. It lies on one side of the bipartition.
The rectangular off-diagonal block of $N$ is therefore $F$ with
one row or one column appended. A visible nonzero cofactor
at a scanned position gives a nonzero $\beta$ by
\eqref{eq:path-read}, since the corresponding $s_z$ is nonzero.
Deleting a nonzero
coordinate of $\beta$ from $N$ gives a nonsingular alternating
matrix of order $2u$. Thus the rectangular block before deletion
has dimensions $u,u+1$ in some order and rank $u$.
The cofactor vector is the unique nonzero null vector on the longer
side, extended by zero on the other. Indeed a repeated row or
column in a determinant gives the null equations by expansion,
and the ground field has just one nonzero scalar.

\begin{itemize}
\item If $F$ is square, its corank is at most one. In corank one
use the appropriate null vector of $F$ with appended coordinate
zero. In corank zero set the appended coordinate to one and solve
$Fz=d$ or $F^\top z=d$. For the former compute $B_I d$ and route
this boundary on the tree $J_1$. For the
latter set vertex potentials with prescribed differences $d$ along
$J_1$ and take their differences on $I$.
\item Otherwise the sizes for $F$ differ by two, and the border
is added to its shorter side. Before adding the border the rank
must already be $u-1$, since the border increases it by at most
one. Thus the null space on the longer side has dimension two.
Impose the one additional equation of orthogonality to $d$ on
a basis of this space.
\end{itemize}

For a right null space use the fundamental cycles of $J_1$ relative
to a spanning forest. For a left null space use the cuts of the
components of $J_1$ away from the root, evaluated on $I$.
Indeed $Fz=0$ is equivalent to $B_{J_1}z=0$. Each nonforest
edge determines one independent cycle, and canceling their
coefficients leaves a dependence in the forest, hence zero.
For the left null space, $B_I^{-\top}z$ is constant on each
component of $J_1$, with a zero at the deleted root. The
component indicators give the stated basis. Loops after
contraction yield singleton cycles.

In particular one can combine the two null spaces as the
kernel of $K_0[V(Q)]$. Its dimension in these cases is zero
or two. In dimension two take two independent generators
$g,h$. Use $g$ if $d^\top g=0$, and otherwise use
$h+(d^\top h)g$. This is a nonzero vector satisfying the
border equation. In dimension zero the square solves above
give the answer. Thus only two generators at most need be
materialized, and the given $d$ is used throughout.

\paragraph{A single forest for both directions.}
Here are implementation details for these solves. They also explain
the use of full incidence matrices when routing a boundary.
In this paragraph $B$ is the incidence matrix of the graph on
which we solve, with the deleted row reinstated. Give this row
the sum of the other demands. On a graph with $a$ vertices and
$b$ edges, scan the edges in order,
joining two different components by hanging the smaller root under
the larger, with ties decided by endpoint order. Denote the forest
of accepted edges by $S$ and the final representative map by $c$.
Each parent step at least doubles the size recorded on leaving
the root, so a lookup takes at most $1+\lfloor\log_2 a\rfloor$
steps when $a>0$.

During the scan, record scalar additions $Y_j\gets Y_j+Y_i$.
Reserve $b$ input cells, $a$ offsets and $a$ output cells.
Start the inputs at $z$ and the other cells at zero.
An offset is the difference of the vertex potential and its
parent's potential. Pin all roots to zero. To join on edge $i=uv$,
add the offsets on the two paths to the current roots into input
cell $i$ and then add that cell into the offset of the smaller root.
This shifts one whole component by $z_i+p_u+p_v$. It preserves
the equations on earlier forest edges and imposes $p_u+p_v=z_i$.
Finally add the offsets on each vertex's path to its output.
The resulting map $P$ gives $p= Pz$ with $p_{c(v)}=0$,
and ignores coordinates outside $S$.

Replay the additions in reverse order, interchanging source and
destination in each. With $x$ in the output cells and zeros elsewhere
the input cells now give $y=P^\top x$, since the transpose of
each elementary addition has precisely this form. In particular
$y$ is supported on $S$. For any potential $f$ the pinned solution
$P B^\top f$ has entries $f_v+f_{c(v)}$. Thus if the demand $x$
sums to zero on each component,
\[
 f^\top B y=(P B^\top f)^\top x=f^\top x
\]
for every $f$, giving $By=x$. For each nonforest edge its two
ends constitute such a demand, yielding the corresponding cycle
upon adding the edge itself. The scan and either replay take
$O((1+a+b)\log(2+a))$ operations, including initialization.
No graph traversal or matrix operation is assigned unit cost.

For every shell use the same final replacement forest. At each
position store the ancestor at distance $2^a$ for each available
$a$, computed by composing the two jumps at distance $2^{a-1}$.
A path ends outside the shell precisely when some position on
it is outside, by the initial-interval property following
\eqref{eq:decode}. This tests $d_i$ even for a proper shell.
To select level $f$, find the two prefix lengths in $D(i)$
consisting of positions in $H$ at levels $<f$ and $\le f$,
respectively. Both predicates are monotone along the path.
Check the first position separately and take admissible jumps
from large to small. Membership uses subtree intervals in the
shell forest. Each query takes $O(\log(2m))$ operations.
Equal lengths give zero. Otherwise read the end units of the
telescoping interval,
sort and cancel the resulting labels and keep the full $\beta$
when required. The jump tables and the two tree traversals cost
$O(mw)$ in total, since $n\le4m$ and $\log(2m)=O(w)$. Each
recovery uses $O(1+u)$ jump queries, sorts on $O(1+u)$ entries
and only a constant number of forest solves of that size.
This gives the claimed $O((1+u)w)$ bound.

\paragraph{A coordinate that survives a change of terminal.}
\label{par:two-updates}
The short vector in \eqref{eq:decode} can have a nonzero
coordinate outside $V(Q)$. Restricting it to $V(Q)$ can
change a pivot.
Write $uv$ for an edge and use subscripts $0,1$ for the two
entries of each pair from left to right. The vertices are
$0,\ldots,8,a,b,\ldots,j$. Take the pairs in row order.
\[
\begin{array}{c@{\quad}c@{\quad}c}
 C=(01,02)&D=(03,04)&G=(07,06)\\
 X=(0a,0b)&Z=(0c,0d)&V=(0e,0f)\\
 A=(65,1a)&B=(65,02)&F=(05,03)\\
 E=(04,01)&L=(58,07)&Y=(0b,0c)\\
 U=(0d,0e)&W=(gh,0f)&N=(ij,0a)
\end{array}
\]
Start with $J=\{C,D,G,X,Z,V\}$. An improvement must remove
at least three of these pairs. Indeed suppose at most two are
removed. Charge each new $L,N,W$ to the removed $G,X,V$,
respectively, by the parallel edges. Charge $Y$ or $U$ to $Z$.
Both cannot occur, since that would remove $X,Z,V$.
If $C$ remains, $B,E$ are excluded. Charge $F$ to $D$ and
$A$ to $X$. The triangle $01a$ excludes both $X$ and $N$ in
the presence of $C,A$. If $C$ was removed, the edge $65$ permits at most one of
$A,B$, and $F$ still requires removal of $D$. Adding
$E$ requires removal of both $C,D$. In that case all of $E,F$
and one of $A,B$ cannot occur, since $G$ remains and the
triangle $056$ would be present. Thus the number added never
exceeds the number removed.

Set $\ell=7$. The first improvement below attains this distance.
We illustrate two extensions under rule T. For the cap in
Table~\ref{tab:policy}, take six disjoint copies with the same
completion vertex $o$. Then $n=114$,
$n^{3/13}<7\le n^{999/2000}$ and the cap is two.
Paths in the completion between vertices of a copy stay in
that copy together with $o$. We give the calculation in one copy.

Join $o$ to $0,5,8,g,h,i,j$ in order and denote $ov$ by $\sigma_v$.
The vertex names need not be their indices. For the maximum-index
rule of Section~\ref{subsec:physical}, number these seven vertices
last in each copy, in that order, even when the extra vertices
below are present. The first \textsc{Grow} gives
$A_1,B_1,F_1,L_1,W_1,N_1$. The next discovers $C,X$ from
$A_1$, $D$ from $F_1$, $G$ from $L_1$ and $V$ from $W_1$.
The \textsc{Join} at $C_1,B_1$ has common position $\sigma_0$,
retires $A_0$ and inserts bud $\xi$ and tip $\tau$. At level
two the order is $C_1,X_1,D_1,G_1,V_0,C_0$. The next
\textsc{Grow} discovers $Y,E,U$ from $X_1,D_1,V_0$.
The \textsc{Join} at $E_1,C_0$ again has common position $\sigma_0$,
retires $F_0$ and uses $\xi$ as the other head. With the new
bud $p$ and tip $q$, the maximal shell $H$ on $A,B,C,D,E,F$
has two terminal paths of interest,
\[
\begin{split}
 P(A_1)&=\sigma_0\,p\,q\,\xi\,\tau\,A_0\,A_1,\\
 P(\xi)&=\sigma_0\,p\,q\,F_0\,F_1\,D_0\,D_1\,E_0\,E_1\,
             C_0\,C_1\,B_1\,B_0\,\tau\,\xi .
\end{split}
\]
They give $Q_1=\{A\}$ and $Q_2=\{B,C,D,E,F\}$.
At height one the shell is open. Its only proper descendant
excludes its own bud $\xi$, so the move to $\xi$ is permitted.

The full cofactor has support $\{A_1\}$ for $Q_1$ and
$\{B_0,F_0,\xi\}$ for $Q_2$. For the latter, sum the three
columns on $V(Q_2)\cup\{\xi,\tau,q\}$. The tip $\tau$ sees
$B_0,\xi$, and $q$ sees $F_0,\xi$. The selected tree positions
also read zero in the sum. This is the kernel vector with
coefficient one at $\xi$, unique by nonsingularity after deletion
of the terminal. Project to level five. The level of $B_0$ is
three, the retired $F_0$ represents zero, and $\xi$ represents
the sum of the two original units of $A_0,F_0$. Hence
\[
              r_H(Q_2)=\mathbf e_{A_0}+\mathbf e_{F_0}.
\]
Of these two, only $A_0$ reads $G_1$. The tree path from $6$ to $5$ uses
$06$ and that from $0$ to $5$ avoids it. Thus the short vector uses $A_0$
even though $Q_1\cap Q_2=\varnothing$.

\Needspace{12\baselineskip}
Write $r_j$ for the private entrance and $z_j$ for the zero
exit at step $j$. The shell records used in the two extensions
are $(p,A_1)$ followed by $(r_2,z_2),(r_3,z_3),(r_4,z_4),(r_5,\xi)$.
Here are the two rows and two columns of each pivot.
\[
\begin{array}{c|cc|cc}
 &\multicolumn{2}{c|}{\text{First extension}}
 &\multicolumn{2}{c}{\text{Second extension}}\\
 i&\text{rows}&\text{columns}&\text{rows}&\text{columns}\\ \hline
 0&\sigma_0,\sigma_g&p,W_0&\sigma_5,\sigma_i&L_0,N_0\\
 1&A_1,W_1&X_0,V_1&L_1,N_1&G_0,r_2\\
 2&X_1,V_0&Y_0,U_1&G_1,z_2&\xi,r_3\\
 3&Y_1,U_0&Z_0,Z_1&r_5,z_3&z_4,r_4
\end{array}
\]
In the displayed orders all four first pivots are identities.
At level one the second
block starts as $\operatorname{diag}(1,0)$. The Schur term
in its lower right corner is one via $N_1,X_0,A_1,r_2$.
All four residual pivots in these orders are again identities. The row $G_1$
vanishes on the earlier columns $Y_0,U_1$, so its Schur
correction is zero. Truncating $r_H(Q_2)$ to $V(Q_2)$ in
the fixed table would therefore give the level-two pivot
$\operatorname{diag}(0,1)$ and reject the extension.
The decoded sets are $\{C,D,G,A,Y,U,W\}$ and
$\{B,F,E,L,Y,U,W,N\}$. The latter differs from $J$ in
fourteen pairs and from the former in nine. Tightness is measured
from the start of the batch.

The error here is truncating the projected vector.
In fact the unprojected original part $\beta$ gives the same
ordinary contacts against other blocks at complementary level.
For a maximal shell the zero extension of $w$ satisfies
all tip equations, so $B(w)=\beta$ by \eqref{eq:tip-id}.
By pricing and \eqref{eq:ext}, terms below the target level
vanish against those positions. Terms above it have
zero cofactor. Here $\beta=\mathbf e_{B_0}+\mathbf e_{F_0}$,
and $B_0$ is parallel to $A_0$. In general $\beta$ can
have more than two entries, as for $Q'$ in
Section~\ref{sec:short-support}.

There is also a short certificate for the answer on one copy.
Group the pairs by the first edge up to and including $B$, and
by the second edge thereafter. The groups are
\[
 \{A,B\},\ \{C,E\},\ \{D,F\},\ \{G,L\},\
 \{X,N\},\ \{Z,Y\},\ \{V,U\},\ \{W\}.
\]
A forest takes at most one per group. Equality forces $W$, hence
$U,Y,N$ successively by $0f,0d,0b$. Either $C$ or $E$ supplies
$01$, so the triangle $01a$ excludes $A$. Hence $B$ is forced
and excludes $C$ by $02$. This forces $E$, which excludes $D$
by $04$, and then $F$. The triangle $056$ now excludes $G$,
forcing $L$. These choices give precisely the second forest.
Indeed every edge in it except $05$ has a private leaf.
Thus the eight-pair solution is unique.

\paragraph{Exhaustion need not finish the length.}
Changing one endpoint and adding the pairs below gives
equality $v=i=1$ under rule T in Lemma~\ref{lem:restart}.
Replace $U_0=0d$ by $3d$. Keep $J$ and
the displayed completion. Only the contact $U_0D_0$ is added
to the initial table, since the two tree paths differ by $03$.
The same insertions occur. Indeed $D_0$ is already discovered
but unlabeled when $U$ is discovered, and the new contact has
level sum seven once $D_0$ is labeled. The shell and its
internal contacts are unchanged.

The distance bound above still holds. The only new case for the
charging argument is that $U,Z$ coexist. Then $V$ is absent and
so are $D,F$ by the triangle $03d$. With at most two removals
$C,G,X,Z$ remain, excluding $A,B,E,L,Y,N$. Thus only $U,W$
can be added. The same eight groups certify the same unique
optimum. In an eight-pair solution $D$ or $F$ must supply $03$,
so $U$ again excludes $Z$. The eight chosen pairs remain a
forest since the new edge $3d$ attaches $d$ as a leaf.

Test $(r_4,D_0)$ first at the center, choosing $U_0$ against
$D_0$ at depth three. Use sources
$\sigma_0,\sigma_g$ and successive column pairs
\[
        (p,W_0),\quad (r_2,V_1),\quad (r_3,U_1),\quad (r_4,D_0).
\]
Use zero exits on steps one through three.
All four pivots are identities, the last using $U_0D_0$.
The path to $D_0$ uses $B,C,D,E$ inside $H$.
The new forest is $\{G,X,Z,B,E,U,W\}$. The shell closes
at height four. A further gain would have to reach the unique
optimum, which requires five changes in $H$ from $J$. Closure
prevents that fifth step in this table. The optimum is tight
from the new forest as well, differing by just seven pairs.
Thus a fresh test at this length succeeds.

Trying $Z$ first as in the preceding example still permits
both gains on one table. Neither extension uses the new
contact. Even for the first query $(r_4,D_0)$, choosing
$r_5$ instead of $U_0$ can lead to two successes in one batch.
These choices concern both order and witnesses. In the central
array of the formal implementation $(r_4,D_0)$ precedes $Z$.
Both $U_0$ and $r_5$ give entry one against $D_0$. With $r_5$,
step four is intermediate and its zero copy retains the private
link. With $U_0$, using the zero copy would lose the pivot.
We do not prescribe which witness the numerical search returns.
Trying $Z$ first illustrates another allowed comparison order.

For the policy of Table~\ref{tab:policy} add vertices
$u_1,\ldots,u_{80}$ and append the pairs
\[
 P_j=(0u_{2j-1},0u_{2j})\quad(1\le j\le40),\qquad
 R_g=(0g,u_1u_3),\qquad R_i=(0i,u_5u_7).
\]
The graph is connected and all labels survive simplification.
The two disjoint triples $P_1,P_2,R_g$ and $P_3,P_4,R_i$
each contain a triangle. Thus at most forty of the added pairs
can be chosen. The increasing pass takes all forty $P_j$.
In any solution tight from this start at length seven, a gain
of $a$ requires a gain of at least $a$ on the first fifteen
labels. By Lemma~\ref{lem:distance} these alone need at least
$7a$ changes, leaving none on the added labels. This applies
across restarts by \eqref{eq:tight}.
The extra branches in the search do not affect the displayed
calculation. From $\sigma_0$ we reach $R_g,R_i$, whose lower
slots reach just $P_1,P_2$ and $P_3,P_4$, respectively.
The other spoke pairs are unseen. After closure at height four with $U_0$,
$Y_1$ is the only remaining direct row at depth three.
Now $n=99$, $m=57$ and the third range gives cap two.
There are exactly nine optima of size 48. The first fifteen
labels force the unique choice of eight above. One must take
all 36 other spoke pairs and two pairs in each triple. All nine
choices work. In each triple, the two selected edges of its
triangle give a tree on three vertices. Each remaining selected
spoke adds a leaf, and each of $gh,ij$ is attached to the
main component by at most one edge. Even 48 pairs are too few
to span 99 vertices. Both the size and span tests fail.
Choosing $U_0$ at the first query uses two tables of three rounds each, with one
gain in each table. The intervening four-round test, using sources
at $5,8,h,i,j$, finds a contact. It does not change the selection.
The final four-round test fails. Each of the other two choices fills
the first table and starts the second without an intervening test.
The second gives no gain, and the final test fails. Thus these
three specified runs use 14, 10 and 10 rounds at length seven.
See \code{examples/restart.py} for all three choices.

\subsection{Fixed contacts in a realization scan}\label{subsec:fixed}

A scan for a replacement in one minor varies a single position.
The other position on that side and the two opposite positions
are fixed throughout the scan. Each is either virtual or already
realized. The distinction matters for the cost of computing
cofactors. We charge \emph{before} the scan for the preparation
of all three fixed positions, even if a previous scan has
prepared one of them.

For a realized scanned exit $x$ of step $j$ read the original
pair labels of $Q_x$ from the recorded search path of
Lemma~\ref{lem:triangular}. Its length in original pairs is $j$.
The indexed path representation in Section~\ref{subsec:prepare}
permits listing these labels in $O((1+j)w)$ time. Apply the
preceding calculation with $u=j$, using \eqref{eq:triangle}
for its nonzero cofactor.
Keep the two resulting names with the slot address.
First entrances, direct positions and zero copies require
only their ordinary records. A private entrance is identified
by its step. No computation within a trial requires a new
cofactor for the varying position. Its trial is on an original
unit or the vacant copy, as in Section~\ref{subsec:common}.

For each success we process at most two positions at each of
$k+1$ depths. Thus the total time for this preparation is
$O(\ell^2 w)$ per success. All subsequent numerical accesses
within the scan use the prepared names or virtual positions.
Storing a choice for the scan takes only its address. Even
if we prepare all four positions afresh in each rectangle for
the pivot log, the $4(k+1)$ additional preparations preserve
the $O(\ell^2w)$ bound per success. Finding a new path after
a failed comparison incurs no preparation charge.

\subsection{Two probes and the current basis}

At a state of the batch, after realizing the committed terminals,
let $U$ consist of the original changed positions and the spent
sources. Put
\[
 I=U\cap T,\qquad J_1=U\setminus T,\qquad F=C[I,J_1],
 \qquad T'=(T\setminus I)\cup J_1 .
\]
Now $F$ is square and nonsingular, and $T'$ is a tree. Write $C'$
for its fundamental matrix. All scans realizing one extension
use this same $U$ and $T'$. Tentative substitutions change the
probes, and we commit only after realizing the entire extension.
Fix one rectangle. Transpose it for
this calculation if necessary so that the two probes $y,x$ lie
on the original tree and nontree sides, respectively. Each probe
is an unused source or a slot of an unused step or direct pair.
Keep the frozen levels and sides even for realized exits. Let
$M_{yx}$ be their \emph{initial} entry,
including the same-shell exclusion and the special connections
between consecutive steps.

Ordinarily use $s_z$ as in \eqref{eq:ext}. For a realized exit
let $s_z$ denote the sum in \eqref{eq:decode}, and for a transformed
high exit use \eqref{eq:unmarked}. In either case a private link,
when present, retains value one by \eqref{eq:copies}.
Use zero for a zero exit
or a private entrance, meaning an entrance after the first step.
We write $U_H^0=V(Q\cap E(H))$ for the changed original positions
inside $H$. Define $h_z$ on $U$, extending it by zero elsewhere.
\begin{enumerate}
\item For an ordinary unused exit of an occupied maximal shell $H$,
put $h_z(i)=s_z^\top K_0 e_i$ on $U_H^0$. This cancels ordinary
contacts to the same shell.
\item For a private entrance just beyond the current terminal of $H$,
let $a$ be the scanned position used to realize that terminal.
Put $h_z(i)=[a\in D(i)]$ on $U_H^0$.
\item All unspecified coordinates are zero.
\end{enumerate}
Set $d_z(i)=s_z^\top K_0 e_i+h_z(i)$ on $U$. Thus $d_y$ is
supported on $J_1$, and $d_x$ on $I$. For the private entrance
case, $a\in D(i)$ implies that $i$ is on the side of $a$, since
the unit transfers preserve sides, and $a$ is opposite the
following entrance.

\begin{lemma}[Two probes]\label{lem:probes}
The residual entry at these positions is
\begin{equation}\label{eq:probe}
 R_{yx}=M_{yx}+d_y[J_1]^\top F^{-1}d_x[I].
\end{equation}
\end{lemma}
\begin{proof}
Write $W=U\sqcup T_*$ and let $l_z$ denote the contact vector of
a probe $z$ on this uneliminated exchange. Add the two probes at
the root, at the levels of $y,x$, with mutual value $M_{yx}$. For
a probe $z$
at an ordinary position, connect to the positions $v$ outside its
own final block by $s_z^\top K_0s_v$. Use the same rule for a
first entrance. For any slot of a shell, its block includes both
the entire maximal shell and its bud. Each source or direct pair
forms a separate block. A private entrance following a selected
terminal connects only to $a$, with
coefficient one. Other private entrances have no connection to
the selected exchange. A zero exit has none either.

The two additional prices sum to zero. Every nonzero ordinary
probe edge comes from a contact of a position at the indicated
level with another block. For a realized exit this follows by
expanding its projected cofactor, and the same holds for the
virtual sums in Section~\ref{subsec:common}. The exceptional
connection to $a$ has level sum $\ell$. Thus all probe edges
obey the price inequalities, including the mutual edge.

Compute the augmented Pfaffian in two orders. First the total
slack remains zero. Apply the one-crossing argument of
\eqref{eq:root-evaluation} with the probes as extra root
positions. For a private entrance meeting a terminal the
contraction gives the coefficient at $a$, which is one by
\eqref{eq:triangle}. Ordinary contacts of level sum greater than
$\ell$ drop out. Restoring the private links inside each selected
prefix leaves the sum unchanged. A probe cannot offer another
copy of a committed step. Thus each private entrance of this
prefix still forces the preceding exit. This gives the
determinant of the enlarged cumulative rectangle times the
unchanged determinants of the other rectangles, by expanding the
matching on complementary levels. Each old determinant is one.
By the one-row, one-column Schur formula the value is $R_{yx}$.

Instead eliminate all auxiliary pairs. Neither probe sees a tip.
On the auxiliary submatrix the solution with right hand side
$l_z|_{T_*}$ is therefore supported on tips, by the triangular
tip equations. Hence the mutual entry does not change. At each
$i\in U$ the reduced contact is
\[
    l_z^\top Y(\mathbf e_i),
\]
where $l_z$ is extended by zero off $W$. Indeed, the auxiliary
part of $Y(\mathbf e_i)$ solves exactly the equations used in
this Schur complement. A position with $s_v=0$ contributes
nothing to this product. This follows from the ordinary rule
and the fact that a private probe sees no member of $W$ except
possibly the scanned terminal $a$. At all remaining positions
\eqref{eq:path-read} gives $Y(\mathbf e_i)_v=[v\in D(i)]$.
Thus any original position on
$D(i)$ equals $i$ and $D(i)\subseteq W$ for $i\in U$.
In this sum each $s_v$ is still read on the full original
label set. In particular a change of terminal may remove an
input pair from the exchange while one of its labels still
occurs in a difference. For an ordinary probe and a different
block the reduced contact is
$s_z^\top K_0\sum_{v\in D(i)}s_v=s_z^\top K_0e_i$.
Here $D(i)$ stays in the final block of $i$, since each move
is inside a block and blocks only merge. In the excluded block
the contact is zero, giving exactly the cancellation by $h_z$.
Indeed an unused source or direct pair has no position in $U$,
and an unused first entrance belongs to an untouched shell.
A private probe meeting $a$ gives $[a\in D(i)]$, which vanishes
unless $i\in U_H^0$ by the same block property. The two reduced
columns are thus $d_y,d_x$. Eliminating $K_0[U]$, whose two off-diagonal
blocks are $F,F^\top$, gives \eqref{eq:probe}.
\end{proof}

For the basis $T'$ define the row and column vectors, written as
columns, by
\[
 \widehat y=(s_y|_{T\setminus I},h_y|_{J_1}),\qquad
 \widehat x=(s_x|_{(E\setminus T)\setminus J_1},h_x|_I),
\]
where $E$ includes the completion edges. We obtain
\begin{equation}\label{eq:tree-residual}
 R_{yx}=\widehat y^\top C'\widehat x
 +h_y^\top s_x+s_y^\top h_x+M_{yx}+s_y^\top C s_x .
\end{equation}
For a proof that keeps all the original labels, write $K'$ for
the symmetric matrix with blocks $C'$ and $(C')^\top$ between
the two new sides and zeros elsewhere. Put $L=K_0[U,U]$.
When $a$ is a vector on the labels and $b=K_0a$, the vector
equal to $a$ on $T$ and $b$ elsewhere is a cut. Its entries
are the values of the linear functional on the incidence columns
prescribed by $a|_T$. The complementary choice, $b$ on $T$ and
$a$ elsewhere, is a dependence among the columns, by the defining
equations of $C$. Conversely these two properties determine $b$
uniquely, since the columns of $T$ are a basis. The same statements
hold with $T',K'$.

Let $[a,b]_U$ mean $a$ outside $U$ and $b$ on $U$. Changing
the basis leaves both properties unchanged if one interchanges
$a,b$ on $U$. Thus
\[
        K'[a,K_0a]_U=[K_0a,a]_U.
\]
This also certifies nonsingularity of $L$. A null vector extended
by zero outside $U$ would give zero input on the left and hence
zero on the right, which contains that vector on $U$.

Take $r=L^{-1}d_x$, extended by zero, and $a=s_x+r$.
Then $(K_0a)|_U=h_x|_U$, so the input on the left is $\widehat x$.
Taking the scalar product with $\widehat y$ gives
\[
\begin{aligned}
 \widehat y^\top K'\widehat x
 &= s_y^\top K_0a+s_y^\top h_x+h_y^\top a\\
 &= s_y^\top K_0s_x+d_y^\top r+s_y^\top h_x+h_y^\top s_x .
\end{aligned}
\]
The two restrictions of $d_y,d_x$ give
$d_y^\top r=d_y[J_1]^\top F^{-1}d_x[I]$. Since the lifted vectors
are supported on opposite new sides, \eqref{eq:probe} now gives
\eqref{eq:tree-residual}.

For instance, after the first success on
page~\pageref{par:two-updates}, take $y=G_1$, $x=\xi$.
The used positions in $H$ are $A_0,A_1$, both originally
nontree, so $h_x=h_y=0$. Now $A_0$ belongs to $T'$.
Consequently $\widehat y=\mathbf e_{G_1}$ and
$\widehat x=\mathbf e_{F_0}$. The last two terms of
\eqref{eq:tree-residual} are both one and cancel. The new
tree path for $05$ uses $06,65$, so the residual is one.
This basis change accounts for $A_0$ even though the
lifted column has only the $F_0$ coordinate.

\begin{lemma}[Surviving probes under S]\label{lem:surviving}
At any numerical state under rule S, let $y,x$ be two positions
available for a test in one rectangle, including the fixed
realizations of Section~\ref{subsec:fixed}. Then
\begin{equation}\label{eq:surviving}
 R_{yx}=s_y^\top K's_x+\bigl(M_{yx}+s_y^\top K_0s_x\bigr).
\end{equation}
The tree status of every label in either support is unchanged.
\end{lemma}
\begin{proof}
Each unit in a frozen representation comes from its own final
block. Indeed, a fresh assignment \eqref{eq:insert} takes its
two units from the blocks being merged, and puts both the new
difference and the inheriting bud in the new block. Merging
without an assignment preserves the assertion. Equivalently,
restrict $Y(\mathbf e_i)$ to a whole final block not containing
$i$. Every tip equation is preserved by the restriction, since
all the neighbors of a tip are in its block. The original part
vanishes, so \eqref{eq:path-read} excludes any member of $D(i)$
in that block. In particular the basis expansion of every
original unit stays in its block. The inverse change of basis
has the same property.

A remaining source or direct position carries its own unchanged
unit. A remaining shell is untouched under S, hence the preceding
argument applies to the bud, scanned exits and their realized
linear combinations. Thus $s_y,s_x$ vanish on $U$. Also
$h_y=h_x=0$ since the defining corrections require a used shell.
Substitution in \eqref{eq:tree-residual} proves the formula.
The parenthesis is zero for ordinary contacts between different
blocks. Within a shell it keeps the original exclusion and the
private link to a preceding step, including a zero exit.
\end{proof}

\subsection{Tour coordinates}\label{subsec:tour}

For the use of Euler tours to represent dynamic trees see
Tarjan~\cite{Ta}. Here we record changes of order as
translations of intervals.
Give each end of each edge a permanent token at its vertex.
This includes completion edges. The tokens of nontree edges
are stationary. Use a separate stationary token at every
vertex, including a distinguished one at the super-root.
We may also reserve stationary tokens for the unused completion
edges, so that $(n+1)+2(2m+n)$ tokens suffice.
Fix a cyclic order at each vertex, say by input labels with a
fixed tie rule on the two ends. The successor of a token is
the next token at its vertex if stationary, and the next token
at the opposite end if it represents a tree edge. Thus toggling
the status of an edge swaps the successors of its two tokens.

For a spanning tree this permutation has a single circuit.
Indeed, begin with the separate vertex cycles and insert the
tree edges in any order. Each insertion joins two components
and splices their circuits into one. Order the resulting tour
linearly just after the distinguished token. The only transitions
between the two sides of a fundamental cut are traversals of
its tree edge. Thus a stationary token lies strictly between
that edge's two tokens precisely when its vertex is on the side
away from the super-root. These intervals are nested or disjoint,
since traversals of every other tree edge lie on one side of
the cut. With $a,a'$ the ranks of the two tokens and $c,c'$ the
ranks of two stationary visits, membership of the tree edge in
the connecting path is therefore
\begin{equation}\label{eq:tour}
             [a<c]+[a<c']+[a'<c]+[a'<c']\pmod 2 .
\end{equation}
Changing the origin of the tour leaves this expression invariant.
A nontree edge uses its own stationary tokens for $c,c'$.
Constructing the initial circuit and recording ranks takes
$O(n+m)$ operations by listing tokens at each vertex and
following successors.

For $q$ changes in tree status cut the old order just after the
two tokens of every changing edge and at the origin. The marker
is stationary and last, so these give exactly $2q+1$ nonempty
pieces, including the case $q=0$. Sort the cuts, retaining for
each its partner in the swap. The intervening pieces keep their
internal order. Link their ends to the new successors as prescribed
by the swaps. The final tree gives one circuit of pieces. From
the origin compute the new starting ranks by prefix sums of
lengths. One list, sorted by old starts, permits rank translation
by binary search and addition of the within-piece offset. A second
list in the new order serves for inverse translations.

With an old rank available in $O(c)$ time, construction costs
$O((1+q)(c+w))$, using two rank reads per changed edge, sorting
on $O(w)$-bit ranks and linear work on the pieces. Either lookup
takes $O(\log(2+q))$. There is no need to materialize an
intermediate tree.
\section{Short corrections inside a shell}\label{sec:local}

For the rule S, unselected probes of surviving blocks have $h_z=0$.
For T, a shell can be used again. Then a vector $h_z$ can be long.
We shall replace it by a vector on at most two original positions.
We first identify the subspace on which this replacement must agree,
then justify using two replacements in the same entry.

\subsection{A bound on the levels in a solution}

Use a fixed realized, nonsingular tight exchange. In each shell $J$
put
\[
 t_J=p_J+|Q\cap E(J)|,\qquad L_J=U_J^0\cup(T_*\cap J),
 \qquad M_J=K^*[L_J].
\]
Here $L_J$ is an index set, distinct from the slack $L_J(U)$
of Section~\ref{sec:distance}. Write $w_J$ for the full cofactor
vector, $\beta_J=w_J^0$ for its original part and $r_J$ for its
representation after projection to height $t_J$ as in
\eqref{eq:decode}. To see why these systems have just one
degree of freedom, group a nonzero full matching sum by the
unique edge crossing $J$. At least one group is nonzero, so
its inner cofactor is one and the exposed level is $t_J$.
Deleting that position gives a nonsingular matrix of order
$|L_J|-1$. The odd alternating matrix $M_J$ therefore has
kernel spanned by $w_J$. For an occupied $J$ the exposed
position is a non-tip by the one-crossing argument.

\begin{lemma}[Level bound]\label{lem:level}
Suppose $M_Jv=\rho$ and $\rho$ is supported at levels at least
$f$. Fix $a$ of level $t_J$ with $(w_J)_a=1$. Then
\begin{equation}\label{eq:level}
 v=v_a w_J+v^-,\qquad
       (v^-)_x=0\quad\text{for }f_x>D_J-f .
\end{equation}
If $D_J-f\ge t_J$ the upper bound holds for $v$ as well.
\end{lemma}
\begin{proof}
Set $v^-=v+v_aw_J$. The restriction of $v^-$ off $a$ is the
solution with the corresponding restriction of $\rho$ for the
nonsingular matrix $N=M_J[L_J\setminus\{a\}]$. For distinct
$x,y$ in this matrix,
\[
 (N^{-1})_{xy}=\operatorname{Pf}N[(L_J\setminus\{a\})\setminus\{x,y\}].
\]
Indeed border $N$ by two positions adjacent just to $x$ and
$y$, respectively. Expansion of the Pfaffian deletes both.
On eliminating $N$ the two-by-two Schur complement is the
restriction of $N^{-1}$ to $x,y$. It is alternating because
$N^{-1}=(N^{-1})^\top N N^{-1}$. Equate the two determinants
using $\det N=1$ and the injectivity of squaring.

The displayed Pfaffian vanishes if $f_x+f_y>D_J$. In the local pricing
argument force the test edge at $a$, and force two more edges
at $x,y$ from new positions at levels $D_J-f_x,D_J-f_y$.
The price slack, initially zero, becomes $D_J-f_x-f_y$, which
would be negative. Diagonal inverse entries are zero by
alternation. This proves the bound on $v^-$. The support of
$w_J$ has levels at most $t_J$ by the one-deletion argument.
\end{proof}

In a shell $J$ call $v$ an \emph{admissible solution at $f$} if
it is supported on $L_J$ and $M_Jv$ vanishes on tips and below
level $f$. Extend such a vector by zero. Tips outside $J$ cannot
see its support, so all tip equations hold and $B(v)=v^0$.
For any restriction we keep the actual coordinates and test
these equations afresh.

\paragraph{Restriction.}
Suppose $f>t_J$ and the support of an admissible solution has
levels at most $j_J=D_J-f$. Then it restricts to an admissible
solution at $f$ in each child $K$. Indeed, the outside bud of
an occupied child, if in $J$, has level $D_J-p_K>j_J$, since
$p_K<t_K\le t_J<f$. The bud of an empty child has coefficient
zero by descent in insertion order using the tip equations,
as in Lemma~\ref{lem:two}. Thus no tip equation in $K$ changes.
Each remaining contact into $K$ from the support outside $K$
joins positions with least common shell $J$. It lands at level
at least $D_J-j_J=f$. This proves admissibility of the restriction.

\subsection{A coordinate that reads the kernel coefficient}

Fix an occupied shell $J$ of height $t=t_J$. Follow the unique
occupied child of height $t$ for as long as possible, ending at
$P$. Define
\[
 Z_J=\{x\in U_P^0 : f_x\ge t\ \text{or}\ f_x+t\ge D_P\}.
\]
This is the same set for every shell on the chain.

\begin{lemma}[Reading a coefficient]\label{lem:read}
There exists an index $e_J\in Z_J$ with $\beta_J(e_J)=1$.
For $f>t$ and $D_J-f<t$, the decomposition \eqref{eq:level}
of any admissible solution at $f$ satisfies
\begin{equation}\label{eq:read}
  v|_{Z_J}=v_a\,\beta_J|_{Z_J},\qquad v_a=v_{e_J}.
\end{equation}
\end{lemma}
\begin{proof}
Take any nonzero non-tip coordinate of $w_J$ at level $t$.
By Lemma~\ref{lem:two} and its proof it lies directly at $P$.
If it is original we are done. If it is a bud, the tip equation
supplies a different nonzero neighbor. This neighbor is original
or a strictly older bud. The tip belongs to $P$ and the new
position stays there. As long as the tip is direct, this move
stays direct at level $t$ by complementarity. If the first
nondirect tip lies in a child $K$ of $P$, its bud was outside
$K$, so $p_K=D_P-t$. The next position is inside $K$ and any
further moves remain inside. All these positions have level at
least $p_K$. The descent terminates at an original position in
$Z_J$.

The residual $v^-$ satisfies the same tip and lower-level
equations as $v$. Its support lies strictly below $t$. Restrict
it down the chain. At each child $K$ of height $t$ it still
vanishes at level $t$. In particular it is zero at a nonzero
cofactor position of $w_K$ at this level, so \eqref{eq:level}
bounds its levels by $D_K-f$. This justifies continuing, even
if a negative bound makes the restriction zero. At $P$ the
bound is strictly smaller than both $t$ and $D_P-t$. Thus $v^-$
vanishes everywhere on $Z_J$, giving \eqref{eq:read}.
\end{proof}

\subsection{The last possible contribution}

Let $H$ be an occupied maximal shell, $a$ its current terminal
anchor and $z$ a permitted later exit at level $f>t=t_H$. Let
$B$ be the least shell containing $a,z$. Every shell $J$ from
$H$ down to $B$ has height $t$, since it contains $a$. The levels
$j_J=D_J-f\ge p_J$ strictly decrease. At $B$ take the following
candidate at level $j_B$, if present.
\[
\begin{array}{c|cc}
 & q & c\\ \hline
\text{selected direct input position }i\text{ at }j_B
    &\mathbf e_i&i\\
\text{occupied child }K,\quad t_K=j_B<t
    &r_K&e_K
\end{array}
\]
Omit the term involving $q,c$ when there is no candidate.

\begin{lemma}[Two-coordinate correction]\label{lem:two-correction}
There is at most one candidate. For every admissible solution
$v$ at $f$ in $H$, writing $r=v^0$, we have
\begin{equation}\label{eq:correction}
 s_z^\top K_0 r =
 (s_z^\top K_0\beta_H)\,r_{e_H}
 +(s_z^\top K_0q)\bigl(r_c+\beta_H(c)r_{e_H}\bigr).
\end{equation}
Thus on these vectors $h_z$ agrees with a vector $\bar h_z$
supported on at most two original positions. A high private
entrance immediately after the current terminal needs only
one such position.
\end{lemma}

\begin{proof}
Normalize once by setting $v'=v+r_{e_H}w_H$. Thus
$(v')^0=r+r_{e_H}\beta_H$ vanishes at $e_H$. We first show
that $v'$ restricts to an admissible solution at $f$ with
levels at most $j_J$ at every node $J$ on the entire chain
of occupied shells of height $t$, including any below $B$.

Until the first node $A$ with $j_A<t$, if any, apply
Lemma~\ref{lem:level} and the restriction argument successively.
The bound holds above $A$ for $w_H$ as well as $v'$, since
$w_H$ has levels at most $t$. Both vectors are therefore
admissible when restricted to $A$. Choose $a_A$ witnessing a
nonzero cofactor at level $t$ in $A$. Since $Z_A=Z_H$,
applying \eqref{eq:read} to $w_H|_{L_A}$ gives
\[
  1=w_H(e_H)=w_H(a_A)\,\beta_A(e_H).
\]
Thus $\beta_A(e_H)=1$. The same identity for $v'|_{L_A}$ gives
$v'_{a_A}=v'_{e_H}=0$. Now \eqref{eq:level} bounds its levels
by $j_A<t$. At every further node this precludes a nonzero
coordinate at level $t$, so restriction and \eqref{eq:level}
continue to apply without a new kernel term.

\paragraph{Pricing a physical inner product.}
We explain why the lower levels can be discarded even though
\eqref{eq:ext} was asserted only across blocks. For each position
$x$ we construct $V_x$ satisfying all tip equations and
$B(V_x)=s_x$. Order insertions $e$ chronologically, with retired
heads $g_e$. Write $\psi_e$ for the linear form given by tip row
$\tau_e$ in the final table. Its only neighbors are the bud and
the two then available heads. In particular $\psi_e(\mathbf e_{g_e})=1$
and $\psi_e(\mathbf e_{g_d})=0$ for all $d<e$. Define successively
\[
 \eta_e=\mathbf e_{g_e}+\sum_{d<e}\psi_d(\mathbf e_{g_e})\eta_d,
 \qquad
 V_x=\mathbf e_x+\sum_e \psi_e(\mathbf e_x)\eta_e .
\]
Induction gives $\psi_d(\eta_e)=[d=e]$. The earlier equations cancel
in pairs, and no later tip sees an earlier retiree. Every $\eta_e$
uses only retired heads, so $B(\eta_e)=0$. Both required properties
of $V_x$ follow.

Each summand introduced on expanding these formulas moves
between neighbors of one tip, ending at its retired head. Such
a move stays inside every shell containing its starting position
by the tip-neighbor property. It never increases the level.
Indeed, in the smallest shell containing the tip, both old heads
are internal and have the same level by complementarity. If the
bud is exterior it has at least that level by its later date.

Fix $J$, $z\in J$ and a vector $E$ in $J$ satisfying the tip equations.
Suppose each position $x$ in its support shares no child of
$J$ with $z$, and $f_x+f_z<D_J$. These properties persist
when moving from $z$ to its corrections. Indeed a first entry
into a child $K$ containing $x$ would have to start at $b_K$.
That bud must then be in $J$ and have level
$D_J-p_K\ge D_J-f_x>f_z$, an impossibility. Every pair of
positions from the supports of $V_z,E$ thus has common date
$D_J$ and level sum strictly smaller. By pricing and
\eqref{eq:tip-pair},
\[
 s_z^\top K_0 B(E)= V_z^\top K^* E=0 .
\]
In particular, if $x$ lies in a child not containing $z$ and
$f_x+f_z<D_J$, take $E=V_x$. Its support stays in that child
and at levels at most $f_x$, giving $s_z^\top K_0s_x=0$.

\paragraph{Splitting a normalized solution.}
At a node $J$ from $H$ down to $B$, split the restriction of $v'$ into its direct positions
and its restrictions to the children. Each level slice of the
direct positions satisfies the tip equations. A direct tip
sees just one level among its neighbors in $J$, and a child
tip could only see its split bud, whose coefficient is zero.
Therefore all direct levels below $j_J$ contribute zero, and
at $j_J$ the representation is simply the original part by
\eqref{eq:tip-id}.

An empty child contributes zero since its restriction has no
original part. For an occupied child $K$ not containing $z$
only level $j_J$ can contribute. Indeed the preceding
calculation kills each lower summand of
$B(v'|_{L_K})=\sum_{x\in L_K}v'_x s_x$ individually. The
admissible solution in $K$ has nonkernel part at levels
at most $D_K-f<j_J$. If $t_K<j_J$, even its
kernel has no coordinate at $j_J$. If $t_K>j_J$, the kernel
coefficient vanishes by the inherited upper bound. If
$t_K=j_J=t$, it vanishes by the normalization along the
full height-$t$ chain. For $t_K=j_J<t$, \eqref{eq:read} applies
because $D_K-f<t_K<f$. The level-$j_J$ part therefore contributes
$r_K$ multiplied by $v'_{e_K}$.

\paragraph{Counting the remaining choices.}
Use \eqref{eq:level-count} at $j=j_J$. Its left side is at most
one since $t<f=D_J-j$ gives $\theta_j(t)\le0$ and
$\theta_j(p_J)\ge-1$. Every occupied child with $t_K=j$
uses at least one unit of this gain, since $p_K<j$.
Consequently there is at most one candidate. For $J\ne B$ the
chain child $K$ containing $z$ has $t_K=t$ and
$p_K+f\le D_K<D_J$. In particular $p_K<j$ and $p_K<f$,
so $\theta_j(p_K)=-1$. Its gain is at least the whole left
side. No direct term or other child can contribute. This
justifies descending to $K$ in the inner product.

At $B$ every occupied child misses $z$. Indeed, one containing
$z$ would have $p_K<t_K\le t$, so \eqref{eq:permit} would put
$a$ there as well. The surviving term is therefore
$(s_z^\top K_0q)v'_c$. Adding back the kernel gives
\eqref{eq:correction}. Both projections of an admissible
solution to the sides of the bipartition stay admissible,
since each equation reads just one side. The functional on
the left reads only the side opposite $z$. We may therefore
omit any correction coordinates on the side of $z$.

For a high private entrance just beyond the current terminal,
$f=\ell-t>t$ and $D_H-f<t$. Its desired functional is $v_a$,
by \eqref{eq:path-read}. As $f_a=t$ and $(w_H)_a=1$, this
equals $r_{e_H}$ by \eqref{eq:read}.
\end{proof}

The calculation also works for the realized exit used in a later
pivot. Its nonzero non-tip components at this level all have
the same shell ancestry by Lemma~\ref{lem:permission}. Tips
have zero representation. The node $B$ and the indices in
\eqref{eq:correction} are common to all the components and the
formula is linear in $s_z$. The private link is kept separately.
Thus Lemma~\ref{lem:two} supplies all the physical coordinates
required for the calculation.

\subsection{Using two corrections simultaneously}

Fix the nonsingular full exchange $N=K^*[U\cup T_*]$.
Take unused probes at the state being evaluated. Require
\eqref{eq:permit} for exit copies. A private entrance immediately
following a committed terminal of $H$ is available only while
$H$ is open. Rule S has already closed such a shell. Under T we
therefore have $t_H\le k$, so this entrance has level
$\ell-t_H>t_H$. An unused exit of an occupied shell also lies
above $t_H$, since the committed steps form a prefix.
Begin with probes whose corrections, if present, belong to
distinct maximal shells. At the root the two forced
edges of Lemma~\ref{lem:level} give
\[
            (N^{-1})_{uv}=0\qquad(f_u+f_v>\ell).
\]
Take probes $z,y$ of levels $f,g$ with $f+g=\ell$. Suppose
$z$ needs a correction in $H$. Let $l_z,l_y$ denote the columns
on $N$ from Lemma~\ref{lem:probes}. Both vanish on tips and are
supported at levels at least $g,f$, respectively.

On the original positions put $\delta_z=h_z+\bar h_z$, extended
by zero on \emph{all} auxiliary positions. Its support lies in
$U_H^0$. Adding this column to $l_z$ adds exactly $\delta_z$ to
the reduced column on $U$. Indeed the Schur elimination of the
auxiliary positions uses only the auxiliary part of $l_z$ to
modify the column on $U$. It also leaves the mutual term
unchanged by this addition. Thus it suffices to prove the
vanishing of the two linear terms and the mixed term in the
inverse pairing on $N$.

We first prove
\begin{equation}\label{eq:annihilate}
 \left.
 \begin{array}{ll}
 (Nv)_i=0 & (i\in L_H,\ f_i<f\text{ or }i\text{ a tip}),\\
 v_j=0 & (j\notin L_H,\ f_j>g,\ j\text{ not a tip})
 \end{array}
 \right\}
 \quad\Longrightarrow\quad \delta_z^\top v=0 .
\end{equation}
At a tested position $i$ in $L_H$, no exterior neighbor $j$
can be a tip. If $f_i<f$, pricing gives
$f_j\ge\ell-f_i>g$. For a tip in $L_H$ the only possible
exterior neighbor is $b_H$, at level $\ell-p_H>g$. Thus all
exterior contributions to each tested equation vanish. Restricting
to $L_H$ gives an admissible solution at $f$ and does not change
the pairing with $\delta_z$.
The implication follows from Lemma~\ref{lem:two-correction}.

For $v=N^{-1}l_y$ the first condition of
\eqref{eq:annihilate} follows from the support of $l_y$. If
$f_j>g$, then $f_j+f_u>\ell$ for every $u$ in that support,
giving the second condition by the root inverse bound. This proves
$\delta_z^\top N^{-1}l_y=0$. We may equally well replace $l_y$
by a unit vector at any non-tip position of level at least $f$.
By symmetry $N^{-1}\delta_z$ vanishes at every such position.
If $y$ also needs a correction, interchange the probes to obtain
the other linear cancellation and the same unit tests for $y$.

Finally use $v=N^{-1}\delta_y$ in \eqref{eq:annihilate}. The
support of $\delta_y$ is disjoint from $L_H$ and the preceding
unit tests for $y$ give the second condition. This proves
$\delta_z^\top N^{-1}\delta_y=0$. Both corrections can be
shortened in \eqref{eq:probe} and \eqref{eq:tree-residual}.

The proof of each linear cancellation works even when both
probes come from one shell. Only the mixed term used
disjointness. Thus we may always shorten one correction if the
other is left in full. This suffices for exact entries in
realization scans. Section~\ref{sec:forced} explains how to
avoid the same-shell case in searches over sets of rows.

Use each correction consistently in \eqref{eq:tree-residual}.
For instance, shortening $h_y$ substitutes $\bar h_y$ both
in $\widehat y$ and in $h_y^\top s_x$. When $x$ is an ordinary
exit of the same occupied maximal shell, retain the full $h_x$
in both of its occurrences.

\paragraph{The mixed term can be one.}
The hypothesis of distinct maximal shells matters for the
particular shortening in \eqref{eq:correction}.
Use vertices $0,1,2,a,\ldots,j$ in one copy and take these
pairs in row order, denoting their slots by superscripts $u,v$.
\[
\begin{array}{lll}
 A_2=(0a,0b)& B_2=(0c,0d)& C_2=(0e,0f)\\
 C_4=(0g,0h)& C_6=(0i,0j)& A_1=(02,0a)\\
 A_3=(ba,dj)& B_1=(b2,0c)& C_1=(12,0e)\\
 C_3=(0f,0g)& C_5=(0h,0i).
\end{array}
\]
The increasing pass takes the first five. A later pair would
repeat a spoke or give the triangle $0ab$. A six-pair forest must
span. Vertices $1,f,h,j$ successively force $C_1,C_3,C_5,A_3$,
using the parallel conflicts to exclude $C_2,C_4,C_6$.
The triangle $0ab$ excludes $A_2$. Taking $B_1$ would exclude
$B_2$ and force $A_1$, giving the cycle $0ab20$. Thus the
six pairs are the forced four together with $A_1,B_2$.
This gives a tree and changes nine pairs, so the shortest
augmentation has length nine.

Take thirteen disjoint copies, numbering $0,1,2$ last in
each copy in that order. The decreasing pass takes $C_5,C_3,C_1,B_1,A_3$ in each copy.
With $n=169$ and $m=143$, the size $65$ fails the stopping test.
Simplification keeps every label. At $\ell=9$ the policy uses
T with cap $\lfloor 169/81\rfloor=2$, since the other cap is three.
Lemma~\ref{lem:restart} excludes exhaustion without a success.
The first success improves some copy. This uses all nine
changes, so the other copies stay fixed.

In that copy the four \textsc{Grow} rounds discover
$(A_1,B_1,C_1),(A_2,B_2,C_2),(A_3,C_3),(C_6,C_4)$.
The sole merge, at $A_3^v,B_2^v$, has common source
$o0$ and retires $A_1^u$. Its shell $H$ has $p_H=0,D_H=5$
and contains the $A,B$ pairs and the tip. The committed path
uses the three $A$ pairs, leaving $H$ open at height three.
There are no descendant shells. Its local cofactor
is the unit at $A_3^v$. Its row vanishes locally and deletion
forces the matches $\tau A_1^u,A_1^v A_2^u,A_2^v A_3^u$.

Consider the unused exits $y=A_2^u$, $x=B_1^u$ at levels
four and five. Writing names for unit vectors gives
\[
\begin{array}{c|ccc}
 &s&h&\bar h\\ \hline
 y&A_2^u&A_1^v+A_3^u&A_1^v\\
 x&B_1^u+A_1^u&A_2^v&0 .
\end{array}
\]
Indeed the old tree edge $0a$ is on both paths for $0a,ba$.
The old paths of $b2,02$ differ just on $0b$.
Both kernel terms in \eqref{eq:correction} vanish.
Level one supplies $A_1^v$ and level zero has no candidate.

The mutual entry is suppressed. Only the current-tree product
in \eqref{eq:tree-residual} can contribute. With full corrections
its rows are $A_1^v,A_3^u$ and its columns $B_1^u,A_2^v$.
All four entries are one,
since the new paths $b,a,0,2$ and $0,a,b$ both use $0a,ab$,
whichever source survived. Shortening $y$ deletes the second
row and shortening $x$ deletes the second column. Either
alone preserves zero. Together they give one.
This is an entry of the conceptual residual after a success.
The comparison procedure need never request it.
In fact $x$ has no ordinary contacts outside $H$, and
Section~\ref{sec:forced} avoids this entry.
For an independent finite check, \code{GMP.CorrectionExample.discrepancy}
in \code{Tests/Correction.lean} computes the direct residual and
all four variants for each surviving source.

\paragraph{Evaluating an individual entry.}
Here is a fixed choice that works in either orientation. Shorten
the correction at the first probe. At the second, retain the
full correction for an ordinary exit of an occupied maximal
shell, and otherwise shorten it. The shell for the correction
is the maximal shell supplying the step in the root table,
even when the scanned position lies in a proper descendant
used in computing \eqref{eq:correction}. When shortening the second correction,
the only possible nonzero
correction at the second probe is for the private entrance just
after the current terminal of a shell $H$. Its level is
$\ell-t_H>t_H$, since $H$ is still open under T. A correction
in $H$ at the first probe would then require a remaining exit
or successor entrance of level $t_H$. All such remaining levels
are strictly greater than $t_H$.

For clarity let the second probe be $x$, an ordinary exit of
$H$. Write $\widehat y$ for the first vector of
\eqref{eq:tree-residual} with its shortened correction. It
consists of at most two surviving positions and at most two
positions from the correction. In the scalar product with
$\widehat x$ evaluate the part involving $s_x$ off $U$
directly. For the other part we need
\begin{equation}\label{eq:mixed}
   \sum_{i\in U_H^0}
       \bigl(s_x^\top K_0\mathbf e_i\bigr)
       \bigl(\widehat y^\top K'\mathbf e_i\bigr).
\end{equation}
We use the symmetric forms, so this expression also applies
with the tree and nontree sides interchanged. The separate term
$s_y^\top h_x$ in \eqref{eq:tree-residual} needs only membership
tests in $U_H^0$ for the at most two original names of $y$ and
their old contacts with $s_x$.

For each occupied maximal shell $H$, group $U_H^0$ by old side
and store four points per $i\in U_H^0$, one per
choice of an old endpoint rank and a current endpoint rank.
Only maximal shells require this index, so the sets $U_H^0$
are disjoint and we store at most $4|U|$ points in all.
These are ranks of the tokens in Section~\ref{subsec:tour}.
In the old tree one may equivalently use the two boundaries
of a subtree and the two endpoint visits in \eqref{eq:tree}.
A label on the same side as $i$ gives zero in the corresponding
factor. For example, take $x$ on the old nontree side. The
contributing $i$ are old tree edges, now nontree. With $p_i,p'_i$
their old and current endpoint ranks, expansion of
\eqref{eq:tour} uses products
\[
                 [p_i<p_x]\,[p_y<p'_i]
\]
for endpoint ranks $p_x,p_y$ of terms of $s_x,\widehat y$ in
their respective tours. The other orientation reverses both
comparisons. Thus each query sums the four stored points per
label over a quadrant, modulo two. Reverse the appropriate
axis to use strict prefixes. There are at most $2\cdot4\cdot2^2$
queries, using two ranks per term of each probe.

Here and below a dyadic interval of width $2^j$ starts at
a multiple of $2^j$. If the coordinates use $u=O(w)$ bits,
a point belongs to one interval of each width for
$0\le j\le u$ on each axis. Increment the count for every
product of these intervals. The address is the tuple consisting
of the shell, side, exponents and the two quotients by the
widths. Its range is polynomial and the counts can be stored
in a sparse array. A strict prefix ending before $r$ is the
disjoint union of at most $u+1$ intervals, one for each set
digit of $r$, by taking its binary expansion from the high end.
Given the ranks, we can list the widths through $2^u$ by
successive doubling in $O(w)$ time. With this list, each
pair of exponents requires only a bounded number of scalar
arithmetic operations, tests and array accesses. Thus insertion and query cost
$O(w^2)$ each. The grid routines in the formal proof recompute
the powers for each pair of exponents. Their cost is $O(w^3)$
per insertion or query, since
$\sum_{i,j=0}^u(1+i+j)=(u+1)^3$.
Either implementation builds the mixed counts in
$\widetilde O(1+|U|)$ operations, with individual entries
available in $\widetilde O(1)$ time.

\subsection{Preparing only the relevant shells}\label{subsec:prepare}

\paragraph{Indexing the search paths.}
For use here and in Section~\ref{subsec:fixed} we give the
cost of reading a terminal of a given step. Keep the input
pair labels on $P(x)$ in order, recording only one designated
endpoint of each pair. Call the resulting list $W_x$. It has
length $f_x$ for a labeled position. A source has an empty list.
A discovery appends the discovered pair to the list of the
discoverer, also for the two immediate paths. A tip copies its
anchor. Splicing buds and tips does not change old lists.
At a turn of the $x$ arm toward $y$, assign each newly labeled
$z$ on that arm the list
\[
 W_z=W_y\,\operatorname{rev}
           \bigl(W_x[\,|W_{\rho(z)}|,\ |W_x|\,)\bigr),
\]
using the old predecessor and zero-based intervals. Indeed the
old path to $x$ begins with $P(\rho(z))$ followed by $z$ and
its suffix. Reversing from $z$ gives exactly the added list.
Interchange the arms for the other assignments. Record one
gate with these three ordered arguments per new label. The two
arms are already distinguished when merging their lists of
entrances in the synchronized search. These are the gates
used in Section~\ref{subsec:physical}, with the order of
the first two arguments retained.

Store each nonempty list in a tree with two or three children
of equal height at each internal node. A reference contains a
node index, height, length and reversal bit. Reversal toggles
one bit. To descend a reversed node read its children in reverse
order with their bits toggled. Write all new nodes to the ends
of arrays so earlier versions stay available. To concatenate
trees of heights $i\le h$, descend the leftmost branch of the
second to height $i$, placing the first tree immediately to
the left of the subtree there. Carry one or two trees back up. At each level the other
children give a total of two to four trees. Split four into
two binary nodes, otherwise form one node. Add a root if two
trees remain at the top. This costs $O(1+h-i)$ and yields height
$h$ or $h+1$. For the opposite inequality concatenate the
reversed second and reversed first list, then reverse the result.

Extract a nonempty suffix by descending to its first letter
using the stored lengths. On the return keep the suffix already
built, of height $i$ at most the original child height $h$.
If there is a right sibling, concatenate with the first such
sibling as above. If there are two, take the one or two trees
returned at height $h$ before adding a root, and join these
and the last sibling under one root. The new height $i'$ is
at most $h+1$ and at least $h$ if there was a sibling.
Thus the cost on return is $O(1+i'-i)$, including the case
of no sibling. The height increments telescope. The empty
list uses a separate reference. Since a tree of height $h$
has at least $2^h$ leaves and each path uses at most $m$
pairs, a suffix or a concatenation takes $O(w)$ scalar
operations. This includes a stack of constant-size records.
All $O(m)$ gates therefore cost $O(mw)$.

For the terminal $x$ of step $j$ in $H$ read just the letters
of $W_x$ in $[p_H,p_H+j)$. The path through the tip is the
omitted prefix. The remaining $j$ letters are exactly the
labels of $Q_x$, by Lemma~\ref{lem:triangular}. These indexed
descents cost $O((1+j)w)$ in total.

\paragraph{Gathering the current exchange.}
After $i$ successes put $q=i\ell$. Keep in order of commitment
the two spent sources, two records at each interior depth and
one central record per success. This gives $2k+3=\ell+2$
entries per success. Keep also the current terminal step and
its chosen position for each used shell, including closed ones.
Scan these $i(\ell+2)$ entries. Report the sources and direct
records as encountered. Of the entries from a shell report
only the one at its current terminal step, listing its path
labels as above. This entry occurs exactly once by the prefix
property, even when the new path has replaced all the labels
of an earlier path. The reported direct and path labels number
$q$ in all, since the lengths of the current prefixes plus
the number of direct records equal $q$. Hence we obtain $U$,
of size $2q+2i$, in $O((1+q)w)$ time without scanning the
whole table again.

\paragraph{The chain of equal heights.}
A state with $q$ changed pairs needs $\widetilde O(q+1)$
preparation after the common preprocessing. To avoid a factor
for nesting depth, observe that in an occupied maximal shell
$H$ the ancestors of $a$ up through $H$ are precisely the chain of
nonempty shells of height $t_H$. A descendant containing this
visible level-$t_H$ exposure cannot be empty. For the chain we need
only $\beta_H,e_H$, the selected direct pairs at the chain nodes,
and $t_K,r_K,e_K$ for nonempty children branching away from the
chain. Those off-chain children have disjoint sets of pairs.

For each selected pair in $H$, start at its innermost shell.
Both positions have the same innermost shell. By binary lifting
find its lowest ancestor containing $a$, allowing the starting
shell itself. In the latter case the pair is direct there.
Otherwise record the child leading back toward the pair, which
must branch away from the chain by minimality. This classifies
each pair once, with no walk through empty sections of the chain.
For each branching child and for $H$ compute $\beta,r$ by the
small-graph algorithm of Section~\ref{sec:tree}. To locate the
end of the chain for any such $J$, choose a nonzero original
coordinate of $r_J$. Such a coordinate exists. In a tight
matching term the crossing of an occupied shell must use a
position open to the exterior, since the split bud cannot be
its tight partner. In the projected sum at least one such
position has nonzero coefficient by nonsingularity. Its basis
element is nonzero by \eqref{eq:insert}, and cannot be canceled
by the other basis elements. Every occupied same-height
descendant contains the original support of $r_J$. Indeed it
contains the non-tip positions of the projection, and for
each of them the vector $V_x$ in the proof of
Lemma~\ref{lem:two-correction} stays in the descendant.
Its original part equals $B(V_x)=s_x$ by \eqref{eq:tip-id}.
Use the position of the chosen coordinate in the full frozen
forest, since it need not itself be selected. On the path to
that position, counts of selected pairs are given by depth-first
subtree intervals on
the sorted selected labels. Occupied heights are nonincreasing
and emptiness persists. Binary search for the last occupied
node $P$ with height $t_J$. Scan the selected positions of
$J$ once, testing membership in $P$ and the two inequalities
defining $Z_J$, until a nonzero coordinate of $\beta_J$ in
$Z_J$ is found.

Store candidates by chain node and level. A list under a
given key can be queried at its first entry, since the candidate
count is at most one at every requested key. Store sorted tour
coordinates with parity counts for $\beta_H$ to evaluate
$s_z^\top K_0\beta_H$ by \eqref{eq:tour}. Determine the branch
point using the scanned position naming the probe, even when
its short representation uses original labels in smaller
shells. A constant number of ancestor, dictionary and predecessor
queries now suffice for \eqref{eq:correction}. The mixed counts
for \eqref{eq:mixed}
have the same preprocessing bound. Thus, after $O(mw)$ common
preparation, gathering and indexing the current exchange at
every state of a batch capped at $b$ costs
\[
 \widetilde O\left(\sum_{i=0}^{b}(1+i\ell)\right)
       =\widetilde O(1+\ell b^2).
\]
This includes recovering the current terminals. Different steps
adopted in one success may belong to the same shell, but only
its final terminal is needed here. Scanning the permitted
candidates in the original order for adoption uses $O(m)$
individual tests in total, since each step is adopted only
once. Preparing the fixed positions during these scans has
the separate charge of Section~\ref{subsec:fixed}. Faster
coordinate access in Section~\ref{sec:near} will also be
charged separately.

For \eqref{eq:permit}, list the descendants of $H$ in increasing
tip level, ancestors first in ties. As $t_H$ increases, process
only nodes newly satisfying $p_K<t_H$. Of those previously processed
and still eligible, the ones containing the old anchor form an
ancestor chain. Pop the suffix that no longer contains the new
anchor and exclude all exits in those subtrees. Do the same for
each new node missing the anchor, and append the new ancestors.
No excluded subtree can be reentered. Each node is pushed and
popped at most once. To implement these exclusions use the
depth-first order of shell openings and positions, with a
separate rank for each opening. A subtree is a half-open
interval. Keep a forward list on the ranks. If the opening
is already inactive, a previous exclusion covered the entire
interval by laminarity. This mark is separate from the
pending status of any row. Otherwise traverse the interval, reporting
each newly inactive rank and marking it inactive. Retain just
the opening in the list with a link to the first remaining
rank beyond the interval. Every other visited rank disappears
from the list, so all traversals together cost $O(m)$.
The inverse array at a reported rank gives the position
addresses to withdraw, if present. Sorting the events by
shell, tip level and opening rank costs at most $O(mw)$.
Keep the original scan order separately for realization.
The numerical costs of withdrawing records are included in
the update counts below.
\section{Deterministic searches by short closed walks}\label{sec:walk}

We next implement the comparison searches in the two intermediate
ranges of lengths. The queries are adaptive. The algorithm may
return any qualifying row, with all choices made deterministically.
For instance order ties by the original labels and give new records
successive numbers. Requiring the least possible qualifying label
would impose a stronger problem.

\subsection{A reduction for dynamically changing graphs}

Here and in this section only, regard a row as a directed edge of
an auxiliary multigraph. The direction is used to organize the
data. Walks may traverse an edge either way. Loops are allowed.
Write $w=\lceil\log_2(2n)\rceil$ and put
\[
         a=2^{\lceil w/4096\rceil},\qquad F=a^{16}.
\]
We use $F$ as a radix and $a$ as the maximum number of children
of a time interval. We have $2^w\le a^{4096}$ and
$a\le4n^{1/4096}$, so $Fa^5=O(n^{1/64})$. Both parameters
are found by doubling and multiplication in $O(w)$ time.

\begin{lemma}[Digit reduction]\label{lem:digit}
Fix a polynomial bound in $n$ on the number $N$ of available
vertex names. One can maintain a subset $P$ of the present edges
and a family $\mathcal W$ of closed walks of bounded length with
the following property. For any labeling of the edges by bits,
\begin{equation}\label{eq:reduction}
 r|_P=0,\quad
 \bigoplus_{e\in W}r_e=0\ \ (W\in\mathcal W)
       \quad\Longrightarrow\quad r=0 .
\end{equation}
Occurrences are counted with multiplicity. One has
$|P|=O(NF)$. Each insertion or deletion causes
$O(1)$ changes in $P$ and in the walk list, in $\widetilde O(1)$
time. With $M$ edge slots one can initialize the representation
in $O(M+NF+1)$ time and space.
\end{lemma}
\begin{proof}
Use a fixed $d\ge1$ with $F^d\ge N$, numbering the vertices
from zero. The integer $d$ can be chosen before seeing the input.
Indeed $F^{256}\ge2^w$, and the name ranges used below have a
common polynomial bound in $2^w$. At stage zero take the single
edges. Number digits from the least significant, so digit $j$
of $v$ is $\lfloor v/F^j\rfloor\bmod F$. The powers through
$F^d$ take a fixed number of multiplications. At stage $j$
the endpoints of each walk agree in their
first $j$ digits. If $j<d$, group the walks by their start $u$
and the next digit of their end. Maintain each nonempty group
in a fixed order. Put every original edge of its first walk in
$P$ with reference counting. For consecutive walks from $u$ to
$v$ and from $u$ to $v'$, pass the reverse of the first followed
by the second to stage $j+1$. The ends $v,v'$ agree in the first
$j+1$ digits. The last stage consists of closed walks.

The bit of the concatenation is the sum of the two old bits.
If the next stage is zero, the bits in a group are equal.
Its first bit vanishes by the condition on $P$. Backward induction
gives \eqref{eq:reduction}. At stage $j$ the length is at most
$2^j$, so at most $NF\sum_{j<d}2^j$ occurrences are marked.
The number of walks never increases from one stage to the next.
An update in one group changes its first walk at most once and
changes at most three adjacencies. Thus at stage $j$ there
are at most $3^j$ walk insertions or deletions per original
update. This costs $O(6^d)$ occurrence changes over all stages,
independently of $F$. One can count how many marks each original
edge carries, or keep all the marked occurrences separately.

Here are indexing details. Number the slots from 0 through $M-1$.
The group with start $u$ and digit $v$ has its own header at
$M+Fu+v$. Use a circular list in two arrays of forward and backward
links, initializing every location to point to itself. Insert after
the header. For the new walk made from two consecutive walks,
use the slot of the first. Each slot is used at most once per
stage. If a walk with neighbors $y,z$ is removed, delete its two
incident joins, then add the join from $y$ to $z$. Omit each
join involving a header. Process the withdrawals before the new
join, so its slot is free. If $y$ is the header, replace the
representative as well. On insertion only the head and the first
adjacency can change. Store the ordered occurrences of a walk of
stage $j$ in $2^j$ scalar slots. All these lengths, including
those of the notification lists, are bounded by absolute
constants. Initializing all links, counters and slots therefore
costs $O(M+NF+1)$ at the fixed number of stages. This also
covers loading up to $M$ given edges, since each update of the
walks themselves takes a bounded number of scalar operations.
\end{proof}

Suppose a query $x$ gives edge values of the form
\begin{equation}\label{eq:potentials}
                   r_e(x)=g_e(x)+a_x(u_e)+a_x(v_e).
\end{equation}
In a closed walk the vertex terms cancel. If a walk has odd
$g$ sum, evaluating its constantly many true entries finds a
witness. If all walk tests fail, it suffices to search $P$.
Representatives are passed on as individual original rows, so their
coordinate count stays bounded in a second application.

\paragraph{Finding an odd walk.}
We describe the comparison search used here. Let the two arguments
be the stored row and the query. An atomic test compares two
scalar coordinates in $[0,2^z)$, one from each argument, where
$z=O(w)$. Flags and constants are allowed. A fixed Boolean formula
in these tests can be indexed as follows. For each truth value
produce a common range of tags. On each tag, the two arguments
separately compute an enable bit and a key of fixed length.
The truth value holds if and only if, on some tag, both bits are
one and the keys agree.

For equality use one tag and the coordinate as key. For $a<b$
use the tags $0\le j<z$. The row enables digit zero at $j$, the
query enables digit one there, and their keys consist of the
quotients above $j$. A matching tag is exactly the highest
differing digit. Compute the digits by scalar quotients and
remainders, forming powers of two by doubling. Reversing the
arguments gives $a>b$. These three relations give both truth
values for every comparison. For a disjunction use disjoint
tag ranges, padding unused key fields with zeros. For a
conjunction take the product of the tag ranges, conjoin the two
enable bits on each side and concatenate key tuples. For ranges
of sizes $u_1,u_2$ extract the two tags of $i<u_1u_2$ by quotient
and remainder with divisor $u_2$. An empty range needs no probes.
Interchange truth values for negation. The tag count and work
per tag are polynomial in $z+1$ by induction on the fixed formula.

Give each tag its own binary trie. For each enabled key follow
$z$ digits of each coordinate in order, creating a missing node
only on insertion. Children are accessed by one array index.
At the reached node store a circular list of the registered rows.
As in the proof of Lemma~\ref{lem:digit}, deletion uses the slot
of the record. For $D$ tags the slot for row $r$ and tag $j$
is $rD+j$. Null has an empty list. Each trie node has its own
list header and two child cells. A nonroot node has a unique
parent and incoming digit.
Thus sharing a terminal implies agreement of the tag and all
coordinates. With $M$ possible walk slots, initialize $D$ roots,
a null entry and $MD$ registration slots. Before inserting an
enabled key of $W$ coordinates, reserve space for $zW$ new nodes.
Appending the two child cells and two list links for each of
these positions takes $O(1+zW)$ time, even when the path already
exists. Insertion, deletion and query each
visit at most $D$ tags and use $O(z+1)$ digit steps per tag,
in addition to the formula work. All three operations therefore
cost $\widetilde O(1)$. Nodes left over after deletions may be
retained, since only insertions create nodes.

Encode one or two columns by a bounded number of tokens, giving
a missing column a zero contribution. When $g_e(x)$ is a fixed
Boolean formula as above, the parity of its values over a walk
has the same form, since the number of occurrences is bounded.
Use the index for its nonzero value and read the walk of the
returned slot. Individual rows have the same implementation.
The formula need only be correct on the queries and rows used.

\paragraph{Excluding one color.}
Use one graph per bit position and bit value of the current color
name, and query the values opposite the excluded name. With no
exclusion we can use both values at every bit. Each eligible
row occurs in a queried graph and no ineligible row does.
Keep a list of original members of each color, including former
members for size accounting. On a merge move the smaller list
and redirect its members to the larger name. Each move at least
doubles the size of the containing list, hence there are $O(w)$
moves per original member. For a still active row withdraw the
old registrations and insert the new ones. Each move affects
$O(w)$ bit positions. Together with the deletions of
Section~\ref{sec:compare} this gives $\widetilde O(m)$ updates.
Every row of a returned walk satisfies the exclusion.

\paragraph{Private links.}
For $0\le i\le k$ separate the rows of $R_i$ into two lists.
List $2i$ contains the ordinary rows and list $2i+1$ the private
entrances. Each ordinary row is on the tree side exactly for
even $i$, by the level and side rule in the construction of the
rectangles. The two columns of a comparison use the opposite
side. Store the list number at the row address. Probe both
lists for the requested level and take the first list's
witness if it has one.

A low private entrance corresponds to a step with exit level
$\ell+1-i\ge k+2$. Its preceding exit cannot have been used
without closing the shell under either rule. It therefore has
ones precisely at that preceding step and is unchanged by
elimination. Conversely, a high private entrance with unused
preceding step is one precisely on the remaining low exits of that
step. They belong to one known color.

Give the maximal shells distinct positive names in the range of
the row addresses. Give sources and direct pairs name zero. At a
fixed level and for a specified direction, the shell name determines
the step, since exit levels in a shell are strictly increasing.
Thus within list $2i+1$ a high exit asks for its own shell name.
A direct pair with name zero finds no private row, and a high
entrance asks for nothing. In list $2i$ a high private entrance
with unused preceding step also asks for its own name. All
ordinary rows of this shell at level $i$ are low exits of the
required step. Indeed, the required exit has level
$i=p+j$ with $j\ge1$. The first entrance has level
$\ell-p>k$ and any other entrance is in the private list.
This also shows why the two lists have to be separated before
testing names.

Maintain two families of registrations for each color bit and
value. In the first family use the geometric coordinates described
below. In the second, store the two consecutive ranks $(a,a+1)$
for name $a$. To ask for name $b$ compare both ranks with $b+1$,
using strict inequality. The sum of the two bits is $[a=b]$.
Use threshold zero for an absent request. For a sum of two columns
apply both thresholds, so repeated names cancel. Pad unused pairs
with repeated ranks. The test uses no historical correction, and
pairs of consecutive ranks never alternate. In each list only
one family can contribute. Give the other family the identically
zero test. Duplication therefore costs a constant factor
and adds no axis to a geometric search.

When a high exit and a low exit of the same shell are both
unused, use the forced test of Section~\ref{sec:forced}.
It excludes the color of the low exits before searching the
high exit. In all other comparisons involving a high private
entrance with unused preceding step, use the variant of
Section~\ref{sec:compare} for a confined support, including when
both columns are private. This avoids taking the sum of a step
test and a geometric test. With the preceding step used,
the raw values of the entrance on remaining rows are zero. Its
Schur correction is still needed. These conventions apply in
the rest of the paper.

\subsection{Intervals of successive numerical states}\label{subsec:intervals}

A numerical state is the residual table after some number of
successes, before the next pivot. Deletions and recolorings can
occur within a state. Write $R^{(s)}$ for one rectangle after $s$
successes, retaining the conceptual copies as needed. For
$s\le t$ let $P_*,Q_*$ be the row and column lists of the
intervening pivots in this rectangle. On the surviving indices,
associativity of Schur complementation gives
\begin{equation}\label{eq:relative}
 R^{(t)}=R^{(s)}+
 R^{(s)}[:,Q_*]\,R^{(s)}[P_*,Q_*]^{-1}R^{(s)}[P_*,:].
\end{equation}
The inverse exists by the cumulative pivot criterion. Later actual
copies can be included in the conceptual table from the beginning.
Throughout the right side, the tree, its ranks, the changed
positions and the shell terminals used for corrections all
belong to state $s$. A pivot made later supplies its actual
probe names. Only the choice of names comes from the later state.

Suppose that in an interval with first state $s$ each remaining
row has $2d_0$ fixed scalar coordinates, with $d_0=2$ or $4$.
Assume that for each new pivot column, its entry at $s$ on a
still remaining row is a sum of one-variable step functions on
these axes, with a bounded number of thresholds each. Remove
rows invalidated by the pivot before inserting its thresholds.
On dividing the axes at all thresholds, a row can be identified
for purposes of the added term in \eqref{eq:relative} by two
vertex names. Use the tuples of interval numbers on the first
and last $d_0$ axes, prefixing the two tuples by distinct side
bits. For a fixed query the intervening inverse times the
query column in \eqref{eq:relative} is independent of the row.
Hence the correction is a linear combination of the intervening
columns at $s$. Grouping their one-variable functions by side
gives \eqref{eq:potentials} with $g_e$ the entry at $s$.
The side bit lets the two functions differ even on equal tuples.
This argument uses the step-function description only for the
columns $R^{(s)}[:,Q_*]$ on rows still present. The remaining factor
$R^{(s)}[P_*,Q_*]^{-1}R^{(s)}[P_*,x]$ is common to all such rows,
even when it includes same-shell entries. Neither this factor
nor the potentials need be computed. The same names work for
every query. The implementation below keeps only the names
needed to distinguish the current steps, refining the search
by passing some records to a child. We require that the entry
at $s$ for a query have the comparison form above, and that
any one true entry at the current state be available in
$\widetilde O(1)$ time.

Number states from zero. Given a bound $1\le p\le2n$ on their
number, round it to $T=2^{\lceil\log_2 p\rceil}\le2^w$.
Use the widths
\[
             \min(T,a^j),\qquad j=4096,4095,\ldots,1.
\]
A width $h$ partitions the period into consecutive intervals
of $h$ states, starting at multiples of $h$. These powers of two
divide one another, including repetitions at the top. The first
width is $T$. Use one additional level of individual tests at
width one. Each interval has at most $a$ children. A width $h$
is active at date $t$ with start $h\lfloor t/h\rfloor$, and closes
on the transition to $t+1$ precisely if $h$ divides $t+1$.
The same schedule works if the process stops early.
Doubling up to $p$ gives its ceiling logarithm. Taking minima
on exponents and doubling to each specified power costs $O(w)$
over the fixed number of depths.

\paragraph{An open interval.}
Use a channel for each list, color bit class and family.
The channels at a depth share one array of slots. Prefixing
the vertex names by the channel keeps the graphs disjoint.
In particular every walk stays in its own channel. Conjoin
channel equality with the comparison predicate and extend
the potential by zero to the other channels. Let $M$ count
the records in one channel at opening. A record includes a
distinct slot. Several records may refer to the same physical row.
For example, with $r$ color bits and two families put $u=2r$.
Write $j=2j'+\eta<u$ for color bit $0\le j'<r$ and family
$\eta\in\{0,1\}$. With two records for slot $i$, allocate
addresses $2ui+2j$ and $2ui+2j+1$. The channel number is
$2uL+2j+\varepsilon$, for list number $L$ and color digit
$\varepsilon$. We can duplicate an exact record if only one
is needed. The color digits are read by division by successive
powers of two. The powers and the $O(u)$ updates cost
$\widetilde O(1)$ per changed slot before accounting for the
forwarding through the time intervals.

Set $H=ah$. Sort the occurrences of all the scalar coordinates
together in this channel, retaining the originating slots. If
there are $L$ occurrences, use chunks of width
$D=1+\lfloor L/H\rfloor$, starting from index zero.
For a value $x$ present in this order let $i_x,j_x$ be the
first and last indices with value $x$. Give it the name
\[
                  \lfloor i_x/D\rfloor+\lfloor j_x/D\rfloor .
\]
These names are monotone and less than $2H$. If $x<y$ have
the same name, all four indices are in one chunk, by
$i_x\le j_x<i_y\le j_y$. In particular large ties cause no
problem. The $d_0$ names at an end are digits of radix $2H$.
Starting with twice the channel number plus the side bit,
multiply by the radix and add one digit at a time. This gives
disjoint ranges and $O(H^{d_0})$ vertex names per channel.
When counts of past thresholds are added below, increase the
radix by a bound on those counts.

We can sort all channels together by channel and scalar, by
stable radix passes with two buckets per pass. Each pass counts
the two sizes and scatters to successive indices, costing
$O(1+L)$ for $L$ occurrences. The number of passes is $O(w)$.
Binary searches give the two boundaries of a channel and the
two boundaries of a run of equal values. Start each binary
search with a sentinel and an exclusive upper bound. Each step
uses a constant number of operations and halves the number
of undecided positions, rounding down. This gives the names
and also permits threshold searches in $\widetilde O(1)$ time.
Sort the resulting endpoint names as well and take a prefix
sum of changes between successive names. Replacing each name
by its rank among distinct names preserves equality and takes
$\widetilde O(1)$ work per record plus $\widetilde O(1)$ per
opening. This same compression is useful in
Section~\ref{sec:short}.

Build the graph at opening. Keep precisely the marked
occurrences of its digit reduction in the input to the child.
When a threshold $q$ is introduced, find the first index of
a value at least $q$, using $L$ at the end. If $D>1$, scan
the chunk of that index, clipped to the channel. Move each
still present graph row encountered in this scan out of the
graph and directly into the child input. If $D=1$, do nothing.
If equal names straddled the threshold, their values would
be distinct, and all their occurrences would be in one chunk.
The first index at or above $q$ would lie between the last lower
and the first upper occurrence, in that very chunk. Thus after
the scan, every remaining name determines the comparison with
$q$. A singleton chunk needs no scan. For $D>1$ the scan visits
at most $2L/H$ occurrences since $H\le L$. This also bounds a
repeated scan of an already emptied chunk. The $O(h)$ thresholds
in this channel together cost $O(M/a)$ visits, since
$L=2d_0M$ and $H=ah$.

\paragraph{Maintaining the child input.}
The child input is the union, with separate addresses, of
the current marks and the records bypassing the graph. A new
arrival after opening bypasses the graph. Forward each change
of a representative, including withdrawals, by its occurrence
address. For instance use $2i$ for a representative at slot
$i$ in the first digit layer. Recursively give the two halves
of a marked pair with address $j$ in the remaining layers
the addresses $4j+1,4j+3$. Double the resulting addresses
once more and use $2i+1$ for the bypass of input slot $i$.
For a genuine deletion look up the input slot in the graph.
Delete the graph record if found and otherwise delete its
bypass. A slot can be recycled immediately. A threshold scan
can affect only the graph, so a recycled slot used for a later
arrival is safe.

Keep each input in an array by slot and also maintain a
permutation of the slots and its inverse, with the live slots
first. On insertion swap to the first free position, on
deletion to the last live position. Each change takes constant
time in these arrays. During the initial graph build send
notifications to the child's array alone. Open the child
by scanning its final live prefix. During the interval,
forward changes to the open child as well. On closing, first
close all descendants. Keep the input array intact and scan
its live prefix to unload the records by the same deletion
rule, again sending changes only to the child's array. This
empties the graph, its mark lists and the child's array. We can
therefore allocate the slot arrays and group headers once per
depth. The slot capacity grows by a fixed factor per depth.

More precisely, on a change of numerical state first remove the
invalidated rows. Descend from the root, issuing the new cuts to
each interval that continues. Forward all their effects while
the old state is still available. At the first boundary close
the entire suffix, advance the date once and open that suffix
from the outside in. There is always such a boundary if the
individual tests at width one are included. The continuing
prefix has already passed its final changes to the input at
the boundary depth when the new interval opens.

At the bottom register the individual records with their
values at that state. To answer a query search for an odd
walk and, if one is found, evaluate the true entries of its
occurrences to choose a witness. Otherwise continue to the
child. At the bottom use the individual tests. On failure
of a child all marks and bypasses have value zero.
Equation~\eqref{eq:reduction} then implies that all the
remaining graph rows have value zero. Induction gives the
claim for every eligible record at the root.

\paragraph{Cost of openings and changes.}
Let $Z$ count the allocated input slots at the root, including
inactive ones, plus all insertions and deletions there. For
example the root may open with an empty pool and receive the
initial input by insertions. With the two families and the bit
classes we have $Z=\widetilde O(m)$ by the color accounting
above. At depth $j$ from the root let $I_j$ sum the sizes of
the live inputs at openings and let $D_j$ count subsequent
input changes while those intervals are open. Thus
$I_0+D_0\le Z$. For each graph depth let $K_j$ sum $FN$
over its openings, using the nominal vertex capacity $N$
for all channels, including empty ones.

At most $D_j$ insertions or deletions are due to external
updates at this depth. Scans move $O(I_j/a)$ records
to bypasses. The digit reduction sends only a bounded number
of changes per such operation, including all withdrawals, so
$D_{j+1}=O(D_j+I_j/a)$. At a child opening the live input
consists of bypasses and marks. A bypass, created by an arrival
or a scan, can be present at most $a$ times in this count.
By Lemma~\ref{lem:digit} each parent supplies at most $O(FN)$
marks at each of its at most $a$ child openings. Consequently
\[
 I_{j+1}=O(aK_j+aD_j+I_j),\qquad
 D_{j+1}=O(D_j+I_j/a).
\]
The factor $F$ applies only to the mark bounds. In terms of
$Y_j=I_j+aD_j$, this is
\begin{equation}\label{eq:depth}
                  Y_{j+1}\le C(Y_j+aK_j)
\end{equation}
with an absolute constant $C$. Changes made while building
or unloading a graph affect only the next input array. Charging
them to $O(I_j+D_j)$ record updates suffices, since the final
live size is at most the opening size plus the number of changes.
This is why temporary marks at one opening need no further
factor of $a$ at every subsequent depth.

Include the individual tests in the last $I_j,D_j$.
Increase $C$ to at least one. By induction on depth,
\[
  Y_j\le C^j\left(aZ+a\sum_{i<j}K_i\right),
\]
since $Y_0\le aZ$. Even with both depth ranges below there
are at most $8192$ graph depths. Hence a multiplier of
$8193C^{8192}$ suffices in
\[
                 \sum_j (I_j+D_j)=O\left(aZ+a\sum_j K_j\right).
\]
The slot capacities over these depths total $O(Z)$, with a
constant depending on the digit depth. The group headers take
$O(\sum_j K_j)$ space. Thus initializing the arrays and tries,
sorting the opening records, and applying changes cost at most
$\widetilde O(aZ+a\sum_j K_j)$, apart from issuing cuts.
Even reserving a constant number of cut slots per channel per
date, including padding, costs only $\widetilde O(\ell T)$
over all depths. The scans have already been charged.

Equivalently, one can reserve the future visits when an
occurrence first bypasses a graph. For a parent width $h$ and
child width $h'$ let $e$ be the exclusive end of the parent
interval. Count $e/h'-\lfloor t/h'\rfloor$ remaining child
intervals at date $t$. This count is at most $a$, drops by one
at each child boundary, and pays for the current closing as
well. A threshold scan reserves at most $2L/H$ visits per
possible threshold, using the initial list length. A deletion
may discard unused reserves. Thus the accounting does not depend
on the number of successes actually reached.
In counting the fixed costs, the $T/h$ boundaries include
one at the end of the padded horizon. It pays for the first
opening. No operation at a fictitious date is required.

For width $h$ there are at most $T/h$ openings. Suppose
that the opening state supplies the fixed term $g_e$, so no
past thresholds are needed at opening. Using $O(\ell w)$
channels and $O((ah)^{d_0})$ names per channel gives
$K_j=\widetilde O(F\ell(ah)^{d_0}T/h)$. The number of
input slots need not appear in this product. The slot
and trie arrays are shared over the channels at that depth,
and a common sort takes the live prefix with a channel
field on each occurrence.
We have $h^{d_0}T/h\le T^{d_0}=O(p^{d_0})$, which also
covers the daily cuts and empty channels. The total time
apart from shared tours and queries is
\begin{equation}\label{eq:period}
 \widetilde O\left(a Z+ F a^{d_0+1}\ell p^{d_0}\right)
       =\widetilde O\left(a Z+n^{1/64}\ell p^{d_0}\right).
\end{equation}
Each comparison takes $\widetilde O(1)$ time. It addresses
$O(w)$ channels, with one open interval per depth and bounded
work apart from logarithmic factors per walk search and witness.

\paragraph{Index bounds.}
We give explicit, loose bounds to separate the digit depth
from the slot numbers it generates. Take $u=32w$ in the
duplication by color bit and family above. There are
$2(k+1)=\ell+1$ lists, at most $2\ell$, and color names
may use the original slot addresses before duplication.
One bound on the number of these slots is $14m+6n+6$.
To see this, the cut forest and the pairs have $O(m)$
positions as in Section~\ref{sec:frozen}. More explicitly,
starting with the $2m$ input labels in separate blocks,
each discovery or merger reduces their count, so there are
at most $2m$ auxiliary pairs. Thus the input and auxiliary labels
number at most $6m$. There is one copy per scanned exit,
at most $m$ zero copies by the step bound, and at most one
record per direct pair. In these counts each direct pair
already has two labels outside every shell. Doubling the
record count for the central addresses and adding the sources
suffices. Put $R=14m+6n+8$. We have
$R\le46m\le (2^w)^{10}$ and $2u=64w\le(2^w)^7$.
In particular $16w$ bits suffice for a color. We can reserve
$R$ ranks per channel for the coordinates and the thresholds,
including the unit shift for strict comparisons. In the
combined sort encode scalar $x$ of channel $c$ by $cR+x$.

Put $D=2^{32w}$. The number $C\le 2\ell(2u)$ of channels,
the initial number of slots after duplication, $T$, $a$ and $\ell$ are
each at most $D$. Below we use $H\le aT\ell$ and add at most
$64T$ earlier thresholds to a name, so the radix is at most
$2H+64T\le D^5$. The four-digit bound gives at most
$2C(D^5)^4\le D^{22}$ names. The short-length case below
also fits this bound. Since $F^{256}\ge2^w$, one may use
$d=256\cdot32\cdot22$ in Lemma~\ref{lem:digit}.
There are at most $8192$ graph depths in the two applications
combined. For $M$ slots the current layer uses even addresses
$2i$ and the two halves from the next layer use $4j+1,4j+3$.
Thus we may reserve a range of length $Mu_d$ with
$u_0=0$ and $u_{j+1}=2+4u_j$. Including the bypass and allowing
one more bit gives $(2u_d+2)M\le 2^{2d+1}M$ slots at the
next depth. The coefficient $u_d=2(4^d-1)/3$ is fixed before
the input is given. For example, we can use the width
\[
 704w+(2d+1)8192+4=704w+2\,952\,798\,212
\]
for graph vertex names, scalar sort keys and occurrence
addresses. Indeed $CR\le D^2$ and every input slot contributes
at most eight scalar occurrences. The running digit multiplier
is at most $F^d\le 2^{704w+2\,883\,584}$. Powers with a computed
exponent are formed by charged doublings. A trie registration
has the additional factor given by its number of tags. This
is a fixed polynomial in $w$, whose degree can depend on the
formula and $d$. For keys of width $z$, a tag can exceed $z$.
Before extracting a digit we split product tags by quotient
and remainder and subtract the appropriate offset in disjoint
ranges. The resulting digit test uses an exponent at most $z$.
Beyond the roots and the null entry, each
trie position is paid for by a digit step of an insertion.
The total capacity is therefore polynomial in $n$, including
unused positions. These auxiliary addresses need $O(w)$ bits, with
their own constants. A walk of length $2^d$ is stored and
processed by individual scalar accesses to all its occurrences.

\subsection{One period for S and two reductions for T}

\begin{proposition}[Intermediate lengths]\label{prop:middle}
With a cap $b\ge1$ satisfying $b\ell^2\le n$, we can perform a
deterministic batch, including setup and decoding, within
\begin{align}
 \widetilde O(am+n^{1/64}\ell b^2)      &\quad\text{under S}, \tag{J2}\label{eq:J2}\\
 \widetilde O(am+n^{1/64}\ell b^{5/2})  &\quad\text{under T}. \tag{J3}\label{eq:J3}
\end{align}
\end{proposition}
\begin{proof}
For S, use Lemma~\ref{lem:surviving} at the starting state $s$
of an interval. If $x$ is a new pivot column and $y$ a row still
present after its deletions, they belong to different blocks.
Indeed, selecting a direct record removes both positions and
selecting any step closes the shell. Hence
\[
                  R^{(s)}[y,x]=s_y^\top K'_s s_x ,
\]
where $K'_s$ is the alternating form of the tree at $s$. In
particular, a private entrance gives zero in this calculation.
For a general comparison before the deletions we use all of
\eqref{eq:surviving}. A private entrance may then have ones
on the preceding step.

For one entry cancel repetitions on each side and pad to two
labels by dummy pairs of equal ranks. Read two ranks per label,
at most eight individual lookups. For each of the four label
pairs apply \eqref{eq:tour} on opposite sides and use zero on
like sides. Add the four bits and the parenthesis in
\eqref{eq:surviving}, obtained from the original ranks and the
shell and step labels. This last term vanishes on surviving
rows for a new pivot.
For opposite sides always put the row rank first.
Distinct physical labels have disjoint tokens, so reversing
the four strict comparisons complements all four bits and
preserves their sum. A dummy contributes zero in either order.
Thus each comparison has form $[r<q]$ with row rank $r$ and
column threshold $q$. The search can handle a sum of two
columns, translating four row ranks and eight column ranks,
including padding. In particular two new pivot columns give
at most eight thresholds per channel.
The same computation at the current state gives a true
entry, with each rank costing $O(w^2)$ by the translation
lists in Section~\ref{sec:short}. The test leaves those
lists intact.

Apply \eqref{eq:period} to one period with $p=b+1$ and $d_0=2$,
including a spare state after the last pivot. The tour shared
by the rectangles at an interval start is given by translations
of the initial tour. Building these descriptions costs at
most $\widetilde O(1+b\ell)$ per interval and there are $O(b)$
intervals across all depths. Thus even rebuilding the shared
descriptions costs $\widetilde O(\ell b^2)$. There are
$O(m+b\ell)$ comparison queries by Section~\ref{sec:compare}.
Each step needs realization only once, so its scan for the first
nonzero test is paid for by the original list of copies.
Together with $Z=\widetilde O(m)$ this gives \eqref{eq:J2}.

For T, first work in the original tour for the entire batch.
For an ordinary surviving row $y$ in rectangle $i$, the entries
$A_i[y,Q_i]$ at the cumulative pivot columns need no private
correction or same-shell correction. Indeed if $y$ is an unused
low exit at $i$ in a shell, its height is still less than $i$.
A selected high exit in that shell would already have used this
step, and a selected high entrance there would have used the
step at $i+1$. Both are impossible. A direct row or source is
immediate. This argument applies also to a newly committed
column, after invalidated rows are removed.

We use two consecutive sets of depths in \eqref{eq:depth}.
Put $T=2^{\lceil\log_2(b+1)\rceil}$,
$p=2^{\lceil(\log_2 T)/2\rceil}$ and $r=T/p$. Thus
$T\le p^2\le 2T$. The first set has widths
$\min(T,pa^j)$ for $j=4096,\ldots,1$. Each graph here
uses the original tour, even if opened later. For width $h$
use $H=ah$ and the four original scalar axes.
In each channel add to the name of each value the number of
thresholds already passed in scalar order among \emph{all} earlier
pivots, counting a threshold $q$ if $q\le x$. The sum of the
two monotone names agrees for two values only when both names
agree. It uses $O(ah+b)$ names. For every channel, including
an empty one, allow a block of $64T$ past thresholds. Each
preceding state contributes at most eight relevant thresholds
per channel. Unused slots can repeat any in-range value, since
extra thresholds preserve monotonicity and can only refine names.
Sort the past thresholds once per opening and obtain the counts
by binary search. These cuts must be available even for a color
class into which a record has only recently moved. For new
thresholds use the chunk scans above.

On each remaining graph, both old and new thresholds are now
constant as tests of any one name. Use pairs of names as the two
vertices. By \eqref{eq:residual} we have \eqref{eq:potentials}
with $g_e$ given by the initial table $A_i$.
At a depth of width $h$ there are at most $T/h\le r$
openings. The count with historical cuts is therefore
\[
 K_j=\widetilde O\bigl((T/h) F\ell(ah+T)^2\bigr)
     =\widetilde O(r F\ell a^2 b^2),
\]
since $p\le h\le T=O(b)$.
Sorting and looking up the past thresholds costs
$\widetilde O(r b\ell)$ plus a polylogarithmic amount per
opening record, covered by these bounds and \eqref{eq:depth}.
This treatment lets us use the same insertion, deletion and
threshold routines at every depth.

In each period of $p$ states, possibly shorter at the end,
continue with the second set of depths of widths
$\min(p,a^j)$, again in decreasing order. The last width of the
first set is $\min(T,pa)$, and the next width is $p$. Their
ratio is at most $a$, so \eqref{eq:depth} applies across this
boundary too. The second set takes the marks and bypasses of
the first as its input. Starting a new period enumerates only
that input. Here we change the coordinate system.
For an interval starting at $s$ use the shortened version
of the vectors in \eqref{eq:tree-residual}, writing
\[
 \widehat z^{\,s}=(s_z\setminus U_s)\cup\bar h_z^s
\]
in indicator notation. Here $s_z$ denotes the physical
representation, $U_s$ the changed original positions at state
$s$, and the union joins disjoint sets. If $x$ is a new pivot
column and $y$ an ordinary row still present after its commitment,
\begin{equation}\label{eq:second}
                 R^{(s)}[y,x]=(\widehat y^{\,s})^\top K'_s \widehat x^{\,s} .
\end{equation}
Indeed they are from different blocks by the preceding height
argument. The mixed products vanish by disjointness and the
initial entry cancels the old-tree term in
\eqref{eq:tree-residual}. For a private entrance with predecessor
unused at $s$ take $\widehat x^{\,s}=0$, since the preceding step cannot
survive this pivot. Both descriptions use at most four positions
by Lemmas~\ref{lem:two} and~\ref{lem:two-correction}. The latter
applies to a later realized position because permissions shrink.
Thus eight row scalars suffice. Each of the two new pivot
columns has at most eight ranks, hence at most sixteen
thresholds suffice in each channel. The threshold loops
reserve $64$ positions per date and channel in both ranges,
charging for unused positions as well. Keep these coordinates
at $s$ even when the anchor changes later.

For a geometric query at an intermediate date use
\eqref{eq:second} on the eligible ordinary rows. A current
private link uses the separate name test above. If the predecessor
of a private entrance was unused at $s$ and has since been
used, there is no remaining row of that step.
Its term at $s$ vanishes on these rows. The added term of
\eqref{eq:relative} still accounts for its current correction.
A query involving incompatible exits is made only in structures
omitting their common lower color. This includes every row of a
tested walk. So we have the required bounded comparison formula
on each queried structure. For individual entries outside the
search, use the exact same-shell calculation of
Section~\ref{sec:local}.

For instance, consider $N_1,r_2$ on
page~\pageref{par:two-updates}. At state zero $r_2$ has zero
physical part and zero correction. At state one its correction
is $\mathbf e_{A_1}$, since only $D(A_1)$ of the two paths for
$A$ contains $A_1$. The new tree path for $N_1=0a$ is $0,1,a$,
giving one. In the old tree both $N_1$ and $A_1$ were nontree
labels. Changing just the tree or just the correction would
give zero. With base state zero the intervening pivot supplies
the one in \eqref{eq:relative}.

Use $d_0=4$ in this second set of depths. The coordinates
are now taken at opening, without a list of earlier cuts.
Since $h\le p$ the bound at a depth is
\[
 K_j=\widetilde O\bigl((T/h) F\ell(ah)^4\bigr)
     =\widetilde O(r F\ell a^4 p^4).
\]
Both depth ranges thus have $K_j$ bounded by
$\widetilde O(F\ell a^4T^2p)$, using $p^2\le 2T$. For each
commitment store the two row and two column addresses with
their realized names for each of the $k+1$ rectangles. Index
them by success number and depth. Use the tour and correction
data of the interval start to translate the row names at
opening, the pivot names when installing thresholds and the
query names at query time. A transition can replace all
changes in the shells used. After $i$ successes the two lists of changed
positions before and after the next transition have total size
at most $2(2i+1)(\ell+1)$. Sort and cancel repeated labels
to find the swaps. Their translation lists cost
$\widetilde O(1+(i+1)\ell)$ to build, even if obtained
directly from the initial tour. Binary searches suffice for
access to any stored date. These descriptions and the local
corrections, built once per numerical state, together cost
$\widetilde O(m+\ell b^2)$ by Section~\ref{subsec:prepare}.
Alternatively, store the dyadic translations of
Section~\ref{subsec:crossing}. Each change has $O(b\ell)$
pieces. Charging their compositions at each depth gives
the same total bound amortized over the updates.
The $O(m+b\ell)$ comparisons and the realization scans fit
this bound. The two sets of depths share the original charge
$aZ=\widetilde O(am)$ at the root. Applying \eqref{eq:depth}
through both sets gives
\[
 \widetilde O\left(am+\ell b^2+
            r\ell(Fa^3 b^2+Fa^5p^4)\right).
\]
In particular the two mark bounds enter additively. The first
enters the second through $I_j+aD_j$ in \eqref{eq:depth} and
incurs no further factor of $F$. As $r=O(\sqrt b)$ and
$p^4=O(b^2)$, this proves \eqref{eq:J3}.
For both bounds, hitting the cap ends the batch immediately,
so comparisons start in at most $b$ states. The spare state
covers a final transition. Preparing the fixed contacts during
realization costs $O(b\ell^2 w)$ by Section~\ref{subsec:fixed}.
This fits both bounds since $b\ell^2\le n\le4m$.
Setup uses the search of Theorem~\ref{thm:search}, proved below.
\end{proof}
\section{Uncapped batches at short lengths}\label{sec:short}

We give the remaining implementation of S. The cost of maintaining
the graph reductions will now be linear in the number of
possible successes, up to fixed factors in $n$ and $\ell$.
Let $T'$ be the completed tree at the current state. On surviving
blocks the tree or nontree status of each original coordinate is
unchanged, since S closes every used shell. Across different
remaining blocks \eqref{eq:surviving} reduces to a physical
contact in $T'$. Recall that the retained table has tree positions
at even levels and nontree positions at odd levels. This agrees
with the scan order. A path starts on the tree side. A contact
changes sides. Crossing the following pair preserves the side
for an input pair and changes it back for an auxiliary pair.

A tree-side position represents a cut, with bit
$\delta_z(v)$ on a vertex $v$ flipping across exactly the tree
edges of $s_z$. Fix either value at the root. A nontree position
represents the symmetric difference of the tree paths joining the
ends of its edges. We say it \emph{touches} a tree edge when this
indicator is one on the edge. Thus its physical contact with a
tree position is the parity of the touched edges in that position.
Equivalently, sum the cut bit at the nontree endpoint occurrences,
with repetitions.

\begin{proposition}[Short lengths]\label{prop:short}
For $3\le\ell\le a_0$, an entire batch under S, without a cap on
the number of successes, can be performed deterministically in time
\begin{equation}\tag{H1}\label{eq:H1}
                         \widetilde O(n^{1/64}m\ell).
\end{equation}
\end{proposition}

The obstacle is a nontree row with four endpoint occurrences. Pairing
them into two edges lets us find an edge across a given cut.
The returned row may have value zero if both edges cross.
Even a decomposition into two edge-disjoint tree paths
\cite[Lemma~35]{T} can have this defect. For a star with leaves
$a,b,c,d$, the paths $ab$ and $cd$ share no edge, yet each
has one end in $\{a,c\}$.
We prove that, with the liveness checks specified below,
each row needs at most one change of pairing. We first explain
the dynamic forest operations, then give the structural argument.

\subsection{Searching for a crossing}\label{subsec:crossing}

We give an implementation by the same digit reduction as in
Section~\ref{sec:walk}. It only needs the two token orders at
the beginning and end of an interval. The important point is
that the tokens of a tree edge cannot occupy an arbitrary pair
of intervals.

\paragraph{Changes of tour order.}
In a successful extension under S, earlier changes and spent
sources remain in force, since a used shell cannot be extended.
The new changes concern $O(\ell)$ edges. Use the permanent
tokens and the simultaneous successor swaps of
Section~\ref{subsec:tour}. The old ranks of the changing tokens
are obtained by the lookups below. A single extension gives
two translation lists of size $O(\ell)$ and costs
$\widetilde O(\ell)$.

Two translations with $u,v$ pieces compose in
$\widetilde O(u+v)$ time. In the intermediate order refine the
two partitions at the combined boundaries. Each new cut splits
at most one piece. Translate the resulting pieces in both
directions and sort by the respective origins. For every
completed dyadic interval of extensions compose the lists of
its two halves. A list for an interval of $h$ extensions has
$O(1+h\ell)$ pieces, since a composition has at most the sum
of the two input sizes. Each extension contributes to at most
one interval per depth. Thus building all lists costs
$\widetilde O(\ell)$ amortized per extension. Each reached prefix
decomposes into $O(w)$ completed dyadic intervals. To move from
one date to another, follow the inverse lists for the first
prefix back to the initial order and the forward lists for
the second prefix. This takes $O(w^2)$ time, since each lookup
takes $O(w)$ scalar operations for a binary search and a
translation.

\begin{lemma}[Interval pairs]\label{lem:interval-pairs}
Partition the linear order of a tree tour into $L$ consecutive
intervals. At most $3L$ different ordered pairs of interval
numbers contain the first and second traversal of an edge.
\end{lemma}
\begin{proof}
Between the two traversals of an edge the tour visits one of
the components of its deletion. Thus two edges cannot alternate
in the tour. Mapping ranks to interval numbers cannot create a
strict alternation $i<i'<j<j'$. There are at most $L$ equal
pairs and at most $L$ pairs of consecutive indices. For every
remaining pair $(i,j)$ choose the largest of $i+1$ and all
$k<j$ such that $(i,k)$ occurs. Call it $c$. A proper subinterval
$(i',j')$ with $i\le i'<c<j'\le j$ cannot occur. If $i'=i$ this
follows by maximality, and otherwise $(i,c)$ occurs and the two
pairs alternate. Two pairs charged to the same $c$ would be
nested, contradicting this property for the larger. This gives
at most $L$ more pairs.
\end{proof}

\paragraph{Two kinds of records.}
For a nontree row, store each of its at most two auxiliary edges
as a separate record. A record with ends $u,v$ is sought when
$\delta_x(u)+\delta_x(v)=1$ for the specified cut $x$. For a
tree row, store the pair of tree edges in its representation,
supplying a dummy outside all paths when necessary. Here a query
is a sum of constantly many paths, and the required value is the
sum of their incidences on the two edges. This last test is exact.
In both kinds of records the required bit is the sum of a function
of one end and the same function of the other. For the second
kind an end is itself a tree edge.

For a uniform representation let $r$ denote the last rank, that
of the distinguished stationary token. Store a vertex of rank $c$
as $(c,r)$ at each end of an auxiliary edge. The two extra
copies of $r$ cancel. Store a tree edge as its two ranks in
increasing order and a missing edge as $(r,r)$. Missing query
tokens can likewise be supplied in identical pairs. Thus four
row coordinates suffice in either orientation. The path formula
can always be written with the row rank to the left of $<$.
Reversing a comparison of two distinct ranks adds one modulo
two, and the number of these comparisons is even. The ranks of
vertex markers and of tree-edge tokens are distinct. Identical
padding terms cancel separately. Use separate channels for the
two orientations.

Use $a=2^{\lceil w/4096\rceil}$ and $F=a^{16}$ from
Section~\ref{sec:walk}. Apply the interval procedure of
Section~\ref{subsec:intervals} to the entire batch with
$p=1+\lfloor n/\ell\rfloor$. This
many numerical states suffice by \eqref{eq:distance}. For a
graph interval of width $h$, including the root, put $H=ah\ell$.
At opening state $s$ partition
the tour into $O(H)$ intervals using all the end tokens of its
$M$ records. As before, an interval has at most $O(M/H)$
occurrences, or isolates one token. Use the monotone names
of Section~\ref{subsec:intervals}, extending the partition
across gaps in the ranks. Name each occupied pair of interval
numbers by its position among distinct pairs in sorted order,
retaining the side and channel. For vertex ends every pair
has the same last component. For tree-edge ends use
Lemma~\ref{lem:interval-pairs}. A missing edge has two equal
ranks and creates no alternation. Thus per side and channel
there are at most three times the range of single names.
Sorting and distributing the new names takes
$\widetilde O(M+1)$ time without enumerating a square
range of pairs.

For each later swap translate the ranks of its two changed
tokens back to $s$ and apply the threshold just after each
of these ranks, using the chunk scans of
Section~\ref{subsec:intervals}. If two surviving occurrences
have the same name, no such threshold has ever fallen strictly
after the earlier and at or before the later rank at $s$.
Hence the entire block between them is still consecutive and
in order. Indeed a first disruption would have to change the
successor of some token in this block other than its last,
and at that swap we processed the corresponding threshold.
Such a block cannot wrap around the linear order, since the
distinguished stationary token stays last. Rows invalidated
by closure are removed first. A repair withdraws both old
records in all their color channels and inserts the new ones
under the same color. Like every arrival after opening, a new
record bypasses the current graph. Thus each record still
in the graph uses the same pairing as at its opening.
The $\ell$ newly changed pairs and
two new spent sources give $2\ell+2$ changes of tree status
and $4\ell+4$ relevant token thresholds per success. One can
pad to $64\ell$ requests per channel using arbitrary token cuts.
A padding cut can only move further records to the child, and
we charge its scan in full. Thus there are
$O(h\ell)$ cuts per channel and hence $O(M/a)$ visits,
including repeated visits and their notifications, at this
opening. This count charges visits to records. Locating the
cuts also takes work in empty channels. Over at most $p-1$
transitions we issue $O(\ell)$ cuts to each of $O(\ell w)$
channels at a fixed number of depths. Thus the historical
lookups and binary searches, in addition to the scans, cost
$\widetilde O(\ell^2 p)$ in all.

To check \eqref{eq:potentials} let $g$ be the answer at $s$ by
\eqref{eq:tour}. All the query tokens at a later comparison are
available at $s$. Indeed the query uses only vertex tokens and
tree edges of untouched positions. For a fixed such query token,
the change in its comparison with an end token is constant
throughout each uninterrupted block. If the query token is
inside the block its relative order is unchanged. Otherwise at
each date the comparison is constant on the entire block. Add
these changes for the two tokens of a tree edge when appropriate.
This defines the required potential on each name. The raw
tests at $s$ have the bounded comparison form required in
Section~\ref{sec:walk}. For a nontree row, $r_e$ in
\eqref{eq:potentials} is the current crossing bit of the
individual auxiliary edge $e$. Use this bit to extract a
witness from an odd walk. Only then test the physical contact
of its row. The other auxiliary edge of that row may cross
too, even when it is absent from the walk.

There are $O(\ell)$ rectangles. With a nominal interval width $h$,
the quantity $K_j$ in \eqref{eq:depth} is now
$\widetilde O(Fa\ell^2 h\lceil p/h\rceil)
=\widetilde O(Fa\ell^2 p)$, since $h\le T<2p$ implies
$h\lceil p/h\rceil\le p+h<3p$.
Charge in $Z$ every allocated initial record slot, including
inactive ones, and all subsequent updates. Including the opening
scans the work is
\[
          \widetilde O(aZ+Fa^2\ell^2p)
          =\widetilde O(aZ+n^{1/64}m\ell).
\]
Here $\ell p\le n+\ell\le 2n\le8m$ and
$Fa^2=a^{18}=O(n^{1/64})$ by Section~\ref{sec:walk}.
The exclusion of one known color is handled as before. Each
query costs $\widetilde O(1)$, including reading the corresponding
true entry if a record is returned.

\subsection{True colors and the motion of the tree}

For the proof only, fix the current state and define liveness
by \eqref{eq:directions} on the entire unused table after
closures, including indices the numerical comparison has yet to
certify or has stopped inspecting. Here the ordinary rows are
the unused sources, low direct positions and low exits, including
zero copies. The other rows are low private entrances. Such an
entrance can only support the preceding high exit of its own
shell. Thus the input to an ordinary low row is supported on
ordinary rows one level below. This also follows directly from
\eqref{eq:surviving}, since a private entrance has zero physical
representation and its shell is untouched.

Give unused sources distinct names. For a nonempty set $B$ of
live ordinary rows at level $j$ let $\chi_j(B)$ be their common
color if monochromatic. Otherwise give it a new name $(j,B)$,
identical for equal $j,B$ and distinct from every earlier name.
The \emph{true color} of a live ordinary row at level $j+1$ is
$\chi_j(B)$ for the support $B$ of its incoming column among the
live rows. Thus two supports with the same assigned color
either coincide or are both monochromatic in that color.

At each level two such rows have the same true color exactly
when their formal directions are proportional. Indeed equal
nonempty supports or a monochromatic union give dependence.
Otherwise the supports differ and their union is multicolored.
After ordering the columns, a row in the difference and a row in
the second support have types $(1,0)$ and $(*,1)$. If they have
one color, a nonzero row of another color is numerically
independent of at least one of them. Use \eqref{eq:directions}.
The naming convention also propagates an unchanged color up
through levels on which only that color is used.

When the first step of an untouched shell $H$ is live, its low
exits, including zero copies, are all live and of this same color,
by the successive private links. Give its high scanned exits
this color as well. This assignment to a high exit does not
require its own incoming column to be live. Write $\gamma(z)$
for these colors and for the true colors of live ordinary rows.
All such names are local to one state.

In the structural argument the positions considered are these
rows and high exits of such live shells, omitting zero
representations unless stated. This includes the change of
high columns of Section~\ref{subsec:common}. Different colors
imply distinct final blocks. A direct pair has
at most one low position, a source is alone, and all positions
considered in a shell inherit one color. Thus different colors
have disjoint sets of original coordinates, since substitutions
stay within blocks. Disjointness alone does not imply independence.

\begin{lemma}[Change of coordinates]\label{lem:motion}
In two states $s\le t$ of S, take a position $z$ of level
$f_z\le k$ still available at $t$. If it is a tree position,
its cut function at $t$, up to a constant, is its function at $s$
plus a sum of functions at $s$ of live tree positions in blocks
used between $s$ and $t$, at levels at most $f_z$. For a nontree
position the corresponding assertion holds for path indicators
on the common surviving tree edges.
\end{lemma}
\begin{proof}
Write $K'_s$ for the alternating form of the tree at $s$ on the
fixed set of all edge labels. The vector $(1+K'_s)s_z$, with $1$
the identity matrix, is a cut vector or a cycle vector. Its
restriction to the tree or the cotree, respectively, determines
it uniquely. For the cumulative changed labels and spent sources
$U_t$ use $N=K^*[U_t\cup T_*]$ and the external column $l_z$
in the proof of Lemma~\ref{lem:probes}. This column vanishes
below level
$\ell-f_z$, and the root inverse bound gives
$(N^{-1})_{ux}=0$ for $f_u+f_x>\ell$. Hence $v=N^{-1}l_z$
is supported at levels at most $f_z$. It is on the side of
$z$ by bipartiteness. Extend $v$ by zero outside the exchange.
Since $l_z$ vanishes on tips, \eqref{eq:tip-id} gives
$w'=\sum_x v_xs_x=v^0$, supported on $U_t$. Eliminating the
auxiliary pairs as in Lemma~\ref{lem:probes} gives
$K_0[U_t]w'[U_t]=(K_0s_z)[U_t]$, since the block of $z$ is
untouched. Consequently
\[
                   (1+K'_t)s_z=(1+K_0)(s_z+w').
\]
To verify this, the two sides belong to the same cut or cycle
space on the graph. Restrict to the tree at $t$ for a cut, or
the cotree for a cycle. On unchanged labels the right hand side
there equals $s_z$, since $w'$ is supported on $U_t$ and
$K_0(s_z+w')$ lies on the opposite old side. At labels entering
the defining side the latter vector vanishes by the reduced
equation, and $s_z+w'$ vanishes by its old side. This gives
the required restriction.

Now restrict instead to the defining side at $s$. Labels
entering that side by $s$ persist to $t$ under S and have zero
value on this vector. On labels of the original defining side
still there at $s$ the value is $s_z+w'$. Group
$w'=\sum_x v_xs_x$ by final block. Each group is supported
in its own block. A block unused through $t$ thus contributes
zero, since $w'$ is supported on $U_t$. In a block used by $s$
we have $U_t=U_s$ locally, and all the old defining labels
of this set have left that side. For a block used after $s$
and by $t$, the full group survives the restriction.

Expand this last description in the fundamental vectors at $s$.
Every contributing position of level at most $k$ is a source or
a scanned position, since tips and retirees represent zero, and
pending entrances have levels greater than $k$. The sources and
low direct positions used in a success were live just before it.
For a used shell its first step was live, hence so were all its
low exits. By Lemma~\ref{lem:progress} these rows were live at
$s$. In the cut case equality on all edges gives equality of
vertex bits up to a constant since the graph contains a spanning
tree. In the cycle case read the identity on the common tree
edges. This proves
the claim.
\end{proof}

In particular, across distinct surviving blocks a physical contact
with level sum below $\ell$ is zero. Initially this follows from
the prices. For later trees expand the lower position by
Lemma~\ref{lem:motion}, using the initial contact rule for each
position of no greater level. At level sum $\ell$ the actual entry
for an ordinary contact between distinct blocks is given by the
current tree.

\paragraph{The two heads of a difference.}
Record, for this proof, the scan position which first reached each
entrance unit in \textsc{Grow}. If both positions of a pair are reached
together, record the same position for both before the immediate insertion.
A pending entrance always carries one unit and its predecessor
is the recorded position. Indeed an ordinary discovery starts this
rule. In a fresh insertion the two entrances touched by the anchor
have that anchor as predecessor, the new bud inherits a unit and
this same predecessor, and the old entrances cease to be pending.
A reuse keeps the predecessor of the surviving entrance. Thus
the two units of every difference on the scan list have a
common recorded position, called their anchor here. This
also holds for a difference obtained by telescoping a segment
as in Section~\ref{subsec:common}, since consecutive differences
share a unit. Splicing a tip may redirect a predecessor of
a labeled position. It changes neither the recorded anchor
nor the level of that predecessor.

For $s_z=\mathbf e_g+\mathbf e_h$ let $b_z$ be the level of this
common position. An occurrence of either unit in a scanned label
has level greater than $b_z$. At birth this follows from the
discovery level or from the turning rule for \textsc{Join}. In the latter
case the new level and the old predecessor level sum to the date
of insertion. The tip spliced into the predecessor chain has that
same predecessor level. Thus a scanned occurrence inside a shell
of date $D$ has level at most $D-b_z$, also after further unions.
All terms of a telescoping segment have the same level.
Consequently $b_z<f_z$ and $b_z+f_z\le\ell-2$.
Before discovery no opposite scan position of level below $b_z$
could meet either unit. Such a position completed its scan
while the input pair was unseen, so \eqref{eq:ext} reads its
physical contact with that unit. Its representation never
changes, since the two heads at an insertion were either
unseen or unlabeled entrances before their discovery or merger.
Later additions to the scan list have level greater than $b_z$.
Thus below $b_z$ no position on the same side uses either unit
and no opposite position reads either unit. The latter assertion
persists by Lemma~\ref{lem:motion}, since it adds terms of no
greater level. In particular, when $g,h$ are tree edges they
are free through $b_z-1$ in the terminology below.

Let $G_g,G_h$ be the sets of level-$b_z$ live ordinary rows
in physical contact with $g,h$, respectively. We claim
\begin{equation}\tag{H2}\label{eq:witness}
 G_g\cap G_h\ne\varnothing,\qquad
             \chi_{b_z}(G_g)=\chi_{b_z}(G_h)=\gamma(z).
\end{equation}
Let $H$ be the containing maximal shell. The two original
units lie in $H$. The lists $D(g),D(h)$ consist of scanned
positions there, possibly ending in the outside bud $b_H$.
Each difference on either list has both units assigned to
the same recorded position as $g,h$, since a move follows
a shared unit. The same assignment holds for the last unit.
Each scanned term thus has level at most
$D_H-b_z\le\ell-2-b_z$.
We now show that $p_H\le b_z$. When the anchor is outside
the final block it reads each original unit $g,h$ in the
initial tree, since it discovered the unit while its input pair
was unseen. No scanned term of either expansion can supply this
contact, by the strict level inequality. The bud must therefore
occur in both lists. Its pending unit has the same recorded
predecessor, giving $p_H=b_z$. When the anchor is inside,
$p_H<b_z$ by Lemma~\ref{lem:triangular}.

If $p_H<b_z$, the bud occurs in neither list, and any
position at $b_z$ reading one of the units is
therefore in $H$, by the strict contact bound across blocks.
The original anchor reads both and is in $H$. It is a low
scanned position since $b_z<f_z$ and $b_z+f_z\le\ell-2$
imply $b_z\le k-1$. Its representation was fixed when it
discovered the two units, and the shell is live.
Changes of tree add only terms from other blocks of levels
at most $b_z$, with zero contact to both units by the same
expansion. The live low exits of $H$ all have the
required color.

If $p_H=b_z$ there is no ordinary low row of $H$ at or below
that level. Initially, for any external row at level at most
$b_z$, contact with either head equals contact with the bud,
since all other terms of both expansions vanish against the row.
At a later date the same equalities hold by
Lemma~\ref{lem:motion}. Indeed the added terms at the initial
date have levels at most $b_z$ and come from blocks other than
$H$. Hence $G_g=G_h$ is exactly the live support of the first
entrance. It is nonempty because the shell is live, and its
assigned color is $\gamma(z)$. This proves \eqref{eq:witness}.

Call members of the intersection common witnesses. If all common
witnesses have one color, that is $\gamma(z)$, since a multicolored
support in \eqref{eq:witness} forces equality of the two supports.
Thus whenever $\gamma(z)\ne C$, some common witness has color
different from $C$.

\subsection{Four endpoints on the tree}\label{subsec:four}

Call a tree edge \emph{free through $a$} if no live ordinary tree
row of level at most $a$ uses it and no live ordinary nontree
row through that level touches it. All edges are free through
negative levels. If $x$ is not in the representation of a tree
position $u$, denote the common value of $\delta_u$ at its ends by
$\delta_u(x)$. Let $\Pi_a$ be the partition of vertices by all
bits $\delta_u$ of live ordinary tree rows up to level $a$.
Write $\Pi_a^{-C}$ when omitting the rows of a given true color
$C$. The notation includes the option to omit none. A free edge
has a well-defined part. If two such edges $x,z$ are first
distinguished at level $d$, put
\[
 \Delta_d(x,z)=\{u:\ u\text{ a live ordinary tree row},\
                 f_u=d,\ \delta_u(x)\ne\delta_u(z)\}.
\]

Fix a live ordinary nontree row $y$ at level $i\le k$. For an
empty or single-edge representation take the empty family or the
single path, respectively. For a two-edge representation $g,h$
put $b=b_y$ and retain all four endpoint occurrences $Q_4$.
A \emph{split} here is the unordered bipartition by a nonconstant
bit on these occurrences. We count two occurrences at the same
vertex separately, although every bit agrees on them.

Let $d$ be the first level at which a live ordinary tree row is
nonconstant on $Q_4$. By \eqref{eq:witness} we have $d\le b<i$,
since a common witness at $b$ separates the ends of each of $g,h$.
If $d<b$, no row at $d$ touches either edge, so the only split
there separates $g$ from $h$. If $d=b$, a common witness gives
a split into two pairs. Choose any split into two pairs at the
first level $d$, and join the two ends within each part. Call the
resulting tree paths the auxiliary paths. A path of length zero
is allowed. Their symmetric difference is always the physical path
indicator of $y$.

\begin{lemma}[Four endpoints]\label{lem:four}
For every allowed choice above, the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item An edge free through $i-1$ lies on at most one auxiliary path.
\item Suppose a tree position $A$ satisfies $f_A\le\ell-i$ and
$\gamma(A)\ne\gamma(y)$. If its physical contact with $y$ is zero,
each auxiliary path contains an even number of edges of $s_A$.
\item Suppose two edges $x,z$ free through $i-1$ both touch $y$.
If they lie on different auxiliary paths, $\Pi_{i-1}$ distinguishes
them. Whether on the same path or not, let $r<i$ be their first
distinguishing level, if any. This level refers to $x,z$ and
need not be the first split level of the four occurrences. Then
\begin{equation}\tag{H3}\label{eq:first-color}
                        \chi_r(\Delta_r(x,z))=\gamma(y).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We induct on the nontree level $i$. First we derive a
localization property through level $i-1$ from the three
assertions at earlier nontree levels. We then prove (i) and
all cases of (ii) except $b_A=i$ for every row at $i$. Next
we prove (iii) for all these rows, and only then use (iii)
at the same level to finish (ii).

The localization property is as follows. If two vertices belong
to one part of $\Pi_a^{-C}$, every edge free through $a$ on
their connecting path lies in that part. We allow $C$ to be
absent, in which case no row is omitted.

\paragraph{Localization from the lower nontree levels.}
For $a\le i-1$ prove localization by induction on $a$,
using (i)--(iii) only at nontree levels below $i$. For $a<0$
there is a single part. Suppose a tree row $B$ of level at
most $a$, not excluded, distinguishes a free edge $x$ from
both ends of the path. On each side of $x$ the bit of $B$
must change at least once. Thus $B$ has two edges $e,f$ in
the order $e,x,f$. Put $r=b_B<f_B$. Both $e,f$ are free
through $r-1$ by the facts preceding \eqref{eq:witness}. The
two path ends agree through $r-1$ with the same exclusion, so
earlier localization puts $e,f$ in the same part of
$\Pi_{r-1}^{-C}$. There is a common witness $w'$ at $r$ with
color different from $C$. If the two edges lay on different
auxiliary paths of $w'$, assertion (iii) below level $i$ would
give a first distinguishing level below $r$ whose distinguishing
set has assigned color $\gamma(w')$. But all its members would
have to be excluded, forcing assigned color $C$ if an exclusion
is in effect, and ruling out a distinction otherwise. Hence one
path of $w'$ contains $e,f$ and therefore $x$. By (i) at $r$
the edge $x$ cannot be on a second path, so it touches $w'$,
contradicting freedom through $a$. This proves
localization through $i-1$. The initial tree rows are single
units, for which the obstruction needs two edges and cannot occur.

\paragraph{Crossing splits.}
Two bits cross on a terminal set if all four pairs of values
occur. In particular two different splits of four occurrences
into pairs cross. Call an edge active here if its cut is
nonconstant on the terminals, or equivalently if the edge is
in their minimal subtree $R$. For distinct tree edges $x,y$
and a vertex $v$ we have
\[
   \delta_x(v)=\delta_x(y) \quad\text{or}\quad
   \delta_y(v)=\delta_y(x).
\]
Indeed the two components away from the other edge are disjoint.

We use a consequence for two disjoint supports $A,B$ of size
at most two whose bits cross. After possibly interchanging them,
$B$ consists of two active edges $e,f$ with
$\delta_A(e)\ne\delta_A(f)$. To prove this, first suppose no
active edge of either support separates two active edges of the
other. Form a reference bit for $A$ by adding the constant bits
of its inactive edges and the bits of its active edges at an
active edge of $B$. The choice of this edge is immaterial. Do
the same for $B$. A terminal opposite both reference bits lies
on the far sides of some active $x\in A$ and $y\in B$ as viewed
from each other. This contradicts the preceding alternative.

Thus some $x\in A$ separates active $e,f\in B$, say.
If $\delta_A(e)=\delta_A(f)$, both edges of $A$ must separate
$e,f$. A terminal with $\delta_B(v)\ne\delta_B(x)$ is beyond
$e$ or $f$ as viewed from $x$. In either case
$\delta_A(v)=\delta_A(e)=\delta_A(f)$, contradicting crossing.
This proves the consequence. In particular exactly one edge of
$A$ lies between $e$ and $f$.

Return to $Q_4$ and its first distinguishing level $d$. We claim
that if two tree positions $A,B$ of levels at most $\ell-i$
give crossing splits, and each two-edge one has anchor level
less than $d$, then they have the same color. If the colors
differ their supports are disjoint. Apply the consequence just
proved, using the names $e,x,f$ as above.

Put $r=b_B<d$. The edges $e,f$ are free through $r-1$.
All four terminals agree through $r-1$, and each active edge
lies on a path between terminals. Thus localization puts $e,f$
in the same part of $\Pi_{r-1}$. Every common witness of $B$
touches both. By (iii) at level $r$ the edges $e,f$ lie on
one auxiliary path of the witness. This path contains $x$.
Choose a witness $w'$ of color $W\ne\gamma(A)$.
Since $r+f_A<\ell$, it has zero physical contact with $A$.
By (ii) at $r$, that path also passes the other edge $z$ of
$A$, possibly outside $R$. Since $x$ is the unique edge of $A$
between $e$ and $f$, we can interchange $e,f$ to obtain the
order $e,x,f,z$ along this path.

Put $u=b_A<d$. For every live tree row through $u-1$ of color
other than $W$, its contact with $w'$ is zero by the strict
level bound. Thus (ii) at $r$ puts the ends of this path of
$w'$ in one part of $\Pi_{u-1}^{-W}$. The edges $x,z$ are free
through $u-1$, so localization puts both in that same part.
If $\Pi_{u-1}$ distinguishes them, the first distinction uses
only color $W$. Applying (iii) at $u$ to every common witness
of $A$ forces all those witnesses to have color $W$. This
contradicts \eqref{eq:witness} since $W\ne\gamma(A)$.

Hence every common witness of $A$ has a path through $x,z$,
again by (iii). Such a path contains the intervening $f$.
If $r<u$, then $x$ is free through $r$ yet lies on one path of
a level-$r$ witness of $B$. By (i) it cannot lie on both paths,
so it touches this witness, a contradiction. If $u<r$, use
$f$ and a witness of $A$ instead. Thus $u=r$.

Now (i) implies that every common witness of $B$ touches $x$,
and every one of $A$ touches $f$. In the notation of
\eqref{eq:witness},
\[
 G_e\cap G_f\subseteq G_x,\qquad G_x\cap G_z\subseteq G_f .
\]
If $G_e$ is multicolored, \eqref{eq:witness} gives $G_e=G_f$.
Thus $G_x$ is multicolored too, giving $G_x=G_z$ and then
equality of all four sets. The argument also works starting
from any multicolored set. Otherwise both pairs of sets are
monochromatic with a nonempty overlap. In either case the
colors agree, proving the claim.

\paragraph{Where a free edge can lie.}
Let $D$ consist of the level-$d$ live ordinary tree rows that
are nonconstant on $Q_4$. A free edge through $d$ cannot lie
between two active edges of a level-$d$ row. Indeed those two
edges are in the same part just below their anchor level by
localization. A common witness therefore has one path containing
both and would touch the intervening free edge by (i).

Consequently, if a support of one or two edges free through
$d$ crosses the split of $A\in D$, the separation proved above
must be by a support edge of $A$. The reverse alternative would
put a free edge between two active edges of $A$. Thus the
free support consists of two active edges $x,z$ with
$\delta_A(x)\ne\delta_A(z)$. In particular a single such free
edge cannot cross the split. Localization puts
$x,z$ together through $d-1$. Any level-$d$ position constant on
$Q_4$ also takes its constant value at each of $x,z$. Indeed
take a path joining terminals that uses the given edge. A different
value there would require two support edges along this path with
the free edge between them, which we have just ruled out.
It follows that $\varnothing\ne\Delta_d(x,z)\subseteq D$.
If all members of $D$ give the same split, repeating the
crossing argument with each of them gives $\Delta_d(x,z)=D$.

\paragraph{Color of the first distinction.}
We show
\begin{equation}\tag{H4}\label{eq:first-set}
                         \chi_d(D)=\gamma(y).
\end{equation}
Moreover, if there are two different splits into pairs at $d$
or a split isolating one terminal, every member of $D$ has
color $\gamma(y)$.

When $d=b$, members of $G_g\cap G_h$ split each nontree edge.
Members of $G_g\triangle G_h$ isolate one terminal. The rest
of $D$ separate $g$ from $h$. If a singleton split occurs,
$G_g\ne G_h$, so \eqref{eq:witness} gives color $\gamma(y)$ to
every row of their union. A split separating $g$ from $h$
crosses that of a common witness, giving it this same color
by the crossing claim. Here every two-edge row at $d$ has
anchor level below $d$, as required. In the absence of a
singleton, two different splits into pairs likewise identify
all the colors in $D$ by crossing. This common color is
$\gamma(y)$ by \eqref{eq:witness}. With just one split and no
singleton, $D=G_g=G_h$, again proving the assertions at $d=b$.

When $d<b$, every member of $D$ separates $g$ from $h$.
Any common witness $A$ at $b$ crosses this split.
If it is a singleton representation or $b_A<d$,
the crossing claim identifies its color with each color in $D$.
Otherwise $A$ has two edges $x,z$ with $b_A>d$.
Equality is excluded since $b_A,d$ are levels on opposite sides.
Both edges are free through $d$, so $\Delta_d(x,z)=D$ by the
preceding paragraph. Every common witness of $A$ has color
$\chi_d(D)$ by (iii) at $b_A<i$, and hence $A$ has that color
by \eqref{eq:witness}. Thus all common witnesses of $y$ have
color $\chi_d(D)$, proving \eqref{eq:first-set}.

\paragraph{Completion of the induction.}
Let $P$ be the chosen split. An edge on both auxiliary paths
would split the terminals into pairs crossing $P$. This is
impossible for a free edge through $i-1$, proving (i).
Failure of (ii) also gives a split by $A$ crossing $P$.
For a single edge or for $b_A<d$, the crossing claim identifies
the color of $A$ with that of each row giving $P$. This forces
$\gamma(A)=\gamma(y)$. Indeed, if all of $D$ give $P$, apply
\eqref{eq:first-set} to this monochromatic set. Otherwise we
already know that every member of $D$ has color $\gamma(y)$.
Again $b_A=d$ is impossible because the levels have opposite
parity. For $d<b_A<i$ the two edges $x,z$ of $A$ are free through $d$.
The preceding observations give
$\chi_d(\Delta_d(x,z))=\gamma(y)$, whether $\Delta_d=D$ or the
members of $D$ all have this color. Applying (iii) to the common
witnesses of $A$ and then \eqref{eq:witness} gives the same
contradiction. For $b_A>i$ both edges are free through $i$ and
by (i) cannot lie on either path, since they do not touch $y$.
Reserve the case $b_A=i$ for the last step. With at most one
auxiliary path (i) and (ii) already hold.

For (iii), if $x,z$ touch $y$ on different auxiliary paths,
each is on exactly one path by (i). Their sum separates the
ends of both paths, hence crosses $P$. Thus the first distinction
is at $d$. Since $\varnothing\ne\Delta_d(x,z)\subseteq D$,
with equality unless all members of $D$ have color $\gamma(y)$,
\eqref{eq:first-set} gives (iii). If the edges lie on one
path, every live tree row of level less than $i$ and color
different from $\gamma(y)$ has zero physical contact with
$y$ by the strict level bound. Apply the cases of (ii) already
proved to these rows. The path ends lie in one part of
$\Pi_{i-1}^{-\gamma(y)}$, and localization puts both edges
in that part. A first distinction must use only $\gamma(y)$.
This also works with just one auxiliary path.

Finally, if (ii) fails with $b_A=i$, then (i) puts the two edges
of $A$ on different auxiliary paths of $y$, both touching $y$.
By (iii) just proved, they have a first distinction with color
$\gamma(y)$. Applying the same (iii) to each common witness of
$A$ gives it this color. Equation~\eqref{eq:witness} again
contradicts the distinct colors. The induction is complete.
\end{proof}

\subsection{One repair per row}\label{subsec:repair}

The implementation does not compute $\Pi_a$ or the first
distinguishing level. For a two-edge row $y$ it keeps a
pairing of the four occurrences, initially along $g,h$.
The stored pairing need not be one of the splits allowed in
Lemma~\ref{lem:four}. Once the row is proved live, each of
the following observations permits a repair.
\begin{enumerate}
\item An edge free through $i-1$ traverses both current paths.
\item For some tree position $A$ with $f_A\le\ell-i$,
$\gamma(A)\ne\gamma(y)$ and zero physical contact with $y$,
each of the two stored paths contains an odd number of edges
of $s_A$.
\item Two edges free through $i-1$ both touch the row and lie
on different current paths. Another live ordinary row at $i$
of different true color touches both.
\end{enumerate}
The tested bit is respectively the single edge cut, the bit
of the position, or the sum of the two edge cuts. In every
case it separates the ends of both stored paths. Thus equality
of its values defines a pairing $P'$ different from the stored
one. We claim that $P'$ is the unique split into pairs at the
first distinguishing level $d$.

Indeed, consider any allowed split $P$ there. If $P\ne P'$,
each pair of $P$ has opposite tested bits, since these are
distinct bipartitions into pairs. In the first two cases this
violates (i) or (ii), respectively, on the auxiliary paths
defined by $P$. In case 3 each of the two edges touches $y$,
so it lies on exactly one of the two paths for $P$. The odd
parity of the sum on both paths puts them on different paths.
By (iii) the edges have a first distinction below $i$ with
assigned color $\gamma(y)$. But the same two edges touch the
other live row at $i$. The last assertion of (iii) for that row
applies even if they are on one path of the other row. The set
of distinguishing tree rows is the same, so the two true colors
agree, a contradiction. An allowed split exists. The claim
follows, and we switch the stored edges to $P'$.

At the first repair $d=b_y$, since for $d<b_y$ the original
pairing would be allowed. Both original edges cross the tested
bit, so comparing the bits at their first ends chooses the new
pairing. This comparison uses the current tour ranks as in
\eqref{eq:tour}. Record the following invariant at the date
of repair. Below $d$ every live ordinary tree row is
constant on $Q_4$. Through $d$ each such row of even parity on
$Q_4$ is constant on each pair of $P'$. This follows from
uniqueness, since a nonconstant even bit on four occurrences
gives a split into pairs.

Consider any later state where $y$ is still live. Its shell is
untouched, and $Q_4$ and $b_y$ have not changed. For a live
ordinary tree row of level $a\le d$, apply
Lemmas~\ref{lem:motion} and~\ref{lem:progress} from the date
of repair. Up to a constant its bit is that of the same old
live row plus bits of old live rows of levels at most $a$ from
blocks used in the meantime. Each added row is from a different
block from $y$ and therefore has even parity on $Q_4$, since
$d+i<\ell$. Hence its bit is constant on each repaired pair.
If the new row has even parity, so does the old row to which the
sum was added. This proves the invariant at the new date,
including constancy below $d$.

By \eqref{eq:witness} a common witness for $y$ at $b_y=d$
still exists. Its bit is nonconstant and even on $Q_4$, so
it gives $P'$. Thus the stored split is still allowed, making
a second repair impossible. This argument needs no identification
of true colors between the two dates. A row which has ceased
to be live cannot pass the tests authorizing a repair.

\subsection{Implementing the tests}\label{subsec:short-tests}

\begin{proof}[Proof of Proposition~\ref{prop:short}]
Use the pending sets of Section~\ref{sec:compare}. Call their
colors \emph{known} colors. Distinct known colors of live rows
can represent the same true color. Conversely a known color
among live ordinary rows has only one true color, by the
equality or support certificate and \eqref{eq:directions}.
Indeed omitted rows in the unused table are either dead or
zero on all remaining columns. Restoring them cannot supply
a new live witness for a minor. We verify the true-color
hypotheses before each repair.

On the nontree row side the crossing structure returns an auxiliary
edge. Absence certifies a zero on every eligible row. On a hit,
read the physical contact itself. A zero contact requires a
two-edge row with both auxiliary edges crossing, since their
crossing bits sum to zero. The following rules ensure that each
false hit used by the comparison makes progress. The dictionaries for low private
entrances are queried separately, as in Section~\ref{sec:walk}.

\paragraph{Column types.}
In the nontree row search at depth $i$, a direct column or
the first entrance of a shell is a single tree edge free through
$i-1$. This includes either slot of an undiscovered central
pair on the tree side. Indeed its level is $\ell-i$, so earlier
external contacts vanish by price and Lemma~\ref{lem:motion},
and outside blocks cannot use its unit. Its own block has no
available lower row through $i-1$. For a first bud the tip level
is $i$, so the low exits start at $i+1$. For a direct column
the paired position is at $i+1$, or is central. Call these
columns single.
A high private entrance has support on one known color of the
preceding low exits, if any. A high exit $A$ can only be compared
with a forced entrance $d$ as in Section~\ref{sec:forced}.
Indeed under S the shell is untouched, and
$f_A=\ell-i\le\ell-2-p_H$ implies $p_H<i$. Exclude the known
color of the support of $d$ in searching $A$. Every ordinary
row of this level in the same shell is a low exit linked to
$d$, so every pending one has the excluded color. If the
support is empty, first eliminate $d$. Thus on ordinary rows
eligible for a single column or a high exit the physical test
gives the actual entry. For $d$ itself use its private links.

\paragraph{Auxiliary descents.}
To prove liveness of an ordinary row, search for a nonzero entry
of its incoming column on pending rows and recurse on the row
found, ending at an unused source. An empty support entails a
deletion. Each successful return certifies liveness by the first
equivalence of \eqref{eq:directions}. To prove independence of
two ordinary rows of distinct known colors, compare their
incoming columns by Section~\ref{sec:compare}. A successful
descent uses the second equivalence, thus certifying distinct
true colors. The incoming columns of these ordinary rows are
single or private entrances, supported only on ordinary rows.
This avoids any appeal within such a descent to a forced
comparison whose proof needs an unbroken chain from the center.
A success in an auxiliary descent performs no pivot.

\paragraph{Single and private columns.}
On a false hit for a single column, including when a known color
is excluded, test the row for liveness. Failure gives a deletion
or merge and success permits repair 1 in Section~\ref{subsec:repair}.
With a private column use the support-color query. For two private
columns the dictionaries suffice. With a single column use the
rule just given. With a high exit $A$, compare a falsely returned
ordinary row $y$ with any pending row $u$ in the support of $d$.
The two known colors differ. Failure makes progress. Success
proves $y$ live and the shell of $u$ live, with
$\gamma(y)\ne\gamma(u)=\gamma(A)$. Repair 2 is valid. With a
genuine hit use it together with a supporting row of $d$. With
no hit apply Section~\ref{sec:forced}.

\paragraph{Two single columns.}
Obtain a nonzero row for each of $x,z$ or eliminate a zero column.
If the rows have the same known color, search both columns outside
it. Absence gives a common-support certificate. On a hit replace
the row for that column. We now have two rows of distinct known
colors. They give a nonsingular minor unless both are $(1,1)$.
In this last case request an auxiliary edge crossing $x+z$.
\begin{itemize}
\item If none exists, the two columns agree on pending rows.
\item For a row of type $(1,0)$ or $(0,1)$ use it with a previous
row of a different known color.
\item For $(0,0)$ each of $x,z$ traverses both paths or neither.
Since their sum crosses a path, exactly one traverses both.
If $x$ separates the ends of the returned auxiliary edge,
treat this as a false hit for $x$. Otherwise use $z$.
\item For $(1,1)$ each edge traverses one path. Their sum
crosses a path only if these paths are different. Compare
the returned row with a previous row of a different known color,
which exists since the previous two have distinct known colors.
Failure gives a deletion or merge. Success certifies the two
distinct true colors needed for repair 3.
\end{itemize}
The checked implementation issues all five searches before
deciding. Both searches with an exclusion use the color field
of the first reply. A false hit in any of the four single-column
searches has priority and starts a liveness test. The sum reply
is used only for two chosen rows of type $(1,1)$ with different
known colors.

On the tree row side the physical searches are exact by
Section~\ref{subsec:crossing}. All individual entries, including
those for realization, use \eqref{eq:surviving} with the
private-link conventions. In particular no same-shell
exclusion is inferred from the geometric value alone.

\paragraph{Total work.}
When a deletion, merge or repair interrupts a descent, discard
all suspended calls and retry the current central record.
The cursor advances only at a definitive rejection or a success.
A repair alone does not reject a record. There are
$O(m)$ such changes by the certificate accounting and the
one-repair property. A successful auxiliary descent immediately
gives a repair. Entering even a nested auxiliary descent moves
to the next lower level. Thus between interruptions, final
rejections or successes there are $O(\ell)$ levels and a
bounded number of searches per level. With $O(m)$ central
records this gives $O(m\ell)$ searches.
The sets of original pairs used by the successive gains under S
are disjoint. Maintaining the tour descriptions takes
$\widetilde O(m)$ time in total. Each row changes its known
color at most $O(w)$ times by the doubling argument in
Section~\ref{sec:compare}, is deleted at most once and needs
at most one repair. Hence $Z=\widetilde O(m)$ in
Section~\ref{subsec:crossing}. Each selected step needs at most
one realization scan, and steps used in different successes
belong to different shells.
There are at most $m/\ell$ successes by disjointness, so preparing
fixed contacts as in Section~\ref{subsec:fixed} adds at most
$O(m\ell w)$. This proves \eqref{eq:H1}.
\end{proof}
\section{Synchronized search in a graphic representation}\label{sec:search}

We now implement the search itself.  Its output includes the ordered
history, since a phase can need the labels even when the search returns
no augmentation.  All bounds in this section refer to the reduced
instance.  Put $w=\lceil\log_2(2n)\rceil$ and
$s=1+\lceil\log_2 w\rceil$, so that $\log(2m)=O(w)$.
Use the scalar operations of Section~\ref{sec:intro}. Tables shared
between queries are constructed within the time bound.

\begin{theorem}[Cost of a search]\label{thm:search}
Starting from a feasible set, the first $r_0$ rounds of
Algorithm~\ref{alg:round}, stopping sooner on a return, can be performed deterministically
in time
\begin{equation*}
                   O\bigl(mw+(1+r_0)n^{1/4}\bigr).
                   \tag{U1}\label{eq:U1}
\end{equation*}
More precisely, $r_0$ on the right can be replaced by the
number of rounds entered, including any round interrupted by
a hit. The structures built before the first round are independent
of the requested limit. We use this bound for $r_0=O(n)$.
The result has the same discoveries,
ordered labels, block changes and first contact between trees as the
ordered scan of~\cite[Section~5]{M}.  The search returns the selected
input pairs on a hit.  Its history represents the table by the initial
tree and the recorded changes.
\end{theorem}

\subsection{What has to be reported}\label{subsec:physical}

Complete the current forest to a tree $T$ by joining a new vertex to
one vertex of each component.  The new edges are the roots of the
search.  On the tree side a unit is a tree edge.  A unit $uv$ on the
other side gives the indicator of $T[u,v]$.  Indeed, in the reduced
incidence matrix over $\mathbb F_2$ the sum of the columns on this
path is the column of $uv$.  For a tree edge $e$ let $I_e$ be the
preorder interval below it.  Path membership is the sum modulo two of
the two endpoint tests against $I_e$.

The completion and all these intervals take $O(n+m)$ time.
Link the two incidences of every selected edge into adjacency
lists. Try the vertices in decreasing order. At each unseen
vertex start a depth-first traversal, even for an isolated
vertex. Attach a source there. Number vertices on entry.
On exit store the interval from the entry number up to but
excluding the next free number. Record it on the parent edge
or, for a traversal root, on its source. There are at most
$n$ root tests, $4m$ incidences to consume and $n$ vertices
to close. These are constant-time steps with a stack.
A final pass records the two endpoint ranks of each unselected
edge. List the sources by increasing root index.

This chooses the largest vertex in each component at a fresh
search. Equivalently insert only the pairs in $J$ by the rule
of \cite[Section~4.1]{M}, starting with all singleton columns.
In the coordinates given by component sums, the new pair
joins two disjoint pairs of components or joins three components
in a path, since $V(J)$ is a forest. In the latter case the
nonzero rows are $(1,0),(1,1),(0,1)$, any two independent.
Taking the first nonzero row and then the first independent
row removes the smaller index in each disjoint pair or the two
smallest among the three. Thus the largest index survives in
each new component. The examples above specify their own allowed
attachments. Within a batch keep the surviving sources in place.

We recall the order of Section~\ref{sec:frozen}, from
\cite[Sections~5 and~9]{M} and the forest and order properties
of~\cite[Sections~4.3--4.5]{HI}.
Use $f_x=a(x)$ for the level of a scan position $x$ and order scan
positions by the key $(f_x,\text{insertion number})$.  Tips and
retired names are omitted.  The scan lists only grow.  Even levels
are on the tree side, odd levels on the other side.  Call round $i$
day $D=2i+1$.
\begin{enumerate}
\item In Grow, scan level $i$ in order.  For each position discover
the as yet undiscovered pairs it touches, in order of first input
endpoint touched.  Test both endpoints on discovery, and do the
immediate insertion if both are touched.
\item In Join, process contacts $xy$ with $f_x+f_y=D$ and $f_x>f_y$,
in increasing order of the key of $x$ and then that of $y$.  Ignore
contacts within a block.  At a contact between distinct blocks,
return if the trees differ.  Otherwise perform the prescribed blossom
operation.  This makes the two blocks part of one block.  A scan
position created in Grow has level $i+1$.  A new one created at $x$
in Join has level at least $f_x$, and follows $x$ in case of equality.
\end{enumerate}

For use across distinct blocks, keep the vectors $s_x$ of
\eqref{eq:ext} on the original units of their respective sides.
Initially use the corresponding unit. At a fresh insertion the
anchor touches just two inside entrances $g,g'$ on the opposite
side. Use the two newly discovered
endpoints in the immediate case.  If $b,t$ are the bud and the tip,
the simultaneous change over $\mathbb F_2$ is
\[
     s_b\gets s_g,\qquad s_{g'}\gets s_g+s_{g'},\qquad s_g,s_t\gets0 .
\]
The two inside entrances are identified in~\cite[Section~9.2]{M}.
The change follows from the rank-one correction across the boundary
in~\cite[Eq.~(5.1)]{M}. The two old vectors are distinct units.
A pending entrance is either an original entrance or a bud which
inherited its unit. The inheritance stays inside the merged
block. Thus units from different old blocks are distinct, as
are the two newly discovered endpoints in the immediate case.
The sum gets a label, the other old name retires and the new
pending bud again has one unit. An inheritance without an
insertion changes no vector.  Thus a position, once on a scan list,
has a fixed representation of size at most two.  In these assertions
the immediate insertion is completed before registering the new scan
position.

Call the value given by the two representations and the initial
path matrix the \emph{physical contact}, even for positions which
have become internal.  We use the value as a table entry only across
distinct blocks.  A tree-side position has the form $t=(e,f)$,
padding by an unused dummy edge if necessary.  The other position
$q$ gives the symmetric difference $W$ of at most two paths.  They
have physical contact precisely when
\[
                [e\in W]\mathbin{\oplus}[f\in W]=1 .
\]
The dummy edge belongs to no such path.

\begin{lemma}[No new contact in the past]\label{lem:past}
If a scan position $x$ is created on day $D$, an earlier scan position
$y$ with $f_x+f_y<D$ has physical contact zero with $x$, including
when they now belong to the same block.
\end{lemma}
\begin{proof}
Write $D=2i+1$.  At a discovery $f_x=i+1$, and both endpoints of
the new pair were still undiscovered.  Each had zero physical
contact with any position of level less than $i$, by the Grow
invariant.  This remains true of their sum.

For Join let $z$ be a pending entrance just before the update, and
write $\rho(z)$ for its predecessor.  If an old scan position $y$
has physical contact with $z$, then
\[
                         f_{\rho(z)}\le f_y .
\]
Across blocks this follows from the predecessor inequality
of~\cite[Section~5]{M}, since the contact is an actual edge.
Within the block of $z$ the same inequality holds for \emph{all}
labels $y$.  Indeed the predecessor of the entrance precedes the
labels in its block by ancestry.  At an ordinary discovery the lower
label is a level higher.  At a fresh insertion the anchor precedes
the labels in the absorbed blocks and has the level of its new tip.
A reuse retains the entrance of the common block and absorbs only
descendants. The pending entrances labeled in Join receive
levels greater than $i$, whereas the predecessor of the
resulting block's entrance has level at most $i$ by ancestry
on the lower path.

The new $x$ comes from such a pending entrance, with
$f_{\rho(x)}=D-f_x$ in the old tree.  If the code is a sum, both
entrances in the sum had this same predecessor.  Thus $f_y<D-f_x$
makes both terms zero.  All older scan positions retain their codes.
\end{proof}

\paragraph{Forest operations.}
There are at most $n$ roots and $2m$ input names.  An immediate
insertion accompanies a discovery, so there are at most $m$ such
insertions.  Each other insertion coalesces at least two blocks,
and at most $n+m$ blocks arise from roots and discoveries together.
Each insertion creates two names.  Thus there are at most $3n+6m$
names, which is $O(m)$ by reduction.  Move the smaller
member list into the larger at a block union and keep the logical
entrance separately.  Each move doubles the size of the containing
list, so all block lookups can be made in constant time with $O(mw)$
total work.

We implement the parent jumps of~\cite[Section~9.1]{M}.
At a position record its current block and jump to the
predecessor of the block entrance, repeating a root if reached.
This traces the contracted path in reverse, entering each preceding
block at its particular exit on the path. Climb simultaneously
from the two endpoints of a same-tree contact, recording also
the first index and position at each visited block on each side.
Use two arrays stamped by the merger number. Stop when a block
has been seen from both sides. If $u,v$ are the numbers of blocks
on the strict arms, the first intersection occurs after exactly
$\max(u,v)$ jumps on each side. Indeed every strict arm block
is absent from the whole opposite path. At that time both have
seen the common block and at least one has only just reached it.
The two first visits give the exits, which can differ. Truncate
the stacks to the first $u,v$ entries, discarding any visits
farther up the tree. The retained block entrances are precisely
the pending positions now receiving labels. Thus the work
$O(1+u+v)$ sums to $O(m)$, even including the discarded visits.

In Join, merge the two stacks in decreasing order of old
predecessor keys, placing the retiring name first on a tie.
The order on either stack is already strict by ancestry.
A tie between stacks requires equal predecessors. Their block
is then the common block and the two tied entrances are the
ones immediately below its common exit.
In Grow keep discovery order. The predecessor of a
pending entrance always has a scan key. At discovery it is the
discoverer, reuse only labels entrances, and a new pending bud
inherits the predecessor of the retiring entrance. Any old
pending entrance whose predecessor changes to the new tip is
in the batch receiving labels. Inserting the tip just after its
anchor therefore preserves the comparisons used in the sort.

\paragraph{Recovering the exchange.}
Distinguish one endpoint in every input pair.  For a list $P$ let
$\pi(P)$ be the binary vector counting just these distinguished
endpoints, indexed by input pairs.  Concatenation adds projections,
reversal preserves them and an auxiliary bud and tip contribute zero.
For every label $x$ keep a reference to a gate for $p_x=\pi(P_x)$,
where $P_x$ is its current path.  Use zero and the $m$ unit vectors as
input gates.  The root references start at zero.  A discovery of
pair $j$ at $x$ gives the new input labels the value $p_x+e_j$.
A tip copies its anchor.

At a Join of $x,y$ a newly labeled entrance $z$ gets the gate
\[
                        p_x+p_y+p_{\rho(z)}
\]
with the \emph{old} parent $\rho(z)$.  Indeed the arm containing
$z$ has prefix $P_{\rho(z)}$ followed by $z$ and a suffix.  Turning
reverses that suffix, appends it to the opposite path and then
appends $z$.  Thus adding the old prefix cancels exactly its earlier
contribution.  The same formula holds after a fresh insertion
because the splice changes no projection and leaves the suffix
after $z$ unchanged.  This is the prefix property
of~\cite[Section~9.1]{M}.  All arguments can be read before
redirecting any parent.  The gates use a constant number of
references per new label, in creation order.

On a hit mark the two final references by addition modulo two.
Sweep the gates backwards, adding each mark to the marks of its
arguments.  After eliminating any suffix of gates the represented
linear combination is unchanged.  The marks on the input units
therefore give the sum of the two projections.  The two disjoint
hitting paths have no repeated names and use both ends of every
input pair they meet. The marked units are exactly the pairs to
toggle. The gate construction and readout take $O(m)$ operations.
The forest work takes $O(mw)$ in total. Logging each new cut by
its children, and each path operation used for the lists in
Section~\ref{subsec:prepare}, adds linear work. The lists
themselves are indexed there only when needed.

\subsection{Scheduling contacts on a directed acyclic graph}\label{subsec:dag}

Partition the physical contacts among a directed acyclic graph and
a family of small bipartite graphs.  The assignment of an existing
pair never changes.  First consider the directed graph, with one side
as sources and the other as sinks.  We will use the reverse direction
as well.  Call its other vertices relays.  We require three properties.
\begin{enumerate}
\item Vertices and arcs are added, never removed.  The addition of
a terminal, or the creation of an entire collection of new relays,
may be carried out as a single operation.
\item After each operation, a source reaches a sink precisely
for the contacts assigned to this graph.
\item A path from an old vertex to an old sink, or from an old
source to an old vertex, uses only old arcs.  In particular an
old source and an old sink cannot obtain a new route.
\end{enumerate}
Here a source has no incoming arc, a sink no outgoing arc,
and their sets are disjoint. Reachability refers to the simple
directed graph. Multiple records of the same arc can be kept.
They are installed together at the birth of the arc and charged
separately. Let $Z$ count all vertices and all arc
records ever created. Updates in an operation finish before the
next query. Property~3 holds in either orientation.

\paragraph{Grow.}
Place a terminal for each original target endpoint at initialization.
These terminals carry no scan key.  A separate terminal for a scan
position is installed when it becomes scannable.  In a given
orientation, activate the \emph{sinks} when their Grow turns are
reached, in increasing key order.  At each vertex $v$ store the
minimum reachable active sink $l(v)$, initially blank.  Write
the first arriving mark and pass it backwards over every incoming
arc.  Stop propagation at an already marked vertex.  Report
original target terminals at their first marking.  With the
reverse orientation as well this covers both kinds of Grow turns.

When adding relays, take a topological order just on the new
vertices and initialize their marks in reverse order by taking
minima over outgoing arcs, treating blank as infinity. Read the
marks of old heads directly. This takes linear time in the new
vertices and arcs and also initializes a new source. By
property~3 no old vertex acquires a route to an old active sink.
New sinks start inactive. Thus additions do not change any old
mark. During an atomic addition the minima at new vertices
are temporary until the whole reverse scan finishes. Test the
new arcs for Join reservations only then. All original targets
were present before any activation. Consequently the reported
targets are exactly the newly reached ones. The small graphs below
give the remaining reports.

Discard reports of already discovered pairs. Use a temporary
mark per input endpoint, clearing only the marked entries, to
retain one report per touched endpoint at this turn. Sort by
input index and recheck the discovery flag before each action.
If both ends of a pair were reported, the earlier one therefore
acts first. On discovery both contacts are available directly
by the interval tests. Each target is reported at most once
in each graph in which it occurs. The linear work is charged to
the occurrences. Only distinct live input endpoints are sorted.
Each is discovered at that turn, so sorting costs $O(mw)$ in
total.

\paragraph{Join.}
In each orientation the sources play the high role, the sinks
the low role.  Use the same low marks as in Grow.  A level-$i$
low position is active from its turn in Grow on day $2i+1$.
No position created in the remainder of that day has such a low
level.

Each scannable source carries its own high mark. All other
vertices start without one. Each high mark once written is
permanent, as is each low mark. When an arc $u\to v$ first has
a high mark $x$ at $u$ and $l(v)=y$, reserve the event
\[
                       (f_x+f_y,x,y,u\to v).
\]
Test the same condition at the birth of an arc. Each record
needs only the birth test and a test when the mark at either
end is set. Reserve it once, only if $f_x>f_y$ and the turn
has yet to be processed. Equality of levels is excluded by
parity. The clock for this test is the pair (day, high key).
A turn stays open during propagation, including the processing
of all newly due events with this same clock value. It closes
before the first block test.

Process the event on its day at the turn of $x$. Emit $xy$
even if $v$ already has a high mark. If $v$ is unmarked on
the high side, give it mark $x$ and test all its outgoing arcs.
Along an arc, reachable sink sets can only shrink. Thus every
event newly due in this propagation is for the same turn or
a later day. Keep a list of the same-turn events and drain
it, including further extensions, before inspecting the
candidates. Every emitted pair has physical contact since its
marks witness a path through the event arc. We make no block
test while propagating marks.

\begin{lemma}[First required contact]\label{lem:first}
Suppose all earlier required contacts in the ordered scan have been
processed.  If the next contact $xy$ between distinct blocks belongs
to the directed graph, it is emitted at the turn of $x$.
\end{lemma}
\begin{proof}
Use the orientation with $f_x>f_y$ and let
$x=v_0,v_1,\ldots,v_k=y$ be any such path.  At a vertex the reaching
sources and reachable sinks form a complete bipartite graph of
physical contacts.  If both sides contained an earlier key than the
respective endpoint, say $x'$ and $y'$, then
$x'y,xy',x'y'$ would all precede $xy$.  Decreasing one level
decreases the day, and ties follow scan order.  The other orientation
handles a reversal of the high role.  By Lemma~\ref{lem:past} and
the rule for same-day insertions, the earlier contacts were available
in time.  Each is now internal or the search has returned.  The
three internal contacts put $x$ and $y$ in the same block, a
contradiction.

Thus at every vertex either $x$ is the minimum reaching source or
$y$ is the minimum reachable sink. Here only terminals with scan
keys are considered. In particular $y$ is active, and any smaller
reachable sink is active too. Source sets increase and sink sets
decrease along the path. Take the first index $j+1\ge 1$ at
which $y$ is minimum. Such an index exists since $y$ is a sink.
Then $x$ is minimum up to $v_j$, also at $v_0$ since $x$ is a
source. For $1\le a\le j+1$ let $y_a$ be the minimum
sink reachable from $v_a$.  Then
\[
 y_a\preceq y,\qquad f_{y_a}<f_x,\qquad
 D_1\le\cdots\le D_{j+1}=f_x+f_y,\qquad D_a=f_x+f_{y_a}.
\]
The path from $x$ through $v_a$ to $y_a$ already existed at the
turn of $x$ on day $D_a$.  Indeed the two endpoints were available
by Lemma~\ref{lem:past}, with only the high endpoint possibly new
that day.  Property~3 preserves every arc of that path back to the
arrival of the later endpoint.  Activation is in time since $2f_{y_a}+1\le D_a$.
Thus $l(v_a)=y_a$ by then.

Induct along the first $j$ arcs. The mark $x$ at the tail is
in time by induction and the dates are nondecreasing. The event
on this arc is therefore processed by the indicated turn,
including when its creation and processing occur in the same
turn. A different high mark at the head must have been written
previously using that same permanent low mark $y_a$. With one
low key fixed, date followed by high key is strictly increasing
in the high key. The other mark would therefore be a smaller
source than $x$ reaching that vertex, a contradiction. Finally
the arc $v_j\to v_{j+1}$ emits $xy$. This also covers a next
required contact within the current turn since propagation
precedes all block tests.
\end{proof}

A low activation on day $2i+1$ introduces dates at least
$2i+1$, including possibly the Join immediately following Grow.
All such reservations are in place before that Join. During
Join the active sinks are fixed. A graph addition can create
a same-day reservation only for a new high position. Indeed
the new arc would otherwise lie on a route from an old source
to an old active sink, contrary to property~3. The new high
turn follows the current one by the label order. During a turn
same-day propagation stays in that turn. Each vertex receives
each mark at most once, and each arc record is tested a bounded
number of times. Thus all marking and reservation work costs
$O(Z)$ apart from ordering the candidates.

\subsection{Reservations in a small bipartite graph}\label{subsec:reserve}

A small graph has two sides $X,Y$ with distinct keys on each side.
When a vertex enters, its edges to present opposite vertices are
fixed.  Side $Y$ enters in increasing key order.  Side $X$ may enter
in any order.  The priority of edges is a total order which agrees
with the opposite key when one endpoint is fixed.  No arriving edge
precedes the processed prefix.  Consider the local Kruskal scan,
initially with singleton components.

Each vertex points to the least neighbor in another component,
if one exists.  Reserve a pair when its ends point to each other.
Keep the reservation even if a pointer changes, until the ends become
connected.  Never reserve a pair twice.  Process a due reservation
in priority order by outputting the edge and joining its components
if still distinct. Discard internal reservations. After an
insertion or union, issue any new mutual reservations. Indeed,
consider the first edge between distinct components. A pointer
from either end to a different external neighbor would give an
earlier such edge, so this edge is mutual. It must already be
reserved, even if some other reservation precedes it but has
become internal. This proves correctness on every prefix.

\begin{lemma}[Number of reservations]\label{lem:reservations}
For $k\ge1$ vertices there are at most
$3k(1+\lfloor\log_2 k\rfloor)$ reservations, including those
pending when the scan stops.
\end{lemma}
\begin{proof}
A high vertex $x\in X$ keeps pointing to its chosen $y$ until they
become connected.  Later vertices of $Y$ have larger keys, and
components never split.  Thus the preceding reservation of $x$
has become internal by the time its next reservation is issued.

Complete the binary forest of unions by arbitrary future unions.
Assign each reservation to the first union connecting its ends,
even when another edge triggered that union. For fixed $x$,
each new assignment is strictly above the preceding one.
Indeed the preceding endpoints have already been joined and
the new neighbor is still external. At every join place
the larger child first, breaking ties arbitrarily.  Number the
leaves from zero in this order, using their names also for the
numbers.  The leaves of node $V$ occupy an interval $[L_V,R_V)$.
Put $d_V(x)=R_V-x$ for a leaf of $V$.  Both $|V|$ and $d_V(x)$
are nondecreasing on the path from $x$ to the root.  The rank
of a positive integer $a$ is $\lfloor\log_2 a\rfloor$.

For a reservation $xy$ assigned to $V$, use one of three disjoint
sets of charges.
\begin{enumerate}
\item If this is the first assignment of $x$, or the size has at
least doubled from its preceding assignment, charge $x$ at the
rank of $|V|$.
\item Otherwise, if the suffix size has at least doubled, charge
$x$ at the rank of $d_V(x)$.
\item In all other cases charge $y$ at the rank of $d_V(x)$.
\end{enumerate}
The first two rules are injective within their respective sets.
For the third rule, let $U$ be the preceding assignment of $x$.
Then $2|U|>|V|$ and $2d_U(x)>d_V(x)$.  As $U$ has more than
half the leaves of $V$, every step down to $U$ goes to the first
child.  Thus $L_U=L_V$, and $x,y$ lie in the first and second
children of $V$, respectively.  The second child's size is at most
$R_V-R_U=d_V(x)-d_U(x)<d_V(x)/2$.

Fix $y$.  For two third-rule charges at distinct joins, one join
is below the other.  The lower join lies entirely in the upper
join's second child, so its suffix size is less than half the
upper one.  For two charges at the same $V$, let $xy$ precede
$x'y$ in issue order.  The vertex $x$ was still eligible for $y$
when $x'y$ was reserved.  Hence $x'$ has smaller key and could
not yet have arrived when $xy$ was reserved. Indeed, otherwise
$x'y$ would already have been present and external, since no
component ever splits, and $y$ could not have pointed to $x$.
In particular $x'$
arrived after the join at $U$.  It is outside $U$ and in $V$, so
$x'\ge R_U$.  It follows that $d_V(x')<d_V(x)/2$.  In both cases
the ranks differ.  Each of the three sets therefore has at most
$k(1+\lfloor\log_2 k\rfloor)$ charges.  The proof uses no restriction
on which unions were performed.
\end{proof}

\paragraph{Application to Join.}
For each orientation let $X$ carry the high positions and $Y$ the
low ones, retaining only edges with $f_x>f_y$. Use day and scan
order as priority. Distinguish the assignment of a slot in a
graph from its activation for this scan. Entry in the
reservation lemma means activation. Only edges with two
active ends participate and inactive slots remain isolated.
Activate $y$ on the low side at its
Grow turn, in increasing key order. At this time every incident
high position gives a day at least $2f_y+1$. Activate a high
position on becoming scannable, with the exception for positions
created during Join given below. Lemma~\ref{lem:past} and the
order of new labels ensure no edge enters behind the scan.

When copying terminals into a new small graph, exclude all
edges between jointly inherited vertices. Carry over the
activation flags. The already active low copies may enter
together in key order, or equivalently be marked active at
once since there are no edges among inherited vertices.
The remaining low copies have larger keys. Keep the old
graphs for later activations, even after their domains split.
For each position keep the list of all its copies so that
activating it visits precisely the relevant slots.

Local components are independent of global blocks. We will
ensure that each omitted edge has a path of strictly earlier
outputs in its own graph. By the time it is needed, each
edge on the path has become internal globally or the search
has stopped. Hence the first required global edge cannot be
omitted.

\paragraph{The order within a day.}
Maintain two partitions, both initially discrete.  The reservation
partition $E$ can run ahead to the end of the day.  A second
partition $C$ records only the outputs of step~3 below, at
the activation turn of a high position created during Join.
On later days that position is an old high. Both partitions
persist from day to day.
\begin{enumerate}
\item After Grow, load the reservations due today into each affected
graph. On the active vertices, process them using $E$ in priority
order, including every newly issued reservation due today.
Keep a local relation of due pairs and forward future
reservations to their date buckets. Send the output edges
to the common sort. Leave $C$ unchanged. Deliver these edges
as candidates at the indicated old high turns.
\item For a high position $x$ created during Join, record its
memberships but defer high activation until its turn. Schedule
the position once, independently of the number of copies.
It follows the current turn, and its level is at most $D$
since it is $D$ minus a predecessor level. There are no
new low activations during Join.
\item At this turn activate every high copy of $x$, including
copies inherited in the meantime. In each graph take its
earliest low neighbor outside its $C$-class. While this neighbor
exists and has level $D-f_x$, emit the edge and join its ends
in $C$ and also in $E$, then repeat. After the turn issue
any new mutual reservations in $E$ for later days.
\end{enumerate}
We verify that every due edge either is output or has a path
of strictly earlier outputs in its graph.  At the start of the
day, each $E$-class is connected by outputs of earlier days.
The first step preserves the assertion for edges on old high
vertices by the mutual-pointer rule.  Its paths remain valid when
fresh turns intervene.  A graph without a due reservation has no
due edge between distinct $E$-classes, by the same rule.
The distinction between $C$ and $E$ is essential at a fresh
turn. The graph may already have used an old high edge
scheduled \emph{after} this turn to form $E$. Therefore test
only $C$ when deciding which fresh edges can be omitted.
All eligible neighbors have date at least $D$ by
Lemma~\ref{lem:past}, so those of date $D$ form an initial
segment. Each omitted neighbor in this segment is connected
to $x$ in $C$ by outputs at strictly earlier turns or earlier
in the same turn. This proves the required path property
without using any unprocessed edge from the first step.
At the end of the turn all new edges of date $D$ are internal
to $C$ and hence to $E$. Unions cannot expose an old internal
edge, so any mutual reservation still to be issued in $E$
is for a later day. A copy of $x$ inherited after this turn
starts active, but none of its possible current low partners
is adjacent to it there, by the exclusion of inherited pairs.

Throughout, $C$ refines $E$.  Thus all edges due today are internal
to $E$ by the end of the day, and all connections made in $E$ are
witnessed by outputs through today.  The two partitions may still
differ. For a graph with $k\ge1$ Join activations, the first
and last steps each emit at most $k-1$ edges over its lifetime,
by counting successful unions in $E$ and $C$, respectively.
If $k=0$ there are no outputs or reservations in Join.
Lemma~\ref{lem:reservations}
applies to $E$, since its proof allows arbitrary unions.  A graph
without events or additions requires no daily work.

\paragraph{Local implementation.}
Let $K$ be the slot bound for a small graph, with $K^2=o(w)$.
We give the implementation since an uncharged Boolean matrix
product would change the cost model. Number the relations on
$K$ slots by their $K^2$ row-major bits, as in
Section~\ref{par:tables}. For each ordered pair of numbers $A,B$
in $[0,2^{K^2})$ store nine relations as numbers. Four are the intersection,
union, difference and Boolean product of the two relations. The
others are the transpose of the first, the singleton at
$(A,B)$ if both indices are slots and the empty relation otherwise,
and the strict order, successor and identity on slot numbers.
Set $P_*=2^{K^2}$ by $K^2$ doublings. At record index
$P_*A+B$ store for each answer the three integers $P_*$, its
relation number and $1+Ki+j$ for one occupied cell $(i,j)$,
using zero in this last field for the empty relation. Each
record thus occupies 27 scalar cells. To extract a witness
from a relation with number $C$, look up $P_*C+C$ and take
the witness for $C\cap C$. Subtract one with truncation and
take quotient and remainder by $K$. Use these coordinates only
if the witness field was positive. Thus computing a product
and then extracting a witness uses two record reads, even
for an empty product. Build three tables during
setup, one for preparing the local samples and one for each
orientation.
Each input bit can be read by
at most $K^2$ scalar divisions and one remainder. Each cell of a
product uses at most $K$ such pairs of bits. Scanning all cells
and encoding the results takes $O(K^5)$ per pair. The preprocessing costs
$O(2^{2K^2}K^5)$, which is $o(n)$. A use of an answer
afterwards takes a bounded number of scalar address operations
and reads.

A position keeps a stable slot. Store each sorted order as a
permutation relation from ranks to occupied slots. A singleton
rank selects its slot by a product and the stored witness.
Use binary search on the actual scalar keys. A new key inserted
at rank $r$ preserves the rows before $r$ and shifts all others
one place by left multiplication by the transpose of the
successor relation, then adds one singleton.
Intervals of ranks are obtained from strict order and a singleton
by products and differences. Thus comparisons with a new key
give a relation on the old slots in $O(1)$ more work.
The full keys, levels and pointers are stored separately.

In particular let $B$ consist of the present edges between
different components. Let $H,L$ be the strict orders of the high
and low slots. Removing $BL$ and $H^\top B$ from $B$ leaves the
mutual pairs. Remove the already issued pairs and use the stored
witness to issue one more, repeating until none remains.
For a nonempty relation $A$ of due external pairs, the first
pair is given by
\[
             (A\setminus AL)\setminus (I\cap VV^\top)A,
             \qquad V=H^\top A .
\]
Here $I$ is the diagonal. The first difference retains only the
first entry in each nonempty row. A row of $V$ is nonempty
exactly when an earlier row of $A$ is nonempty. Thus
$I\cap VV^\top$ marks precisely the rows to remove.
A component relation $E$ with
its diagonal changes at a union of $x,y$ to
\[
                 E\cup E\{(x,y),(y,x)\}E .
\]
Every operation here uses only a fixed number of the stored
answers. Compute dates separately from the two levels. A stale
event in a date bucket is detected by its two stable slots and
the current component relation. During the turn of a new high
$x$, take the first external low neighbor in key order, repeating
after each union. Stop at the first date different from $D$.
All dates are at least $D$ and the key order is nondecreasing in
the low level. These tests also cover the case of no neighbor.

Let $a$ count registered slots, including inherited slots and
those never activated. There are at most $a$ Join activations
even if the search stops during a turn. Charge the rank searches
at registration and a constant per examination of a due event.
By Lemma~\ref{lem:reservations} this gives $O(1+a\log(2K))$
work per graph apart from common tables and adjacency construction.
In Grow keep the diagonal of unreported targets.
Extract one neighbor at a time by the stored witness and remove
its diagonal entry by difference. Each target is reported at
most once in that graph.

\subsection{Tree clusters and the first coordinate}\label{subsec:clusters}

We use the two-boundary cluster convention of top
trees~\cite[Section~2]{AHdLT}. Our hierarchy is static.
We describe the cluster construction explicitly, since both the
height and the positions of the boundary vertices will be used in
two different searches. Root the completed tree, give its root a
dummy incoming edge, and make it binary by replacing a branching
vertex by a path of copies. For instance, take the vertices in
preorder, use a distinguished copy and an attachment vertex for
each nonroot vertex, and link the attachment vertices of siblings
into a chain starting at the distinguished copy of their parent.
The edge from the attachment to its distinguished copy is the
old edge. Endpoints of paths use the distinguished copies. The
new tree has at most $2n+1$ edges and maximum degree three. The
dummy edge belongs to none of the old paths. This expansion
preserves membership of old edges in paths and takes $O(n)$ time
using child and next-sibling pointers.

\paragraph{Building the clusters.}
A cluster is a connected edge set. Its boundary vertices are
incident both to an edge of the cluster and to an edge outside it.
Initially each edge is a cluster. Represent the active clusters by
a binary tree with the dummy edge at the root. The children of a
cluster start at its lower junction. The only possible boundary
vertices are the upper junction for a nonroot and the lower junction
for a nonleaf. In a round visit the slots from descendants to
ancestors, skipping a cluster created during this round.
\begin{itemize}
\item If there is just one child and it is old, join the child
to the cluster and inherit the child's children.
\item If there are two children and one is an old leaf, join
one such leaf to the cluster, retaining the other child.
\end{itemize}
Use the left leaf in a tie. The first join removes the shared
junction from the boundary. In the second it stays on the
boundary because of the sibling. Indeed, at the lower junction
of an active cluster all incident edges belong to it and its
children. This property holds initially and the two joins preserve
it. Keeping the parent slot, deleting the child slot and recording
the two old identifiers as children of a fresh identifier take
constant time. Parent slots precede child slots throughout, so a
reverse scan of the original slots suffices.

If more than one slot survives, write $J$ for the number of new
clusters, $U$ for the number of unary slots and $L$ for the
number of leaves, all at the end of a round. An old surviving
unary slot has a new child. Each old surviving leaf has a new
parent. Otherwise its old parent would have performed a join.
Thus $U\le 2J$ and $L\le 3J$. Counting the child pointers gives
$U+2L-1\le8J$ active slots. Each join decreases the slot count
by one, and no new cluster joins again that round. Hence a
nonfinal round multiplies the count by at most $8/9$. Since
$(8/9)^8<1/2$, at most $8(w+1)$ rounds suffice. The binary tree
$\mathcal C$ of recorded joins has the old single edges as leaves,
height $O(w)$ and branching bound $\Delta=2$. Total construction
time is $O(nw)$. In the implementation we schedule exactly
$8(w+1)$ scans of $2n+1$ slots. A vacant slot is tested and
skipped. If a single cluster remains, the subsequent scans
leave it unchanged.

Store the leaf interval $[l_U,r_U)$ of every cluster $U$.
Subtree sizes are accumulated in creation order, and depths and
left endpoints are assigned in reverse order. We use a
range-minimum sparse table, as in Bender and
Farach-Colton~\cite[Sections~2--3]{BFC}. For constant-time
lowest common ancestors in $\mathcal C$, give leaf $i$ inorder
key $2i-1$ and each fork the even key immediately before the
first leaf of its right subtree. The minimum depth on the closed
interval between two keys is attained at their lowest common
ancestor. Store range minima on all power-of-two lengths, merging
two halves per entry. Two overlapping intervals of the largest
fitting length answer a query. For the expanded tree one can use
the minimum depth between first visits in an Euler traversal.
These tables and the integer logarithms of the lengths require
$O(nw)$ time, including initialization.

\paragraph{Boundary information.}
For an edge set $R$ write $\partial R$ for its boundary vertices.
At each endpoint of the paths defining $W$, mark the incoming
edge of its distinguished copy, using the dummy at the root.
Allow repeated marks. If $R$ contains no mark,
the odd-degree vertices of $W\cap R$ lie in $\partial R$.  Indeed,
at an interior vertex all incident edges, including the designated
one, belong to $R$.  An edge set in a tree is determined by its
odd-degree vertices.  Equivalently, add the paths from a common
root to these vertices modulo two.  The root contributes zero
net excess since the number of odd vertices is even.  The
difference from the desired set has no odd vertex, hence is empty in a forest.  For bounded
boundary size, the actual odd vertices can be found in constant
time by testing the at most three incident edges at each candidate,
using preorder intervals. Similarly, a path description on $R$
can be restricted in constant time to a specified part of bounded
boundary size when the odd vertices of the restriction lie on that
boundary. For each incident edge, test membership in the part
and in the indicated paths, adding the path bits modulo two.
In the applications the parts are specified by a constant
number of leaf intervals.

For a list $a_1,\ldots,a_t$ of boundary candidates, the
\emph{signature} of an edge records the $t$ membership bits of
the edge on the root paths to the candidates.  A missing candidate
has bit zero.  Mark each odd vertex once in the list, keeping
just its first occurrence. The scalar product modulo two of this
mark vector with the signature gives the membership bit in the
restricted set.  When restricting individual root paths, we can
include the common root as an extra candidate.  Its bit is always
zero, so omitting that candidate has no effect.  Thus, from a
signature on a smaller part one obtains the signature on a
containing part.  Restrict each of the latter's root paths to
the smaller part and use its odd vertices.  Interior endpoints
of such a restriction can occur only at the root or at a
boundary vertex of the containing part.  Any such boundary
vertex incident to the smaller part is a boundary vertex there
as well.  We shall use lists of absolute constant length.

\paragraph{Several levels at once.}
Put
\[
   \lambda=1+\lfloor s/10000\rfloor,\quad
   F=2^\lambda,\qquad K=F^5,\quad T_0=K/2 .
\]
Here $F=O(w^{1/10000})$ and $K^2=O(w^{1/1000})$.
These parameters work also for small instances.  In fact
$K\ge32$, $T_0\ge16$ and $2K^2=2^{10\lambda+1}$.
For $s<24$ we have $K=32$. For $s\ge24$ we have
$10\lambda+5\le s$, whence $32K^2\le 2^s<4w$.
Thus $6K^2\le w+6144$ in both cases. Since
$5\log_2 K\le 5K\le K^2$, the factor in the construction bound satisfies
\[
       (2^{2K^2}K^5)^2\le 2^{6K^2}\le 4\cdot2^{6144}n .
\]
This proves the asserted sublinear estimate uniformly.
We also have $sF^5=sK=O(w)$. Indeed for $s\ge24$ use
$s^2\le2^s<4w$ together with $K^2\le w/8$, while for
$s<24$ the product is bounded by $23\cdot32$.
In particular its addresses and all the individual relation
numbers are polynomially bounded.

For an explicit estimate on the relation tables, put
$d=5\lambda$ and $r=2K^2=2^{1+2d}$. The two row addresses
for a product and its witness, including the intermediate
multiplications, use at most $r$ bits each. In fixed-record
units the cost of preparing all three tables plus their
combined row count is at most $4096\cdot2^rK^5$ by
\code{GMP.Search.Audit.generated}. For $s<10000$ we have
$r=2048$ and $12+r+5d=2085$. For $s\ge10000$ we have
$1+2d+9977+2\le s$, so $2^{9977}r<w$ and $12+r+5d\le2r$.
Thus for $w\ge2087$ the preparation cost plus the number
of rows is at most $2^{w-2}<n$. See
\code{Tests/RelationWidth.lean}. This estimate only concerns
the three relation tables.

Group $\lambda=\Theta(s)$ successive levels into one step,
stopping at a leaf if reached earlier. Write $\mathcal C'$ for
this tree. Use a separate structure at each internal node $P$
of $\mathcal C'$.
\begin{itemize}
\item A tree-side terminal $(e,f)$ occurs at every such $P$ above
$e$. Its index $j$ consists of the grouped child containing $e$
and the two-bit signature of $e$ on that child's boundary list.
\item A path-side terminal $q$ starts at the root and descends
only into marked nonleaf children.  At $P$ it handles all the other
children.  In an unmarked child the value $[e\in W]$ depends only
on $j$ by the boundary observation.  In a marked leaf it is known
directly.
\end{itemize}
Thus a mask at $P$ assigns to each $j$ either no responsibility or a
required bit $\sigma_q(j)$ for $[f\in W]$.  Each pair of terminals
has exactly one responsible node, the first point at which $q$
does not follow $e$.  At that node the test is precisely
\begin{equation}
          j\text{ is handled},\qquad [f\in W]=\sigma_q(j).
          \label{eq:mask}
\end{equation}
The number of occurrences in all structures is $M=O(mw/s)$.
Indeed, for $H=8(w+1)$ the number of visits along one path
is at most $1+\lfloor H/\lambda\rfloor$. Its product with
$\lambda$ is at most $H+\lambda\le21w$, and $s\le10000\lambda$.
Each $e$ follows one path and $q$ follows at most four paths.
For a uniform loop one can visit $4(1+\lfloor H/\lambda\rfloor)$
positions per terminal, even repeating the path of $e$. Charge
$O(\lambda)$ per position. Skip leaves and all but the first
route at each common internal node when registering. Thus the
padded work still takes $O(mw)$ and $M$ counts only actual
occurrences. An occurrence uses the address of the original
terminal at its
source or sink end. No other vertices of the directed graph
are shared between structures.

There are $O(F^4)$ relevant masks at one node. Number each grouped
child by one plus the binary value of its route, with the first
branch least significant and zeros after reaching a leaf.
The numbers of distinct children are distinct since the
routes are prefix-free. Use zero for a mark outside $P$.
For each of four marks, store this child number together
with the bit of $W$ at the marked edge. Repetitions are
allowed, padding by a coincident pair of endpoints if
necessary. The resulting four digits have radix $b=2(F+1)$.
After deleting the marked children the candidate list has
length at most $2+4\cdot2+1=11$, from $P$, the deleted children
and the root. The odd-vertex bits on that list complete the
specification.
For a marked child use the stored bit if it is a leaf and defer
if it is internal.  For any other child, restrict the indicated
paths and take the scalar product with the child's signature.
Complement the first-coordinate bit to obtain $\sigma_q(j)$.

One may tabulate the entire test, including unused combinations.
There are $2^{11}b^4$ patterns and at most $4b$ indices $j$ per
node.  Decoding a child by its route takes $O(\lambda)$ time.
Store two scalar relation rows for each pattern, indicating the
handled indices and the required bits.  Build them one bit at a
time by doubling and adding.  Since $4b\le K$, these occupy only
one relation number each.  Even doing this at all $O(n)$ nodes
of $\mathcal C$ costs $O(n\lambda F^5)=O(nw)$.  On arrival obtain
the pattern in $O(s)$ time by following the four routes for
$\lambda$ levels and testing the incident edges at the boundary.
When several marked paths reach the same node, only the least
index there registers the occurrence.

\subsection{History of the second coordinate}\label{subsec:history}

Fix one responsible node.  Write $D(u)$ for the leaf set below $u$
in $\mathcal C$.  Partition the second coordinate into nonempty
regions $D(u)$ or $D(u)\setminus D(v)$, with $v$ a proper descendant
of $u$.  A region has at most two leaf intervals and four boundary
vertices.  Its history is a tree $\mathcal B$ whose leaves are
current regions.  Retain its internal vertices after splitting.
If a difference is just a single full child, use that child's full
description.

\paragraph{Weighted splitting.}
Use four marks for each occurrence, counting multiplicity.
For a tree-side occurrence repeat $f$ four times. For a path-side
occurrence use the four designated edges with the padding above.
The multiplicities affect the split ranks. Repeating a mark
does not create another local slot for the terminal.
Before registering a new occurrence, visit the current region
of each of its marks, splitting a nonsingleton if its existing
mark count $t$ is at least $T_0$. Do all these tests before
registering the new marks. An insertion adds at most four
marks per region. The child bound below gives
$T_0\le t\le T_0+3<K$ at each split. A single leaf never
splits. Sort the marks in leaf order, numbered from zero.
Take the leaves $e,f$ of ranks $\lfloor t/3\rfloor$ and
$\lfloor 2t/3\rfloor$. Write $z$ for their lowest common
ancestor. Write $v$ for the hole if present, and put
$w_0=\operatorname{lca}(z,v)$ in this case and $w_0=z$ otherwise.

Take the upper part $D(u)\setminus D(w_0)$. If $w_0\ne z$,
let $c,c'$ be its children toward $z,v$, respectively. Take
$D(c)\setminus D(z)$ and $D(c')\setminus D(v)$ as two more
parts. Finally split $D(z)$ into its two children, removing the
old hole if it lies under $z$. When $z$ is a leaf take it alone.
Discard empty parts. This partitions the old region into at most
five regions of the required form. The work including sorting and
redistribution is $O(t\log(2t))$.

Every nonsingleton part receives at most $2t/3$ marks. Indeed
outside $D(z)$ all ranks are strictly before the first chosen
leaf or strictly after the second, with total multiplicity at
most $2t/3$. If $e\ne f$, one child of $z$ is strictly before
$f$ and the other strictly after $e$, giving the same bound on
each. The case $e=f$ leaves just the unsplit singleton below $z$,
regardless of its multiplicity. A nonsingleton child starts with
at most $2(T_0+3)/3$ marks. Since $T_0\ge16$, it needs at least
$T_0-2(T_0+3)/3\ge T_0/6$ new marks before splitting again.
Thus splits on one insertion involve disjoint old regions.
Charge the redistribution at a split to the new marks received
since the region was created. Each such mark is charged only
at its first split. This gives $O(M/K)$ splits, $O(M)$ mark
registrations including inherited copies, and $O(Ms)$ total
time for sorting and redistributing.

The history depth is $O(w^2)$. When the top $u$ changes it moves
strictly down. While $u$ is fixed a hole first appears or its root
moves strictly up.  With $H=8(w+1)$ this gives the bound
$(H+1)(H+2)$ on the number of regions along a chain.  It is less
than $2^{2s+12}$, so $2s+12$ jump lengths suffice below.

\paragraph{Gates on an unmarked region.}
We describe arcs with $(e,f)$ as source, reversing all arcs in the
opposite copy.  The type of $f$ in $P$ uses its signature
on the four boundary candidates and the common root.  In a region
unmarked by $q$ this signature decides $[f\in W]$.  A child signature
also decides the parent signature by the restriction procedure
above.  Keep the first-coordinate index $j$ as part of the type.

For every type of $P$ make gates $L_P,G_P$ and an arc $L_P\to G_P$.
A newly arriving source enters the appropriate $L_P$ of its current
region.  On splitting, connect each child $L_C$ to the corresponding
parent $L_P$.  Give each inherited source in $C$ a direct arc to
$G_C$, with no arc to $L_C$.  There is no upward arc from $G_C$.
Consequently a source reaches the appropriate $G$ of each region
containing its point exactly once.  It reaches those created later
by a direct arc, and those already present by ascending the $L$ gates.
Use a separate registration number for each terminal, also during
initialization. Its preliminary splits and its own registration
share this number. Thus among sources with $f\in C$, $L_C$ admits
exactly those with registration number \emph{at least} the birth
number of $C$. This includes the source whose own mark triggered
the split. Only strictly older sources are inherited.
For both $L$ and $G$ prepare gates selecting
the types satisfying~\eqref{eq:mask}, for each mask and boundary
parity.  Include two selections for the constant second-coordinate
bits $0,1$, used on marked singletons.  Thus one may use $32$
signature values and $34$ selections per mask.  A type is
connected to a given selection once.  This costs
$O(F^5)$ per region.

\paragraph{Compressing a history chain.}
For an ancestor $U$ and descendant $V$ the side children of the chain
from $U$ down to $V$, excluding children of $V$, partition
$U\setminus V$. The difference is a union of at most four leaf
intervals and $\partial(U\setminus V)\subseteq\partial U\cup\partial V$.
Use the two five-entry candidate lists together, allowing the
root to occur twice. When the history distance is a power of
two, precompute a gate for every mask and every one of the
$2^{10}$ lists of parity bits. It is to collect the selected
$G$ gates on these side children.

At distance one restrict the indicated paths to each side
child and use its selection directly. At greater distances,
with midpoint $B$, restrict the paths to $U\setminus B$ and
$B\setminus V$ and take the two corresponding half-length
gates. These transfers take constant time by the boundary
procedure. Induction on the length shows that each point in
the difference routes through just its own side child whenever
it passes the test. Indeed it belongs to only one half at
each subdivision. The precomputed entries for unrealizable
parameters need no correctness condition. Create the gates
at the birth of $V$, with all sibling gates available first.
Use increasing distances and add arcs only toward the new
union. A table of ancestors for the same jumps is obtained by
composing two shorter jumps. The depth bound gives $O(s)$
lengths and $O(sF^5)$ preparation per new region.

On arrival of $q$, give its four marks distinct indices, including
those supplied by padding. Marked edges and their current regions
may coincide. Follow the ancestors of each marked current region.
At $V$ count the marks in $V$ by interval membership.
Scan the jump lengths in decreasing order, taking a jump if the
ancestor exists and has the same count. Counts are nondecreasing
toward the root, so this finds the highest $U$ with that count.
Exactly when the present index is least among the marks in $V$,
use the selected unions along the jumps, which partition
$U\setminus V$. The equal counts imply that these differences
are unmarked, so the required parity bits come from testing
$W$ at the boundary candidates. If $U$ has a parent, visit
it next, handling its unmarked children directly only for
its least index. Repeat from that parent. Each such step
strictly increases the count, so four scans per index suffice.
Every maximal unmarked region is a child of a marked parent.
If this parent has only one marked child, that step of the
chain belongs to an equal-count stretch. Otherwise the parent
is visited at a strict increase. The least-index rule therefore
covers each maximal unmarked region once.

Connect the selected unions and direct selections to $q$.
This takes $O(s)$ time and arcs including ancestor searches.
When a marked current region later splits, pass $q$ to the
marked children only. From each unmarked child connect the
selected \emph{$L$} gate to $q$. This takes constant time per
inherited occurrence with the mask already available.

\paragraph{Uniqueness through a split.}
Fix a source and a sink at their responsible node. Follow
the history branch containing $f$ and consider first the
arrival of $q$. If a region on this branch is unmarked at
that time, its first unmarked region supplies the unique
$G$ selection, directly or in a chain union. This selection
sees the source whether it arrived earlier or arrives later.
The sink is never passed farther down this branch. If the
branch ends at a marked singleton, use the same rule with
the constant-bit selection described below.

Otherwise the branch ends at a marked nonsingleton. If
the source is present, the pair is assigned to its small
graph. If the source arrives later, follow the branch up
to its arrival. While the current owner is still a marked
nonsingleton, the sink is represented there. On reaching
an unmarked child or a marked singleton the sink acquires
the appropriate $L$ selection there and goes no farther.
Thus if the source arrives after the sink it uses that first
$L$ selection (even when its registration causes the split)
or, if still in a marked nonsingleton, is assigned to the
current small graph.
This reasoning uses arrival of the terminal, independently
of any deferred activation of a copy.

After assignment in a small graph the two terminals, if
both passed on, are inherited together. This excludes a
second small-graph assignment, and a later $L$ selection
cannot admit the earlier source. At the chosen place the tests
are exactly \eqref{eq:mask}. For a directed assignment the sink
fixes one selection on the branch. In a chain union the point
chooses just one half at every subdivision, while the parameters
of the output gate prescribe a single input gate on that half.
At the selection the source has just one reachable type, by
signature restriction and the $L,G$ rule. This gives a single
route in the simple graph when the test passes. Coincident
marks use the same mask and, on a marked singleton, the same
bit. They can repeat an arc record but cannot give a different
route. The records are counted in $Z$ and can give duplicate
candidates. The scheduling proof does not depend on this
stronger conclusion of path uniqueness.

\paragraph{Why old routes do not change.}
Give each vertex its birth operation. A terminal is installed
together with all the splits just preceding its registration.
Siblings are born together, strictly after their parent.
Call sources, $L$ gates and their selections left vertices.
Call sinks, $G$ gates, their selections and all chain unions
right vertices. No arc goes from right to left. Birth times
are nonincreasing along left-to-left arcs and nondecreasing
along right-to-right arcs. On the left the only change of
region is toward an ancestor. On the right a distance-one
union receives inputs from siblings of the same age. Each
larger union receives the two shorter ones at its own
descendant endpoint and at the older midpoint. A newly
installed source enters an existing $L$, and a newly
installed sink receives from existing right vertices.
The extra arcs for an inherited source or sink both go
from left to right.

It follows that every vertex on a path is born no later
than the later of its endpoints. Moreover every new arc
has a newly born endpoint, since a split neither changes
the old gate tables nor adds any child to an old family
of siblings. Hence every path between two old vertices
uses only old arcs. This proves property~3 and also its
reverse.

Within one birth operation a topological order is given by
sources, $L$ gates, their selections, $G$ gates, their
selections, chain unions in increasing length and sinks.
This also rules out cycles, since a cycle would have to
stay on one side and have a single birth time. To process
one atomic addition, bucket its new arcs by these $O(s)$
classes of their tails and relax low marks in reverse order,
reversing the classes for the opposite orientation. Old
heads can be read directly, and an old tail cannot
improve by property~3. The overhead beyond the arc scans
is $O(s)$ per terminal installation, or $O(ms)$ in total.

\subsection{Locating all occurrences of a terminal}\label{subsec:locate}

It remains to locate marks in $O(s)$ time each. For each
responsible node store the left endpoints of the current leaf
intervals in a van Emde Boas dictionary~\cite{vEB}, with the region as
payload. A region with a hole contributes at most two intervals.
The first rank is one and always occurs. A split preserves every
old interval boundary, since different old regions stay separate.
Insert the new left endpoints and overwrite the payloads of any
retained left endpoints whose regions changed. This requires a
bounded number of updates per split. A predecessor query at a mark
now gives exactly its current region.

Here are the scalar implementation and cost, including space
initialization. For $N=2n+1$ put $b(q)=\lceil\log_2(2q)\rceil$,
$h=b(b(N))$, and $U_j=2^{2^j}$. Then
$N<U_h\le(4N)^4$ and $h=O(s)$. Compute $h$ just once by
doubling, in $O(w)$ time. Each dictionary prepares its $h+1$
radices by successive squaring. Reserve a sparse array of size $U_h^2+1$
for the tree starting at index one, and another of size $U_h$
for the payloads, as in
Section~\ref{sec:intro}. At height zero use a constant-size
record. At height $j>0$ store the minimum and maximum, each
increased by one, with zero denoting an empty set. Next come
a summary and $U_{j-1}$ children of height $j-1$. These fit
since, for $a=U_{j-1}\ge2$, $2+(a+1)a^2\le a^4$. The children hold the keys other than the
minimum, split by quotient on division by $a$ and stored as
remainders. The summary stores precisely the occupied child
indices. An untouched record denotes the empty set. Initialize
each dictionary by inserting the first left endpoint.

At height $j>0$, if the node starts at $p$, its summary
starts at $p+2$ and child $i$ at $p+2+a^2(i+1)$. The latter
uses two multiplications, three additions and four assignments,
for a cost of nine. For an insertion,
update the extrema. Stop at height zero, at a previously empty
node or if the key equals the old minimum. Otherwise insert
the larger of the key and the old minimum in its child. If
the child was empty, initialize it in constant time and insert
its index in the summary. Otherwise recurse just in the child.
In all cases write the new payload at the original key.

Every query here has a predecessor since the first rank is
present. At height zero the extrema suffice. At positive height
with query $ai+r$, $0\le r<a$, search child $i$ if it is
occupied and its minimum is at most $r$. Otherwise, if the
summary has a key below $i$, search it for the greatest such
key and read the corresponding child's maximum. A residue $t$
from child $b$ gives $ab+t$. If neither case applies, return
the node minimum. Thus each operation follows at most one
branch per level. Including the stack of $h+1$ records and
sparse-array accesses, each costs $O(1+h)=O(s)$. All reserved
addresses are polynomial in $n$.

For each new occurrence at a responsible node, locate its
marks in turn, splitting a full nonsingleton when necessary.
Locate the marks again to register the new copies. These two
passes take at most eight predecessor searches, counting repeated
marks. Each split updates at most ten interval starts, since
each of at most five children has at most two intervals.

\subsection{The local constructions and the total cost}\label{subsec:local}

A current region $P$ handles pairs with $f\in P$ and a mark of
$q$ in $P$, except when both occurrences were inherited into
$P$. If $P$ is a single leaf then $f$ is fixed. There is no
small graph or mark list to maintain there, since it cannot
split again. Use the constant-bit selections at $P$ with bit $[f\in W]$.
A new sink connects from the $G$ selection and an inherited sink
from the $L$ selection. Among the sources in the leaf passing
\eqref{eq:mask}, the former sees all and the latter sees precisely
those registered from the leaf's birth operation onward.
This excludes the jointly inherited pairs.  It takes constant
work per registration and imposes no size bound on the leaf.

A nonsingleton uses one small graph per orientation. Keep one
slot per terminal in each such graph, even when several of
its marks are there. Every copy has at least one mark there,
so the bound $T_0+3<K$ gives enough slots even after insertion.
For a tree-side copy
store $j$ and the two ends of the preorder interval $I_f$.
For a path-side copy store the mask and the at most four path
endpoints in preorder, padding by equal pairs if needed.
Maintain sorted orders for the six endpoint fields, the position
keys and the levels. One can keep separate lists for each of the
eight comparisons between an interval end and a path endpoint.
Compare $a\le b$ as $a<b+1$. For a matrix $[v_i<w_j]$ and
new entries $x,y$ of these lists, search the old $v$ list for
$y$ and the old $w$ list for $x+1$. Stop at the first rank
at least the search key, or at the end. Translate the two
prefixes back to slots by the permutation relations. Use the
first for the new column and the complement of the second
among old slots for the new row. The corner is $[x<y]$.
Two further searches
give the insertion ranks of $x,y$. Thus the eight endpoint
comparisons and the key and level orders together take
40 rank searches of Section~\ref{subsec:reserve}, in $O(s)$ time.

To see how the new adjacency is obtained, regard the classifications
by $j$ and the two arrays of mask bits (handled and required)
as relations between slots and indices. They fit because
$4b\le K$. The row with just bit $j$ set is the relation
number returned by the singleton lookup at $(0,j)$. Boolean
products give precisely the handled and required bits for the
pairs, since each tree slot has just one index. For a newly inserted
slot, threshold tests in the opposite lists compare each endpoint
with both interval ends. For $I_f=[a,b')$ use the difference
of $[a\le y]$ and $[b'\le y]$ as relations on slots to test
membership of $y$. The exclusive-or over endpoints is $[f\in W]$.
Exclusive-or uses union, intersection and difference. Compare
with the required bit on the handled pairs. If $U$ is the
one-column relation marking inherited slots, subtract $UU^\top$.
Keep this adjacency before activation. In each orientation
write $R$ for the resulting relation from sources to sinks.
In Join restrict $R$ to $f_x>f_y$ using the level order and
multiply on the left and right by the diagonals of active
high and low slots. The key order decides priority among the
remaining pairs. In Grow use $R^\top$ without the level test.
Multiply on the right by the diagonal of unreported targets
and select the row of the new low slot. These restrictions
use a fixed number of
table calls after the searches, also for a delayed activation.
Keep references to all copies,
including those in older graphs, for later activations and
deferred high turns. The uniqueness argument through a split
proves that the directed graph and the small graphs assign each
physical contact once.

\begin{proof}[Proof of Theorem~\ref{thm:search}]
There are $O(n)$ responsible nodes and $O(n+M/K)$ regions over
the entire history. The masks, ancestor records and history
gates take
\[
       O\bigl((n+M/K)sF^5\bigr)=O(nw+Ms)
\]
since $sF^5=O(w)$ and $F^5=K$. Locating and connecting
occurrences, including the work of sorting and inheritance at
splits, takes $O(mw+Ms)$. Thus the directed graph has $Z=O(mw)$
vertices and arcs in total. Summing Lemma~\ref{lem:reservations}
over the small graphs gives $O(Ms)$ events and processing time
because $\log(2K)=O(s)$. Share the three relation tables across
all small graphs and charge their construction once per search.

Use sparse date buckets for reservations. The levels count
input pairs on simple paths. With $N_0=6m+3n+3$ there are
fewer than $N_0$ scan positions, levels and slots per level.
Index the position of slot $j$ at level $f$ by $1+(N_0+1)f+j$.
Use the common range $[0,(N_0+1)^2+1)$ for dates and for
these keys, with zero a blank key. Date headers store lists
of due high keys. The corresponding records can be linked
by the pair (date, high key) in a second sparse array.
Relay identifiers have a constant number of fields such as
site, region, jump length, type and mask. For $N=2n+1$ and
$h=(H+1)(H+2)$ one can use $2+5(N+1)(h+1)$ region numbers
per site. Allow a sentinel and a root, then five slots per
split, even for empty parts. Each split is identified by
its depth and one leaf rank in its region, since regions of
the same depth are disjoint. All fields and mixed-radix
addresses are polynomially bounded. Initialize sparse
incidence lists and mark arrays as in Section~\ref{sec:intro}.

First install the permanent arcs at the roots of the histories.
For each terminal, starting with the original targets, use two
fresh lists for the arcs and small-graph registrations made
in this operation, including its splits. Pass both lists through
the two orientations in succession, then discard them. The
retained graph state includes the old incidence and copy lists.
Index a small graph by site and region, using a sparse directory
of indices into a growing array of records. Take out its record
for an update and put it back, moving references to its lists.
An empty record costs $O(1)$ since the lists start empty and the
relations need only their numbers. Charge a copy, even an
inherited one, to a mark registered in its region. The $O(s)$
work per copy thus applies to $O(M)$ records. The two passes
over the arcs together take $O(Z)$ beyond the bucket setup
already counted.

During Grow the calendar cursor is still at the preceding
Join, with initial date zero. Thus a reservation for today's
Join can be entered as a future event. After Grow, read the
due small-graph reservations, putting their pairs into the
local due relations. Run the first step of
Section~\ref{subsec:reserve} just on the graphs listed.
A repeated mention costs constant time after the first visit,
since the relation is then clear and there are no new mutual
pairs to issue. Add the outputs to the day header and to
their respective record lists. Thus an untouched graph takes
no daily work, even to decide whether to run it.

Collect the high keys from the day header. Sort them by stable
counting passes on successive digits, least significant first,
in base $R=2^{1+\lfloor w/4\rfloor}$. Indeed $R^4\le64n$, and
\[
       (N_0+1)^2+1 < (32(2n)^4)^2 < R^{64}\le (64n)^{16}
\]
because $m\le n^4$ and $\log_2 R\ge (w+1)/4$. Thus 64 passes
suffice, costing linear time in the items plus $O(n^{1/4})$
per date. Compute a digit by division and remainder, updating
its place value once per pass. The implementation also drains
the intervening even date before opening an odd date. No
physical contact is due on an even date, by parity. This gives
at most two bucket openings per round. For $i\ge N_0$ there
is neither a level-$i$ position nor a higher one, so the
calendar need no longer advance.

During Join use a tournament tree for fresh high positions.
For $a=2(N_0+1)+3$ insertion slots take
$2^{\lceil\log_2(2a)\rceil}<4a$ leaves. Doubling to obtain this
power and initializing the tree cost $O(m)$ once per search.
Inserting or removing a key updates
one chain of minima in $O(w)$ time. There is only one
insertion per fresh position, including positions with no
local copy at birth. The tournament costs $O(mw)$ in all.

Take the smaller of the next sorted key and the tournament
minimum. Finish the current turn before extracting another key,
then compare again. A fresh key must exceed the key being served
but may precede the next sorted key. Its records for today can
be appended after the day header has been read. They are found
directly under $(D,\text{high key})$ on the tournament visit,
so there is no second sort of the header. On a first visit read
the record lists, process all same-turn propagation and supply
any deferred activations.
The activation flag is permanent, so later visits on other
days do not rescan old copies. Repeated mentions of the key
on the same day are skipped by comparison with the last key
served. On a completed day this processes every due event.
A key appended to a header after its sort need never be read
there. Indeed all preexisting reservations due today were in
the header or processed by the local scans. A new same-day reservation
during Join belongs either to the turn in progress or to
a fresh high position, scheduled independently of the
number of its records. Future dates use their own buckets.
Thus between turns on day $D$, every still needed key for a
later day occurs in that day's header. Every remaining turn
of day $D$ is ahead of the cursor and occurs in the unread
sorted suffix or in the tournament. This includes a pending
high activation with no records. The current turn drains its
own newly due records before the block tests. Total linear work
on lists, repeated keys and copies is $O(mw)$.

To verify the filtering within a high turn, fix its position
$x$. Assume the earlier turns have been handled correctly.
Take any other current block $B$ with a physical contact
$xy$ due at this turn, choosing the earliest $y$ in $B$.
Temporarily color each position according as it belongs
to $B$ or not. Every earlier contact has equally colored
ends. For earlier turns this follows from coalescence, and
for earlier tests of this turn it follows from minimality
of $y$. Hence $xy$ is emitted. Indeed the proof of
Lemma~\ref{lem:first} applies to the two color classes, as
its contradiction only uses equality across earlier contacts.
In a small graph a path of earlier outputs would likewise
have equally colored ends. This argument needs no actual
recoloring. To see that skipping keys is safe, imagine
visiting every high key. One absent from both schedules
has no record to drain and no activation to perform. It
therefore gives no candidate, so the preceding argument
excludes a required contact at that key.

Remove candidates internal to the current block of $x$ and
keep only the earliest low key per other block. A temporary
array and list of touched entries suffice. Sort these survivors
and check block membership again before each operation. Once
the first candidate for a block becomes internal, all later
ones from that block remain internal. Newly inserted positions
follow this turn, so the sorted survivors give exactly the
required order. Induction over turns now proves equivalence
to the ordered scan, including a return in the middle of
a turn.

On a completed turn every retained block has coalesced with
the block of $x$. Thus the number sorted is at most the
corresponding decrease in the number of blocks, allowing for
the linear number of new names over the search. A final
interrupted turn contributes at most $O(m)$ further candidates.
These comparison sorts cost $O(mw)$ in total. The digit
passes on headers have a different charge. Write $r_*$ for the number
of rounds entered. For each date
$\tau$ opened, let $h_\tau$ be the number of entries at
the time of its sort. Include repeated keys and keys never
reached because of a hit. Each entry is posted once and
participates in at most one such sort. Thus
$\sum_\tau h_\tau=O(mw)$, and at most $2r_*$ openings cost
$O(mw+r_*R)$ in all, including empty dates. Reservations are
charged when issued. On return, keep the required history and
discard the calendar without draining future buckets.
Together with the forest work this proves~\eqref{eq:U1}.
\end{proof}
\section{Batches near the square root}\label{sec:near}

In the remaining range there can be order $\sqrt n$ batches. We
cannot afford a second logarithm in their cost. Let
\[
 1\le b\le n^{1/1000},\qquad B=b+2,\qquad
 h=s+\lceil\log_2 B\rceil.
\]
For use in both partitions put
\[
 D_* = 2^{1+\lfloor s/32\rfloor},\qquad
 G=B^{120}D_*^4.
\]
Recall that $s=1+\lceil\log_2 w\rceil$. Hence
$2w\le D_*^{32}\le 2^{34}w$ and $D_*^{36}\ge8(w+1)$.
Compute $w,s,D_*$ by doubling and integer division. The test
$B^{10000}\le w$ and the computation of $G$ then take a bounded
number of multiplications. We use T and assume $b\ell^2\le n$.
All batch bounds include every rectangle, the initial state
and at most $b$ more states after successes. Recall $n\le4m$
and $m\le n^4$. Break ties in the searches by the construction
order of the lists and their registrations.

\begin{proposition}[Shared search lists]\label{prop:near}
After the synchronized search a batch takes deterministic time
\begin{equation}\tag{Q1$'$}\label{eq:Q1}
          O(mw h^c)+\widetilde O(\ell B^{140}+n^{4/5})
\end{equation}
for an absolute constant $c$. For $B\le w^{1/10000}$ the time can
be reduced to
\begin{equation}\tag{Q6}\label{eq:Q6}
                              O(mw).
\end{equation}
\end{proposition}

The two sides of a contact have a useful asymmetry. When the row
is a point, the query prescribes a symmetric difference of paths.
In the reverse direction the row can carry a symmetric difference
of paths and the query ordinarily requires several points. We
first reduce this last case to two freely specified points and
one from a small dictionary. We can then use the same binary
partition twice. Storing all the lists in the second partition
explicitly would cost a factor of $w$. Instead we share them by
means of unions. Only at the small leaves of either partition
will we have to search on both axes simultaneously.

\subsection{A common coordinate for high exits}\label{subsec:common}

Call a position of a shell $K$ direct in $K$ if it lies in no
proper shell descendant. In particular the bud of a child lies
outside the child. Recall that cuts with the same date as their
parent have been suppressed. We change the virtual columns,
keeping the array of scan positions and their order.

\begin{lemma}[A common boundary unit]\label{lem:unmarked}
Let $x$ be a direct scan position of $K$ at level $g$.
Write $\iota(x)$ for the tail of its arc if $s_x$ is a
difference, and for the index of its unit label otherwise.
The latter index can be inherited. The first position on
$D(\iota(x))$ is $x$. Take its longest initial segment in $K$.
All its positions are direct scan positions of $K$ at level $g$.
The sum of their labels is
\begin{equation}\tag{P1}\label{eq:unmarked}
  \widehat s_x=\mathbf e_{\iota(x)}+\rho_x,\qquad
  \rho_x=0\quad\text{or}\quad
  \bigl(\rho_x=\mathbf e_{i_K}\ \text{and}\ p_K+g=D_K\bigr),
\end{equation}
where $i_K$ is the original name inherited by $b_K$ when its
auxiliary pair was inserted.
\end{lemma}

\begin{proof}
Recall the paths and the names $i_e$ of Section~\ref{sec:exits}.
A position $z$ carrying a difference with second unit $v$ leads
to the position with first unit $v$ by a sequence of moves
from a neighbor of $\tau_e$ to $b_e$, always with $i_e=v$.
Indeed the initial move is the insertion that creates the
difference. When the position holding $v$ is retired,
\eqref{eq:insert} appends another such move. When it becomes
a difference with first unit $v$ it keeps that first unit.
All the tip contacts used by these moves persist.

Consider a move from a direct position of $K$ and ignore a move
from a bud to itself. By the tip-neighbor properties the tip is
in $K$. It cannot be in a child since the starting position is
outside that child and differs from the tip's bud. The tip and
the starting position have level sum $D_K$. In fact their sum
is at least $D_K$ by pricing. It is at most the date of the
original cut of this tip by the level bound inside that cut,
which lies in $K$. If the bud is in $K$, it too is direct,
since any child containing the bud contains its tip. The
auxiliary mate identity then gives the same level for the
bud as for the starting position. Otherwise the move uses the
unique split pair of $K$, so $v=i_K$ and $p_K+g=D_K$.

In this last case, if $K$ is a proper descendant, $b_K$ itself
may be retired later and never appear on $D(\iota(x))$. The
boundary unit is still $i_K$, since each such retirement
moves the same unit to a new bud without adding a label to this path.

Iterate along the path. Once outside, it never returns, by
the initial-interval property of \eqref{eq:decode}. Every
nonzero label in a shell is scanned, since only the new tip
and retiree are omitted at insertion and both have zero
representation. The sum telescopes to the first unit and the
first unit outside the segment, with the latter omitted at the
end of the path. This proves \eqref{eq:unmarked}.
\end{proof}

For each high virtual exit ($g\ge k+1$) use the sum of the
corresponding scan positions in this segment. This is an
invertible change within the direct positions at that level.
Indeed the old position $x$ is the new column at $x$, plus the
new column at the next position if the segment has length
greater than one. This identity holds already on the formal
scan positions before taking external representations.
In particular all positions in each sum have identical
permission in \eqref{eq:permit}. For the common entrance
and the private link, adjust each linear combination to
coefficient sum one with the zero-exit copy, as in
\eqref{eq:copies}. Suppressed contacts stay zero and each required
private link retains value one. A minor using a step once is
linear in the varying exit
with its entrance fixed. This applies also to a central pair,
and two uses of the same step give repeated entrances.

Use the new columns in comparisons, in handling twins and in
all certificate updates. For realization, test the original
scan positions in the original order. A nonzero test on a
new column has a nonzero test on an original summand or on
the zero-exit copy. To see this with a partly realized chain,
fix the other three positions of the minor and keep their
current representations. Each of the two contacts in the
varying side has form $c+L(s)$ for a linear form $L$.
Expanding both contacts with the same coefficients of sum one
expands the determinant with those coefficients. At a terminal
step the zero exit fails, since no following entrance was selected
and it has no ordinary contacts. An intermediate step may use
that zero exit. Thus the first-success argument following
\eqref{eq:triangle} still gives a successful terminal cofactor.

Here is an explicit implementation. Write $V(x)$ for a contact
of the new virtual copy against the current opposite position.
For a nontrivial segment let $y$ be its second position and
let $0$ denote the zero-exit copy of this step. Read
\[
                     V(x)+V(y)+V(0).
\]
This cancels two occurrences of $c$ and gives the contact
of the old position. If no correction is needed, use $x$ in
both extra reads. To locate $y$, use the second name of $s_x$
as an index in the table of first names. A missing name or a
position outside the innermost shell of $x$ ends the segment.
The latter test uses two ancestry endpoints and one rank.
Keep the side of the central pair unchanged in all three
addresses. The reads are sequential, so their changes of
credit telescope. Charge each trial contact for the three
individual numerical tests of Section~\ref{subsec:exact}
and a constant number of additional scalar operations.

The probes of Section~\ref{sec:local} remain valid. For a
fixed terminal the branching node is common to all direct
positions of $K$, using $K$ if the terminal is direct there
too. The two levels differ. Consequently the choice of short
vectors in \eqref{eq:correction} is common and their coefficients
are linear in $s_z$. We may use \eqref{eq:unmarked} without
expansion. Store the innermost shell of every position by a
traversal of the shell forest. The jump tables following
\eqref{eq:decode} find the first unit outside the segment in
$O(w)$ time per position. Keep also the next position when
it is inside the segment. The preprocessing costs $O(mw)$.

\begin{lemma}[The third point]\label{lem:third}
In a rectangle with nontree rows, every aggregate test can use
a set of tree edges of the form
\begin{equation}\tag{P3}\label{eq:third}
                 e+f+\rho,\qquad
           \rho\in\{0,r_1,\ldots,r_a\},\qquad a\le 2b .
\end{equation}
A zero slot denotes a dummy point outside every path.
The bound on the dictionary holds over \emph{all} states of
this rectangle.
\end{lemma}

\begin{proof}
Put $g=\ell-i$. At most one of two columns compared from the
center can be a high exit. This holds at $g=k+1$ by the form of
a central pair. For $g>k+1$, the row in the next rectangle paired
to such an exit of $H$ sees only exits at $g-1$ of $H$. Since
$H$ is open, $t_H<k+1\le g-1$, and the row is unchanged by the
pivots. Following the already chosen nonsingular minors forces
a central pair of $H$. Two different shells would force different
central pairs. Two copies of the same step would give identical
rows in the next rectangle. This reasoning uses the descent from
the center even when $t_H\ge i$.

All other columns use at most one tree edge. If $t_H<i$, the
test of Section~\ref{sec:forced} needs the high exit alone, so
its two edges fit in $e,f$. Suppose $t_H\ge i$ and a permitted
high exit still needs two edges. By \eqref{eq:unmarked} its
direct shell $K$ satisfies
\[
               p_K=D_K-g\le\ell-2-g=i-2<t_H .
\]
Hence $K$ contains the current terminal by \eqref{eq:permit},
including the possibility $K=H$. On that ancestor chain $D_K$
strictly decreases toward the terminal while $p_K$ does not
decrease. Thus there is at most one such $K$ for $H,i$ and just
one possible boundary name. Permission can only shrink. Thus a
new name is needed only at the first update with $t_H\ge i$,
since $p_H\le p_K<i$. This update must consume the step at $i$
even if several steps of $H$ are taken at once. Its record uses
one of the two selected slots at level $i$. The two slots give
at most two new names per success, including updates of different
shells. Keeping every name ever inserted proves the bound.

Here is a way to find the names. For each direct position
requiring a second name, record the subtree interval of $K$,
indexed by $i=\ell-D_K+p_K$ and labeled by $i_K$. At a fixed
$i$ the intervals are equal or disjoint, by the strict decrease
of $D_K-p_K$ along ancestor chains. Equal intervals have the
same name. Sort by $i$ and left endpoint. For each level with
$t_H<i\le t'_H$ look in its subarray for the last left endpoint
at most the rank of the new terminal. Test the right endpoint
if found and insert the name on a hit. This suffices
since every required $K$ contains the terminal. Keep each entry
in its order of insertion and use a sorted auxiliary list of
names with these indices. An unused slot represents zero.

The sort costs $O(mw)$. Each update has $O(\ell)$ selected
records. Group them by shell and take the last step in each
group to locate its terminal. A binary search takes $O(w)$ per
crossed level. At any state the groups and dictionaries for
all preceding updates can be rebuilt by comparison sorting
$O(b\ell)$ records in $O(b\ell w)$ time. Thus even a full
replay in each state costs $O(b^2\ell w)=O(mw)$, since
$b\le n^{1/1000}$ and $\ell\le\sqrt n$. For a query cancel
repeated names in the two columns. If three remain, at least
one is in the dictionary. Find it by binary search in $O(\log B)$
time. With fewer than three use the zero third point.
\end{proof}

\subsection{The two numerical tests}\label{subsec:exact}

For an individual value, in each state use the initial tour and
the exact cumulative matrix in \eqref{eq:residual}. In a rectangle
write $P,Q$ for the old pivot lists, of length at most $2b$.
Append the two rows and two columns in order of commitment,
saving each slot's step, shell and four initial token ranks,
padded as below. A later extension may change the entire path decoded
from a shell, but leaves these old choices intact by
Lemma~\ref{lem:panel}. Preparing even the last realized positions
afresh when appending costs $O(\ell^2w)$ per success by
Section~\ref{subsec:fixed}. Thus each entry of $A[P,Q]$ takes a
bounded number of scalar comparisons and field operations.
By \eqref{eq:tour}, the variable probes defining $A[y,Q]$ and
$A[P,x]$ use at most four scalar rank coordinates each. Pad missing token pairs
with duplicate zero ranks. For variable $r$ and fixed $u$ one
can write $[u<r]=1+[r<u+1]$ over the binary field, also at ties.
Thus we can use strict comparisons with $r$ on the left.
The constant terms cancel in comparisons against an even tuple.
Cutting at the opposing thresholds gives $O(B)$ intervals per
coordinate, retaining old boundaries. Each interval supplies a
fixed binary vector on the opposing pivots. For example, sort
the thresholds and use the left endpoint in each nonempty
interval to evaluate its vector. Correct the sum of the four
vectors at up to two exceptional entries from one shell, by
adding the corresponding singleton for each mismatch. At a
specified level that shell can supply only one chosen exit and
one chosen entrance. The mismatch is found by comparing the
ordinary value with the same-shell or private-link rule.
Thus on either side a code is a tuple of interval and
singleton indices,
with at most $O(B^8)$ possibilities. Include the empty code.
The correction
\[
                  A[y,Q]A[P,Q]^{-1}A[P,x]
\]
can be tabulated within $O(B^{18})$ operations per state
and rectangle. To see the cost of elimination explicitly, let
$X$ have one row per possible single summand on the left and
$Y$ one column per possible single summand on the right.
There are $O(B)$ intervals and singleton indices. Form
\[
             \begin{pmatrix}A[P,Q]&Y\\ X&0\end{pmatrix}
\]
by scalar contact tests and the comparisons defining the
intervals. Replay the two-by-two pivots in chronological order.
Each pivot is nonsingular by \eqref{eq:minor}. Its inverse is
its adjugate divided by its determinant, with constant scalar
cost. For each entry of the new array read its old value,
the two entries of its row and column at this pivot, and apply
the two-by-two Schur formula. This uses $O(B^2)$ operations
per pivot and $O(B^3)$ in all. The resulting lower right
block is $XA[P,Q]^{-1}Y$. With at most six summands per
side, bilinearity gives each correction by adding at most
36 entries. Even writing out all pairs of codes fits the
stated bound. Interval location and
lookup of a pivot from a given shell take $O(\log B)$ time by
binary search. The codes handle
realized exits by Lemma~\ref{lem:two}. This gives the true
individual test, with no excluded rows.

For an aggregate search separate the private cases as in
Section~\ref{sec:walk}. For a pending ordinary row $y$,
$A[y,Q]$ needs \emph{no} exceptional entry. Indeed, if $y$ is
an exit of $H$ then $t_H<i$, while choosing either the high
exit at $\ell-i$ or the entrance of step $i+1$ would violate
this inequality. A direct row or a source needs no adjustment
either. The four interval indices now suffice, giving a cell
$C(y)$ among $O(B^4)$ possibilities. For one or two queried
columns, denoted collectively by $x$, the required bit on
eligible rows is
\begin{equation}\tag{P5}\label{eq:aggregate}
                    a(y,x)+d_{C(y)}(x).
\end{equation}
Here $d$ is the sum of the tabulated Schur corrections and $a$
is the raw physical value. A private column with spent predecessor
has zero raw value on remaining rows. Private columns with
unspent predecessors use the separate support test. In particular
Section~\ref{sec:walk} uses single-column requests when one
support is confined to a color. This avoids mixing a private
support lookup with an ordinary sum. Whenever a same-shell value
could disagree with the raw contact, the affected rows belong
to the color excluded in Section~\ref{sec:forced}. We impose
\eqref{eq:aggregate} only on eligible rows.

If the rows are tree positions, write $(e_y,f_y)$ for their
two points. A query gives a symmetric difference $W$ of constantly
many paths. The two bits of the raw value are
$[e_y\in W],[f_y\in W]$. If the rows are nontree positions,
write $W_y$ for their path differences. By \eqref{eq:third} the
first two bits are $[e\in W_y],[f\in W_y]$ and the remaining
bit is $[\rho\in W_y]$. We treat this last bit together with
the correction. On the four row axes it adds only $O(B)$
boundaries altogether by \eqref{eq:tour} and Lemma~\ref{lem:third}.
The two column codes, the index of $\rho$ and a bit $\alpha$
for the sum of the first two bits form an index $\lambda$ with
\begin{equation}\label{eq:index-count}
                     O(B^{8+8+1})=O(B^{17})
                     \quad\text{possibilities}.
\end{equation}
For a disabled column use a code representing the zero vector.
Four identical interval terms and two identical singleton terms
cancel in characteristic two. Compute both indices, for
$\alpha=0,1$, once per search.

For clarity, the following numbering gives a slightly smaller
range than \eqref{eq:index-count}. After $t$ updates, each of the
$2t$ pivot slots supplies four upper thresholds, four lower ones
and four for a possible third point. Taking their common refinement,
with repeated cuts allowed, gives $24t+1$ interval slots. Including
$2t$ genuine pivots and $2t+1$ singleton slots with padding, the
augmented matrix has side $r_t=28t+2$. Use its indices from zero
as digits. A column contributes four interval and two singleton
digits, so two column codes $c,c'$ satisfy $0\le c,c'<r_t^6$.
Number the third point by $0\le j<r_t$, allowing unused positions.
The two consecutive indices are
\[
   \alpha+2\bigl(j+r_t(c+r_t^6 c')\bigr)
       <2r_t^{13}\le 2(28 B)^{13},\qquad \alpha\in\{0,1\}.
\]
They share the two rank conversions. Repeated division with
remainder recovers all digits. Even at an unused index every
resulting matrix access $a r_t+b$ is below $r_t^2$.
See \code{Tests/Address13.lean} for the arithmetic details.

The first step in searching for a row is to return
$O(w)$ nodes whose lists together cover the requested ordinary
rows. Every registration reached must be from this rectangle.
On each ordinary node the same $\alpha$ must apply to all its
registrations. A small list is returned directly, with no
prescribed bit. Repetition is harmless. Pending status and
color exclusion are tested when searching these lists.

\subsection{Sharing the second coordinate}\label{subsec:share}

We give a common partition for the two orientations. Its input
is the binary cluster tree $\mathcal C$ of
Section~\ref{subsec:clusters}. Write $E(U)$ for the edge set of a
cluster, and $E(0)=\varnothing$. We shall also use regions
$E(U)\setminus E(V)$ for a descendant $V$ or $V=0$.
Such a region occupies at most two leaf intervals and its boundary
is contained in the at most four boundary vertices of $U,V$.
All the tests below on a specified edge and a fixed number of
paths take constant time.

The original preorder can also be recovered from the saved
intervals. Root the same augmented tree at its new vertex
and traverse the tree in any order. For each original vertex $x$
let $e_x$ be the entering edge, and read the left endpoint
$L_x$ of the saved interval $I_{e_x}$. The side of the cut
away from the root is independent of the traversal. Thus $L_x$
is at most the old preorder number of $x$. The entering edges
are distinct and the saved left endpoints form a permutation
of the preorder numbers. Summing gives equality throughout.
This takes linear time. A fixed number of separate copies
of the cluster data, one for each consumer, costs $O(mw)$.

\paragraph{Types and restrictions.}
Fix a vertex $o$ of the expanded tree. The type of an edge in a
region records its membership in the paths from $o$ to the
boundary candidates. Include $o$ itself and pad to five positions
by repeating $o$.
A path difference without an endpoint mark in the region selects
a union of types. Indeed the odd vertices of its restriction are
boundary candidates, and summing the paths from $o$ to these odd
vertices gives the restriction. As in Section~\ref{subsec:clusters},
mark only the first occurrence of each odd vertex among the five
candidates. At most three incident edges per candidate need
testing. The scalar product of this mask with the type, over
the binary field, gives the membership bit.

A type in a smaller region determines the type in a containing
one. To restrict one of the defining paths of the latter, its odd
vertices inside the smaller edge set are again among the boundary
candidates of that set, with $o$ allowed as an additional candidate.
In fact a boundary candidate of the larger region cannot be an
interior vertex of the smaller one. It is incident either to an
edge outside the larger region or to no edge in it. Compute the
odd vertices by the same constant number of incident-edge tests.
This gives the transfer of types by a constant number of bit
sums. Unused types may be given arbitrary consistent transfers
on edges with no representatives.

\paragraph{Sampling a collection of lists.}
The following construction is used twice. Call the list identifier
its owner. For each occurrence mark either its point or the
designated incident edges of the endpoints of its path difference.
Use the dummy edge for a zero point. Count repetitions. For
instance, always take nine marks, repeating a point nine times,
or taking the two endpoints of each of four paths and an extra
mark at $o$. Pad by paths of length zero. Sort the marks of
all owners by owner and leaf rank and sample every $G$th
entry in this array.
For each owner, even an empty one, retain the root of $\mathcal C$, the
sampled leaves and the lowest common ancestors of consecutive
sampled leaves of this owner. The retained vertices with nearest
retained ancestors as parents form a virtual tree.
They are closed under lowest common ancestors. In fact every fork
having a sample in each child is obtained at the unique gap between
the last sample in the left child and the first in the right one.
Duplicate samples at one leaf create only one retained leaf.

At every retained $U$ internal in $\mathcal C$ consider its two
physical children $P$, even if $U$ has no virtual children.
There is at most one immediate virtual child $V$ on this side, by
closure. Use $V=0$ if absent. The side consists of the terminal
region $E(P)\setminus E(V)$ and, when present, the continuing
subtree at $V$. Ignore empty regions. A terminal contains no sample
and hence fewer than $2G$ marks, since each of its two intervals
is sample-free. A retained leaf is a separate terminal on one
edge, possibly with arbitrarily many marks. On such a leaf the
membership bit is always determined directly. For $M$ occurrences
and $R$ owners there are $O(R+M/G)$ virtual vertices and terminal
regions, even when all the samples coincide.

Here and below initial sorts are simultaneous radix sorts. For
clarity, the virtual parents and the terminal locations for all
input marks can be constructed without a separate tree search for
each mark. Give each retained vertex an entry and an exit at the
ends of its half-open interval of inorder keys. Sort these events
and the location requests by owner and key, with exits first in
decreasing depth, entries next in increasing depth and requests
last. Maintain the deepest open vertex. On entry store it as the
parent of the new vertex, with a null parent for a root. On exit
return to the stored parent. Nested intervals give the claimed
parent and the deepest retained ancestor at every request. The
side of the request there determines its terminal. Retain the
last open vertex at each distinct event key for later predecessor
queries. A second pass can locate any additional requests made
using the first answers. The number of marks and pairwise
lowest common ancestors requested per occurrence is bounded.
These simultaneous sorts and scans cost $O(n+R+M)$. Indeed
owner identifiers are consecutive, and every key used here
is polynomially bounded in $n$. A fixed number of stable
counting passes of radix $n+R+M+1$ suffices, including
initialization.

\paragraph{The first partition.}
Start with one owner per rectangle and the first coordinate.
The following two descriptions give $O(w)$ known-bit lists per
query and a bounded number of small lists on which the bit is
left undecided.
\begin{itemize}
\item For point rows store the rows of each visited subtree and
each terminal by type. A query descends through a virtual child
only when it contains a mark of $W$. At an unmarked child or
terminal take the prescribed type lists. At a marked terminal
other than a retained leaf take the small list of all its rows.
At a retained leaf compute the exact bit.
\item For path rows send the row into each virtual child with a
mark of $W_y$. At every unmarked part of a visited vertex store
it by its mask. At a marked terminal store it in the small list,
or by its exact bit at a retained leaf. A point query follows
the single route to its terminal and reads the lists belonging
to that route. For a mask list the type of the point specifies
the bit. At the terminal take also the marked rows as above.
\end{itemize}
Each occurrence visits $O(w)$ vertices, since it has a bounded
number of marks. At a visited vertex one can inspect all its
parts and all the marks in constant time. We may scan the
ancestor chain of each mark separately, using one slot per
mark, depth and part. Count repeated visits with multiplicity.
Every returned row is in the requested rectangle. Each needed row occurs in some list
and every prescribed bit for it is correct. The static list
count is $O(\ell+m/G)$ and the sum of the list sizes is $O(mw)$.

\paragraph{The second partition.}
Use each known-bit list as a new owner and apply the same sampling
rule to the second coordinate. We need just a constant number of
selections in each such virtual tree. First describe the selections
when $W$ is a query and the second coordinate is a point.
Create a node for each type of a full virtual subtree and of a
terminal. A full node is a union over the child and terminal types
mapping to its type. Terminal type lists are ordinary lists.
We also need unions for differences $E(U)\setminus E(V)$ along
a chain of virtual ancestors. Each such difference is the union
of the side parts on the chain, including the terminal on the side
of a continuing child. We store the unions by type of the
difference, using the transfer just proved.

Given the marks, take the root, their deepest retained
ancestors and the deepest retained ancestors of their pairwise
physical lowest common ancestors. This is the compressed tree
needed for the search. Indeed the common retained ancestors
of two marks are exactly the retained ancestors of their
physical lowest common ancestor. This also handles a mark
whose route stops on the route of another. Order these
constantly many vertices by containment of their leaf
intervals. At each inspect the terminals and
the unmarked child subtrees. For a marked child $U$ leading to the
next compressed vertex $V$ the entire difference
$E(U)\setminus E(V)$ has no mark. Otherwise a mark would stop
before $V$ or a branch would intervene. Take this difference by
the following rule. Marked terminals use the small lists or the
retained-leaf rule of the first partition.

\paragraph{Covering a chain.}
Write $D=D_*$ for this paragraph. Use step sizes $p=D^i$,
$0\le i\le36$. For a virtual vertex $v$ at depth a multiple of
$p$, store the type unions for the difference between its
ancestor $dp$ steps up and $v$, for $1\le d\le D$ whenever
the ancestor exists. The ancestor endpoints can be read by a
second entry and exit scan with an array indexed by active depth.
This array may be shared across owners. Write only the depths
entered on the current path. For each vertex and scale also
record the ancestor at the largest aligned depth not exceeding
its depth. The scan takes $O(D)$ time per virtual vertex.
Divide an arbitrary chain into aligned intervals in base $D$.
Starting at each end take the remaining steps to the next coarser
boundary, if it lies in the interval. Once both ends are aligned,
pass to the next scale. If no coarser boundary lies inside, one
interval at the current scale suffices. The middle disappears
after at most 37 scales because the height is at most $D^{36}$.
Thus only a bounded number of differences are needed. An
ancestor on the route from the lower end can be retrieved by
these same jumps, decomposing its distance upward by the digits
up to the first alignment and then down the scales. Equivalently,
decompose the interval of depths first and follow its pieces
from the deeper end, each of which starts at an aligned depth.
The masks for the differences take constant time. There are
at most two end pieces per scale. Thus the selections can be
formed by inspecting all ordered pairs of compressed vertices,
the two sides, and at most $3+2\cdot37$ choices per pair
and side, including full subtrees and terminals. Discard
inapplicable choices. All addresses are computed by a bounded
number of operations on depths, powers of $D$ and the jump
array.

Call the search from a selected union to its constituents
the forward search. For path rows we shall use the reverse
search. We bound both degrees and the common depth.
Write $R(v,p,d)$ for such a difference,
$B(v,p)=R(v,p,1)$. A unit block uses just the other parts of the
parent. A larger block $B(v,pD)$ uses $R(v,p,D)$. For $d>1$
combine $B(v,p)$ with $R(u,p,d-1)$, where $u$ is $p$ steps
above $v$. Transfer the constituent types separately. Forward
degree is bounded since the number of types is constant.
In reverse, distribute a block to the $d$ choices along a chain
with the $d$th choice reached in $O(d)$ steps. To pass from
$R(u,p,d-1)$ to the descendants $v$ at distance $p$, use a copy
of the virtual tree between successive depths divisible by $p$,
for each $p,d$ and type. Different starting vertices at this scale
use disjoint arcs by alignment. Transfer the type at the end of
the route. These copies have bounded degree and total size
$O(D)$ per virtual vertex.

Form the chain of choices only through values of $d$ for
which the indicated ancestor exists. To check the height,
put $H=8(w+1)$ and orient the arcs as in the reverse search,
from a constituent to its union. A full subtree at depth $j$
has weight $H+1-j$, and a terminal of that vertex has weight
$H-j$. For $p=D^i$
give a difference or a copy weight $H+2+i$ plus the following
increment.
\[
 \begin{array}{ll}
  R(v,p,d) & 2dp,\\
  \text{copy of }B(v,p)\text{ for choice }d\ge2 & 2p+d-1,\\
  \text{copy of }R(u,p,d-1)\text{ at distance }0<e<p
      & 2(d-1)p+e .
 \end{array}
\]
The increments increase on both kinds of distribution and
at their final step to $2dp$. The change from $R(v,p,D)$
to $B(v,pD)$ keeps the increment and increases $i$.
Thus every arc increases weight. For a stored difference or
a copy on its chain of choices, $dp\le H$. In the last row
$(d-1)p+e\le H$ even for an unfinished route. All weights
are at most $3H+38$. The same bound on path length applies
in either orientation. Each fan can be made binary by
constant-size trees, preserving depth $O(w)$.

\paragraph{Reversing the roles.}
For path rows, compute the bounded set of second-stage selections
for $W_y$ for each desired bit, using the offline locations.
Register the row at the selected nodes in a separate copy for
that bit and reverse the arcs. Give each such node an extra
child for its own list of registrations. In the forward search
the terminal type of a point is reached from a selected node
exactly when the point belongs to the selected region and
has the prescribed type there. Necessity follows from
inclusion and transfer of types. For sufficiency, expand the
union along a constituent containing the point. Its actual
type maps to the prescribed one. This descent ends at the
terminal containing the point. Reversing the route proves
that a point query can read the two copies starting at
its terminal type. Keep a separate small list at each marked
terminal other than a retained leaf, consulted when the
point is there. Both orientations thus give the sum $\alpha$
of the two known bits, or leave the bit undecided at a
small list. Small lists are searched on original coordinates.

At either stage each registration in a small list has a
witnessing mark in its terminal. Distinct input occurrences
have different mark records even at identical ranks. A
bounded number of registration slots per occurrence and
terminal suffices. In the first stage the depth is fixed
there, so a mark can contribute only the bounded number
of parts at that depth. In the second stage use the bounded
set of choices just described, with at most 32 types and
one small list per choice. Hence the physical length is at
most $c_0G$ for an absolute integer $c_0$, counting repeated
registrations. A retained leaf needs no such bound.

For an explicit bound, each of the nine
first-coordinate marks uses at most five parts at a given depth,
the full subtree, its two terminals and its two child subtrees.
On the second coordinate there are at most $9^2+1=82$
compressed vertices, counting the root and allowing a mark
to be paired with itself. Thus $2\cdot82^2\cdot77$ choices
suffice for a path difference and three for a point, including
the small list. Allow $33$ slots per path choice and one
additional slot for a first-stage terminal. Since a small
terminal has fewer than $2G$ marks, we may take
\[
 c_0=2\cdot9\cdot5(1+33\cdot2\cdot82^2\cdot77)
\]
for path rows and $2\cdot9\cdot5(1+3)$ for point rows.
These are bounds on multiplicities. The lists themselves
use their actual lengths. In a fixed layout direct unused
registration slots to an isolated ordinary list unreachable
by any query. Give these slots the same original row number
so this list too belongs to one rectangle. If there are no
rows there are no slots. Include the unused slots in $Z$
below.

The sum of the first list sizes is $O(mw)$ and each occurrence
in them requires only constantly many second registrations. The
number $N$ of nodes, lists and arcs before numerical replication,
and the total number $Z$ of registrations, therefore satisfy
\begin{equation}\tag{Q3}\label{eq:lists}
 N=O\bigl((\ell+mw/G)D_*^2\bigr),\qquad Z=O(mw).
\end{equation}
For example, enumerate the scales, the $D_*$ choices and
the bounded number of types and copies at each virtual vertex.
The ancestor array and at most two child pointers locate
the endpoints of each arc. Testing all pairs of choices still
costs only $O(D_*^2)$ per vertex. The storage for a list uses
its actual length, obtainable by counting registrations in a
first pass. All static preparation so far costs
$O(n+mw+(\ell+mw/G)D_*^2)$, including the array scans.

\paragraph{Locating all terminals together.}
Attach each sorted event catalog for a second tree to the
first-tree vertex that owns its list. There are constantly many
per vertex. A query needs the predecessor of the same second
point or designated mark, and of the same pairwise ancestor
keys, at all visited vertices. The visited vertices and their
ancestors form a subtree of size $O(w)$.

Use fractional cascading~\cite[pp.~141--142]{CG}. At each vertex merge its own
catalogs with entries $2,4,6,\ldots$ of each augmented child
catalog, numbering from one. Fix the tie order and search
past equal keys. For each gap store the number of each
catalog's contributions to the preceding prefix, including
zeros at the initial gap. A count $a$ from a sampled child
gives child rank $2a$ or $2a+1$, since its next even entry,
if any, is too large. One comparison suffices, including on
ties. The sum of augmented lengths is at most the sum of
the original lengths plus half the sum of augmented lengths.
Linear merges and gap counts therefore cost linear total
time including the tree size. A root binary search and all
transfers take $O(w)$ time for the bounded family of keys.
The compressed-tree
selections add only constant work per first-stage list. There
is no separate predecessor search per registration.

\subsection{Queries on a union graph}\label{subsec:union}

The following accounting will also be used for the smallest
batches. Fix a directed acyclic graph of binary unions over lists
subject to deletions and color merges. A query asks for one
remaining member outside a specified color $D$, using a nonexistent
color for no exclusion. At each node store one of three assertions.
\begin{enumerate}
\item Nothing is known.
\item All remaining members have color $C$, possibly with none left.
\item The set is empty.
\end{enumerate}
Compare colors by stable references to original positions, including
positions subsequently deleted. Keep the current names explicitly
by moving the smaller class on each merge, including historical
members in the sizes. A total of $O(mw)$ work suffices across
all names, since they are shared by all lists.

At an empty node or one recorded as monochromatic in the current
color $D$, return failure immediately. Otherwise search the
children in order, returning on the first success. At a terminal
consult the list. On failure of all tests advance the assertion.
An unknown node becomes monochromatic in $D$, and one previously
known to have a different color becomes empty. With no exclusion
a failure directly gives emptiness. These assertions persist
because colors only merge and members only disappear.

For $z$ nodes, $q$ queries, $p$ successful queries and maximum
path length $d_0$, counting each list inspection as one operation,
total time is
\begin{equation}\tag{Q2}\label{eq:unions}
                          O(z+q+p d_0).
\end{equation}
Every failed recursive exploration beyond an immediate test
advances an assertion, at most twice per node. The successful
explorations for one query form one path. All other calls are
top-level calls or boundedly many children of calls already
counted. Start the stack with the root and append records
as needed. The iteration bound requires no advance initialization
of stack cells. When a query examines several roots, charge
each initial test but only one successful path, since the
first success ends the search.

\subsection{Ordinary lists}\label{subsec:ordinary}

For each numerical state use a copy of the ordinary union
records for every index $\lambda$ in \eqref{eq:index-count}.
A small list is always consulted directly. At an ordinary node
put in a copy exactly the registrations giving one in
\eqref{eq:aggregate} for the specified $\alpha$, correction
codes and third point. This is a fixed set apart from deletions
within the state. Thus \eqref{eq:unions} applies to each copy.
Only the assertions, lists of bin references and their cursors
will be copied. Pending flags, current color names, original
bins and their members are shared. Apply the color exclusion
at query time.

For a list of initial size $M$, sort its four row axes and
divide each into consecutive parts of size
$1+\lfloor M/p\rfloor$ except possibly for the last part,
where $p=B^{20}$. There are at most $p$ parts per axis. Break
ties by registration number. Intersect the four partitions
to get at most $p^4$ bins. A comparison boundary for a pivot
or third point can split at most one part on its axis. Mark
all registrations of such a part and use them individually
from then on. Old boundaries are retained, so marks persist.

Prepare a singleton bin for every registration. In each
state list all the original bins and, for each boundary,
the singleton bins from its split part. Allow repeated
references to one singleton. Repeated marking has no effect.
When consulting an original bin skip its marked members. The
singleton references test only the pending flag. If an original bin
has an unmarked member, then none of its four defining parts was
split, so \emph{every} initial member has the same comparisons as
that member. One saved initial member suffices to classify the bin,
even after deletion. A bin with no initial member can be skipped.

There are $O(B)$ boundaries in all on each axis. Simultaneous
radix passes by list and coordinate, and then by bin, take
$O(n+Z+N)$ time. The formal implementation reserves
$\Theta(mw)$ registration slots including unused ones. Even
initializing a direct directory for every bin, including empty
bins, fits this budget. Indeed, \eqref{eq:lists} gives
\[
 (N+1)p^4=O\bigl(mw+\ell B^{80}D_*^2\bigr)=O(mw),
\]
since $\ell\le\sqrt n$, $B\le3n^{1/1000}$ and
$D_*^2=O(w^{1/16})$. In each state find the split part by scanning
at most $p$ parts per boundary. The number of bin references
per list before copying is
\[
                     O\bigl(p^4+B(1+M/p)\bigr).
\]
One can preassign the space for a boundary by using
$1+\lfloor(i+M)/p\rfloor-\lfloor i/p\rfloor$ slots for a list
starting at offset $i$ in the array of registrations.
This is sufficient and the differences telescope.

For each $\lambda$ select the references giving bit one,
using \eqref{eq:aggregate} with the prescribed first two
bits. Allow $O(B)$ work per reference even in each copy,
by scanning the cut comparisons. Over all states, including
the graph copies and the unreplicated scans, the work is
\begin{equation}\tag{P7}\label{eq:bin-work}
 O\bigl(NB^{99}+ZB^{20}/p+Z+n\bigr)
      =O(mw)+\widetilde O(\ell B^{99}).
\end{equation}
Indeed $99=1+17+1+4\cdot20$, for the states, the indices,
the tests and the bins respectively. The factor $B$ from
the number of split parts gives $20=1+17+1+1$ in the term
with $M/p$. Use $D_*^2B^{99}/G=B^{-21}D_*^{-2}\le1$
in \eqref{eq:lists}.

\paragraph{Lazy color tests.}
We use the following rule twice. A list of sets admits
deletions and color mergers. A call to one set returns
either an empty answer, a member certifying that all its
members have the same color, or two members of different
colors. The latter answer always suffices for the full
list. Save two cursors $l\le r$, both initially at the
start. The sets before $l$ are empty and the union before
$r$ is monochromatic or empty. Both assertions persist.

Seek the first nonempty set at $l$, advancing past empty
sets and raising $r$ to $l$ if necessary. Stop on any
two-color answer. If the end is reached report emptiness.
Otherwise hold the witness $x$ from $l$ and raise $r$ past
$l$ if needed. Starting at $r$, skip empty sets and those
certified to have the color of $x$, advancing $r$ each time.
Any other nonempty answer supplies two colors by itself
or together with $x$. If $r$ reaches the end return $x$
with a monochromatic certificate. This proves the cursor
invariants. Each call costs a constant number of set
inspections plus at most one per cursor advance.

Use this rule inside each bin, where the sets are individual
registrations. Keep these cursors throughout the batch.
Use it again on each list of selected bin references, with
fresh cursors for that list. Changing a cursor inside a bin
requires no update of the lists referring to it.
The witnesses decide every single-color exclusion. The cost
beyond constant time per visit is covered by the initial
list sizes and \eqref{eq:bin-work}.

There are $O(m+b\ell)$ aggregate tests by Section~\ref{sec:compare}.
Each starts $O(w)$ union queries but stops at its first success,
so the number of successful union queries is $O(m+b\ell)$.
By \eqref{eq:unions} even depth $O(w)$ on successful queries
therefore costs only $O((m+b\ell)w)$ in total. This completes
the ordinary-list accounting.

\subsection{Small lists with local colors}\label{subsec:small}

For \eqref{eq:Q1} we can spend a fixed power of
$h=\Theta(\log(2G))$ per registration or visit.
Indeed $120\log_2 B+s/8\le\log_2 G\le120\log_2 B+s/8+4$
by the choice of $D_*$. Rebuilding the
$O(G)$ registrations of a list at each numerical state could
multiply $Z$ by $B$. We describe how to keep the large part
of its index throughout the batch.

\paragraph{Local colors.}
Initially each registration in a small list has a different
positive local color. Use zero for a locally deleted
registration. The surviving local classes refine the global
colors, using the historical names even for positions which
have ceased to be pending. The local list can therefore lag
behind the global deletions and mergers.

In one visit, start with no local exclusion. Request a candidate
outside the current local exclusion by the procedure below.
If there is none, report failure. If its original position is
no longer pending, delete the registration locally and retry.
Otherwise, if the global color is allowed, return the position.
The remaining case is a hit in the excluded global color $D$.
Exclude the candidate's local class if this is the first such
hit. On each further hit unite that class with the excluded
local class, exclude the result and retry. Throughout this
visit every locally excluded registration has global color $D$.
Unions remain valid across visits, as global names can only
coalesce. Each visit pays for at most one initial hit in $D$,
and the other retries over all states consume at most $Z$
deletions and $Z$ unions. On a union retain the name of the
larger class and move the smaller one, using historical sizes
and keeping deleted entries on the class lists. A moved entry's
class at least doubles. Thus in a list of actual length $a$
the number of registrations initialized, deleted or visited
in moves is $O(a\log(2+a))$. On summing we get $O(Zh)$.
Use the actual lengths for dense allocation.

\paragraph{Two tests for a registration.}
For this visit let $a_i$ denote the bit $\alpha$ of
registration $i$, the sum of the first two bits on the
initial tour. Keep any third point in the correction, as in
Section~\ref{subsec:exact}. Write $Q_i$ for the resulting bit
of \eqref{eq:aggregate} before testing eligibility. Evaluate
this formula even on ineligible rows. In one cell of the
four-axis cuts, both the Schur correction and the third-point
term are constant. Thus for two rows in that cell
\[
                           Q_i+Q_j=a_i+a_j .
\]
By Section~\ref{subsec:exact}, $Q_i$ is the required answer bit
for every eligible row.

We also use a bit $P_i$ computed from the current tour.
Freeze the pending flag at the start of each numerical
state. It covers all currently pending positions and is set
only at positions present in that state. To do this in constant
time per deletion, number the states starting at zero. Initially
store zero at pending positions and one elsewhere. On deletion
in state $t$ write $t+2$. The frozen flag tests for zero or
$t+2$. Increment $t$ only after processing the deletions that
precede the next state. No pass over the positions is needed.

Put $P_i=1$ if the flag is clear or if the row and an enabled
query column belong to the same shell. Otherwise evaluate
the corrected contact on the current tour, adding the
contacts for two enabled columns. In this last case the row
was pending at the start of the state, so it has no exceptional
contact with the pivot columns. Its initial contacts with
the enabled columns are physical ones. In the notation of
\eqref{eq:tree-residual}, the probes $y,x$ have
$M_{yx}=s_y^\top C s_x$. The two terms $h_y^\top s_x$
and $s_y^\top h_x$ vanish since each nonzero correction is
supported in its own maximal shell, disjoint from the other
probe's original names. This remains true after shortening
both corrections by \eqref{eq:correction}. Hence the current
contact is just $\widehat y^\top C'\widehat x$ with the
shortened vectors. It agrees with the cumulative calculation
even if the row has since been deleted. Eligible ordinary
rows have the frozen flag set and avoid the same-shell
exception by Section~\ref{sec:forced}.
We have
\[
 Q_i=1\ \Longrightarrow\ P_i=1,\qquad
 i\text{ eligible and }P_i=1\ \Longrightarrow\ Q_i=1 .
\]
Thus the local search may return a positive $P_i$ outside
the local exclusion, or certify that every positive $Q_i$
among the locally surviving registrations is locally excluded.
These alternatives suffice even for lists containing stale rows.

\paragraph{Dyadic products.}
Sort the four axes of the initial tour in each list, breaking
ties by local index. Represent a strict threshold by the number
of values below it, found by binary search. Use dyadic intervals
on the zero-based ranks, extending the range of each axis to
a common power of two of size $O(G)$. The extra ranks need no
initialization. A product has one such interval on each of the
four axes. A point belongs to $O(h^4)$ products.

Mark the nonleaf ancestors of each threshold position, including
its parent and the root. Clamp a position just beyond the root
interval to the last rank. We may share the marks among all four
axes. A dyadic interval containing ranks on both sides of a
threshold must be marked. A product of unmarked intervals
therefore has all its registrations in one correction cell.
Marks persist because the old cuts are retained and the ranks
are those of the initial lists.

In each state list the root interval and both children of
each marked interval. There are $O(1+Bh)$ entries, even if
we list the same children again for every threshold that
marks the parent. Form all fourfold products of this list.
Every registration lies in one of the resulting products
whose intervals are all unmarked. Indeed, on each axis
descend toward its rank until reaching the first unmarked
interval. A leaf is always unmarked.

\paragraph{Edges and representatives.}
For every product keep a binary tree on a fifth axis, the
local indices. The leaves stand for the registrations belonging
to the product. Each node stores at most two locally surviving
representatives, one for a nonempty monochromatic set, two of
different colors when possible. Choose them from the two child
summaries. If any member below a node avoids the local exclusion,
some stored representative at that node does so as well.
Register as edges all pairs consisting of one representative
from each child. On any change at a registration recompute
the affected ancestor summaries from the bottom up. This visits
$O(h^5)$ nodes. We use the sparse arrays described in the
introduction, indexed by dyadic levels and interval numbers.
Only paths from actual registrations need to be written.

In the persistent edge index consider only products whose
intervals are all unmarked. Ask for an edge with both local
colors allowed and
\begin{equation}\label{eq:edge-test}
                              a_i+a_j=1 .
\end{equation}
If found, at least one endpoint has $Q=1$, so testing $P$
on the endpoints gives a candidate. Otherwise, the raw bit
is constant on the locally allowed survivors of each such
product. To see this induct on its fifth-axis tree. If both
children contain an allowed survivor, an allowed edge connects
the two summaries. Its ends have equal raw bit, so the two
constant values agree. This proves the claim, and $Q$ is
then constant on the same set.

Use a second index on the root representatives of the
$O((1+Bh)^4)$ products listed for the current state. Ask
for an allowed representative with $P=1$. If this also fails,
any allowed survivor with $Q=1$ would lie in a listed product
of unmarked intervals, whose root would have an allowed
representative with $Q=1$ and hence $P=1$. This contradiction
proves the required failure certificate.

In each list keep a clock distinct from the numerical state.
Advance it on each local change and save the time at the
changed registration and on new records. A record remains
usable if neither endpoint has changed since its insertion
and, for an edge, the product still has all intervals unmarked.
These conditions preserve local colors and ensure that an
edge still compares rows in one cell. A stored representative
can continue to witness a hit after ceasing to be a preferred
representative. The same holds for an edge. For completeness,
reinsert the edges and representatives of every recomputed
node. This includes all required roots without testing whether
a product is listed. Any extra representative passing the
same exclusion and $P$ tests gives a valid hit. Changing a
stored representative triggers recomputation along its whole
path. Consequently
all required entries exist after each local change, regardless
of how many older entries remain. Rebuild the representative
index at each numerical state, retaining the edge index
throughout.

\paragraph{Implementing the two indices.}
A search uses a fixed Boolean combination of comparisons
$z_j<t_j$ between stored coordinates and query thresholds.
The raw bit uses $4\cdot8=32$ comparisons by \eqref{eq:tour}.
A color comparison with $x$ uses thresholds $x,x+1$.
Consequently the edge test takes $2(32+2)=68$ comparisons.
For a representative, the current row and each current column
use at most eight ranks each by the two short corrections.
Pad missing terms in pairs, so that they cancel. Comparing
the row with two columns uses $8\cdot16=128$ comparisons.
Add one for the frozen flag and two per column for equality
of shell numbers. The distinguished value zero denotes no
shell, and a disabled column can be ignored. Thus the
representative test uses at most $32+2+133=167$ comparisons,
including the raw bit and local exclusion. The current
coordinates are fixed within the state.

Here is a deterministic implementation of either index.
Each insertion contributes a new record. Keep blocks by
binary carrying, with at most one block at each power of two.
For a static block sort the records on each coordinate,
breaking ties by record number. Convert $z_j$ to its
zero-based rank $r_j$ and $t_j$ to the count $c_j$ of
strictly smaller values. Binary search gives $c_j$. Compare
$2r_j+1$ with $2c_j$, which are always distinct and give the
desired strict comparison. In a block of $L$ records use
a dyadic range containing $0,\ldots,2L$, including both
possible extreme query ranks.

Register the record at every tuple of dyadic ancestors of
the odd ranks. For a query, take in each coordinate every
sibling interval on the path from its even rank to the root.
These intervals partition all ranks other than the even
rank. Thus the products of the sibling intervals cover the
records, and every comparison has a constant answer on
each product. At a head check that the time of the last change
at either endpoint is at most the time of insertion. For an
edge also inspect the four mark flags. Remove unusable records
until a head is usable or the list ends. Each removed record
stays unusable, since modification dates and the sets of
marked intervals only increase. A usable head decides the
test on all usable records of the product.

In a list of length $a$, the number of insertions before
binary carrying, including repetitions, is
\[
       O\bigl(ah\cdot h^5+B(1+Bh)^4\bigr).
\]
The two terms count local changes and the initial representatives
of all states respectively. This is polynomial in $G$ since
$a=O(G)$, $B\le G$ and $h=\Theta(\log(2G))$. A block therefore
has depth $O(h)$. For $r\le167$ coordinates, enumerate at most
$O(h^r)$ tuples per record or query in one block. Number each
dyadic interval by its heap index in a complete binary tree
covering $0,\ldots,2L$. Even a common tree of polynomial
size in $G$ suffices. Form tuple addresses by $r$ multiply-adds
in a radix larger than these indices. Sparse arrays of heads and
linked entries for actual insertions suffice. No scan of a
multidimensional address range is needed.

Here are bounds also covering unsuccessful probes. The
implementation represents an interval by its height and its
number at that height. Let $U=2^H$ be a polynomial upper
bound in $G$ on the number $s$ of insertions. A block level
$b\le H$ can be tested even when it has no block. For
$L=2^b$ the trial start is
$o=L\max(\lfloor s/L\rfloor-1,0)$, so $o+L\le U$ even at
$s=0$. After $i\le b$ binary decisions the prefix $p$ is
below $2^i$. The next trial rank $j=(2p+1)2^{b-i}$ is below
$2L$. Thus $o+j-1<2U$ even on rejection. Permutation cells
hold original record numbers below $U$, with zero in unwritten
cells. The final rank is at most $L$. The height tuple and
the tuple of interval numbers have ranges of sizes $(H+2)^r$
and $(2U+2)^r$, both polynomial since $r\le167$.

Store the original dated records separately from the lists
used for queries. A carry rebuilds a block from these records,
preserving dates. Each insertion participates in $O(h)$ builds
since its block size at least doubles each time. Reappearance
of an unusable record is paid for on its new insertion in a
list. Thus sorting, writing the lists, and all subsequent head
removals cost $h^{O(1)}$ per original insertion. Each query
visits $O(h)$ blocks. Summing over the lists gives
\[
                      O\bigl((Z+NB^5)h^{O(1)}\bigr)
\]
apart from $h^{O(1)}$ per visit. This includes the local retries.
Here we use constant access to each current coordinate, as
justified next.

\paragraph{Obtaining the coordinates.}
It remains to check the cost of a representative's insertion.
Using a binary search of depth $w$ for each insertion could lose
the desired bound. Prepare the common ancestry data in
$O(mw)$ time. In the Euler traversal of the shell tree,
attach each direct position as a leaf. Store range minima of
depth, with ties taken last, as in Section~\ref{subsec:clusters}.
Between the first visits of an ancestor and a proper descendant,
the last minimum is the last visit to the ancestor before that
descendant. The next Euler item gives the required child. This
also gives constant time for the first-child query just below
a lowest common ancestor. The common preprocessing includes
the lifting tables for the replacement forest, the initial tour
and the sorted position lists. Lifted paths needed during
decoding are charged to the selected pairs.

Here are details for the current tour. Keep the tokens of
Section~\ref{subsec:tour} even on edges outside the tree.
Under T, a transition may change $O(b\ell)$ edges, since both
before and after the change the selected steps have this total
size. Use the two translation lists of
Section~\ref{subsec:crossing}, now with $O(b\ell)$ pieces per
transition. Compose the completed dyadic intervals of the
prefix in chronological order, starting with the single identity
piece. At date $t$ this gives an array of $O(1+tb\ell)$ triples
$(x,y,\lambda)$ in order of $x$, giving the old start, new
start and length. Each composition takes time quasilinear in
the combined number of pieces. There are $O(w)$ compositions.
For an original rank $i$ use the \emph{last} triple with
$x\le i$. Its interval contains $i$, even with repeated starts,
since its end is the next start or the end of the tour. The new
rank is $y+(i-x)$.

Within a numerical state also keep the dictionaries for exchanged
coordinates, the branch and level lookups of
Section~\ref{subsec:prepare}, and the sorted parity counts for
$s_z^\top K_0\beta_H$. After the common preparation their total
size before indexing is $\widetilde O(1+b\ell)$. Use a fixed
number of digits of radix $R=2^{1+\lfloor w/8\rfloor}$ for the
indices. Keys are tuples of a bounded number of integers of
size $n^{O(1)}$. For each dictionary use a sparse array of
counts or maxima, addressed by digit position $j$, higher
prefix $\lfloor x/R^{j+1}\rfloor$ and digit $d$. To insert
a key $x$, update for every $d$ greater than digit $j$ of
$x$, at every $j$. This costs $O(R)$ per key, since the
number of digits is bounded. For a strict prefix query
use the higher prefixes and digits of the query key itself.
Each smaller key contributes exactly at its first differing
digit, reading from the most significant end. A missing cell
contributes zero. For the tour take the maximum zero-based
array index and query at $i+1$, with space for that successor
in the key range. The first interval starts at zero, so the
default zero is safe. Thus each coordinate takes constant
time. Including the dictionaries and the tour, construction
over all states costs
\[
 \widetilde O\bigl(B(1+b^2\ell)R\bigr)
                         =\widetilde O(n^{4/5}),
\]
since $R=O(n^{1/8})$, $B=O(n^{1/1000})$ and
$\ell\le\sqrt n$.

Both near procedures in the formal proof also build the
mixed counts of \eqref{eq:mixed}. After $i$ successes the
changed pairs and spent sources give $|U|\le 2i\ell+2i$.
At most four grid insertions per position therefore take
$O((1+\ell b^2)w^3)$ time in all, summing over $0\le i\le b$.
This is within the preceding construction bound. The parity
counts for coordinate queries are one-dimensional, and the
individual tests use the Schur table of Section~\ref{subsec:exact}.
Neither operation queries the mixed counts.

\paragraph{Private dictionaries.}
Let $r=O(m)$ be the number of original positions,
including vacant ones. Each position has a fixed level $i$, a
list bit $\delta$ and the shell code $a$ obtained by adding
one to its shell name. Reserve zero for a missing request.
At the address
\[
                 2\bigl((i+a)^2+i\bigr)+\delta
\]
in a sparse array write the one-based position number. These
addresses are distinct for distinct triples, since for $i+a=t$
the possible values before doubling lie in
$[t^2,t^2+t]$, strictly below $(t+1)^2$. After all writes,
the last position in each nonempty class names that class.
A second pass reads these names. Counting sort on $0,\ldots,r$
now gives one interval for each class, at total cost $O(r+1)$.
A missing key gives the empty interval at zero. The two requested
keys cancel when equal. Otherwise inspect at most two intervals
and stop at the first admissible witness.
Apply the cursor rule in Section~\ref{subsec:ordinary} to
the individual rows of each interval. Thus a query costs
constant time apart from movements of the two cursors, which
together cost $O(r+1)$ over the entire batch.

\paragraph{Other work over the batch.}
The color lists cost $O(mw)$ in total by the doubling argument
of Section~\ref{sec:compare}. E and S require no lists of
references. Section~\ref{subsec:prepare} charges $O(mw)$ for
restrictions and $\widetilde O(1+\ell B^2)$ for the selected
pairs after preprocessing. Realization uses $O(m)$ individual
tests. Its fixed contacts cost $O(b\ell^2w)=O(mw)$ to prepare
by Section~\ref{subsec:fixed}. All initial sorting and tree traversals on the entire
table use $O(mw)$ time. The numerical arrays of
Section~\ref{subsec:exact} need at most $O(\ell B^{19})$ work.

Combining these costs with \eqref{eq:bin-work}, the small-list
updates and the visits takes
\[
 O\bigl((mw+b\ell w+NB^5)h^{O(1)}\bigr)
              +\widetilde O(\ell B^{99}+n^{4/5}).
\]
By \eqref{eq:lists} this proves \eqref{eq:Q1}. The exponent
$140$ allows slack in the rectangle count. The general cost
lemma in Lean permits $O(\ell B^{41})$ rectangles in the
$B^{99}$ term. Here each orientation needs only $k+2$,
including one reserved for skipped positions.

\subsection{Small batches with no iterated logarithm}\label{subsec:tiny}

Assume $B\le w^{1/10000}$. Since $B\ge3$, this branch
requires $w\ge3^{10000}$. Its purpose is asymptotic, to avoid
an unbounded factor as $n$ grows. We use a single construction for
all such inputs. The choice of sampling period gives
\[
       G=B^{120}D_*^4
        =O\bigl(w^{120/10000+4/32}\bigr)=o(w^{1/5}).
\]
Thus one small list fits in a single local state, as we detail
below. It is unnecessary to update difference edges or representatives
in these lists.

The boundary can be attained. Put $q=(3^{10000}-3)/2$,
$x=2^q$, $\ell=x+1$ and $n=2x^2$. Then
$\ell^2\le n<n+1<2\ell^2$ and
$\ell^{2000}>(n+1)^{999}$ since $x^2>3^{999}$.
Both sizes give $b=1$. The widths are $2q+2$ and $2q+3$,
so only the second prescribes the tables.
See \code{Tests/NearSwitch.lean} for these arithmetic facts.
In fact $n+1$ is the first eligible size since
$w\ge3^{10000}$ requires more than $2^{3^{10000}-2}=n$
vertices. There $b=1$ is necessary, so the first eligible
odd length exceeds $\sqrt{(n+1)/2}>x$ and is $\ell$.

\paragraph{A sharp batch count at the switch.}
Here $x\ge8$ is even and $\ell=x+1$ is odd. For
$v\in\{n,n+1\}$ take a star on $v$ vertices. Form $t=2x-4$ disjoint
groups of $\ell+1$ spokes, using $t(\ell+1)=n-8$ spokes.
In each group list $(e_i,e_{i+1})$, $1\le i\le\ell$,
even $i$ before odd, numbering spokes locally.
On the remaining $r=7$ or $8$ spokes append $(f_1,f_j)$,
$2\le j\le r$. Use a fresh copy at each occurrence of a
spoke. All $t\ell+r-1=v-2x+2$ keys are distinct and valid,
and every vertex occurs.

Feasibility means no repeated spoke. Each group is a path
matching problem. The initial decreasing scan of Algorithm~\ref{alg:main}
takes one appended pair and all pairs with odd $i$. Its size
$1+t(\ell+1)/2=x^2-3$ is optimal and both stopping tests
fail. After simplification the increasing scan takes all
pairs with even $i$ and one appended pair, giving
$1+t(\ell-1)/2=(x-1)^2$. Each gain needs one group still
using even $i$ to switch to the unique perfect matching,
forced from one end of the path. This changes all $\ell$
labels in that group and suffices by itself. A shortest gain therefore changes
just one group. At cap one an empty batch is impossible
while such a gain remains by Lemma~\ref{lem:restart}.

Hence exactly $t$ full batches occur at this one length.
This is best possible. At entry with optimum $I$, selection
$J$ and deficit $d$, Lemma~\ref{lem:distance} and the
forest bound give
\[
 d\ell\le |I\triangle J|\le 2|I|-d\le v-1-d,
 \qquad d\le\left\lfloor\frac{v-1}{\ell+1}\right\rfloor=t
\]
since $v-1=t(\ell+1)+r$ and $r<\ell+1$.
See \code{Tests/NearCapacity.lean} for the general bound
and the exact quotient at both sizes.

The file \code{Tests/NearPath.lean} verifies the matching
argument for one group. The proof in \code{Tests/NearGrouped.lean}
combines the groups and verifies both scans. We can now count
the calls of the actual loop. At each of the
$t$ full calls the control returns directly to the next table.
The final empty call is followed by a failed probe. Let $T_i$
be the fixed-record cost of full call $i$, including the quota
adapter, $T_0$ that of the empty call and $P$ that of the probe.
The cost of this phase, as checked in \code{Tests/NearRun.lean}, is
\[
           \sum_{i=1}^t T_i + T_0 + P + 5t + 192 + 9w .
\]
Indeed control costs five per full call and seven at the last
visit, the configuration costs $176+9w$, and the remaining
arithmetic and bindings cost nine. The proof counts the calls
symbolically, without generating the tables.

For every larger power of two $x$ the same construction forces
$\Theta(\sqrt v)$ full batches, now all using \eqref{eq:Q6}.
Here $h=3+\lceil\log_2 w\rceil$. Budgeting $mw h^c$ per
batch for fixed $c>0$ would sum to
$\Theta(mw\sqrt v\,(\log w)^c)$ over these batches alone.

\paragraph{Tables on short strings.}
For chunks of $u=1+\lfloor w/8\rfloor$ bits tabulate the
following data for each pair $(x,y)$. Select the bits of $y$
at the one positions of $x$, preserving their order. Store the
result and $2^j$ where $j$ is the number of selected bits. Also
store the highest power of two at which $x$ and $y$ differ, or
zero for equal chunks. By scanning the bits of each pair this
takes $O(2^{w/4}\operatorname{poly}(w))=o(n)$ time. A key below
$(2n)^c$ uses at most $8c$ chunks for an absolute integer $c$.
Split by quotient and remainder, concatenate the selected
strings by multiplication and addition, and scale the highest
differing power from the last unequal chunk by its place
value. After $i\le8c$ chunks the selected value is below
its running radix, which is at most $2^{ui}\le 2^{8c}(4n)^c$.
The highest differing power is also below $2^{ui}$. Thus
the three operations take constant time, including comparisons
with zero.

Let $A=c_0G$ bound the lengths of the sorted lists. For a
list of $a\le A$ keys keep equal keys with their multiplicities.
Accumulate a mask $M$, initially zero. For each unequal
adjacent pair obtain its highest differing power $q$ as above.
Add $q$ to $M$ if $\lfloor M/q\rfloor\bmod 2=0$. The highest difference
of any two distinct keys is marked. Indeed, among the keys
sharing their common higher bits there must be consecutive
keys on opposite sides of this difference. Write $c(y)$ for
the integer obtained by selecting the marked positions of $y$.
The preceding observation shows that the map $y\mapsto c(y)$
preserves all comparisons between stored keys.

Build a shared table of strict ranks for the shortened keys.
Use radix $P=2^{A+1}$ and concatenate the $a$ shortened keys
in this radix, least significant place first. The unused
high places through length $A$ are automatically zero.
A list takes $O(a+1)$ work to prepare, including its mask.
For every length, string and threshold $t<P$, tabulate the
number among the first $a$ keys strictly below $t$ when the
string is sorted, using a scan. The table has
\[
             (A+1)P^{A+1}=(A+1)2^{(A+1)^2}=2^{o(w)}
\]
entries. Even with polynomial work in $w$ per entry this
takes $n^{o(1)}$ time. Initial radix sorts over all lists
together cost $O(n+N+Z)$. Make one pass to find the mask,
a second to concatenate the shortened keys using a running
power of $P$. The scans take $O(N+Z)$ over all lists and
axes including the empty lists. The table is shared.

For a threshold $x$, first look up the strict rank of $c(x)$.
Test the two neighboring full keys if present. If the preceding
key is below $x$ and the following key at least $x$, the rank
is correct, omitting each test at a missing neighbor. Otherwise
let $y$ be a neighbor on the wrong side. The highest difference
$d$ of $x$ and $y$, counting from position zero, must be
unmarked. Every stored key agreeing with $y$ above $d$ then
agrees with $y$ also at $d$. Among stored keys, comparison of
the prefixes above $d$ is preserved after selecting the marks,
since any first difference of these prefixes is marked.

The chunk table gives $2^d$ itself. Reduce the mask modulo
$2\cdot2^d$ and use the same table to obtain $r$, two to
the number of marks at or below $d$. If the preceding key was
on the wrong side, all keys
in this prefix interval exceed $x$. Use the second lookup
at $t=r\lfloor c(y)/r\rfloor$. If the following key was on
the wrong side, the whole interval lies below $x$. Use
$t=r(1+\lfloor c(y)/r\rfloor)$. These thresholds count exactly
the keys strictly below $x$. Even the upper endpoint fits,
since there are at most $A$ marks and $2^A<P$.
For a threshold beyond the key universe return the full
list length. The code can do both lookups before this test.
Shortening uses only the low $8cu$ bits, and even with a
dummy neighbor the radix $r$ divides the full shortening
radix. Rounding up to the next multiple of $r$ therefore
gives at most the latter radix, at most $2^A$.
At zero difference the mask update adds zero and reduction
of the mask modulo zero leaves it unchanged. This also covers
comparing the first key with itself at the start of the scan.

For instance, the list $0,1,1,6$ marks bits $0$ and $2$,
giving $0,1,1,2$.
The thresholds $3,5$ shorten to $1,3$, producing tentative
ranks $1,4$. The following key $1$ is too small for the
first query and the preceding key $6$ too large for the second.
Both
have $d=1$ and $r=2$. The upper endpoint for the first and
the lower endpoint for the second are both $t=2$, giving
the correct rank three including both copies of $1$.

\paragraph{The predicate in a small list.}
Use ranks on the four axes, breaking ties by local index
and retaining the zero token. As in Section~\ref{subsec:small},
let $a_i$ be the sum of the first two initial-tour bits.
Convert its 32 strict thresholds to ranks by the small
predecessor indices, using the count of strictly smaller
keys in each case. Thus the parity of the 32 comparisons
is $a_i$ even with repeated keys.

Take $K=96(b+1)\le 96B$ cut slots, numbered in common
across the four axes. Per success the two pivot slots each
supply four upper ranks, four lower ranks and at most four
ranks for a third point, with unit shifts for strict
comparisons where needed. Testing each boundary on each
axis uses at most $96$ slots per success. Each slot gives
its cut rank on its own axis and zero on the other three.
Convert cuts to ranks by the same strict-rank procedure.
Unused slots may be zero or redundant cuts, since extra
cuts only refine the cells. Include an extra slot at rank
zero on each axis. A registration chooses the greatest slot boundary at or
below its rank, resolving ties by slot number. The choices
give at most $(K+1)^4$ cells. For each cell take, on each axis,
the key at its chosen lower bound. The four keys may come from
different registrations. In an occupied cell each gives the
same tests as any member on that axis, since a distinguishing
cut would be a larger admissible lower bound. A cell whose
boundary is beyond the last key may be filled arbitrarily.

For each state, list, pair of column codes and index of
$\rho$, prepare two bit arrays on these cells, one for each
possible value $v$ of $a_i$. Use \eqref{eq:aggregate} with
$\alpha=v$, adding the third-point term $[\rho\in W_i]$
when present. Apply the interval tests directly to the four
keys, even for a synthetic tuple. The third-point term is
constant on each occupied cell. The work over a batch is
$O(NB^{23})$, allowing $O(B)$ per cell, $O(B^4)$ cells,
$O(B^{17})$ indices and $O(B)$ states. Form the complete cut
word once per list per state. In computing a mask the program
looks up the four lower ranks again for each cell. These four
constant-time lookups are included in the per-cell allowance.
The total fits in \eqref{eq:bin-work}.

\paragraph{One local state per list.}
Use radix $p=A+K+2$. A registration has five digits, four
ranks and one local color. Zero color denotes deletion or
an unused position. The initial colors are distinct. Keep
the local state across all numerical states and the full
row names separately. Form a universal table addressed by
the local state, $4K$ cut digits, the 32 query thresholds,
two cell bit arrays and one local exclusion digit. Its
number of entries is at most
\[
                   p^{5A+4K+33}\,2^{2(K+1)^4}=2^{o(w)} .
\]
For each orientation build the chunk, predecessor and transition
tables once per batch. All small lists and numerical states of
that orientation share them. The $O(NB^{23})$ estimate above
already covers the cut words and cell masks. Each shared table
has at most $2^{\lfloor w/2\rfloor}$ entries throughout this
branch. Indeed,
\[
 G^{24}=B^{2880}(D_*^{32})^3\le w(2^{34}w)^3 ,
 \qquad G^6\le 2^{34}w.
\]
Since $G\ge B$ and both values of $c_0$ satisfy
$c_0+98\le2^{32}$, we have $p\le 2^{32}G$ and
$p^6\le2^{226}w$. Now $w\ge3^{10000}$ gives
\[
 (48p^4)^3\le 2^{470}w^2\le w^3 .
\]
The base-two logarithm of the displayed table size is at most
$24p^4\le w/2$, using $5A+4K+33\le22p$, $\log_2p\le p$
and $K+1\le p$. Since $24p^4$ is integral, the bound is
also at most $\lfloor w/2\rfloor$. The predecessor table uses at most
$\log_2(A+1)+(A+1)^2\le 2p^2$ address bits before rounding,
and the chunk table uses $2u\le w/2$. In forming a table
address the running place value is at most the table length
and the partial word is strictly below that place value.
The separate multiplier $2^{ui}$ used to extract chunks from
a full key can exceed the chunk table length. It is at most
$2^{8cu}\le 2^{8c}(4n)^c$, and only two digits below $2^u$
index the chunk table.
Since $2^w\le4n$, even polynomial work in $w$ per entry takes
$O(n)$ time in total. See \code{GMP.LocalWidth.installed} in
\code{Tests/LocalWidth.lean} for the finite table bounds.

Append five digits per registration in increasing place
order. The unused high digits are zero, so the total initial
work is linear in the lists and their actual lengths. At
preparation of a state store the $4K$ cut digits as one
index per list and each cell bit array as one index per
list and numerical copy. Concatenation during these scans
is included in the preceding cost. At a visit, retrieve the
cut index and the two bit indices by the list number and
the two copy numbers. Only the 32 threshold digits remain
to be formed by individual rank lookups. A bounded number
of multiply-adds now forms the table address, even when
$K$ grows.

For every address, including unused strings, decode digits
by quotient and remainder. On inconsistent data a fixed default
is permissible. Scan all slots, rejecting zero or excluded
local colors. For each remaining registration compute $a_i$,
choose its four lower bounds and inspect the corresponding
cell bit for $a_i$. If all tests fail report failure, else
return one successful local index. Also return the state
after deleting that registration, the state after merging
its color with the local exclusion and the new exclusion
digit. With no previous exclusion keep the state and use
the registration's color as the new exclusion. These
calculations take a polynomial in $w$ per entry. A single
lookup followed by a constant number of scalar reads thus
implements one attempt of the local color procedure in
Section~\ref{subsec:small}. The globally allowed case
returns the position, a stale hit uses the deletion state
and a forbidden hit uses the merger state and new digit.
Start each visit without a local exclusion. In one visit
at most $2a+2$ attempts suffice for a list of length $a$,
since a retry after the first forbidden hit deletes a slot
or coalesces two classes. Both decreases persist between
visits. Thus all retries beyond one first forbidden hit
per visit cost $O(Z)$ over all numerical states.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:near}]
Thus all small-list visits and updates cost $O(mw)$, using
\eqref{eq:lists} and $b\ell=O(n)$. The ordinary-list indices
and all numerical tables satisfy the same bound. Indeed
\eqref{eq:lists} and $D_*^2 B^{99}\le G$ give
\[
 NB^{99}=O(mw+\ell D_*^2 B^{99})=O(mw),
\]
since here $D_*^2 B^{99}=O(w^{1/16+99/10000})$ and
$\ell\le n\le4m$. The term
$\widetilde O(\ell B^{140}+n^{4/5})$ is $o(n)$.
We use the simultaneous terminal searches of
Section~\ref{subsec:share}, so no extra factor occurs at list
visits. The $O(\log B)$ work for the individual numerical tests
and the column codes is paid once per original test, never per
visited list. The remaining costs in Section~\ref{subsec:small}
are $O(mw)$, proving \eqref{eq:Q6}. In both constructions the
number of cells written is covered by the operation bound.
Sparse ranges have polynomial extent, including over all
blocks, since a tuple address uses boundedly many indices
of polynomial range.
\end{proof}
\section{Summing over lengths}\label{sec:total}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The empty case is immediate. On the reduced graph the greedy
pass of Section~\ref{sec:intro} excludes augmentations of
length one. At entry to a length $\ell=2k+1\le X$ suppose no
shorter augmentation exists. The first $k$ rounds run without
a hit by Section~\ref{sec:frozen}. By Lemma~\ref{lem:panel},
realization and decoding, a batch of $i$ successes gives a
feasible selection with gain $i$ and distance $i\ell$ from its
starting selection. Thus \eqref{eq:tight} preserves the lower
bound $\ell$ after the batch. Section~\ref{sec:compare}
justifies exhausting the comparisons.

A full batch makes progress since its cap is positive.
After an underfilled batch the fresh search on the decoded
selection either finds an augmentation of length $\ell$ or
certifies length at least $2(k+1)+1=\ell+2$, by the miss
argument following Lemma~\ref{lem:freeze}. A hit would be a
tight exchange of gain one. Lemma~\ref{lem:restart} then
forces $i>0$. Thus every repetition increases the size and
every advance preserves the invariant. At most
$\lfloor n/2\rfloor+1$ batches are needed at one length.

Beyond $X$ we take shortest augmentations one at a time.
The same argument using \eqref{eq:tight} excludes the return
of a shorter length. There are at most $\lfloor n/2\rfloor+1$
searches including the final miss. A miss after $\lfloor n/2\rfloor$
rounds gives a lower bound $2\lfloor n/2\rfloor+1$ on length,
so \eqref{eq:distance} implies optimality. Lifting restores a
maximum selection on the original input.

Write $d=\nu-|J|$ for the deficit at the start of a batch.
The $i$ successes have pre-success deficits
$d,d-1,\ldots,d-i+1$, since the realized prefixes have the
corresponding gains even if their changes are not nested.
The next batch starts at $d-i$. For $L>0$, all successes at
lengths at least $L$ total at most $n/L$ by \eqref{eq:distance}
at entry to this range.

At each visited $\ell=2k+1\le X$ let $p_\ell$ count all batches
and $u_\ell$ the underfilled ones. There are $p_\ell$ searches
of $k$ rounds to freeze tables, all without a hit, and $u_\ell$
fresh checks of $k+1$ rounds. A check can hit only in its last
round, since the decoded selection still has lower bound $\ell$.
Exactly one check misses, the one that advances the length.
The other $u_\ell-1$ checks trigger restarts and contribute no
gains themselves. This counts even a length with no gain,
when $p_\ell=u_\ell=1$. If the last gain at this length
fills a batch, we start another batch at the same length. It has
no gains and its check misses. This final batch is included in
both counts.

Through length $X=\sqrt n$ each such search or check
costs $O(mw)$ by Theorem~\ref{thm:search}. Indeed
$O(\ell+1)$ rounds add only $O(n^{1/4}(\ell+1))=O(n)$
and $n\le4m$. Charge a search and at most one fresh check
to each batch, together with $O(m)$ for copying the input
if needed. The $O(w)$ policy computation in
Section~\ref{sec:intro} is covered by the first batch at
each length, and the initial $O(w)$ by the greedy pass.

\paragraph{The first three ranges.}%
\proofbookmark{2}{The first three ranges}%
For $\ell\le a_0$ all batches end by exhaustion. Their number
at this length is $O(\ell w)$ by Section~\ref{sec:restart},
since there can be at most $n$ successes. Thus \eqref{eq:H1}
gives $\widetilde O(m n^{1/64}\ell^2)$ at that length.
Summing uses $\sum_{\ell\le a_0}\ell^2=O(n^{3/8})$ and costs
$\widetilde O(m n^{25/64})$.

For the next two ranges set $q=2$ in the second and
$q=5/2$ in the third. Table~\ref{tab:policy} gives
$n^{1/64}\ell b^q\le n$ in both. The additional condition
$b\ell^2\le n$ holds in the third by construction and in the
second since
\[
 b\ell^2\le n^{63/128}\ell^{3/2}
              \le n^{63/128+9/26}\le n .
\]
The extra constraint can change the order of the cap. For
odd $z\ge3$ take $n=z^{32}$ and $\ell=z^{14}$. This lies in
the third range, with candidate caps $z^7$ and $z^4$ exactly.
The first alone would give $b\ell^2=z^{35}$ in the estimate
for fixed contacts. The smaller cap gives $b\ell^2=n$ but
requires a separate count of full batches. The integer tests
and the two caps on this family are verified in
\code{Tests/QuotaPowers.lean}.

The square constraint gives a budget per table. We can
also check the cost of preparing contacts directly.
In the third range each success needs at most $\ell=2k+1$
realization scans, two per interior depth and one at the center.
Each scan prepares at most three fixed positions, once each.
Recording the pivot can require four more preparations per rectangle. The two
logs for positions and tokens start empty and each receives one
record per committed rectangle. Thus there are at most
$3\ell+4(k+1)$ preparations per success, each costing $O(\ell w)$
by Section~\ref{subsec:fixed}. Let $g_\ell$ count successes in
the third range, with zero at other lengths. For $r=\lfloor a_2\rfloor$
the deficit bound gives
\[
 \sum_{\ell=1}^r \ell^2g_\ell
 =\sum_{j=1}^r(2j-1)\sum_{\ell=j}^r g_\ell
 \le\sum_{j=1}^r(2j-1)n/j\le 2nr .
\]
This preparation alone therefore costs $O(nrw)$ regardless
of the cap. The comparison indices have their own setup costs.
The proof in \code{Tests/ContactSum.lean} gives the same bound
on the weighted sum by keeping the remaining deficit times
the square of the last length. In
\code{Tests/SquaredLengths.lean}, the gains, final mask and
operation count on the reduced instance come from one run.

Since $a=2^{\lceil w/4096\rceil}=O(n^{1/4096})$,
\eqref{eq:J2} and \eqref{eq:J3} give
$\widetilde O(mn^{1/4096}+n)=\widetilde O(mn^{1/4096})$
per batch.

For a full batch charge the reciprocals of
$d,d-1,\ldots,d-b+1$. Their sum is at least $b/d$.
Each real cap $y$ in the two ranges is at least one, so
$\lfloor y\rfloor\ge y/2$. Using $d\le n/\ell$ gives
\[
 \frac{d}{b}\le
 \begin{cases}
  2n^{1/2+1/128}\ell^{-1/2}
       \le 2n^{1/2+1/128-1/16} & (a_0<\ell\le a_1),\\[2pt]
  2\max\{n^{3/5+1/160}\ell^{-3/5},\ell\}
       \le 2a_2 & (a_1<\ell\le a_2).
 \end{cases}
\]
The exponent in the first upper bound is $57/128$. In the
second case use
$3/5-(3/5)(3/13)=6/13$ and $6/13+1/160<1/2-1/2000$.
Hence each full batch charges at least $1/(2a_2)$.
No positive deficit is charged twice, even across lengths,
so the harmonic sum up to $n$ bounds their total charge by
$O(w)$. This gives $O(a_2 w)$ full batches.
By Section~\ref{sec:restart} the underfilled batches number
$O(w\sum_{\ell\le a_1}\ell)=O(w a_1^2)$ under S and
$O(w a_2)$ under T. Since $6/13<1/2-1/2000$, all three counts
are $O(w a_2)$. The exponent $1/2-1/2000+1/4096$ remains
below $1/2$ by $131/512000$.

For each batch bound fix a coefficient and auxiliary
logarithmic exponents that suffice in its estimate.
Take maxima over the five bounds before the graph is given.
Increase only the existing auxiliary powers,
whose bases are at least one. In particular the first term of
\eqref{eq:Q1} keeps the form $mw h^c$, and \eqref{eq:Q6}
keeps $mw$. Such uniform choices are possible because the number of
depths and the walk length bound in Section~\ref{sec:walk}
are absolute, and both index predicates in
Section~\ref{subsec:small} use at most 167 comparisons each.
The comparison formulas stay fixed as the stored coordinates
and query thresholds vary with the selection. For any fixed exponent
$c\ge0$ and $\varepsilon>0$, put
$\delta=\varepsilon/(c+1)$. For all $n\ge1$,
\[
   \frac{\ln(2n)}{\ln 2}\le w
     \le\frac{2\ln(2n)}{\ln 2}
     \le\frac{2(2n)^\delta}{\delta\ln 2}.
\]
The last inequality uses $\ln u\le u$ at $u=(2n)^\delta$.
Thus $w^c=o(n^\varepsilon)$ since $c\delta<\varepsilon$.
This gives $o(m\sqrt n)$ for the first three ranges uniformly
over the reduced instances.

\paragraph{The remaining lengths up to $X$.}%
\proofbookmark{2}{The remaining lengths up to the square root}%
Group the lengths $\ell>a_2$ into bands
\[
              X/2^{j+1}<\ell\le X/2^j,\qquad j\ge0.
\]
The band gives $4^j\le n/\ell^2<4^{j+1}$. Since $4^j$ is an
integer it survives rounding, so $4^j\le b<4^{j+1}$. Also
$b\le n^{1/1000}$ by $\ell>a_2$. At entry to a nonempty band,
\eqref{eq:distance} bounds the deficit by $n/(X/2^{j+1})=2X2^j$,
which bounds all successes in the band.
Let $t_\ell$ be the number of successes at one length.
If $u_\ell\ge2$, the last
underfilled batch may be empty. The preceding one must gain at
least one. Each earlier underfilled batch gains at least the
number of later successes by \eqref{eq:restart}. Consequently
$t_\ell\ge2^{u_\ell-2}$ and, in all cases,
\[
                   u_\ell\le 2j+2+t_\ell/4^j.
\]
Indeed if $r=u_\ell-2j-2>0$, then $t_\ell/4^j\ge2^r\ge r$.
Adding at most $t_\ell/4^j$ full batches, we may bound the
number of batches at this length by $2j+3+2t_\ell/4^j$.
There are at most $X2^{-j}$ possible lengths in this band,
and the $t_\ell$ sum to at most $2X2^j$. Hence
\begin{equation}\label{eq:band}
 \#\{\text{batches in band }j\}\le 7(1+j)X2^{-j}.
\end{equation}
This also counts batches at lengths with no successes.

In particular all synchronized searches, checks, and batches
using \eqref{eq:Q6} cost $O(mwX)$ here. For the remaining
batches $B=b+2\le 2^{2j+3}$ and $w<B^{10000}$, so even
with both ceilings we have
\[
 h=1+\lceil\log_2 w\rceil+\lceil\log_2 B\rceil
       \le 1+10001(2j+3)\le 30004(1+j).
\]
Hence by \eqref{eq:band} the first term of \eqref{eq:Q1} sums to
\[
          O\left(mwX\sum_{j\ge0}(1+j)^{c+1}2^{-j}\right)
                              =O(mwX).
\]
For example, with the fixed integer $r=\lceil c+1\rceil$,
$(j+1)^{c+1}\le r!\binom{j+r}{r}$. The series is consequently at
most $2^{r+1}r!$, by multiplying $r+1$ copies of the geometric
series. Thus even when the exponent is large, this constant
is independent of the last band and of the search history.
The second term is $o(n)$ per batch. Indeed
$\ell B^{140}=O(n^{1/2+140/1000})$ and the other power is
$n^{4/5}$. In particular the construction of the tables for
current coordinates fits this allowance, since
\[
  B(1+b^2\ell)\,2^{1+\lfloor w/8\rfloor}
             = O(n^{1/2+3/1000+1/8}).
\]
The preparation of fixed contacts is charged separately to
$O(b\ell^2w)=O(mw)$, using $b\le n/\ell^2$.
Summing \eqref{eq:band} gives at most $28X$ batches in these bands
since $\sum_{j\ge0}(1+j)2^{-j}=4$,
so the second terms contribute $o(nX)=o(mX)$. This completes
the estimate through length $X$.

\paragraph{Single augmentations.}%
\proofbookmark{2}{Single augmentations}%
At entry to the last range the lower bound on length exceeds
$X$, so \eqref{eq:distance} gives initial deficit $D\le X$.
At deficit $d>0$ a first hit of length $\lambda$ takes
$(\lambda+1)/2$ rounds, counting the interrupted round.
Applying \eqref{eq:distance} at $\lambda$ bounds this by $\nu/d$.
The digit passes of Section~\ref{sec:search} run only on days
reached, so this is the prefix charged in \eqref{eq:U1}.
The $D$ hits reduce the deficit one by one. Including the
unique final miss, the number of rounds in this range is at most
\[
             \nu\sum_{d=1}^{D}\frac1d+\lfloor n/2\rfloor
               = O(nw),
\]
also when $D=0$. Since the count at each success is integral,
the sum over successful calls is at most
$\sum_{d=1}^D\lfloor \nu/d\rfloor$. See
\code{GMP.Days.Observed.sharp} in \code{Tests/Days.lean},
which counts calls to the round body by following its stopping test.
Initialization is charged on each of the $D+1$ calls, including
the final miss. Summing \eqref{eq:U1} gives
\[
 O\!\left((D+1)mw+
 n^{1/4}\left(D+1+\sum_{d=1}^{D}\lfloor\nu/d\rfloor+
                         \lfloor n/2\rfloor\right)\right)
   = O(mw\sqrt n+n^{5/4}w)
   = O(mw\sqrt n).
\]

For clarity, suppose the procedure reaches the increasing scan
on a nonempty reduced graph. Let $\mathcal L$ contain the odd
lengths from $3$ through $X$ and let $\lambda_d$ be the length
found at deficit $d$ in the last range. Summing the actual
round counts $r_*$ of Section~\ref{sec:search} over all calls
gives exactly
\[
 \sum_{\ell\in\mathcal L}
 \left(\frac{\ell-1}{2}p_\ell+\frac{\ell+1}{2}u_\ell\right)
 +\sum_{d=1}^D\frac{\lambda_d+1}{2}+\lfloor n/2\rfloor .
\]
The first sum is at most $X\sum_{\ell\in\mathcal L}p_\ell=O(n)$,
since $u_\ell\le p_\ell$ and the batch counts above give
$O(X)$ tables. Either sum can be empty. The final miss is
always executed.

\paragraph{Returning to the input dimensions.}%
\proofbookmark{2}{Returning to the input dimensions}%
For $n_{\rm in}\ge 1$ the initial stopping test costs
$O(n_{\rm in}+m_{\rm in}\log(2n_{\rm in}))$.
Simplification and restoration of the original indices cost
$O(n_{\rm in}+m_{\rm in})$ and the increasing-order greedy pass
costs $O(mw)$ on the nonempty reduced input.
In fact at any prefix of the first scan let $j$ be the
number accepted. These pairs can be replaced by distinct
representatives in the reduced graph. Hence $j\le m$ and
$2j+1\le\max\{1,n\}$. Each tree has at most $2j+1$
vertices, since the forest has only $2j$ edges. Thus each
root walk uses at most $\lfloor\log_2 A\rfloor$ strict steps,
where
\[
        A=\min\{2m+1,\max\{1,n\}\}.
\]
The algorithm need not know $A$. For $N=n_{\rm in}>0$ and
$M=m_{\rm in}$ the full bound is therefore
\[
 O\bigl(N+M\log(2A)+m\sqrt n\,w\bigr),
\]
omitting the last term if there is no reduced call. This
implies \eqref{eq:U3} since $m\le M$, $n\le N$ and $A\le N$.
\end{proof}

\paragraph{A family attaining the bound for this implementation.}%
\proofbookmark{2}{A family attaining the bound for this implementation}%
To see the importance of charging the rounds actually entered,
take the grouped star of Section~\ref{subsec:tiny}, this time
with an odd $\lambda\ge5$, $\lambda-2$ groups of $\lambda+1$
spokes, and $\lambda$ further spokes. In each group list
$(e_i,e_{i+1})$ for $1\le i\le\lambda$, even $i$ before odd.
Pair the first further spoke with each of the other further
spokes. Then $n=\lambda^2-1$ and $m=\lambda^2-\lambda-1$.
The decreasing scan takes $q=\lambda(\lambda-1)/2$ pairs.
It fails the initial test since $q<m$ and $n-2q=\lambda-1>2$.
Every vertex occurs and the pair keys
are distinct, so simplification retains all labels.
From the increasing scan each shortest
augmentation finishes exactly one group, changing $\lambda$
labels. Thus all $\lambda-2$ augmentations occur beyond
$\sqrt n$. Including the final miss, the searches in this range
request $(\lambda-1)n/2$ rounds in all, but enter only
\[
  (\lambda-2)(\lambda+1)/2+n/2=n-(\lambda+1)/2.
\]
At $\lambda=5$ the two counts are $48$ and $21$.
Using the full limits in the round term of \eqref{eq:U1}
would give a budget of order $n^{7/4}$ on this family.

Each of the $\lambda-1$ calls in
the last range constructs a new cluster tree, even on a miss.
The implementation of Section~\ref{subsec:clusters} schedules
$8(w+1)$ reverse scans of $2n+1$ slots per tree.
Counting just the guard and increment in each inner iteration,
the number of operations per call is at least
\[
         2(2n+1)\cdot 8(w+1)\ \ge\ 32nw .
\]
No charge for processing a nonempty
slot is needed for this estimate. Let $D_{\rm late}$ be the sum of the
fixed-record costs of these calls, and $E$ the scalar trace
of the entire procedure. Since $\lambda-1\ge(4/5)\sqrt n$,
$m\le n$ and $w\ge\ln(2n)$, we have
\[
  9\bigl(n+m\sqrt n\ln(2n)\bigr)
      \le 32(\lambda-1)nw \le D_{\rm late}\le |E|.
\]
Here the last step uses the lower bound for scalar expansion
in Section~\ref{sec:lean}. Thus the upper bound is attained
up to a constant factor on a sparse family.
This conclusion concerns the specified initialization schedule.
It places no such lower bound on other algorithms.
See \code{GMP.LongRun.tight} in \code{Tests/LongRun.lean}
for the inequalities with one program fixed for all inputs.

\paragraph{Simplifying first.}%
\proofbookmark{2}{Simplifying first}%
The initial stopping test is optional. Omitting it gives one
algorithm satisfying \eqref{eq:U3} and, for the same execution,
the possibly sharper bound
\begin{equation}\label{eq:simplified}
    O\!\left(1+n_{\rm in}+m_{\rm in}
        +m\sqrt n\log(2n)\right).
\end{equation}
Take the last term to be zero for an empty reduction.
Indeed the wrapper costs linear time on the original input
and all the searches, including the greedy scan, are now on the
reduced input. In the fixed-record account the cost outside
the reduced call is at most $131+65n_{\rm in}+636m_{\rm in}$.
The scalar expansion uses a single factor for this wrapper
and the reduced call together. The same estimates hold under
the additional implementation checks in Section~\ref{sec:lean}.
See \code{GMP.simplified}.

For example, with a bounded number of usable pair types,
$m$ and $n\le4m$ are bounded and the cost is linear in
either order. The difference matters when the number of
types grows.

\paragraph{When the smaller cap is active.}%
\proofbookmark{2}{When the smaller cap is active}%
Take four disjoint stars in order $a=0,1,2,3$.
In star $a$ write spoke $i$ as $(7a,7a+i)$, center first,
for $1\le i\le6$. Pair $j$ lists spokes $j,j+1$ in that order.
List the pairs in order $2,4,1,3,5$ in each star.
Append the pair $((28,29),(28,30))$. The endpoint order
matters for the exact parent-link counts below.
All 31 vertices and all 21 pairs survive simplification.
The initial decreasing scan takes the three odd pairs
in each star and the separate pair. This is an optimum,
but the size test fails since $31>2\cdot13+2$.
The increasing scan takes $2,4$ in each star, giving nine
pairs in total.

In a six-leaf star the only way to take three pairs is to
take $1,3,5$, as is seen by covering the leaves from left
to right. A gain of $r>0$ from the increasing scan needs at
least $r$ stars to go from two to three pairs. Each such
change replaces both even pairs and costs five in symmetric
difference. Thus the shortest length is five. A selection
tight from this start with gain $r$ changes exactly $r$
stars and nothing else. From it the optimum is still tight,
with gain $4-r$.
At $n=31$ both lengths three and five are in the third range.
Indeed $3^{13}>31^3$ and $5^{50}<31^{24}$.
Since $2^{160}5^{64}\le31^{63}<3^{160}3^{64}$, bisection
returns two in both cases. At length three the cap stays
at two. At length five it becomes
$\min\{2,\lfloor31/25\rfloor\}=1$.
Using the bisection answer alone would give $b\ell^2=50>31$.
At length three Algorithm~\ref{alg:main} runs one batch with no gain. At
length five it runs four full batches and one with no gain.
Indeed, while $r<4$ an underfilled batch would have zero
successes, contradicting Lemma~\ref{lem:restart} with $v=4-r$.
Only the two batches with no gain require fresh checks.
Both checks miss. The last search of step~5 runs all
$\lfloor31/2\rfloor=15$ rounds and also misses. The six
prefixes, two checks and one final search use
$(1+2)+(5\cdot2+3)+15=31$ rounds, including those
whose scans are empty. A contact between different trees in
Join would stop the search immediately. All nine searches miss,
so every round executes both Grow and Join.
The four gains all come from the frozen tables.
See \code{Tests/FourStars.lean} for the distance argument.

In fixed-record notation the three threshold tests with
their branches cost $17+25+73+3=118$.
Bisection probes $16,8,4,2,3$ at 66 operations per predicate.
With initialization, loop control and the adjacency test
this costs $3+5(66+10)+8=391$.
Thus the configuration costs $118+391+4=513$ once per length.
Each new table pays eight operations for the minimum and
one connecting assignment. These two charges alone total
$2\cdot513+6\cdot9=1080$.
The individual charges in \code{Tests/Quota.lean} hold for any
table procedure on the given board. In the reduced driver,
also charge 87 for computing and traversing the two lengths,
nine per length for the length value, fuel and assignments,
five per full call, seven per exhausted call, six for
the terminal loop and three connecting assignments.
Thus the total outside the greedy pass, six original table
calls, two probes and one final search is
\[
 1080+87+2\cdot9+4\cdot5+2\cdot7+6+3=1228 .
\]
In each star the increasing scan follows $0,2,2,4,3$ strict
parent links in its five successive trials. The separate pair
needs none. The nine acceptances and 44 links give a cost of
$15+10\cdot31+87\cdot21+31\cdot9+7\cdot44=2739$.
Simplification and restoration,
including the surrounding assignments, cost
$131+65\cdot31+633\cdot21+3\cdot13=15478$ by the count in
Section~\ref{sec:lean}. Let $H$ count the six table bodies,
the two fresh checks and the final search on their actual boards.
Each table body includes its prefix search and the work on the
frozen table. The whole continuation
therefore costs
\[
   B=15478+2739+1228+H=19445+H
\]
in fixed-record operations. The descending scan follows
$0,2,2,3,4$ strict parent links in each star, again 44 in
total. Including the transfer to the continuation it costs
$31+10\cdot31+96\cdot21+33\cdot13+7\cdot44=3094$ scalar
operations. For the fixed expansion factor $\rho$ of the continuation,
the complete scalar count lies between $3094+B$ and $3094+\rho B$.
The call counts, flags and final mask are independent of which
remaining star is improved next. The formula keeps the three
intermediate selections of \code{GMP.FourStars.CallPath}
and the cost $H$ symbolic. The proof of
\code{GMP.FourStars.exact\_run} in \code{Tests/QuotaRun.lean}
derives the call pattern from the table and search guarantees.
The theorem \code{GMP.FourStars.tally} in \code{Tests/QuotaTally.lean}
gives the scalar bounds for one program valid on all inputs.

To break down $H$, let $S$ cover initialization, both
scans with loop control, tag conversion and release across the
nine searches. Let $P$ cover the six snapshots and the six
third-range batch computations. Then
\[
 H=6\cdot707+2\cdot21+20+S+P=4304+S+P,\qquad
 B=23749+S+P .
\]
Each 707 includes $5+8\cdot84=677$ operations for copying
the 84 endpoint cells. The proof in
\code{GMP.FourStars.synchronized} in \code{Tests/QuotaLedger.lean}
relates this decomposition to the same scalar execution.
This run uses the size test of Algorithm~\ref{alg:main}. The optional span
test of Section~\ref{sec:lean} would already accept the descending
scan, since its forest connects each star.

\section{Formal proof in Lean}\label{sec:lean}

The companion development uses Lean~4.34.1~\cite{Lean}, Mathlib~\cite{Mathlib} and the
formalization of \cite{M}. The main theorem is
\href{https://github.com/tomabou/math/blob/c3d168765d78454c491ab5cd581886c3f1e038ca/graphic-matroid-parity/GMP.lean#L70}{\code{GMP.main : GMP.MainStatement}} in \code{GMP.lean}.
The \href{https://github.com/tomabou/math/blob/c3d168765d78454c491ab5cd581886c3f1e038ca/graphic-matroid-parity/GMP/Solver/Main.lean#L19}{statement}
quantifies over programs before it quantifies over graph sizes.
There exist a single deterministic procedure $P$ and a constant
$C\ge0$ with the following property. For all $n,m$ and every
array $a$ of $4m$ indices less than $n$, there is a unique pair
$(z,E)$ of a Boolean array and a finite list of scalar operations
such that
\[
\begin{gathered}
 P:(n,a)\Downarrow(z,E),\qquad |z|=m,\\
 J=\{i:z_i=1\}\text{ feasible},\qquad
 |I|\le |J|\quad\text{for every feasible }I,\\
 |E|\le C\bigl(n+m\sqrt n\ln(2n)\bigr)\qquad(n>0).
\end{gathered}
\]
Here $n,m$ are the original dimensions. The four consecutive cells
beginning at $4i$ are the endpoints of pair $i$, first edge first.
For $n=0$ necessarily $m=0$ and the bound is $C$.
No incidence matrix, auxiliary pairs or search history are
supplied with the graph. For fixed $P$ and input, uniqueness
refers to the returned mask and the ordered list of operation
classes. It allows different initial contents of unused cells.
Two distinct feasible sets can have maximum cardinality.
The relation $\Downarrow$ is \code{Code.Executes}. The main
statement also requires, on every raw input $x$, that
\[
 P:x\Downarrow(z,E)
 \quad\Longleftrightarrow\quad
 \code{P.eval}\,(x)=(z,E).
\]
This equivalence includes malformed arrays. Only valid inputs
are subject to the graph specification and the time bound.
The formal statement counts exact index operations. The
polynomial range of the indices is a separate argument in
this paper.

The statement tests feasibility by excluding a vertex-simple
path with an additional closing edge. In \code{GMP.Cycles} this
is proved equivalent to the degree-one criterion of
Section~\ref{sec:distance}, including loops and parallel copies.
In \code{GMP.Graph} the latter is proved equivalent to independence
of the binary incidence columns. The corollary \code{GMP.scalar}
uses the degree-one criterion on labeled edges.

\paragraph{Accounting for operations.}%
\proofbookmark{2}{Accounting for operations}%
The program in the theorem is a finite tree of type
\code{GMP.Execution.Code}. Its operands are fixed scalar
literals or components of the current tuple. Even projection,
pairing and transfer of ownership have their own finite syntax.
There is no instruction accepting an arbitrary function.
A read-only view can use the same table several times. By induction
on the syntax, a \code{ScalarTerm} always returns a scalar or a
fixed tuple of scalars. A transfer can duplicate only such values.
Its splitting rule operates on disjoint subtuples. An invocation
passes only scalars to its first call. A framed call has no
access to the component set aside. Thus borrowing
a table for a test cannot retain a second owner across an update.
A branch pays for the test,
the transfer of control and the chosen arm. A loop takes a bound
from an index already computed and charges for each test and
increment. An early exit pays for the flag test. Evaluation
recurses on the expression and on the remaining iteration count.
The event list records operation classes in order. For example,
a scalar cell read contributes a load regardless of the address.
The list belongs to the semantics and cannot be accessed by
the procedure. No external cost function supplies entries.

One can also follow the names of owned arrays. Give the input
array name zero. Issue a fresh name at allocation, and on an
exchange move out the names belonging to the old row and move
in those of the replacement. Write $r_j,r'_j$ for the initial
and final multiplicities of name $j$ in this annotation and
$b,b'$ for the next unused names. Then
\[
   b\le b'\le b+|E|,\qquad r'_j+[j<b]\le r_j+[j<b'] .
\]
Indeed transfers can only discard names or rearrange them.
An allocation pays at least one operation. In a composition
the two indicators at the common boundary cancel.
Thus an initially unique name cannot acquire a second occurrence.
Theorem \code{GMP.Execution.Ownership.endpoints} gives these
bounds on the final annotation of the input-output program,
with the same result and trace as above. Identifying the names
with individual nested arrays in a concrete layout is a
separate argument. The supplementary layout lemmas take an
explicit typing derivation and a correctly labeled initial
state. We supply these for particular examples and wrappers.
The full existence and time proof uses the scalar semantics
and requires no such layout hypothesis on the continuation.

There are two ways to count a record with a fixed number of
fields. First count one access to the record. The rules of
\code{GMP.Cost.Checked} give functions returning the result and
this operation count. The theorem \code{GMP.Execution.checked\_iff}
identifies precisely these functions with those obtained by
evaluating a procedure with no cost annotations and replacing
its event list by its length. This holds on every input.
The theorem \code{GMP.primitive\_trace} gives the resulting
fixed-record formulation of the time bound.

For the main statement we expand each access into one operation
per scalar field. On a product, visit the fields of the left
factor and then those of the right. A reference in a record
uses one index for a dense array and three for a sparse array
with its capacity and occupied count. An update consumes the
old reference.
Initializing $r$ records of $u$ fields takes $ru$ writes, $r$
increments and $r+1$ guards. This convention passes the
already computed length to the filled array. Below we also
count the issue of its name and all changes of length.
Appending a record takes $u+3$ operations.
In particular the occurrences of the bounded walks
in Section~\ref{sec:walk} can all be charged separately.
Exchanging an owned record takes a length read, a comparison,
a branch, $u$ reads and $u$ writes. An invalid exchange stops
after the branch.

Theorem \code{GMP.Execution.Code.realize} proves by induction
that every fixed-record procedure is the erasure of some such
finite code tree. The record formats are data in the tree.
The proof of this conversion needs no choice axiom. The full
solver theorem uses classical reasoning to establish existence
in \code{Prop}, fixing a tree before the graph is supplied.
Executing that tree involves no choice instruction or proof
search. The examples that run directly supply their code.
Theorem \code{GMP.Execution.Code.ordered} gives a positive
integer $K$ such that, for every input, the new trace is a
concatenation of consecutive blocks in the order of the old
trace. A load becomes between one and $K$ loads and a store
between one and $K$ stores. Every other operation remains
a singleton. This relation is preserved by concatenation.
At a branch the test values agree and at the next iteration
the two runs start with the same state. This also proves
agreement at an early exit. Summing block lengths in
\code{GMP.Execution.Code.scalar\_spec} proves that
the expanded evaluation returns the same value on every input and
that its length lies between the fixed-record length and a fixed
multiple of it. The multiplier depends only on the finite procedure,
including its digit depths. Structural operations on the working tuple
rearrange its components or copy scalars. Binding a tuple
contributes one assignment. The syntax fixes its arity and the
routing of its fields, with only a reference transferred for an
array. We can also charge for this routing. In
\code{GMP.Execution.Expansion.linear} the number of visits
is bounded by $S(L+1)$ for program size $S$ and fixed-record
count $L$. For example, let $v$ cover the largest rearrangement
of the working tuple at a node, and $e$ the address arithmetic
at any one scalar access. If $|E|\le CR$ for the time
allowance $R\ge1$, then $L\le |E|$ and
\[
 |E|+vS(L+1)+e|E|\le \bigl(C+(vS+e)(C+1)\bigr)R .
\]
In \code{GMP.overhead} the same procedure and trace work
for all choices of these bookkeeping allowances.
For example, \code{Tests/Addresses.lean} forms the offset
$r=wi+j+1$ and the address $(a+r)(a+r+1)/2+r$ of field
$j<w$ of row $i$ in array $a$ in 17 operations, including
eight bindings. The address is injective for a fixed record
width, and the offset zero for the length is separate.
Distinguishing dense and sparse addresses by parity adds
only a doubling and, on the sparse side, an increment.

\paragraph{Bounding intermediate values.}%
\proofbookmark{2}{Bounding intermediate values}%
We finish the index argument of Section~\ref{sec:intro}.
The time bound is polynomial in the original dimensions.
It bounds the counters advanced by one at each insertion,
including issue times and names retained after deletion.
For a date scheduled as the sum of two levels, recall that
twice either level is below the calendar limit
$(6m+3n+4)^2+1$. Their sum is therefore also below this limit. An array whose capacity
grows from $c$ to $2c+1$ was full.
For two other accumulations, use the invariants of the
represented objects. A saved path word represents part of a
simple path on at most $N_0=6m+3n+3$ positions.
A splice appends the reversal of a suffix of another word,
so even temporary lengths are at most $2N_0$. A tour translation
takes ranks back into the same interval $[0,3n+4m+1)$.
Thus offsets in successive translations do not accumulate.

For instance, with $b=32w$, a forward trial in the tour
history computes an address before the test result is used.
The date so far and the trial step are each at most $2^b$.
Even a rejected date $y$ therefore satisfies $1\le y\le2^{b+1}$
and has slot $(y-1)(b+1)+j<2^{b+1}(b+1)$ for $0\le j\le b$.
Only an accepted trial reads that slot.
Reverse traversal and extension of a history can form a slot
for an unused date $s$, including $s=0$. Since $s\le 2^b$ and
subtraction saturates at zero, this slot is below $2^b(b+1)$.
Doubling the step gives at most $2^{b+1}$. Rounding a reference
date down to a block boundary cannot increase it.
These estimates together with the bounds on powers, tuple
addresses and table sizes give a common polynomial before
address translation. Expanding the fixed records preserves
the arithmetic arguments.

\paragraph{Sparse storage.}%
\proofbookmark{2}{Sparse storage}%
For a sparse table of capacity $N$, the program
\code{GMP.Execution.Table.header} multiplies $N$ by three,
saves the base address, advances the free address by $3N$
and clears the count. Two arithmetic operations and four
assignments suffice. The input $N$ passes to the descriptor.
To validate an inverse position, \code{slotTerm} uses eight
operations and their assignments, including the two reads.
Binding this result, computing the data address, reading it
and testing the flag give $16+1+4+2+1=24$ operations
in \code{readCells}. In \code{writeCells} the range comparison
and guard cost two. Within range, validation and binding cost
17, choosing and binding a position with its increment costs
two, five arithmetic instructions with assignments cost ten,
and three writes with two connecting assignments cost five.
The total is 36 for both insertion and replacement.
All these programs use ordinary scalar instructions and dense
arrays. Theorem
\code{GMP.Execution.Table.implement} proves that, for arbitrary
initial contents of the reserved range, they give the same
answers and the same ordered events as the logical operations
throughout every sequence of queries and updates.
For several simultaneous reservations, the new range starts
beyond all previous ranges. The proof in \code{Tests/Rack.lean}
shows that exchanging descriptors permutes the owners and
that editing one table preserves disjointness. The exchange
visits only the descriptor fields.

\paragraph{Deriving the cost of a library call.}%
\proofbookmark{2}{Deriving the cost of a library call}%
The rules of $\Downarrow$ specify a call by the run of its
implementation. A read must give the result and event list of
\code{readCells} on every backing store representing the input
table. A write must give the events of \code{writeCells} and
the output table must be represented by the resulting store.
Reservation must agree with \code{header} for every base and
every initial content of the new range. Each rule checks the
syntax of the implementation to exclude recursive appeals to
the sparse library. None specifies a numerical cost.

These universal conditions determine actual results.
A logical table is zero beyond its capacity. It always has a
representation, since we could take $k=N$ and fill the $i$th
triple with $i,v_i,i$. This witness in
\code{GMP.Cost.Sparse.representable} is used only in the proof.
Reservation starts at $k=0$ and requires no such filling.
Conversely, a store with its descriptor determines at most
one table, by the round-trip test. Thus the rules determine
the same result and events as the evaluator at every call.
For sequential composition, concatenate the two traces with
one assignment between them, using the first answer in the
second computation. A branch requires a derivation only for
the selected arm. Induction on the syntax and the remaining
iteration counts gives the stated equivalence in
\code{Code.executes\_iff} and unique termination in
\code{Code.terminates}.

For example, reserve a table, write a value, then read a key.
Including the two connecting assignments the cost is
$6+1+36+1+24=68$ for a write in range, and 34 otherwise.
The proof in \code{Tests/RunTable.lean} derives these traces
for all capacities, keys and values. At capacity two, writing
$v$ at key one and reading the same key, it rules out a result
of $v+1$, a shorter trace and even a swap of the first two
events at unchanged cost.
The proof in \code{Tests/Span.lean} treats arbitrary requests
and proves that no cell beyond the reserved range changes.

\paragraph{Explicit array and division checks.}%
\proofbookmark{2}{Explicit array and division checks}%
One can require that a division or remainder have a nonzero
divisor and that every ordinary array index be in range.
The translation \code{GMP.Execution.Code.protect} inserts
these tests in the same language. Before a read, read and
bind the length, compare the index with it and branch.
On a miss take the default directly. Before a write use
the same four operations and keep the old owner on a miss.
A transfer supplies a read-only view of the destination for
this test. A zero divisor selects the specified value without
a division. No new primitive is needed.

All four additional operations at a cell access can be charged
to the first field of that access. The two executions agree on
each original branch decision, each loop state and the exit flag.
Induction on the program and on loop counts in
\code{Code.protect\_spec} shows that the translated run is
defined, has the same value and has length at most five times
the original length, for every input.

We can at the same time remove both dense fill instructions.
Start with an empty array. Assign its name, advance the counter,
store the zero length and bind the new reference. For each row
read the length, write its $u$ fields, increment the length
and store it back. The loop also tests its bound and advances
its own index. For $r$ rows, including the final guard, this takes
\[
    5+r(u+5)\le 5\bigl(1+r(u+2)\bigr)
\]
operations. The right side is five times the original fill cost.
Equality holds at $r=0$. Theorem \code{Code.buildRows\_exact}
proves the result and the count by induction from an arbitrary
prefix of rows. In \code{Code.explicit\_spec} we translate fills
and insert guards in one pass. The same factor five pays for both.
The syntactic check \code{Code.noFill} inspects both arms even
at a branch with constant condition. Hence \code{GMP.guarded}
gives the bound of Theorem~\ref{thm:main} with explicit checks
and incremental initialization in the calling program.

This translation leaves sparse calls intact. Separately,
\code{Table.implement\_protected} applies the checks inside
the library. It proves the fivefold
bound for an entire history on the backing array, including
reservation, for arbitrary old contents. Both sets of tests
can be used together. Each original event belongs either to
a sparse call or to the remaining computation. Charging the
two sets separately gives the same factor five. The added
tests can change the event list, while preserving all answers.
The check in \code{GMP.Execution.Direct} inspects both arms
of every branch. The file \code{Tests/Direct.lean} verifies
it also for the guarded routines. For these particular routines, counting the
ordinary accesses gives smaller bounds. The reservation still
costs six. A read has three loads, so it costs at most
$24+4\cdot3=36$. A write within the range has two loads and
three stores, giving at most $36+4\cdot5=56$. A write outside it
still costs two. See \code{Tests/TableCost.lean}.

\paragraph{Index literals.}%
\proofbookmark{2}{Index literals}%
Starting with a witness $P$ for \code{GMP.main}, the proof of
\code{GMP.unit\_literals} gives a second program with the same
output, explicit checks and only zero and one as index literals
in the calling program. The field is binary. To specify the new
finite code once and for all, traverse the syntax of $P$,
including the fields of literal products, loop bounds
and both arms of branches. Let $k_1,\ldots,k_t$ be the list of
index literals above one, counting occurrences, and $d_i$ the
number of binary digits of $k_i$. Generate a fixed initialization
sequence for a tuple with these entries. Start each entry at zero.
For each digit in order from the most significant, double by
addition and add the digit. With two intervening assignments
this takes four operations per digit. A further assignment per
entry and one to enter the body give the exact cost
\[
                     A=1+\sum_{i=1}^t(4d_i+1).
\]

Carry the tuple through every subroutine and both forms of loop.
Replace each listed occurrence by a fixed projection.
If $P:x\Downarrow(y,E)$, the rewritten body on $(u,x)$
returns $(u,y)$ with the same trace $E$, where $u$ is the
initialized tuple. For the induction, pass $u$ to the
two parts of a split in turn. In a loop apply the invariant
at each iteration, preserving the exit flag as well.
The tuple contains no array references. Theorem
\code{GMP.Execution.Constants.runs} identifies the resulting
execution on every input. It returns the same value and prepends
the fixed initialization trace to the original trace in order.
For instance, the two literals in $5-2$ take 22 operations to
initialize. With the last assignment and the subtraction the
total is 24. For a larger example, $u_d$ of
Section~\ref{sec:walk} has $360448$ binary digits at $d=180224$,
so one occurrence contributes $1\,441\,793$ to $A$.
See \code{Tests/Constants.lean}.

Now insert the guards and expand the fills. Neither change
introduces an index literal above one. The resulting program
still returns the original mask, so the optimality proof applies
unchanged. For its own trace $E'$ and the original trace $E$,
\[
       |E'|\le 5(A+|E|)\le 5(A+C)R,
\]
where the time allowance $R$ is at least one, even on the
empty input.
The structural estimate applies with $S,v$ for the new program,
including any cost of routing the fixed tuple. The bounds on
graph-dependent addresses and tables are separate.

The literal test just described stops at the sparse library
interface. We can impose the same restrictions inside all
three routines and validate each address before using it.

\paragraph{A checked implementation of every sparse call.}%
\proofbookmark{2}{A checked implementation of every sparse call}%
The statement \code{GMP.safe\_access} uses the program just
obtained with the following three direct implementations.
Each uses only the literals zero and one. Compute $3i$ by
two additions and use two increments for $x+2$. Each of
these computations takes three operations including the
intermediate assignment. This changes the reservation cost
from six to eight.

Test $i<N$ on both reading and writing. On failure return
zero or leave the table unchanged, using only the comparison
and its guard. Otherwise $N>0$. After reading the candidate $j$
for key $i$, set
\[
       d=\begin{cases}j&j<k,\\0&j\ge k,\end{cases}
       \qquad k=\text{number of active keys}.
\]
Use $3d+2$ for the reverse address, and require both $j<k$
and equality of the key there to $i$. In particular, a candidate
$j\ge k$ enters no address arithmetic. In this case a reverse
read on row zero is legal and cannot turn the failed range
test into a hit.
For an in-range key, validation emits the same sequence of
operation classes whether the key is present or absent.
On a write requiring a new slot, $k<N$ since $k=N$ would
give $N$ distinct keys in range and hence include $i$.
The three stores are therefore all in range.

Validation now takes 24 operations. For a legal key a read
costs $2+24+1+4+2+2+1=36$, counting the initial test,
validation and its binding, computing and binding $3i$ and
$3i+1$, loading and binding the result, and the final guard.
A write costs $2+24+1+2+2+4+4+4+2+5=50$. After validation
and its binding, these are the choice of slot and increment,
the new count, the four address steps with their bindings
and the three stores with two intervening assignments.
Thus even within one call the coefficient of increase is
at most $3/2$.

For each of the three calls require the same answer and trace
on every representation, with each access in range. The
argument above proves existence and uniqueness as before.
The checked statement combines two requirements.
On the executed path \code{Code.Defined} checks ordinary
array indices and divisors in the caller. The rules of
\code{Code.Safe} require the checked implementations of the
sparse operations and retain the other instructions.
Induction over the program and both loop bounds replaces the
corresponding blocks of the trace in order. The values returned
to the caller, its branch choices and its first stopping
iteration agree. The guards within a sparse operation and
the length of its event block can change.
Consequently $15(A+C)/2$ suffices for the full program.
For example, the client of \code{Tests/Bounded.lean} reserves
a table, writes and reads. With the two intervening assignments
it costs $8+1+50+1+36=96$ operations if both keys are in range,
and $8+1+2+1+2=14$ for capacity zero.
The exact stopping-test counts below refer to the original
programs before these translations.

\paragraph{How much of a vector can influence a computation?}%
\proofbookmark{2}{How much of a vector can influence a computation?}%
The syntactic layout judgment above also gives a semantic check on the
price of array observations.  In this paragraph we assume the judgment
for the code to which we apply it.  Choose a predicate on row layouts.
For a finite set $T$ of indices say that two values agree if scalar values
and sparse tables coincide, product components agree separately, and
arrays have the same length and agree recursively at every index in $T$.
For an array whose row layout satisfies the predicate, require recursive
agreement at \emph{all} indices.

Fix any execution of a well-typed program $P$ and write $b$ for its
number of load events.  There is a set $I$ of at most $b$ indices such
that for \emph{every} finite $T\supseteq I$, agreement of inputs at $T$
implies agreement of outputs at $T$ and equality of the entire sequences
of operation classes.  The indices need no array tags.  This formulation
can protect more positions than the execution read in a given array, yet
bounds the cardinality of $I$ by the number of scalar loads.

To prove this, take supports along the fixed execution.  Projections,
copies of read-only views and moves preserve agreement.  A read adds its
index.  A write replaces the same row by agreeing data on both sides
and preserves all other required rows.  An exchange that also returns
the old row protects the index of that read.  Appending adds agreeing
rows at equal lengths.  Sparse primitives have identical arguments,
including their sparse tables.  For composition take a union.  Requiring
the assertion for supersets lets both constituent arguments use this
very union, so the first output comparison suffices for the second
input comparison.  The scalar guards select the same branches, and the
loop counts and stopping decisions agree.  Induction along the executed
iterations proves the claim, since load counts add.

Consequently a correct typed equality test on two vectors of the same
length $r$ over a nontrivial row type needs at least $r$ loads on
$(x,x)$.  Take the predicate to be false.  With fewer loads, changing
the second vector at an index outside $I$ would preserve the answer.
For parity, expose every Boolean row and allow endpoint rows outside
$I$ to vary.  Every simultaneous edit avoiding $I$ then preserves the
whole mask and the operation sequence.
These statements use \code{GMP.Locality.Program} and, for the guarded
sparse implementation, \code{GMP.Locality.Guarded}.

\paragraph{Which entries suffice to certify a mask?}%
\proofbookmark{2}{Which entries suffice to certify a mask?}%
For clarity one can isolate a graph-theoretic statement from the
operational argument.  Let $n,m$ be the input dimensions here and fix an optimum $J$ of size $q$.  A set $I$ of
endpoint positions \emph{certifies} $J$ if every valid reassignment of
the other positions leaves $J$ optimal.  Say that an edge is fixed
when both its positions are in $I$.  The following conditions are
necessary and sufficient.
\begin{enumerate}
\item Both edges of every selected pair are fixed.
\item If $n\ge2q+3$, then for each set $B$ of $q+1$ labels the fixed
edges in $B$ contain a cycle.
\end{enumerate}
The first condition follows by creating a loop.  If the second fails,
start with the forest of fixed edges in the witnessing $B$.  Add the
remaining edges in $B$ one at a time, keeping the prescribed endpoint
if there is one.  Just before each insertion there are at most $2q+1$
edges, hence at least two components.  Connect the prescribed endpoint
(or any vertex if neither endpoint is prescribed) to another component.
This realizes all of $B$ as a forest using only changes outside $I$.
Conversely, the first condition preserves feasibility.  The second
rules out every better solution by heredity, and when $n\le 2q+2$ the
forest size bound already does so.

In particular the minimum certificate size is even, since fixing just
one endpoint of an edge never helps.  It equals $4q$ when $n\le2q+2$.
Otherwise it is at least $2m+2q$ by applying the second condition to $J$
together with each unused label.  This lower bound is sharp.  Give
each unused label a loop and fix both ends of that loop.  The upper
extreme $4m$ is attained by making each unused label two parallel
edges between different components of the selected forest.  Fixing
just one of these edges cannot create a cycle with $J$.
For a typed solver correct at the given dimensions, the support
constructed above is such a certificate. Hence these lower bounds
apply to the load count. See \code{GMP.Locality.Inputs} and
\code{GMP.Locality.AttainArray}.

Feasibility of the proposed selection matters in both this test
and the definition of tightness. On vertices $0,\ldots,8$ take
four pairs in order, with labels $0,\ldots,3$,
\[
           (01,02),\quad (01,03),\quad (01,04),\quad (56,78).
\]
The set $J=\{0,3\}$ is optimal, since at most one of the first
three labels can be used. With $T=\{1,2,3\}$ we have
$|J\triangle T|=3$ and $|T|-|J|=1$. Fixing all endpoints of $T$
satisfies both conditions with $q=3$. Indeed $n=2q+3$, and the only
set of four labels contains two fixed copies of $01$. These same
copies make $T$ infeasible. In particular $T$ gives no tight gain
at length three.

Here the two orders of the greedy pass give different optima.
The reverse pass finds $\{2,3\}$ but fails the stopping test.
Simplification preserves the input. The increasing pass finds
$J$, and Algorithm~\ref{alg:main} runs the one-round table at $\ell=\sqrt n=3$,
the two-round check and the four-round terminal search. All three
miss. See \code{Tests/Nine.lean} and \code{Tests/NineSchedule.lean}.

For the first greedy pass one can also read the lower bound directly
from the code.  Each of its $m$ iterations contains an ordered list of
$18$ operation classes including four endpoint reads.  The concatenation
of these lists is a subsequence of the trace, including when a later
test or the general solver is needed.  Theorem \code{GMP.sensitive}
retains the upper bound of \code{GMP.main} and proves at least $4m$
loads on every valid input, with no typing hypothesis on the continuation.
If all labels together form a forest, changing any one endpoint to
the other end of its edge forces a different mask.

The same scan can be followed through the explicit checks.
In \code{GMP.safeguarded} one program and one physical execution
give the conclusions of \code{GMP.safe\_access} and the following
additional guarantees. Construct $2$ by adding two ones and $4$
by doubling the result. In the scan this costs four extra operations
for the pair count and six per pair, including the bindings.
Let $A$ be the fixed initialization cost for the literals of the
cardinality test and the remaining code. Before inserting guards,
the extra cost is exactly $A+4+6m$. Since the original scan takes
at least $18m$ operations, a coefficient $C$ for the screened program
can be replaced by
\[
       \frac{15}{2}\left(\frac43 C + A + 4\right).
\]
At each of the four endpoint reads the guard loads the length, binds
it, compares the index and branches. All four tests pass since the
label lies in the input. Thus the physical trace contains, in order,
$m$ blocks of $18+6+16=40$ operations as a subsequence. These include
$4m$ loads of endpoints and $4m$ loads of lengths.
An operation class carries no address. To identify these loads
the proof in \code{GMP.Strict.Traversal} follows the calls and
loop states. At iteration $j<m$ the two edge reads start at
$4(m-1-j)$ and $4(m-1-j)+2$.
The example in \code{Tests/GuardedReads.lean} also checks the
four values supplied to the rest of the trial.
No layout hypothesis on the continuation is needed.

The checks preserve the order of growth on the grouped stars
of Section~\ref{sec:total}. To see why, let $L=|E|+A+4+6m$,
where $E$ is the original scalar trace. Let $b$ count operations
in the fixed-record convention at this intermediate stage.
Scalar expansion gives $L\le\kappa b$ for a fixed $\kappa$.
A rejected read of a wide record can become cheaper.
Nevertheless inserting the guards and using appends in place
of fills costs at least $b$ scalar operations. Each rejected
access or division still pays for its test. The other instructions
retain their fixed-record charges, and the fill loop pays for each
write and iteration. The translated loops stop in the same
iterations because the guards preserve the values.
Replacing the sparse routines can shorten a block by a factor
of at most twelve, from 24 operations to two on a rejected read.
Thus the final event list $E_{\rm safe}$ satisfies
\[
    |E|\le L\le 12\kappa\,|E_{\rm safe}|,
    \qquad 2|E_{\rm safe}|\le 15L .
\]
The first comparison follows from the induction in
\code{Tests/GuardCosts.lean}. The theorem
\code{GMP.Execution.Floor.stable} there also gives the reverse
bound with coefficient $15/2$. In \code{Tests/Sharp.lean},
\code{GMP.Sharp.tight} fixes one checked program for all inputs
and proves the two estimates on the grouped stars.

\paragraph{Costs in the solver.}%
\proofbookmark{2}{Costs in the solver}%
The nested record in \code{GMP.Near.Owners.Window.work}
has 39 scalar fields.
Each successful exchange costs $3+2\cdot39=81$.
Taking the record out and putting it back around the intervening
computation, with the two assignments, thus costs 164 operations
in addition to the computation itself. The corresponding
fixed-record overhead is 12. The proof in \code{Tests/Owner.lean}
works for an arbitrary intervening program of the required type.

The Boolean relations in Section~\ref{sec:search} illustrate
the difference between a matrix operation and a scalar access.
Suppose two relations on $K$ slots have already been encoded
and the three tables prepared. To return the number $A$ of
their Boolean product, form the address by a multiplication
and an addition with two assignments, read 27 scalar fields
and bind the row. This takes 32 operations. To exhibit an
occupied cell of that product, read all 27 fields of the row
for $(A,A)$ and take its intersection witness. The same 32
operations, subtraction of one
from the stored witness, quotient and remainder, an index comparison
and the remaining assignments take 41 operations in all.
The flag distinguishes an empty product. Including the binding
between the two procedures gives $32+1+41=74$ operations.
Checking the two array indices and the two divisors gives
$74+2\cdot4+2\cdot2=86$. Both traces are proved in
\code{Tests/Lookup.lean}.

The program in \code{Tests/LookupSetup.lean} starts instead
from $n$ and the two local relation numbers. It computes the
parameters, builds all three tables and pays one assignment
before the 86 operations. The full scalar count is $o(n)$
uniformly in the two numbers, by the preprocessing estimate
and the $O(w)$ cost of the parameters. This is a calculation
for the prescribed $K$. Reading and encoding a relation given
entry by entry is separate work.

In the fixed-record notation, the bound for the
increasing-order greedy pass on the nonempty reduced graph
with $n$ vertices and $m$ pairs is $15+10n+94m+28mw$ operations,
including initialization, with $w=\lceil\log_2(2n)\rceil$.
The reduction and restoration of the original labels cost at most
$131+65n_{\rm in}+636m_{\rm in}$. We count the initial stopping
test separately below.

The calculation with two nested cuts on seven vertices in
Section~\ref{sec:short-support} can also be checked with
\code{examples/crossed.py}. It constructs both insertions
in the specified order, checks all 16 local choices and
verifies the unique crossing and the two surviving labels.
The direct calculation in \code{Tests/Crossed.lean} checks
the two greedy orders, the insertions and all 16 local choices
in the Lean kernel. In particular, \code{GMP.Crossed.one\_crossing}
checks the matching for $Q$ and
\code{GMP.Crossed.projection\_matters} checks both sums for $Q'$.
These are local checks with the stated source choices.
On four copies the additional span test below would already
stop before the search, since the decreasing scan takes
$B,F,L$ in each copy and these six edges span it.

\paragraph{Cost of simplification and lifting.}%
\proofbookmark{2}{Cost of simplification and lifting}%
Let $N,M$ denote the original numbers of vertices and pairs,
and $a,k$ the corresponding numbers after simplification.
We count the wrapper in the fixed-record convention. The
initial reverse scan, if present, is charged separately.
Each of the four stable passes costs
$15+11N+86M$. Indeed, reading and normalizing a pair and
projecting one digit takes 30 operations. These comprise 18
for the pair, two for orienting each edge, four for ordering
the edges, and four assignments. Including the loops
and initialization, counting takes $5+3N+40M$, the prefix
scan takes $2+8N$, and scattering takes $6+46M$.
There are two intervening assignments. Initializing the
array of labels costs $7+7M$. With four further assignments
the ordering costs
$71+44N+351M$.

For a sorted label at position $i$, look up the keys at
$i$ and $\max(0,i-1)$. This includes a label read and
an assignment per key. Test that $i=0$ or the keys differ,
and that the current key is usable. This takes
$2\cdot31+1+19+15+5+1=103$ operations, including five
assignments and the last conjunction. For an endpoint slot
$j$ test the retained bit at $\lfloor j/4\rfloor$ in five
operations. Each positive marking test adds a read, an
assignment and a write. There are $k$ such tests among the sorted labels and
$4k$ among the original endpoint slots, even with repeated
vertices. Thus marking both sets, including ordering, costs
$83+47N+492M+15k$. Numbering $s$ marked elements among $d$
entries costs $7+12d+6s$. Rewriting the graph costs $6+80k$.
Combining both numberings and the rewrite with three assignments
gives the simplification cost
\[
   106+59N+504M+101k+6a .
\]
For $k>0$, require a returned mask of size $k$ and let $q$ be
the number of selected pairs returned by
the reduced call. Lifting preserves this number. Converting
the reduced Boolean array costs $5+9k$,
scattering the result costs $7+3M+6k+3q$, and conversion to
the final Boolean array costs $5+10M$. The empty case skips
the reduced call, makes a fresh zero array for $3+3M$
operations and pays the same final conversion. In both branches
add four for testing emptiness and two assignments after
simplification and before final conversion. For $k>0$ add
one assignment before the first conversion and one before
scattering. Thus the total outside the reduced call is
\[
  \begin{cases}
    120+59N+517M,& k=0,\\
    131+59N+517M+116k+6a+3q,& k>0 .
  \end{cases}
\]
This gives the bound $131+65N+636M$, with equality precisely
when $M>0$, $a=N$ and $q=k=M$. For instance, take disjoint
two-edge paths, one per pair. The equalities in
\code{GMP.Compact.exact} and \code{GMP.Compact.exact\_outer}
use the reduced and original masks, respectively. See also
\code{Tests/Stable.lean}.

\paragraph{Proof structure.}%
\proofbookmark{2}{Proof structure}%
We indicate where to find the principal steps.
\begin{itemize}
\item \code{GMP.Search.freeze} obtains the frozen state and its
dual price certificate from the reference search at a valid
length. The \code{freeze} clause of \code{GMP.Search.Schedule.Correct}
relates the charged call to this state. The construction uses the
search and exchange theorems
in the Lean development of \cite{M}. They are applied to the
binary incidence matrix of the reduced graph. The component
roots are identified in \code{GMP.Search.Roots.chart\_active}.
For the reduced dimensions $n,m$, \code{GMP.Tree.setup\_spec}
bounds the initial tree data by $52+57n+224m$ operations in
fixed-record notation, and
\code{GMP.Search.Change.RootIds.build\_spec} bounds listing
the sources by $7+13n$.
\item The two tests in \eqref{eq:directions} have recursive
formulations. \code{GMP.Panels.Short.Vital} follows a nonzero
entry at each level down to an active source.
\code{GMP.Panels.Board.Possible} follows nonsingular two-by-two
minors to two distinct active sources. The direction names of
\code{GMP.Panels.Direction.possible\_iff} occur only in the proof.
The procedure maintains the coarser colors of
Section~\ref{sec:compare}.
\item The checked procedures include simplification, restoration
of the original labels and greedy initialization. For an edit
of the digit reduction, \code{GMP.Queries.Digit.System} gives the
recurrence $C_0=1$, $C_{j+1}=54+3C_j$ for the lists with
explicit output tables. The searchable implementation in
\code{GMP.Queries.Net.Search} includes the updates of the index
and the notifications of changed representatives. If the
terminal index has allowance $r$, its recurrence is
$D_0=r+2$, $D_{j+1}=69+3D_j$ in fixed-record notation.
In closed form these allowances satisfy
\[
  C_j=28\cdot3^j-27,\qquad
  2D_j=(2r+73)3^j-69 .
\]
Thus for a fixed digit depth the multiplier of $r$ is independent
of the input even if $r$ varies. Such multipliers can be extremely
large.
\item \code{GMP.Refresh.Frame.swaps} proves the pivot identity.
In \code{GMP.Panels.FrozenChart.Bag} the theorems
\code{regular\_K} and \code{lookup\_entry} apply it and the tour
representation to the completed basis of a batch.
The theorem \code{tree\_residual} converts the Schur expression
of \eqref{eq:probe} to the current-tree expression.
\item \code{GMP.Four.Scene.Sound.resolve} proves the three conclusions
of Lemma~\ref{lem:four} from the head and color conditions at
one date. The theorem \code{GMP.Four.Scene.Seal.move} transports
the invariant of a repaired pairing. The corollary
\code{GMP.Four.Scene.once} rules out a second repair.
In the application,
\code{GMP.Records.directions} verifies the required conditions
on the successive boards. The theorem
\code{GMP.Records.short\_program} supplies a checked batch procedure
for $\ell\le n^{1/8}$. Given the frozen search data, it constructs
the numerical index and returns the updated mask and the cap bit.
It bounds the cost of this same call.
\item For intermediate lengths, the proof in
\code{GMP.Correction.History} inducts on the actual sequence of
pivots. A scalar function constant between consecutive thresholds
accounts for the change of each surviving column. These functions
serve as witnesses in the proof of the search rule and take no
space in the implementation.
The theorem \code{GMP.Press.two\_name\_program} supplies the
batch procedure in the range $n^{1/8}<\ell\le n^{3/13}$.
It charges the two physical copies, each search, the changes to
the tour and the calls made by the numerical directory.
\item \code{GMP.Third.three\_name\_program} handles the range
$n^{3/13}<\ell\le n^{1/2-1/2000}$. The construction
\code{GMP.Panels.Thick.device} supplies both the corrected
coordinates and the individual entries. Its proof charges the
initial tables, preparation at each change of state, rank
queries and the two mixed products.
Here \code{GMP.Capped.table\_spec} verifies the minimum in
Table~\ref{tab:policy}, at a cost of at most nine additional
fixed-record operations.
The allowance \code{GMP.Time.jUnit} uses the untrimmed integer
$x$ found by bisection. Since $b\le x$, \code{GMP.Time.cap\_budget}
gives $n^{1/64}\ell b^{5/2}\le n^{1/64}\ell x^{5/2}\le n$.
The fixed contacts use $b\ell^2\le n$ with the actual cap, and
\code{GMP.Capped.count\_j3} counts batches with the same cap.
In \code{GMP.Capped.split\_sum} these charges are separated
from the other lengths. The trace \code{GMP.Capped.away}
keeps all deficits but has empty lists in the third range.
Thus the older single-cap count is never applied to a batch
with a reduced cap.
\item The integer test $B^{10000}\le w$ of Table~\ref{tab:policy}
selects the last two batch procedures. Its positive branch uses
\code{GMP.Sunrise.packed\_program} and its negative branch uses
\code{GMP.Sunrise.plain\_program}.
The two orientations use separate mutable search lists and
share the color data. The proof charges the initial construction,
the successive choices of a row, the writes at each pivot and
the transition to the next numerical state.
\item \code{GMP.Search.U1.correct} handles the length test, a
shortest improvement or a report of optimality, a frozen
prefix, and the two states around a successful round.
In \code{GMP.Search.Ordered.Input.measured} the state and
endpoints agree with the reference execution for any requested
number of rounds. The companion theorem \code{measured\_span}
multiplies the per-round allowance by the elapsed round count.
A request for $\lfloor n/2\rfloor$ rounds that hits in round
$j$, numbered from zero, pays for $j+1$ rounds in addition
to setup. The search constructs its own lookup tables.
In \code{GMP.Search.Audit}, \code{relations} includes all
three copies of the relation table, \code{relay} bounds the
number of relay addresses by $2(10000n^4)^{11}$, and
\code{daily} bounds the powers used in the radix passes.
\item \code{GMP.Panels.Shelf.solver\_of\_clients} combines these
searches with the five batch procedures and the summation of
Section~\ref{sec:total}. In \code{GMP.Capped.Laws.tally} the
report records only successful single augmentations beyond
the cutoff. The final miss is charged separately as
\code{finalCheck} and included once in the total.
In \code{GMP.Panels.Shelf.assemble}
the five procedures, a common logarithmic exponent and a common
coefficient are chosen before the dimensions, graph, selection
and search history are quantified. The theorem \code{GMP.uniform\_solver}
supplies all the implementations, including the return to the
original labels.
\item \code{GMP.screened} puts the initial stopping test in front
of that algorithm and \code{GMP.Screen.solve} gives the statement
on the original flat array.
\end{itemize}

\paragraph{Uniqueness in the registration records.}%
\proofbookmark{2}{Uniqueness in the registration records}%
The search bound uses persistence of old paths. A supplementary
theorem verifies the stronger uniqueness assertion of
Section~\ref{sec:search} directly on the records.
Fix valid station data and a sequence of $t$ legal terminal
registrations with distinct pins and consecutive numbers starting
at one. Each registration starts with two empty arrays. For
the proof concatenate the records of each kind in their order
of emission, including the initialization. In the directed
array a witness lists the intermediate pins of a nonempty
walk in reverse order. In the ticket array it specifies a site
and a history row in which the two names occur and their
stored samples pass the local edge test. In particular, two
inherited samples do not pass. In the namespace
\code{GMP.Search.City.Sequence}, \code{measured} in
\code{Tests/CityProof.lean} proves that each contact has exactly
one such witness and that a noncontact has none. It bounds the
sum of the call costs and the two array lengths by the startup
allowance plus $t$ times the registration allowance, in fixed-record
units. Each repeated record contributes to length.
In the actual search \code{Coffer.push} sends the two new
arrays immediately to the calendar. The supplementary proof
in \code{Tests/CityUpload.lean} preserves uniqueness in that
operation, charging both calls and twelve more operations.
The theorem \code{stable} in \code{Tests/CityPrefix.lean} identifies
the witness for an old pair before and after any further legal
registrations. Both arrays grow by appending, so the old witness
persists and uniqueness rules out every other one.

\paragraph{A complete execution on five vertices.}%
\proofbookmark{2}{A complete execution on five vertices}%
The procedure \code{GMP.Screen.compile} takes a continuation
and performs the initial stopping test. The function
\code{GMP.Screen.probe} returns the answer and operation list
when this test succeeds. By \code{GMP.Screen.exact\_run}, these
are the result and \emph{entire} list of the combined procedure
for every continuation. On failure the continuation receives
the unchanged graph. Its operations follow the branch guard.

Here is a direct count. Write $N=n_{\rm in}$, $M=m_{\rm in}$
and let $D_i$ count strict parent links traversed in the four
walks of trial $i$. All four walks precede either link and
are made also on rejection. A walk of depth $d$ uses two
operations to read and bind the length, seven per strict step
and six at the root. Thus it costs $8+7d$. The four walks
and six assignments connecting them cost $38+7D_i$.
The reverse index takes four operations, reading the pair
takes 18, planning the links takes 13, testing the edges and
branching takes ten, and there are three more assignments.
The trial body therefore costs $86+7D_i$, plus 31 for
updating the two links and the mask on acceptance.
Put $D=\sum_iD_i$. Including array initialization and loop
control, the first scan costs $14+10N+91M+31q+7D$.
The scan of the mask and the size test cost $14+5M+2q$.
Two assignments and the last guard give the total
\[
 31+10N+96M+33q+7D
   \ \le\ 32+10N+105M+28M\lceil\log_2(2N)\rceil
 \qquad (N>0),
\]
since $q\le M$ and each depth is at most
$\lceil\log_2(2N)\rceil-1$. The theorem
\code{GMP.Screen.exact\_price} gives the exact count through the
guard on either branch. On a hit \code{GMP.Screen.observed\_price}
identifies this with the complete cost.

The counts by operation are also exact. The rows give the
coefficients of $1,N,M,q,D$ for the original stopping test,
including the final branch.
\[
\begin{array}{lrrrrr}
 &1&N&M&q&D\\ \hline
 \text{arithmetic}&3&3&9&3&1\\
 \text{comparison}&2&0&9&1&1\\
 \text{Boolean operation}&1&0&3&0&0\\
 \text{load}&2&0&15&6&1\\
 \text{store}&0&3&1&5&0\\
 \text{assignment}&16&1&43&17&2\\
 \text{guard}&7&3&16&1&2
\end{array}
\]
Neither field operations nor field zero tests occur in this
part of the program. The proof in \code{Tests/Profile.lean}
sums arbitrary natural weights over the actual event list
and specializes to the indicator of each class.

For the three pairs on five vertices in Section~\ref{sec:intro},
the sums $D_i$ in trial order are $0,1,4$. The result is
\code{011} in 470 operations. Reversing the input gives
$q=1$, $D=3$ and a call to the continuation after 423
operations.

The tie rule on the second edge can affect the bill. On five
vertices take $(02,04),(01,23)$ in this order. In the reverse
scan, the second pair gives parent links $0\to1$ and $2\to3$.
The four depths at the next trial are $1,1,1,0$. Writing $32$
in place of $23$ changes these depths to $1,0,1,0$. Both runs
return \code{11}. The event count drops from 360 to 353.

In the example on page~\pageref{par:two-updates}, the first
branch must fail on one copy. Even the unique optimum has only
eight pairs, and $2\cdot8+2<19$. The file
\code{examples/two\_updates.py} checks the calculation for the
specified choices, including all eight pivots and all 64
cofactor tests in the maximal shell. In \code{Tests/Nineteen.lean}
we prove the distance seven and uniqueness of the optimum.
For the solver certified by \code{GMP.screened}, both the solver
and its continuation must return
\code{000000011111111} in the order shown and
\code{111111110000000} in reverse order, regardless of how the
algorithm breaks ties. In the second order the first branch
selects only the original six pairs before calling the continuation.

\paragraph{Why the two input sizes matter.}%
\proofbookmark{2}{Why the two input sizes matter}%
With the continuation analysed in Section~\ref{sec:total},
the first scan can take longer than the reduction and all
subsequent work combined. Set $s=2^h$ with $h\ge1$.
Use two disjoint copies of $0,\ldots,s-1$ and an isolated vertex.
Write a pair by specifying one edge, with its copy understood.
We describe the \emph{trial} order, the reverse of input order.
For an interval of size $2^j>1$, process its left half and
then its right half recursively, then join their last vertices,
left endpoint first. A singleton needs no trial.
On both copies each join is accepted at equal sizes between
roots. The new root is the rightmost vertex. Thus the first
$s-1$ trials use no strict steps. The parent chain from
vertex $0$ in each copy consists of $2^j-1$ for
$j=0,\ldots,h$, in order. Vertex $1$ is the second vertex
of this chain. Their depths are therefore $h$ and $h-1$.

Now offer $s^2$ further copies of the pair for $01$.
There is no path compression, so every rejection adds $4h-2$
to $D$. Thus $N=2s+1$, $M=s-1+s^2$, $q=s-1$ and
$D=(4h-2)s^2$. The mask is optimal, since at most one of
the $1+s^2$ copies of the first pair can be taken. The
test has cost $\Theta(s^2\log s)$ and fails, as $N>2q+2$
and $M>q$. Simplification leaves
$s-1$ pairs on $2s$ vertices. The continuation including
simplification costs $O(s^2+s^{3/2}\log s)=O(s^2)$.
In the notation of Section~\ref{sec:total},
$A=2s-1$ and $\lfloor\log_2 A\rfloor=h$. The ratio
$D/(4Mh)$ tends to one, so even the leading coefficient
in this upper bound on the number of traversed links is sharp.
See \code{Tests/RawUpper.lean} for the bound. The file
\code{Tests/RawScan.lean} verifies the exact first charge,
the miss for every $h\ge1$ and the impossibility of
\eqref{eq:simplified} for this initial test. It also shows
that any nonnegative rational coefficient below four fails
for arbitrarily large numbers of surviving types.

\paragraph{Further stopping tests.}%
\proofbookmark{2}{Further stopping tests}%
The original size test can fail even if the greedy forest
has maximum size. Another sufficient condition is that the
endpoints of every input edge belong to the same component
of this forest. Indeed, summing the incidence columns along
the connecting path expresses each input column in the span
of the chosen ones. If $q$ pairs were selected, this space
has dimension $2q$. Any feasible $k$ pairs contribute $2k$
independent columns to the same space, so $k\le q$.

For each pair, read its four endpoints and find their roots.
Compare the roots of each edge separately and update a flag by two
conjunctions. This costs $18+(38+7D_i')+7+3$ operations
before loop control, where $D_i'$ is the total depth for the
four walks in the final forest. Thus the additional scan costs
$O(M\log(2N)+1)$ for $N>0$. We check the forests obtained
in decreasing and increasing order, stopping at the first
success. Each check includes the cost of constructing its
forest from the original input. On the nineteen-vertex
example on page~\pageref{par:two-updates}, including the
first size test, this takes $2212+3541=5753$
operations in the order shown and $2104+3360+3481=8945$
in reverse order.

One can also guarantee a complete executable branch on every
instance with at most $L$ pairs, for any fixed $L$.
After the other tests, compare $M$ with $L$. If $M>L$, return a
failure flag and an all-zero mask which the caller discards.
This takes $7+3M$ operations plus two for dispatch.
Otherwise form $2^M$ by $M$ doublings. For trial number $j$ from
zero to $2^M-1$ start with an empty forest and $x=j$.
For each label in increasing order, save $\lfloor x/2\rfloor$
and test whether $x\bmod 2=1$, using the old $x$.
These two arithmetic operations, their assignments, the
comparison and the branch cost six before loop control.
Try the label on a positive test and use the saved quotient
for the next label. Count the selected pairs in the returned
mask and keep the best mask. Every subset occurs in a trial, and
every feasible subset is accepted in its own trial. For
fixed $L$ this costs $O(2^L(N+M\log(2N)+1))$ when $N>0$.
No operation processes several bits of a mask at once.
If the tests all fail, the algorithm continues on the
unchanged input.

Theorem \code{GMP.observable} gives this variant with the same
asymptotic bound for each fixed $L$. The tests are composed
in the original scalar language. In \code{GMP.Shortcut.inspect}
one can read off their separate traces. On a success their
concatenation gives the entire trace of the resulting solver.
For $N>0$ put $W=\lceil\log_2(2N)\rceil$. The length of
this concatenation, up to the last test attempted, is at most
\[
   \bigl(5+8(2^L+1)\bigr)(32+10N+105M+28MW).
\]
Indeed each of the two spanning checks costs at most twice
the second factor. The first test uses at most one copy,
and the last at most $8(2^L+1)$ copies. For $M\le L$,
\code{GMP.Shortcut.complete} proves this bound on the
\emph{whole} execution independently of the continuation.

For example, take the four pairs $(04,14)$, $(01,02)$,
$(13,34)$ and $(12,24)$ on five vertices. Adding any
other pair to the first gives a triangle. Combining the last
with the second or third gives respectively a triangle or a
four-cycle. Only the middle two pairs together give a forest,
the path $2,0,1,3,4$. Both greedy orders stop with one pair.
At $L=8$ the tests take $540+833+803+5511=7687$ operations.
The mask is \code{0110}. See \code{Tests/Stopping.lean}.

The last three counts can also be read directly from the
forests. In a spanning test put $D'=\sum_iD_i'$, and use
$D$ and $q$ from the scan in its own order. With
$\gamma=159$ for decreasing order and $155$ for increasing
order the total through dispatch is
\[
 18+10N+\gamma M+31q+7(D+D').
\]
The endpoint check adds $1+68M+7D'$ and the change of
order saves four operations per label. In this example
$(D,D')=(6,8)$ and $(5,7)$, respectively.

In trial $j$ of the last test let $p_j$ count offered labels,
$q_j$ accepted labels and $D_j$ strict steps on all offers.
The trial, including the incumbent comparison and loop
control, takes
\[
 17+10N+16M+82p_j+33q_j+7D_j .
\]
The coefficient $16$ counts three operations per initial mask
entry, eight to choose whether to offer the label, and five to
count the result, including loop control. Each offer uses the
increasing-order body. Acceptance adds 31 operations there and
two more in counting. Since $2\sum_jp_j=M2^M$, inclusion of
setup and final guards gives
\[
 13+7M+2^M(17+10N+57M)+33\sum_jq_j+7\sum_jD_j .
\]
Call the labels $A,B,C,D$ in the displayed order.
Every nonempty mask takes at least one pair.
Only \code{0110} and \code{0111} take two.
With $A$ offered, the remaining labels when offered use
respectively $3,1,1$ strict steps, each in four masks.
Without $A$ but with $B$ offered, $C$ costs no strict steps
and $D$ costs two without $C$ or three with $C$.
Without either $A$ or $B$ only \code{0011} contributes,
with two steps. Thus $\sum_jq_j=15+2=17$ and
$\sum_jD_j=4(3+1+1)+2+3+2=27$, giving $5511$.
Theorem \code{GMP.Shortcut.exact\_price} adds precisely the
attempted charges, followed by the cost of the continuation
on the original input if all four tests fail.

One distinction in the example with costs 360 and 353 is
important. A permutation $\pi$ applied to every endpoint,
preserving all positions in the array, leaves the mask, flag
and ordered list of event classes of each of the four tests
unchanged. Initially corresponding vertices have corresponding
parents and equal sizes. The two walks from $v$ and $\pi(v)$
then stop at the same time. The size and tie rules preserve the
correspondence on every successful link. Hence the frozen scans
also agree. Trial numbers refer to labels, so the same argument
applies to each restricted scan and the same incumbent survives
each comparison. On four failures the two continuations receive
their respective original arrays. Only the common prefix of
events is guaranteed in that case. See \code{Tests/VertexNames.lean}.

\paragraph{Testing after simplification.}%
\proofbookmark{2}{Testing after simplification}%
We can instead simplify first and apply the four tests
to the retained labels. Recall that $a,k$ are the reduced
dimensions, and write $q$ for the final number of selected
pairs. For each fixed $L$, the cutoff now concerns $k$,
independently of the input multiplicities. Keep the original
labels of the survivors in a separate array during this call.
If $k=0$ return an all-zero mask of length $M$ directly.
Otherwise the inner program uses the four tests on $a$ vertices
and $k$ pairs, with the general procedure as continuation.
Its cost is bounded by a constant times $a+k\sqrt a\log(2a)$.
Together with the cost of the wrapper this gives both
\eqref{eq:U3} and \eqref{eq:simplified} for one execution.

The wrapper in \code{GMP.Compact.wrapper\_spec} is executable
scalar code. Each stage of the stable reduction is accompanied
by a proof that replacing its event list by its length recovers
the specified value and cost. All arrays in this wrapper have
one field per cell. The inner program keeps its full scalar
log even when it uses larger records.

On a miss of all four tests the cost through the transfer
to the continuation is the sum of the four charges and
\[
       111+59N+504M+101k+6a.
\]
The constant includes one assignment, the three operations
to test for an empty reduction and the branch. After the
continuation returns, restoring the original labels and
linking the calls takes $20+13M+15k+3q$ operations.
If one of the four tests succeeds the same restoration
applies to its mask.
The observer in \code{GMP.Compact.probe} emits the prefix
through the transfer on a miss, or the entire execution
including restoration on a hit.
Theorem \code{GMP.Compact.execution} identifies these lists in
order by composing the traces at the actual call site.
Theorem \code{GMP.compact} gives one procedure with the
exact count and both asymptotic bounds. When $k\le L$,
\code{GMP.Compact.complete} proves that every continuation
gives the same answer and event list.

For example, take the preceding four pairs three times, in
the same order, and add eleven isolated vertices. Now
$(N,M,a,k,q)=(16,12,5,4,2)$. The first four labels survive
and the two middle ones are returned. At $L=8$ the
cutoff permits enumeration since $k=4$. The wrapper costs
$7537+242=7779$ operations in addition to the $7687$
for the four tests. The output is \code{011000000000}
at cost $15466$. With the tests on the original labels,
all four fail. Each greedy order takes
only one pair, neither forest spans the input columns, and
$M=12>L$.
This example can be run with \code{examples/Simplified.lean}.

For a check of resumption, \code{Tests/Cutover.lean} uses
the same input with $L=3$. All four tests fail. The observer
pauses at operation $9734$. For this example alone, supply
a continuation that enumerates subsets of the four surviving
labels. It costs $5511$, and returning the answer costs a
further $242$. The total $9734+5511+242=15487$ includes
$9+3\cdot4=21$ extra operations for the unsuccessful cutoff
test. The identities \code{GMP.Compact.miss\_trace} and
\code{GMP.Compact.resume\_trace} give the order of events.

\paragraph{An input-dependent cutoff.}%
\proofbookmark{2}{An input-dependent cutoff}%
One can observe complete runs with an unbounded number $k$
of retained labels, even when all three greedy tests fail.
Keep $L\ge0$ fixed and put $S=1+N+M$, $d=\max(k-L,0)$.
Starting at $S$, take $d$ integer quotients by four.
If the final quotient is positive, permit the fourth test to
enumerate all masks. Otherwise keep the cutoff $L$ as before.
This permits enumeration precisely when
\[
    4^d\le S,\quad\text{or equivalently}\quad
    k\le L+\lfloor\log_4 S\rfloor .
\]
The power need never be formed. Each division uses one
arithmetic operation, an assignment, a guard and an increment.
Computing $S$ and $d$ costs five operations each, plus
two assignments. The loop and positivity check use $4d+3$,
including the final loop guard. An assignment and a branch
bring the additional cost to $17+4d$. This test precedes even
the check for $k=0$. The two bodies are fixed.
On the permitted branch the last test
compares $k$ with itself, so its complete list of operations
agrees with that at a fixed cutoff equal to the current $k$.
The comparison in \code{GMP.Adaptive.compare\_run} applies
to any continuation.

To see that the resulting procedure still satisfies both
bounds, suppose $4^d\le S$. Put $w(0)=0$ and
$w(a)=\lceil\log_2(2a)\rceil$ for $a>0$.
Since $a\le4k$ and $w(a)\le2a$,
the four tests, including dispatch, use at most
\[
 (5+8(2^k+1))(32+10a+105k+28k\,w(a))
 \le 21\cdot2^k\cdot224(k+1)^2
 \le 14112\cdot4^k .
\]
Here $(k+1)^2\le3\cdot2^k$, by induction starting at $k=2$
and checking the first two cases separately. Thus $4^k\le4^L S$
bounds even the square of the trial count. Since $d\le k\le M$,
the wrapper and extra test together use at most
$131+65N+636M+17+4d\le640S$. This gives $(640+14112\cdot4^L)S$
as an upper bound
for the entire run. In the other case the added $17+4d$
is linear and the old bound applies. See \code{GMP.adaptive}
and \code{GMP.Adaptive.complete}.

\paragraph{When the volume test reaches enumeration.}%
\proofbookmark{2}{When the volume test reaches enumeration}%
Suppose simplification leaves $t\ge1$ disjoint copies of the
four-pair example, preserving the displayed order
and endpoint slots in each copy. Labels of different copies
may be interleaved. Then $a=5t$, $k=4t$ and $q=2t$.
Both greedy orders take $t$ pairs, with $5t>2t+2$.
Neither forest spans a copy. The first three tests therefore
cost $31+509t$, $18+815t$ and $18+785t$.
Each mask on a single copy occurs $16^{t-1}$ times in the
enumeration. Parent links never cross between copies.
Thus $\sum_jq_j=17t16^{t-1}$ and
$\sum_jD_j=27t16^{t-1}$. When $4^d\le S$ the entire execution costs
\[
 228+59N+517M+2637t+4d+(272+5198t)16^{t-1}.
\]
Otherwise the observer pauses at the transfer after
$204+59N+504M+2555t+4d$ operations. A successful volume
test implies $2^k\le 2^L\sqrt S$, with $S$ measured before
simplification. When enumeration is reached here, the trial
limit $2^k$ has $4t+1$ bits, while $\lceil\log_2(2a)\rceil$
is only $O(\log(2t))$. The limit fits in $O(\log S)$ bits
for fixed $L$. Each trial reads one digit per label and
the winning mask is kept in a Boolean array.

For every $S\ge10t$ these counts occur on a connected
loopless input of maximum degree at most five with no
repeated pair types.
Set $N=\lfloor S/2\rfloor$. Make each new link a pair of
parallel edges, which disappears on simplification. Join
vertex $0$ of each copy except the last to vertex $3$ of
the next. From vertex $0$ of the last copy extend a path
through $N-5t$ new vertices. If $S$ is odd, add the missing
link $23$ in the first copy, also doubled. Thus $M=N-1$ for
even $S$ and $M=N$ for odd $S$. The original degrees in each
copy are $3,4,3,2,4$, so the degree bound holds with both
edges of every link counted. Taking $S\ge\max(10t,4^d)$
forces enumeration for arbitrarily large $t$.

For $t=1,L=2$ the inputs $S=15,16$ both have seven labels.
With the four original labels first, the observer pauses at
$6708$ operations for $S=15$ and returns \code{0110000} after
$12434$ for $S=16$. Resuming the first run with the four-label
enumeration gives $6708+5511+177=12396$ operations. See
\code{Tests/Connected.lean}.

The same threshold can be crossed just by adding isolates.
Take just one copy, $L=2$ and a total of $10$ or $11$
vertices, using isolates. The reduced graph is identical.
Now $4^d=16$, and $S$ changes from $15$ to $16$.
In the first case the observer stops at the transfer
after $5373$ operations. In the second it returns
\code{0110} after $11060$ operations. Both counts include
the additional $25$. See \code{Tests/Adaptive.lean}.

The same load lower bounds from endpoint certificates apply
on successful observations in the last two variants, even
without a layout hypothesis on the unused continuation.
To see this, fix an observed success of length $t$. In the proof
attach a continuation of the correct layout preceded by $t+1$
assignments that leave the input unchanged. The successful run
is identical for every continuation. Apply the observation
argument to this particular program. Any valid completion
off its set of protected positions must give the same log.
A transfer to the replacement continuation would exceed $t$
operations. Hence every such completion gives the same
successful observation and the same optimal mask. The
assignment count is used only in the proof. No procedure
reads its own trace. See \code{GMP.Locality.Bounds}.

\paragraph{Scope and examples.}%
\proofbookmark{2}{Scope and examples}%
Theorem~\ref{thm:main} is an existence result with a scalar
operation bound. It gives no estimate of proof checking time,
bit complexity or physical storage. The local relation table
alone has at least $2^{2048}$ entries.
The file \code{examples/Screen.lean} runs the initial test.
The file \code{examples/Certified.lean} includes the further
tests with $L=8$. If a stopping test succeeds, the count
covers the entire run of the corresponding solver. Otherwise
it covers the prefix through the transfer to the continuation.
The option \code{-{}-events} prints these operations in order.
For small inputs the repository includes a separate exact solver using numerical
tables, with optimality theorem \code{GMP.Batch.maximum}.
The sparse time bound makes no use of this solver.

\Needspace{21\baselineskip}
\paragraph{Reproducibility.}%
\proofbookmark{2}{Reproducibility}%
The companion project is in the \code{graphic-matroid-parity}
directory of \code{tomabou/math}.
\begin{center}
\small\url{https://github.com/tomabou/math/tree/main/graphic-matroid-parity}
\end{center}
\noindent
The link above follows the \code{main} branch. For the proof inputs,
check out \href{https://github.com/tomabou/math/tree/c3d168765d78454c491ab5cd581886c3f1e038ca/graphic-matroid-parity}{commit \code{c3d168765d78}}
and run the commands in its \code{graphic-matroid-parity} directory.
Use \code{bash replay.sh -{}-check-files} for the inventory check alone.
The project pins Mathlib to
\code{d13f23b723b8a846827a245b89c10fc7d3f11612}
and the formalization of \cite{M} to commit \code{e239aabf281d}.
Run \code{bash replay.sh -{}-fresh}.
This checks the manifest, builds the library, audits the local
declarations, verifies a restatement of the theorem, runs the
tests and replays the import closure of \code{GMP} in an
empty kernel environment. Running \code{bash replay.sh}
instead replays the local declarations over the external
dependencies. For a repeated name, this second check also
submits the displaced local proofs under a fresh name.
Both commands use the Lean kernel. The script
\code{scripts/Exclusions.lean} checks that no local declaration
skipped by replay as unsafe or partial is reachable from
\code{GMP.main}. See \href{https://github.com/tomabou/math/blob/c3d168765d78454c491ab5cd581886c3f1e038ca/graphic-matroid-parity/docs/Verification.md}{\code{docs/Verification.md}} for the
transcripts and \href{https://github.com/tomabou/math/blob/main/graphic-matroid-parity/docs/Referee.md}{\code{docs/Referee.md}}
for the numbered statements.
The \href{https://github.com/tomabou/math/blob/main/graphic-matroid-parity/docs/PaperIndex.md}{source index} links
printed names to Lean declarations. Its page and line numbers
refer to the corresponding manuscript in the repository.
The axiom dependencies of \code{GMP.main} are \code{propext},
\code{Classical.choice} and \code{Quot.sound}.
The following SHA-256 digest identifies \code{sources.sha256},
the inventory of local proof and verification inputs including
the dependency lockfile. The paper, documentation and generated
build artifacts are outside this inventory.
\begin{center}
\footnotesize\texttt{d889f18e11f558d3dadc6967572140f8e185d622cd0a03f52495e20ebe9b5d4a}
\end{center}

\paragraph{AI assistance.}
OpenAI Codex was used extensively in developing and checking the
mathematical arguments, refining the algorithm and its cost
analysis, preparing the Lean proofs, and drafting and revising
this manuscript. It also assisted with this editorial revision,
including the reading guide and comparison of input sizes.
We adapted the typesetting from the
\href{https://hexagonmath.org/src/2612.04817v1}{\TeX{} source of
Matoya's paper}~\cite{M} under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY~4.0}.
The Lean verification concerns the formal
statements. The exposition remains subject to independent review.

\clearpage
\begingroup
\linespread{1.045}\selectfont
\phantomsection\pdfbookmark[1]{References}{refs}

\endgroup
\end{document}